\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,enumitem,graphicx,microtype}
\usepackage[hidelinks,unicode,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\usepackage{etoolbox}
\BeforeBeginEnvironment{theorem}{\needspace{4\baselineskip}}
\BeforeBeginEnvironment{lemma}{\needspace{4\baselineskip}}
\BeforeBeginEnvironment{proposition}{\needspace{4\baselineskip}}
\BeforeBeginEnvironment{corollary}{\needspace{4\baselineskip}}
\DeclareTextSymbolDefault{\textsection}{OMS}
\DeclareTextSymbolDefault{\textbullet}{OMS}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lthm}{Theorem}
\newenvironment{lettertheorem}[1]{\renewcommand{\thelthm}{#1}\begin{lthm}}{\end{lthm}}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\gV}{\mathcal V}
\newcommand{\gP}{\mathbb P}
\newcommand{\gO}{\mathcal O}
\newcommand{\gH}{\operatorname{Hom}}
\newcommand{\gGr}{\operatorname{Gr}}
\newcommand{\gSym}{\operatorname{Sym}}
\allowdisplaybreaks[2]
\begin{document}

\title{Effective weak Malle and Manin bounds\\via arithmetic tensor geometry}
\author{Axiom Math}
\date{December 30, 2026}
\maketitle

\begin{abstract}
Recent work of Anthropic proved the upper bound $X^{1/a(G)+\varepsilon}$ of Malle's conjecture for number fields of bounded degree over $\mathbb Q$ with any Galois group $G$, together with the bound $\Delta^{\varepsilon}$ for the $\ell$-torsion in the class group of a number field of bounded degree and discriminant $\Delta$. Recent work of OpenAI proved an effective form of Vojta's height inequality, from which Barreto and Price deduced the upper bound $T^{1+\varepsilon}$ of the weak Manin conjecture for Fano varieties. This paper makes these bounds fully effective, in the sense that the factors $X^{\varepsilon}$ and $T^{\varepsilon}$ are replaced by explicit functions with constants that we compute. We prove that the number of extensions of degree $n$ of a number field $K$ with Galois group $G$ and discriminant of norm at most $X$ is at most $A\,X^{1/a(G)}\exp(C\log X/\log\log\log X)$ for all large $X$, where $A$ and $C$ are explicit and $C$ depends only on $n$ and the degree of $K$. For every $\ell$, the $\ell$-torsion in the class group of a number field of large discriminant $\Delta$ is at most $A\exp(C\log\Delta/\log\log\log\Delta)$, with $A$ and $C$ explicit in terms of $\ell$ and the degree. A smooth Fano variety of positive dimension over a number field, given by explicit equations, has at most $A\,T\exp(C\log T/\log\log\log T)$ rational points of anticanonical height at most $T$ for all large $T$, with computable $A$ and $C$, outside the union of its subvarieties whose Fujita invariant exceeds that of the variety, a closed subset that we compute. This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.


\end{abstract}

\section{Introduction}\label{intro:section}

Let $K$ be a number field, let $n\ge2$, and let $G\le S_n$ be a transitive permutation group. For $X\ge1$ let $N_K(G,X)$ be the number of extensions $L/K$ of degree $n$, inside a fixed algebraic closure, whose Galois closure has Galois group $G$, acting on the $n$ embeddings of $L$ over $K$, and whose relative discriminant has norm at most $X$. Malle conjectured that
\[
N_K(G,X)\asymp_{K,G} X^{1/a(G)}(\log X)^{b(K,G)-1},
\]
where $a(G)$ is the minimum, over the elements $g\ne1$ of $G$, of $n$ minus the number of cycles of $g$, and $b(K,G)\ge1$ is an integer defined by the conjugacy classes of minimal index \cite{malle-2002,malle-2004}. Kl\"uners gave a counterexample to the predicted value of $b(K,G)$ \cite{kluners-2005}. The weak form of the conjecture concerns only the power of $X$. It asserts that $N_K(G,X)\ll_{K,G,\varepsilon}X^{1/a(G)+\varepsilon}$ for every $\varepsilon>0$.

The analogous question for rational points concerns a smooth projective Fano variety over $K$ and the number of its rational points of anticanonical height at most $T$. Manin's conjecture predicts that this number is asymptotic to $cT(\log T)^{\rho-1}$, with $\rho$ the Picard rank, once the points of a suitable exceptional set are removed \cite{fmt-1989,batyrev-manin-1990,peyre-1995}. Batyrev and Tschinkel showed that the exceptional set cannot always be taken to be closed \cite{batyrev-tschinkel-1996}, and Lehmann and Tanimoto described the thin exceptional sets that occur \cite{lehmann-tanimoto-2017}. The weak form of the conjecture asks only for the upper bound $T^{1+\varepsilon}$ on the complement of a proper closed subset.

Counting fields also controls class groups. For a number field $F$ with discriminant of absolute value $\Delta_F$ and an integer $\ell\ge1$, the $\ell$-torsion conjecture predicts that $|\operatorname{Cl}(F)[\ell]|\ll_{[F:\mathbb Q],\ell,\varepsilon}\Delta_F^{\varepsilon}$ \cite{duke-1998,ev-2007}. The unramified cyclic extensions of $F$ of degree dividing $\ell$ are fields of bounded degree ramified only at the primes dividing $\Delta_F$, so bounds for the number of such fields also bound the $\ell$-torsion of the class group.

\subsection{Recent work}

Recent work of Anthropic \cite{lsernau-abc-lean} proves the weak form of Malle's conjecture over $\mathbb Q$ for every transitive group. Let $d,a\ge1$ and $\varepsilon>0$, and consider the number fields of degree at most $d$ in whose normal closure every nonidentity element of the Galois group has index at least $a$. At most $CX^{1/a+\varepsilon}$ of them have absolute discriminant at most $X$, with $C$ depending on $d$, $a$ and $\varepsilon$ \cite[\texttt{malle\_upper\_bound}]{lsernau-abc-lean}, and the choice $a=a(G)$ gives $N_{\mathbb Q}(G,X)\ll_{G,\varepsilon}X^{1/a(G)+\varepsilon}$. The same work proves that at most $Cm^{\varepsilon}$ fields of degree at most $d$ are unramified outside $m$, that at most $CD^{\varepsilon}$ have discriminant $D$, and that $|\operatorname{Cl}(F)[\ell]|\le C\Delta_F^{\varepsilon}$ for fields $F$ of degree at most $d$, which is the $\ell$-torsion conjecture. It also proves Vojta's conjecture for points of bounded degree. The central arithmetic input of these proofs is a Witt vanishing theorem, in which Witt coordinates at a single large prime play the part of derivatives in the function-field proofs of the abc and Roth theorems.

Recent work of OpenAI \cite{openai-vojta-2026} proves an effective form of Vojta's truncated height inequality over number fields \cite[Theorem~A]{openai-vojta-2026}. For a smooth proper variety with a normal crossings divisor and a big line bundle, and for points of bounded degree, one can compute a proper closed exceptional set and an additive constant for which the inequality holds off the exceptional set. From the case of rational points and empty boundary, Barreto and Price deduced a concentration theorem for rational points of bounded height, and from it the upper bound $T^{a(X,L)+\varepsilon}$ of the weak Manin conjecture on a nonempty open subset of a geometrically uniruled variety $X$ with a big and nef line bundle $L$ \cite[Theorem~1.5]{barreto-price-2026}. On a Fano variety, with the anticanonical height, this bound is $T^{1+\varepsilon}$.

\subsection{Effectivity}

In the field counts of Anthropic the constants are explicit, but they grow very fast as $\varepsilon\to0$. For $\varepsilon=1/r$ the constant in the count of fields of degree at most $d$ unramified outside $m$ is a fourfold iterated exponential of $(r+1)^{2^{(d+40)^2}}$, and the counts by discriminant and the bound for class groups have constants of the same kind \cite[\texttt{card\_numberFields\_unramified\_outside\_explicit}]{lsernau-abc-lean}. The implied constant in the weak Manin bound is not effective. The argument of Barreto and Price proceeds by contradiction from a sequence of putative counterexamples, and it requires nothing effective of the exceptional set or of the constant in the height inequality \cite[\S1]{barreto-price-2026}. The exceptional set and the constant of OpenAI's inequality are computable, and they are found by a proof search for which no bound on the running time is given \cite[\S\S1 and~1.1]{openai-vojta-2026}.

The field counts of Anthropic concern number fields over $\mathbb Q$, counted by absolute discriminant. We count relative extensions of every number field, for every transitive group, and replace the factor $X^{\varepsilon}$ by the explicit factor $\exp(C\log X/\log\log\log X)$, with $C$ polynomial in the degree. For smooth Fano varieties we replace $T^{\varepsilon}$ by the same factor, with computable constants, off the union of the subvarieties of larger Fujita invariant.

\subsection{Main results}

For a number field $F$ we write $\Delta_F$ for the absolute value of its discriminant and $R_F$ for the radical of $\Delta_F$. For an extension $L/K$ we write $\mathfrak d_{L/K}$ for the relative discriminant and $D(L/K)$ for its absolute norm. Extensions are counted as subfields of a fixed algebraic closure, and the same bounds hold for isomorphism classes.

Theorems~A, B and~D below are stated with the denominator $\log\log\log\max\{x,e^{e^e}\}$, which equals $\log\log\log x$ for $x\ge e^{e^e}$ and equals $1$ below. Thus $\exp(C\log x/\log\log\log\max\{x,e^{e^e}\})=x^{C/\log\log\log x}$ for $x\ge e^{e^e}$, a factor smaller than any fixed power of $x$ as $x\to\infty$.

\begin{lettertheorem}{A}\label{intro:thmA}
Let $K$ be a number field, let $n\ge1$, and put $d=n[K:\mathbb Q]$. There are explicit constants $A_d,C_d\ge0$, depending only on $d$, with
\[
C_d=O(d^{12}\log d),\qquad \log A_d=O(d^5+d^4\log d),
\]
such that, with
\[
B_K=A_d\exp\Bigl(\frac{C_d\log R_K}{\log\log\log\max\{R_K,e^{e^e}\}}\Bigr),
\]
the following hold for the extensions $L/K$ of degree $n$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item Let $\mathfrak m$ be a nonzero ideal of $\mathcal O_K$, and put $x=\mathrm N\operatorname{rad}\mathfrak m$. The number of $L$ with $\operatorname{rad}\mathfrak d_{L/K}\mid\mathfrak m$ is at most
\[
B_K\exp\Bigl(\frac{C_d\log x}{\log\log\log\max\{x,e^{e^e}\}}\Bigr).
\]
\item For every integer $D\ge1$, the number of $L$ with $D(L/K)=D$ is at most
\[
B_K\exp\Bigl(\frac{C_d\log D}{\log\log\log\max\{D,e^{e^e}\}}\Bigr).
\]
\item If $n\ge2$ and $G\le S_n$ is transitive, then for every $X\ge1$, with $Y=X^{1/a(G)}$,
\[
N_K(G,X)\le B_K\,Y\exp\Bigl(\frac{C_d\log Y}{\log\log\log\max\{Y,e^{e^e}\}}\Bigr).
\]
\end{enumerate}
\end{lettertheorem}

Part~(iii) is the weak Malle conjecture for every transitive group $G$ and every base field, with the loss $X^\varepsilon$ replaced by $\exp(C\log X/\log\log\log X)$. The same bound, with $a(G)$ replaced by an integer $1\le a\le n-1$, holds for the number of all extensions of degree $n$ whose Galois group has minimum index at least $a$. Taking $a=1$, there are at most $X^{1+o(1)}$ extensions of degree $n$ of discriminant norm at most $X$.

Parts~(i) and~(ii) show that the number of fields ramified only at a fixed set of primes, and the number of fields with a fixed discriminant, grow more slowly than any power of the product of the relevant primes. No condition is imposed at the infinite places, and there are no exceptional fields. Part~(i), applied to unramified cyclic extensions, gives the following bound for class groups.

\begin{lettertheorem}{B}\label{intro:thmB}
For all integers $b,\ell\ge1$ there are explicit constants $P_{b,\ell},Q_{b,\ell}\ge0$ such that every number field $F$ of degree $b$ satisfies
\[
|\operatorname{Cl}(F)[\ell]|\le P_{b,\ell}\exp\Bigl(\frac{Q_{b,\ell}\log\Delta_F}{\log\log\log\max\{\Delta_F,e^{e^e}\}}\Bigr).
\]
\end{lettertheorem}

Theorem~\ref{intro:thmB} holds for every integer $\ell$, prime or composite, odd or even, and gives the bound $|\operatorname{Cl}(F)[\ell]|\ll_{b,\ell,\varepsilon}\Delta_F^\varepsilon$ of the $\ell$-torsion conjecture with an explicit rate.

For rational points we use relative heights, which are not normalized by the degree of $K$. A variety is \emph{presented} if it is given by explicit equations over an explicitly given number field, and a constant is \emph{computable} if a terminating procedure produces it from the presentation. For a smooth projective variety $Y$ and a big and nef line bundle $L$ on $Y$, the \emph{Fujita invariant} $a(Y,L)$ is the least real $s$ for which $K_Y+sL$ is pseudo-effective. For a singular variety it is computed on a resolution of singularities.

The first result on rational points concerns almost homogeneous varieties, the smooth compactifications of homogeneous spaces, including those whose stabilizers are finite nonabelian or positive-dimensional reductive. Let $X$ be a presented smooth projective geometrically integral variety over $K$ of positive dimension, on which a smooth algebraic group over $K$ acts with a geometric open orbit $U$. Let $L$ be a big and nef line bundle on $X$, given with an identification $mL=A-D$ for an integer $m\ge1$, a very ample divisor $A$ and a base-point-free divisor $D$, and put $H_L=(H_A/H_D)^{1/m}$.

\begin{lettertheorem}{C}\label{intro:thmC}
With $X$, $U$ and $L$ as above, there are computable constants $A_*,C_*,B_*$ such that
\[
\#\{P\in U(K):H_L(P)\le B\}\le A_*B^{a(X,L)}\exp\Bigl(C_*\frac{\log B}{\log\log\log B}\Bigr)\qquad(B\ge B_*).
\]
\end{lettertheorem}

The count includes every rational point of the open orbit, not only those in a single orbit of the group of rational points. The same method gives the analogous bound for integral points on homogeneous affine cones.

The second result concerns arbitrary smooth Fano varieties. Let $X$ be a smooth projective geometrically integral Fano variety over $K$ of positive dimension, and put $L=-K_X$, so that $a(X,L)=1$. The \emph{strict higher-threshold locus} of $X$ is the union of its positive-dimensional subvarieties of larger Fujita invariant,
\begin{equation}\label{intro:Vgt}
V_>=\bigcup_{\substack{Y\subseteq X_{\overline K}\ \text{integral}\\ \dim Y>0,\ a(Y,L)>1}}Y.
\end{equation}
By a theorem of Lehmann and Tanimoto it is a proper closed subset of $X$ \cite[Theorem~3.3]{lehmann-tanimoto-2017}, and it is defined over $K$. We embed $X$ by $m(-K_X)$ for some $m\ge1$, and we write $H_X=h^{1/m}$, where $h$ is the relative height of this embedding with Hilbert norms at the infinite places and sup norms at the finite places.

\begin{lettertheorem}{D}\label{intro:thmD}
Let $X$ be a presented smooth projective geometrically integral Fano variety over $K$ of positive dimension, embedded by $m(-K_X)$. Then $V_>$ is a computable proper closed subset of $X$, and there are computable constants $C_{\rm all},C_2$ such that
\[
\#\{x\in X(K)\setminus V_>(K):H_X(x)\le T\}\le C_{\rm all}T\exp\Bigl(\frac{C_2\log T}{\log\log\log\max\{T,e^{e^e}\}}\Bigr)\qquad(T\ge1).
\]
\end{lettertheorem}

The exceptional set is the closed set $V_>$, which does not depend on $T$, and the bound holds for any height comparable to $H_X$ with effective constants. No thin set is removed, so the rational points coming from dominant generically finite covers of degree greater than one are counted.

For del Pezzo surfaces the set $V_>$ is explicit. On a del Pezzo surface of degree at least two it is the union of the $(-1)$-curves, for instance the $27$ lines on a smooth cubic surface and the $16$ lines on a smooth intersection of two quadrics in $\mathbb P^4$. In degree one it consists of the $(-1)$-curves and of the singular members of the anticanonical pencil.

\subsection{Further results}

Several further bounds come from the same method. Working directly with $\mathcal O_K$-coordinates, the number of extensions $L/K$ of degree $n$ ramified only above the primes dividing $m$ is at most $A_{K,n}'\exp(C_{K,n}'\log m/\log\log\log m)$ for large $m$, with constants depending only on $K$ and $n$ and $C_{K,n}'=O(bn^3(n^3+b)^3\log(n+b))$, where $b=[K:\mathbb Q]$. For fixed $n$ the exponent grows like $b^4\log b$, in place of the $b^{12}\log b$ of Theorem~\ref{intro:thmA}, and the discriminant of $K$ no longer appears in the loss.

Some bounds reach the double-logarithmic scale $\exp(C\log x/\log\log x)$ or better. For extensions of $K$ with nilpotent Galois closure, the number ramified only above the primes dividing $m$ is at most $A_{K,n}Z_{K,n}^{\omega(m)}$, where $\omega(m)$ is the number of prime factors of $m$, and the weak Malle bound for them has a polylogarithmic loss. A field $F$ of degree $p^h$ whose Galois closure over $\mathbb Q$ is a $p$-extension satisfies $|\operatorname{Cl}(F)[p^e]|\le p^{ehp^h(1+\omega(R_F))}$. The double-logarithmic scale is attained by the number of quadratic fields with given ramification, by the number of quartic fields with given discriminant, and by the even-order torsion in class groups of imaginary quadratic fields.

For systems of linear equations in the products of the variables over the blocks of a partition of the variables, an elementary packing and divisor argument bounds the number of solutions with a double-logarithmic loss. On a Grassmannian $\operatorname{Gr}(r,q)$, geometry of numbers in Pl\"ucker coordinates gives $O_{K,r,q}(T^{q/e})$ points of height at most $T$ for the polarization $e\,\mathcal O(1)$.

A weaker form of Theorem~\ref{intro:thmD} has a second proof, which combines the effective truncated Vojta inequality of OpenAI \cite[Theorem~A]{openai-vojta-2026} with the concentration method of Barreto and Price \cite[\S\S4--5]{barreto-price-2026}, carried out with explicit tracking of effectivity. In this form of the bound, $H$ is the relative height of an embedding of $X$ by $M(-K_X)$.

\begin{lettertheorem}{E}\label{intro:thmE}
Let $X$ be a presented smooth projective geometrically integral Fano variety over $K$ of positive dimension, embedded by $M(-K_X)$. For every integer $j\ge1$ one can compute an integer $C_j\ge2$ such that
\[
\#\{x\in X(K)\setminus V_>(K):H(x)\le P\}<P^{(1+2^{-j})/M}\qquad(P\ge C_j).
\]
\end{lettertheorem}

Taking $P=T^M$, Theorem~\ref{intro:thmE} bounds the number of points of anticanonical height $H^{1/M}$ at most $T$ by $T^{1+o(1)}$, with a computable rate of convergence of the exponent. On a generically finite cover of $X$ whose Fujita invariant is smaller than one, the same concentration argument gives a power saving off a computable proper closed subset.

We also give examples on the passage from bounds at one point to global counts. On a cone whose integral points record ideal classes of imaginary quadratic fields, there are balls of radius $r$ containing $\gg r^2$ integral points. For the regular Klein four group over $\mathbb Q$, the product of the number of discriminants up to $X$ and the largest number of fields with a given discriminant exceeds the number of fields up to $X$ by more than any fixed power of $\log X$.

\subsection{The method of proof}\label{intro:method}

All the results come from one bound for integral solutions of polynomial systems, which we call the common-box counter. It bounds the number of integral solutions of a system of polynomial equations in a box by the number of integral solutions of the linearized system in the same box, times an explicit loss. We first explain it in the linear case, where it is elementary, then describe the nonlinear case, and then explain how fields and rational points become solutions of polynomial systems to which the counter applies.

\subsubsection{The counter}

Let $F(x)=Jx-c$ be a system of linear equations with integer coefficients in $N$ unknowns, and let $\mathcal B$ be the box $|x_i|\le B_i$. If $x$ and $x'$ are solutions in $\mathcal B$, then $u=x-x'$ satisfies $Ju=0$ and lies in the box $2\mathcal B$. Fixing $x'$, the number of solutions in $\mathcal B$ is therefore at most the number of integral vectors of the kernel of $J$ in $2\mathcal B$. This is at most a constant depending only on $N$ times the number $B_0$ of kernel vectors in $\mathcal B$ itself.

For a nonlinear system $F$, the kernel of $J$ is replaced by the kernel of the differential $D_xF(x)$ at each solution $x$, whose integral elements we call the \emph{velocities} at $x$. Suppose that every solution has at most $B_0$ velocities in $\mathcal B$, where all $B_i$ are at most a fixed power of a parameter $T$. The counter concludes that the number of solutions in $\mathcal B$ is at most $B_0\exp(C\log T/\log\log\log T)$ for large $T$, with an explicit constant $C$.

The difference of two solutions is no longer a velocity, and the argument replaces the subtraction above in two steps. The first step separates the solutions into few classes, which we call slices, none of which has a short nonzero velocity. The slices are the level sets of an integral linear form, with weights adapted to the box, chosen to be nonzero on every short nonzero velocity at no fewer than half of the solutions. For a parameter $k\ge1$ there are about $B_0T^{c/k}$ slices, and on each of them the differential has no nonzero velocity, even in the box obtained by enlarging $\mathcal B$ by the factor $T^{c'/k}$.

The second step shows that each slice contains at most $T^{(N+1)/k}$ solutions. A larger slice contains an anchor $x_*$ and $k$ further solutions $\xi_1,\dots,\xi_k$ whose distances $|\xi_j-x_*|$ are large and whose logarithms satisfy no short integral linear relation. The rest of the argument shows that this configuration cannot occur.

\subsubsection{Witt coordinates}

The configuration is ruled out by an auxiliary polynomial, as in transcendence theory, but in $p$-adic coordinates. A $p$-adic number is recorded by its Witt vector, whose digits lie in a field of characteristic $p$, and the ring operations are polynomials in the digits. The digit of index $j$ has weight $p^j$, and the number of digits used is the depth. Each unknown of the configuration contributes one row of Witt digits. The auxiliary polynomial $Q$ is a polynomial over $\overline{\mathbb F}_p$ in these rows, with a cap on the weight in each row, and it must remain a polynomial after the rows are scaled and after the equations of the system are substituted into them. Its existence is a count of dimensions, in which a monomial is weighted by an exponential of the energy $\sum_j jp^j$ of its digits.

To show that $Q$ vanishes to high order at the configuration, we need a prime at which its vanishing propagates from one order to the next. The Witt vanishing theorem of Anthropic provides it. Its input is a rational point together with finitely many families of polynomial conditions that hold at every place, with room to spare in the product formula. Its output is a prime $p$ above any prescribed bound, an algebra of characteristic $p$, and a sequence of sets of seminorms on this algebra, the stages. A polynomial of bounded weight in the Witt coordinates that satisfies the conditions of a family at one stage is small at the next stage, and at the first stages it also vanishes under a specialization to $\overline{\mathbb F}_p$.

We apply the theorem to two families of conditions at once, at one prime and on one sequence of stages. The first family gives an induction on the order of the coefficients of $Q$, which makes all coefficients of low order small after a fixed number of stages. The second carries the separation of the logarithmic distances over to the stages.

The digit of index $0$ alone records the reduction modulo $p$, and the positive digits carry what the reduction loses, so at the end they must be removed. This is done at every prime above an explicit bound by the jet elimination theorem of Anthropic \cite[\texttt{jet\_elimination}]{lsernau-abc-lean}, which we prove in the form we use. If the Taylor coefficients of low weight of $Q$ in Witt coordinates are small at a point, then a single nonzero polynomial $E$ in the digits of index $0$, of degree bounded in terms of the number of rows, the depth and the weight cap, and independent of the point, is small there. The proof removes the positive digits one at a time.

After the positive digits are removed, $E$ becomes a nonzero polynomial in the $k$ ratios of digits of index $0$ attached to the differences $\xi_j-x_*$, and it is small at the later stages. Because the logarithmic distances are separated, a single monomial of $E$ dominates at the point, which contradicts the smallness of $E$. Hence each slice is small, and choosing $k$ of order $\log\log\log T$ gives the counter.

\subsubsection{The triple logarithm}

The number of rows of $Q$ grows linearly with $k$, and in the dimension count the digits of index $0$ carry no weight. The normalized weight of a row is then governed by the harmonic number of the depth, with fluctuations of the order of the reciprocal of the logarithm of the depth. The count needs these fluctuations to be smaller than the reciprocal of the number of rows, so it is carried out at a depth exponentially large in $k$. The height requirements of the Witt vanishing theorem bound the depth by a power of $\log\log T$. Hence $k$ is of order $\log\log\log T$, and the loss $T^{c/k}$ is $\exp(C\log T/\log\log\log T)$. We show that this order is the limit of the construction when the digits of index $0$ carry no weight.

If instead the digit of index $j$ of a row is given the cost $(a+j)p^j$, for a shift $a$ at least the square root of the depth, then Witt sums, integer constants, scalings and affine-linear substitutions do not increase the cost, and the weight of each row concentrates. The auxiliary polynomial then exists at depth polynomial in the number of rows for systems whose equations are affine-linear, or are built from products over disjoint blocks of rows. The shifted cost does not extend to products of overlapping variables, such as the multiplication tables of number fields, so for the general counter the depth stays exponential in $k$.

\subsubsection{Number fields}

As in the work of Schmidt and of Ellenberg and Venkatesh \cite{schmidt-1995,ev-2006}, a field is recorded through small integral elements. We record a field $F$ of degree $d$ with discriminant supported at the primes dividing a squarefree integer $s$ by the multiplication table of a reduced integral basis, together with $q$ times the inverse of its trace matrix, where $q=\operatorname{lcm}(1,\dots,d)\,s$. The records of one field lie in a common box, and the equations of the multiplication table and of the inverse are polynomial in the entries.

A velocity of this system comes from an operator on $F$ with bounded denominator, and the main point is that it has no pole at a prime $p>d$. The polar part at such a prime would be a derivation of the ring of integers modulo $p$ that is skew for the trace pairing divided by $p$ on the radical, and such a derivation vanishes. The counter then bounds the number of records, and the many bases of each field cancel against the count of velocities. Theorem~\ref{intro:thmA} follows through the discriminant tower formula and a bound for discriminant exponents by inertia, and Theorem~\ref{intro:thmB} follows by counting unramified cyclic extensions.

\subsubsection{Rational points}

On an almost homogeneous variety, the vector fields of the group action complete the short integral tangent vectors at a point of the open orbit to a frame. Evaluating a section of a multiple $r(K_X+a(X,L)L)$ of the adjoint bundle on this frame, over all embeddings of $K$, gives a nonzero rational number that is small at the infinite places. The product formula bounds it from below, and the comparison bounds the number of short velocities at a point of height $B$ by $O(B^{a(X,L)})$. The counter then gives Theorem~\ref{intro:thmC}.

A general Fano variety has no group action, and short tangent vectors are controlled instead along families of subvarieties. We record a point together with a plane in its tangent space, cut out by one-forms. A tangent vector to the space of such pairs can move the plane without moving the point, so determinants are measured on these pairs before projection to the tangent space of the point.

The exterior derivatives of the one-forms give a bilinear form on the plane, the contact tensor, which measures its failure to be integrable. When it is nonzero, we pass to a smaller plane, the intersection of the radicals of its components. When it vanishes identically, the planes are integrable, and they are tangent to the fibres of a family of subvarieties. If the family maps generically finitely onto the variety being counted, of any degree, an adjoint section exists on the family, and we keep the rational lift of the point and continue on the cover. Otherwise the fibres have positive dimension, and adjoint sections give derivatives along them of controlled rank.

The rational points of thin sets are therefore never discarded. Each change of cover raises the relative dimension and each passage to a smaller plane lowers a rank, so the recursion stops after boundedly many steps. At the last step every velocity in the box lies, after a fixed rescaling, in a subspace whose determinant is controlled, which bounds all the velocities. Descent in dimension over the closed set where the recursion stops, together with nonvanishing for adjoint systems, gives Theorem~\ref{intro:thmD}.

\subsection{Relation to prior work}

Over $\mathbb Q$, Malle's conjecture is known for $S_n$ with $n\le5$ by the work of Davenport and Heilbronn and of Bhargava \cite{dh-1971,bhargava-2005,bhargava-2010}. Kl\"uners and Malle proved the weak form for nilpotent groups \cite{kluners-malle-2004}, and our bound for nilpotent extensions gives this case with an explicit polylogarithmic loss. For the number of all extensions of degree $n$, the best general bounds before the work of Anthropic were powers of $X$ larger than one. Schmidt proved the bound $X^{(n+2)/4}$ \cite{schmidt-1995}, Ellenberg and Venkatesh the bound $X^{\exp(C\sqrt{\log n})}$ \cite{ev-2006}, and Lemke Oliver and Thorne the bound $X^{C(\log n)^2}$ \cite{lot-2022}.

Alberts, Lemke Oliver, Wang and Wood developed inductive methods for counting fields with prescribed Galois group \cite{aloww-2025}, and Wang gave counterexamples to a proposed correction of the logarithmic exponent \cite{wang-2025}. For the $\ell$-torsion conjecture, Ellenberg and Venkatesh proved nontrivial bounds assuming the generalized Riemann hypothesis, and unconditionally for $3$-torsion in fields of small degree \cite{ev-2007}. Bhargava, Shankar, Taniguchi, Thorne, Tsimerman and Zhao proved a nontrivial bound for $2$-torsion in every degree \cite{bsttz-2020}.

The counterexample of Batyrev and Tschinkel to Manin's conjecture \cite{batyrev-tschinkel-1996} has at least of order $T(\log T)^3$ points of height at most $T$ on every nonempty open subset. This is compatible with Theorem~\ref{intro:thmD} because every power of $\log T$ is eventually smaller than $\exp(C\log T/\log\log\log T)$. Lehmann and Tanimoto proved that the subvarieties with larger Fujita invariant form a closed set \cite{lehmann-tanimoto-2017}, and we use their theorem in the computation of $V_>$.

Our method descends from the work of Anthropic \cite{lsernau-abc-lean}. There a field of degree at most $d$ unramified outside $m$ gives a rational point of height $O(\log m)$ with no small first-order deformation, and the short tangent theorem shows that such points, with a fixed number of coordinates and in a fixed box, number at most $A_\varepsilon e^{\varepsilon H}$ up to height $H$. The common-box counter takes the place of this bound, with any number of velocities allowed. Its proof follows the proof of the short tangent theorem, with the auxiliary polynomial in Witt coordinates, the propagation of its vanishing by the Witt vanishing theorem, and jet elimination. We use the Witt vanishing theorem over $\mathbb Q$ in the form stated by Fang and Tang in their work on the Markov uniqueness conjecture \cite[\S3.3, Definition~3.4 and Theorem~3.5]{fang-tang-2026}, and over a general number field in the form proved in \cite{lsernau-abc-lean}.

What is new is the explicit control of every parameter of this argument, which allows the number $k$ of auxiliary solutions to grow like $\log\log\log T$ and gives the explicit loss, together with the passage to relative extensions of a general number field and to rational points on almost homogeneous and Fano varieties. Theorem~\ref{intro:thmE} uses the effective inequality of OpenAI \cite[Theorem~A]{openai-vojta-2026} and follows the concentration method of Barreto and Price \cite{barreto-price-2026}.

\subsection{Organization}

Section~\ref{wt:section} states the Witt vanishing theorem over $\mathbb Q$ in the form we use and proves the elimination of positive Witt digits. Sections~\ref{gp:section} to~\ref{ec:section} prove the common-box counter. Section~\ref{gp:section} reduces it to slices, Section~\ref{aux:section} constructs the auxiliary polynomial, Section~\ref{ex:section} propagates its vanishing, and Section~\ref{ec:section} completes the proof. Section~\ref{fld:section} proves Theorems~\ref{intro:thmA} and~\ref{intro:thmB} and the other results on number fields, including the bounds for nilpotent extensions.

Section~\ref{pr:main} converts rational points into integral solutions of polynomial systems in a common box, and Section~\ref{orb:section} proves Theorem~\ref{intro:thmC}. Sections~\ref{geo:section} to~\ref{fan:section} prove Theorem~\ref{intro:thmD}, and Section~\ref{conc:main} computes $V_>$ and proves Theorem~\ref{intro:thmE}. Sections~\ref{lim:section} and~\ref{glob:section} treat the limits of the auxiliary construction and the passage from bounds at each point to global counts.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\section{Witt clearing and the elimination of Witt digits}\label{wt:section}

This section states the simultaneous Witt-clearing theorem
(Theorem~\ref{wt:thmW}) and proves an algebraic theorem on truncated Witt
vectors. Both drive the counting arguments. Theorem~\ref{wt:thmW} is
deduced from the case of the base field $\mathbb Q$ of the simultaneous
vanishing-chain theorem, the Witt vanishing theorem of Anthropic \cite{lsernau-abc-lean}, in the
form of Fang and Tang \cite[Theorem~3.5]{fang-tang-2026}. Its input is a rational point
and finitely many families of polynomials, each small at the point in
every completion of $\mathbb Q$. It produces a prime and one chain of
tests such that an element of bounded weight passing the test of any of
the families at one stage is small at the next stage and, at the first
$s$ stages for a prescribed integer $s$, vanishes under a specialization map to a field of characteristic~$p$.

The algebraic theorem, Theorem~\ref{wt:E}, works at \emph{every}
prime above an explicit cutoff and produces one polynomial in the base
digits for all the tests.

\subsection{Witt operations and sizes}

Let $p$ be prime and $n=m+1\ge1$. All rings and algebra maps are unital,
and the rings are commutative. Write $W_n(S)$ for rows of $n$ digits in
$S$, with the $p$-typical operations. These are defined \emph{before}
reduction by requiring the ghosts
\[
g_a(X)=\sum_{i=0}^a p^i X_i^{p^{a-i}}\qquad(0\le a<n)
\]
to respect addition, negation and multiplication. Write $+_W,-_W$ for
Witt addition and negation and use juxtaposition for Witt multiplication.
An integer polynomial on rows is evaluated in the Witt ring, with its
integer constants mapped by the ring map $\mathbb Z\to W_n(S)$.
In characteristic $p$ the last ghost is $X_0^P$, where $P=p^{n-1}$.

For a row $X$ write $p\cdot_W X=(p\,1_{W_n(S)})X$ for the $p$-fold Witt
sum. For $u\in S$ the
Teichm\"uller row is $[u]=(u,0,\ldots,0)$. The Witt operations obey the
following digit calculus.

\begin{lemma}\label{wt:digits}
The Witt operations are integral polynomials in the digits. Giving digit
$i$ weight $p^i$, addition and negation in digit $a$ are homogeneous of
weight $p^a$ in the inputs together, and multiplication has that weight
separately in each row. Addition in digit $a$ is $X_a+Z_a$ plus terms in
lower digits. When $S$ has characteristic $p$, multiplication by a fixed
row $U$ in digit $a$ is $U_0^{p^a}X_a$ plus terms in lower digits of $X$,
and
\[
p\cdot_W X=(0,X_0^p,\ldots,X_{m-1}^p),
\]
which is zero if $m=0$.
\end{lemma}

\begin{proof}
Integrality and the ring identities are
\cite[Theorems~5.2 and~5.14]{hazewinkel-witt}, and truncation to the
first $n$ digits is a ring homomorphism by \cite[\S5.19]{hazewinkel-witt}.
Over the integer polynomial ring in the universal input digits, the
digits $b_a$ of each operation are determined by
\[
p^a b_a=c_a-\sum_{i<a}p^i b_i^{p^{a-i}},\qquad b_0=c_0,
\]
where $c_a$ is the target ghost. Since $g_a$ is homogeneous of weight
$p^a$, induction on $a$ proves the homogeneities and triangular addition.
In the product $UX$ the coefficient of $X_a$ is $g_a(U)$ before
reduction, since lower output digits do not use $X_a$. In characteristic
$p$ this coefficient reduces to $U_0^{p^a}$. The last formula is the
truncation of \cite[(6.2)]{hazewinkel-witt}.
\end{proof}

Sizes of rows are measured by seminorms. For a field $K$ of
characteristic $p$ and a $K$-algebra $S$, a seminorm is a map
$v:S\to\mathbb R_{\ge0}$ with $v(0)=0$, $v(1)=1$, $v(ab)=v(a)v(b)$,
$v(a+b)\le\max(v(a),v(b))$ and $v(K^\times)=\{1\}$. Its kernel
$\ker v=v^{-1}(0)$ is an ideal of $S$. Set
\[
\ell=\log v,\qquad \log 0=-\infty,\qquad
s_v(X)=\max_{0\le a<n}p^{-a}\ell(X_a).
\]
For a list of rows we take the largest of their sizes. Sizes behave as
follows under Witt operations.

\begin{lemma}\label{wt:sizes}
Let $S$ be an algebra over a field of characteristic $p$, with a
seminorm $v$. Then
\[
s_v(X+_W Z)\le\max(s_v(X),s_v(Z)),\qquad
s_v(-_W X)=s_v(X),\qquad s_v(XZ)\le s_v(X)+s_v(Z).
\]
A row with invertible base digit is a unit. If merely $v(U_0)>0$, the
image of $U$ over $\operatorname{Frac}(S/\ker v)$ has inverse of size at
most $(n-1)s_v(U)-n\ell(U_0)$.
\end{lemma}

\begin{proof}
Homogeneity in Lemma~\ref{wt:digits} and the ultrametric inequality give
the three size bounds; applying negation twice gives equality for
negation.

Since $S$ has characteristic $p$, the product of two rows vanishing below
digits $i$ and $j$ vanishes below digit $i+j$
\cite[(6.3)]{hazewinkel-witt}. Thus the ideal of rows with base zero has
$n$-th power zero. By \cite[(5.24)]{hazewinkel-witt} we have
$([u]X)_a=u^{p^a}X_a$. For a unit $U_0$ write $U=[U_0](1+_W U')$ with
$U'_0=0$. As in \cite[\S6.12]{hazewinkel-witt}, the inverse of $U$ is
\[
U^{-1}=[U_0^{-1}]\sum_{j=0}^{n-1}(-_W U')^j
\]
in the Witt ring, compatibly with truncation.

The kernel of $v$ is prime by multiplicativity, and equal residue classes
have equal norms by the ultrametric inequality. The quotient norm extends
to the fraction field by division. There, if $v(U_0)>0$, we have
$s_v(U')\le s_v(U)-\ell(U_0)$, since $s_v(U)-\ell(U_0)\ge0$. The inverse
therefore has size at most $-\ell(U_0)+(n-1)(s_v(U)-\ell(U_0))$, as
asserted.
\end{proof}

\subsection{The simultaneous Witt-clearing theorem}\label{wt:W}

The input of Theorem~\ref{wt:thmW} is a rational point together with
finitely many families of charts, each chart small at the point in every
completion of $\mathbb Q$. We first describe these data. The proof after
the statement explains how Theorem~\ref{wt:thmW} specializes the
vanishing-chain theorem.

\begin{definition}\label{wt:atlas}
Let $I$ and $D'$ be finite index sets, let $a\in\mathbb Q^I$, and let
$f_b$ ($b\in D'$) be integer polynomials in the variables indexed by $I$,
the \emph{ordinary} variables, with $f_b(a)\ne0$. The \emph{extended}
variables are the ordinary ones together with one variable for each
$b\in D'$, and $\widetilde a$ extends $a$ by the coordinates
$f_b(a)^{-1}$. A \emph{rational atlas} over $a$ consists of these data
and a finite list $J$ of families.

Each family $j\in J$ has a finite chart set $C_j$, a finite entry list
$U_j$, real weights $\tau_{ju}$ ($u\in U_j$) and a real bound $\gamma_j$,
none depending on the chart. A chart $c\in C_j$ consists of integer
polynomials $Z_{jcu}$ ($u\in U_j$) and an integer multiplier polynomial
$\lambda_{jc}$, all in the extended variables. In particular, a negative
power of an ordinary scale variable is written as a positive power of its
listed inverse.
\end{definition}

At the place $w=\infty$ of $\mathbb Q$ we use the usual real absolute
value, and at each prime $l$ the normalization $|l|_l=1/l$.

\begin{definition}\label{wt:admissible}
Let $n,s,A,Y$ be positive integers and $H$ real. A rational atlas is
\emph{admissible} for $(n,s,A,Y,H)$ if the following three conditions
hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The parameters satisfy
\begin{equation}\label{wt:range}
\begin{aligned}
|I|+|D'|+|J|+2+\sum_{j\in J}|C_j|(|U_j|+2)&\le A,\\
s<A\le Y,\qquad 256n&\le Y,\\
\nu=(s+3)^2An,\qquad H&\ge Y^{2^{35}\nu}.
\end{aligned}
\end{equation}
\item Every $f_b,Z_{jcu},\lambda_{jc}$ has ordinary total degree at most
$Y$ and sum of absolute coefficients at most $2^Y$, the inverse
coordinates counting as variables in the charts. Each ordinary
coordinate of $a$, written in lowest terms as $a'/b'$, satisfies
$\log\max(|a'|,|b'|)\le H$, and $|\tau_{ju}|,|\gamma_j|\le H$.
\item For each family $j$ and each place $w$ of $\mathbb Q$ there is a
chart $c=c_j(w)\in C_j$ with
\[
\lambda_{jc}(\widetilde a)\ne0,\qquad
|Z_{jcu}(\widetilde a)|_w\le
\begin{cases}1&w\text{ finite},\\ \exp(\tau_{ju})&w=\infty\end{cases}
\quad(u\in U_j),
\]
such that, separately for each $j$,
\[
\sum_w\log|\lambda_{j,c_j(w)}(\widetilde a)|_w-\gamma_j\ge H/Y^2.
\]
\end{enumerate}
\end{definition}

The sum in (iii) has only finitely many nonzero terms, because the chart
lists are finite and each of the finitely many nonzero rationals
$\lambda_{jc}(\widetilde a)$ is a unit at almost every prime.

The conclusion of Theorem~\ref{wt:thmW} is stated in terms of the
following test. Let $p$ be a prime, $K_p=\overline{\mathbb F}_p$,
$S$ a commutative $K_p$-algebra and $\xi\in W_n(S)^{I\sqcup D'}$, and put
$P=p^{n-1}$. Let $\mathcal T$ be a set of pairs $(v,h)$, where $v$ is a
seminorm on $S$ and $0\le h<\infty$.

\begin{definition}\label{wt:passes}
Let $j\in J$. An element $G\in S$ \emph{passes the test of family $j$ on
$\mathcal T$} if for every $(v,h)\in\mathcal T$, every chart $c\in C_j$
and all real $\alpha,b'\ge0$,
\begin{equation}\label{wt:test}
\begin{split}
&s_v(Z_{jcu}(\xi))\le\alpha\tau_{ju}+b'\quad(u\in U_j)\\
&\hspace{12mm}\Longrightarrow\quad
\ell\bigl(\lambda_{jc}(\xi)_0^P G\bigr)
\le P(\alpha\gamma_j+Y^2b').
\end{split}
\end{equation}
\end{definition}

\begin{theorem}[{Simultaneous Witt clearing \cite[\texttt{Atlas.\allowbreak exists\_\allowbreak vanishingChain}]{lsernau-abc-lean}; \cite[Theorem~3.5]{fang-tang-2026}}]\label{wt:thmW}
Let a rational atlas be admissible for $(n,s,A,Y,H)$, and let $B$ be a
positive integer. There exist a prime $p>B$, a commutative
$K_p$-algebra $S$, a $K_p$-algebra map $\pi:S\to K_p$, a point
$\xi\in W_n(S)^{I\sqcup D'}$ with $f_b(\xi_I)\xi_b=1$ for all $b\in D'$,
and sets $\mathcal T_i$ ($i\ge0$) of pairs $(v,h)$ as above, with the
following two properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At every $(v,h)\in\mathcal T_i$, we have $s_v(\xi_l)\le h$ for
\emph{all} extended rows $\xi_l$, including the inverses.
\item Let $j\in J$ and $i\ge0$, and let $G\in S$ be represented by a
$K_p$-polynomial of total weight at most $Y^2P$ in the digits of $\xi$.
If $G$ passes the test of family $j$ on $\mathcal T_i$, then
\[
\ell(G)\le -Y^2hP\quad((v,h)\in\mathcal T_{i+1}),
\qquad \pi(G)=0\quad\text{if }i<s.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
We apply the simultaneous vanishing-chain theorem
\cite[\texttt{WittVanishing.\allowbreak Atlas.\allowbreak exists\_vanishingChain}]{lsernau-abc-lean}
over $\mathbb Q$ with the full ring of integers $\mathbb Z$, width upper
bound $A$, Witt depth $n$, chain length $s$, polynomial parameter $Y$ and
coefficient log-house bound $\Lambda=0$. For an atlas in its range of
parameters, this theorem gives a prime $p>B$, an algebra $S$ with a map
$\pi$, a full Witt point of the atlas over $S$ and a chain of test sets
with the clearing property. Its range of parameters is made explicit by
the range lemma
\cite[\texttt{WittVanishing.\allowbreak inVanishingRange\_top}]{lsernau-abc-lean},
which reduces it to two height conditions, and the theorem applies over
$\mathbb Q$ because $\mathbb Q$ has the small-interpolants property
\cite[\texttt{HasSmallInterpolants}]{lsernau-abc-lean}; see also
\cite[\S3.3, Definition~3.4 and Theorem~3.5]{fang-tang-2026}, where
$B,P,Y^2$ are denoted by $P,P_*,K$.

For the base field $\mathbb Q$ and $\Lambda=0$ the two number-field
parameters of the range lemma equal $1$ and $8$. The two height
conditions therefore reduce to $H\ge Y^{2^{35}\nu}$ and
$H\ge 8Y^{2^{13}\nu}$. Since $Y\ge256$ and $\nu\ge1$, the first implies
the second.

The left side of the first inequality in \eqref{wt:range} is the width of
the atlas, and the theorem requires only that it be at most $A$. The
degree and coefficient bounds place every $f_b,Z_{jcu},\lambda_{jc}$ in
the polynomial-size class for $\Lambda=0$, and condition (iii) gives
the large-multiplier condition.

Truncating the resulting full Witt point to its first $n$ digits is a
ring homomorphism. The point condition
\cite[\texttt{Atlas.IsPoint}]{lsernau-abc-lean}, which says that the
Witt point satisfies the defining equations of the inverse coordinates,
yields $f_b(\xi_I)\xi_b=1$ for all $b\in D'$. The valuation bound
\cite[\texttt{BoundedValuation}]{lsernau-abc-lean}, which bounds the size
of every coordinate of the point at each pair of a test set, gives
$s_v(\xi_l)\le h$ on every original and inverse coordinate, which is (a).
The degree condition \cite[\texttt{valuesDegreeLE}]{lsernau-abc-lean},
which restricts the elements to which the clearing property applies,
imposes the weight cap $Y^2p^{n-1}=Y^2P$ on the representative of $G$
alone.

In characteristic $p$ the final ghost component of $\lambda_{jc}(\xi)$
is $\lambda_{jc}(\xi)_0^P$, so the tests of the theorem are those of
Definition~\ref{wt:passes}. The clearing property
\cite[\texttt{VanishingChain.cleared}]{lsernau-abc-lean} says that an
element of weight at most this cap which passes the test of a family at
stage $i$ is small at stage $i+1$ and vanishes under $\pi$ for $i<s$.
It therefore gives the simultaneous implication in (b) and the
vanishing $\pi(G)=0$ for $i<s$.
\end{proof}

Only the stages $i<s$ of Theorem~\ref{wt:thmW} are used below. For
$G=1$ the conclusion $\pi(G)=0$ is impossible because $\pi(1)=1$, so at
a stage $i<s$ the element $1$ fails the test of every family.

\begin{remark}\label{wt:height}
At the parameters used below, the rational threshold
$H\ge Y^{2^{35}\nu}$ of \eqref{wt:range} holds with a margin of more than
$\log 8$ in $\log H$, so that even $H\ge 8Y^{2^{35}\nu}$ holds. For the
parameters of
Section~\ref{ex:section}, if $m\ge 2^{12}$, $\nu\le m^{320}$,
$\log Y\le m^7$ and $H\ge L$ with $\log L\ge m^{1000}$, then
\[
\log 8+2^{35}\nu\log Y\le m^{330}<\log L\le\log H.
\]
For the parameters of Section~\ref{ec:section} we have $\nu\le m^{12}$ and
$\log Y\le m^7$, so $\log L\ge m^{24}$ suffices.
\end{remark}

\subsection{Elimination of positive digits}

The second main result of this section eliminates the positive digits
from a polynomial in several rows. Let $r\ge1$,
$\mathcal B=\{1,\ldots,r\}\times\{0,\ldots,m\}$, and let
$X=(X_{i,a})_{(i,a)\in\mathcal B}$ be independent variables. For a
nonnegative multi-index $I$ on these digits set
\[
w(I)=\sum_{i,a}p^a I_{i,a},\qquad
D_I F(X)=[Z^I]F(X+_W Z),\qquad
\deg_w F=\max_{[X^I]F\ne0}w(I),
\]
where addition is rowwise, $D_0F=F$ and $\deg_w0=-\infty$, and
$X_0=(X_{i,0})_{1\le i\le r}$ is the tuple of the base digits of all
rows.

Fix integers $r,N,\theta\ge1$ and $m\ge0$, and set
\[
b=r(m+1),\qquad \kappa=(bN+2)^{b+2}.
\]
Let $K$ be an infinite perfect field of prime characteristic $p>\kappa$.
The theorem says that if the low-weight jets of a polynomial decay at a
point, then one polynomial in the base digits alone, of degree at most
$\kappa$, decays there. It is the jet elimination theorem of Anthropic
\cite[\texttt{WittJet.\allowbreak jet\_elimination}]{lsernau-abc-lean}, which we prove
here in the form we use.

\begin{theorem}\label{wt:E}
Let $0\ne Q\in K[X]$ have \emph{total} weight degree at most $N\theta$.
There is a nonzero $E\in K[X_0]$ of ordinary total degree at most
$\kappa$ with the following simultaneous property. For every $K$-algebra
$S$, seminorm $v$ on $S$, point $x\in W_{m+1}(S)^r$ and finite reals
$\sigma,\rho\ge0$,
\begin{equation}\label{wt:low}
\left.\begin{aligned}
s_v(x)&\le\sigma,\\
\ell(D_IQ(x))&\le\theta(N\sigma-\rho)\quad(w(I)<\theta)
\end{aligned}\right\}
\quad\Longrightarrow\quad \ell(E(x_0))\le\kappa\sigma-\rho.
\end{equation}
\end{theorem}

The proof removes the positive digits one at a time. At each step an
ideal intersection produces a polynomial in fewer digits, and we control
the ratio of its weighted degree to its decay. This ratio is bounded
independently of the degrees of the cofactors that express the
polynomial as an element of the ideal. After all
positive digits are gone, a single extraction of a Frobenius power turns
the ratio bound into an absolute degree bound.

\begin{definition}\label{wt:type}
A \emph{disc datum} is a tuple $d=(S,v,x,\sigma,\rho)$ of objects as in
Theorem~\ref{wt:E} with $s_v(x)\le\sigma$. Its \emph{center} is the point $x$, and the inequality $s_v(x)\le\sigma$
is the \emph{center bound}. Its \emph{logarithmic Gauss size} is
\[
G_d(F)=\max_I\bigl(\ell(D_I F(x))-\rho w(I)\bigr).
\]
On a specified family of data, $F$ has \emph{type} $(u,e)$ if
$\deg_w F\le u$ and $G_d(F)\le u\sigma-e\rho$ for every datum in the
family.
\end{definition}

The type parameters are real, and increasing $u$ or decreasing $e$ preserves the assertion. The
next lemma records how types behave under the basic operations and under
jets.

\begin{lemma}\label{wt:jets}
Types add under products, are preserved by sums of like type, and divide
by $a$ on taking an exact $a$-th root, $a\ge1$ integral. We have
\begin{equation}\label{wt:two}
\deg_w D_I F\le\deg_w F-w(I),\qquad
G_d(D_I F)\le G_d(F)+\rho w(I).
\end{equation}
Thus a jet of a polynomial of type $(u,e)$ has type $(u,e-w(I))$.
Degree at most $u$ alone gives type $(u,0)$. On data satisfying the
premises of \eqref{wt:low}, $Q$ has type $(N\theta,\theta)$.
\end{lemma}

\begin{proof}
In the normed fraction field of Lemma~\ref{wt:sizes}, take the largest
lexicographic exponent attaining the weighted Gauss maximum in each of
two nonzero translated polynomials. In the coefficient at the sum of
these exponents, another pair of maximizing terms would require a larger
maximizing exponent in one factor. All other products there have strictly
smaller norm, since the total weight penalty is fixed. Hence that
coefficient realizes the sum of the logarithmic maxima. The reverse bound
holds coefficientwise, and a zero image gives size $-\infty$. This proves
multiplicativity in logarithmic form.

Weighted degrees add, as one sees by multiplying highest homogeneous
parts in a polynomial domain. Together with the ultrametric inequality
this proves the product, root and sum assertions.

Joint homogeneity gives the degree estimate in \eqref{wt:two}. For the
other one, associativity gives
\[
(D_I F)(x+_W Z)=[U^I]\sum_\beta D_\beta F(x)(Z+_W U)^\beta.
\]
Only $w(\beta)=w(I)+w(J)$ contributes to $Z^J$ on the right, with scalar
coefficients of norm at most one. Subtracting $\rho w(J)$ from the log
bound and maximizing over $J$ gives \eqref{wt:two}.

Independently, the center bound gives $\ell(D_I F(x))\le(u-w(I))\sigma$
if $\deg_w F\le u$, proving type $(u,0)$. Thus for $w(I)\ge\theta$,
\[
\ell(D_IQ(x))-\rho w(I)\le N\theta\sigma-(\sigma+\rho)w(I)
\le N\theta\sigma-\theta\rho.
\]
For smaller weights use \eqref{wt:low} directly.
\end{proof}

\begin{remark}\label{wt:warning}
The jet type $(u,e-w(I))$ in Lemma~\ref{wt:jets} cannot be replaced by
$(u-w(I),e-w(I))$. Take $p=257$ and one row of length two over
$\overline{\mathbb F}_{257}$, at the center zero with the trivial norm,
and let $\sigma=p-1$ and $\rho=p$. Then $X_0$ has Gauss size $-p$ and
type $(p,p)$, but its weight-one jet $1$ would require $0\le-(p-1)$.
\end{remark}

\subsection{A determinant from a qualitative ideal intersection}

Call $J\subseteq\mathcal B$ \emph{lower} if it contains all earlier
digits of each digit it contains. Write $K[J]=K[X_{i,a}:(i,a)\in J]$ and
$T=\mathcal B\setminus J$. Let $Z_T$ denote increments that are zero on
$J$, so that translation by $Z_T$ fixes the $J$ digits. Indices on $T$
are extended by zero on $J$ when used in jets.

The next lemma turns a nonzero ideal intersection, of unknown size, into
a polynomial in the lower digits with a controlled ratio of degree to
decay.

\begin{lemma}\label{wt:det}
Let $J$ be lower with $s=|T|$, and let $\gamma,R\ge1$ be integers. Let a
finite set $\mathcal G\subset K[X]$ have common type $(\gamma,\gamma/R)$
on a family of disc data. If $(\mathcal G)\cap K[J]\ne(0)$, with the
ideal taken in $K[X]$, there is a nonzero $F\in K[J]$ of type $(u,e)$ on
the same family, with $u,e>0$ and $u/e\le R(R+2)^{s+1}$.
\end{lemma}

\begin{proof}
\emph{Step 1.} We set up a matrix of translated jets and choose a basis
of its rows. Choose $0\ne \Upsilon=\sum_{g\in\mathcal G}\phi_g g\in K[J]$
and an integer $\omega\ge0$ bounding the weighted degrees of the
cofactors. We work with the parameters
\[
\Gamma=\gamma+\omega,\quad D=(R+2)\Gamma,\quad
\mathcal C_a=\{\beta\in\mathbb N^T:w(\beta)\le a\},\quad n_a=|\mathcal C_a|.
\]
Use columns $\mathcal C_D$ in increasing weight order, with ties fixed.
For every product $f$ of $j\ge0$ generators with repetitions, label it
by $y=j\gamma$. Take all candidate rows
\[
V(f,\alpha)=\bigl([Z_T^\beta]f(X+_W Z_T)Z_T^\alpha\bigr)_{\beta\in\mathcal C_D},
\qquad y+w(\alpha)\le D.
\]
This is a finite list, containing the identity rows from the empty
product. Over $K(X)$ take a greedy basis in increasing lexicographic
order of $(-y,w(\alpha))$, breaking ties arbitrarily. A skipped row lies
in the span of earlier retained rows.

\emph{Step 2.} Each retained row satisfies
\begin{equation}\label{wt:large}
y+w(\alpha)>D-\Gamma.
\end{equation}
Otherwise multiply the row by $\Upsilon(X)=\Upsilon(X+_W Z_T)$ and expand the
translated $\phi_g$ in monomials $Z_T^\nu$ of weight at most $\omega$.
The resulting rows $V(fg,\alpha+\nu)$ are candidates, since the added
weight is at most $\gamma+\omega=\Gamma$, and they are strictly earlier,
since their first order key is $-(y+\gamma)$. Dividing by $\Upsilon(X)$
contradicts retention.

\emph{Step 3.} Let $F$ be the basis determinant, nonzero by
construction. We show that $F$ lies in $K[J]$. Replace each retained row
by the coefficients of $(fX_T^\alpha)(X+_W Z_T)$. Indeed,
\[
(X+_W Z_T)_T^\alpha=Z_T^\alpha+
\sum_{w(\nu)<w(\alpha)}a_\nu(X) Z_T^\nu,
\]
because the part of full increment weight is obtained by setting $X=0$.
Each correction is a combination of strictly earlier candidates with the
same $f$, hence of earlier basis rows. The simultaneous change is unit
triangular.

Expand each $fX_T^\alpha$ in the monomials $X_T^\nu$ in the digits
outside $J$, with coefficients in $K[J]$. Only $\nu\in\mathcal C_D$
occur. Since translation fixes $K[J]$, the new
matrix is this square coefficient matrix times the matrix of translated
outside monomials. The latter has determinant one by the same full-weight
calculation, including identity blocks for equal weights, so
$F\in K[J]$.

\emph{Step 4.} We estimate the type of $F$, returning to the
\emph{original} rows. A nonzero entry in column $\beta$ has
$\beta\ge\alpha$ componentwise and is $D_{\beta-\alpha}f$. Since $f$ has
type $(y,y/R)$, its entry has degree at most $y-w(\beta-\alpha)\le D$
and Gauss bound
\[
y\sigma-\bigl(y/R+w(\alpha)-w(\beta)\bigr)\rho.
\]
For $w(\beta)\le \Gamma$, \eqref{wt:large} gives
\[
y/R+w(\alpha)-w(\beta)\ge (y+w(\alpha))/R-\Gamma
\ge (D-\Gamma)/R-\Gamma=\Gamma/R.
\]
Use type $(D,\Gamma/R)$ in these columns and the degree-only type $(D,0)$
elsewhere. Every determinant term uses each column once, giving type
$(n_D D,n_\Gamma\Gamma/R)$. Componentwise division of $\beta\in\mathcal C_D$ by
$R+2$ gives a quotient in $\mathcal C_\Gamma$ and at most $(R+2)^s$ choices
of remainder vector. Hence the ratio is at most
$R(R+2)n_D/n_\Gamma\le R(R+2)^{s+1}$, independent of $\omega$.
\end{proof}

\subsection{Deleting one positive digit}

For a point $x$ over a field extension of $K$ put
\[
o_x(F)=\min\{w(I):D_I F(x)\ne0\}\quad(F\ne0).
\]
This is finite since translation in the increment variables is invertible.
It adds under products, by multiplication of the lowest nonzero
homogeneous parts. For the trivial norm on this field, with $\sigma=0$
and $\rho=1$, the center bound holds and $G_d(F)=-o_x(F)$.

At a point whose lower digits are algebraically independent, the order
of vanishing of a polynomial in one further positive digit is at most
its weighted degree divided by $p$.

\begin{lemma}\label{wt:one}
Let $K$ be infinite perfect of characteristic $p$. Suppose lower sets
$J\subset J^+$ contain every base digit and differ by one positive digit.
If the $J$ coordinates of a field-valued point $x$ are algebraically
independent over $K$, then
\[
p\,o_x(F)\le\deg_w F\qquad(0\ne F\in K[J^+]).
\]
\end{lemma}

\begin{proof}
\emph{Step 1.} We identify the polynomials vanishing at $x$. Write
$\mathcal A=K[J]$ and $K[J^+]=\mathcal A[\zeta]$, with $\zeta$ the added
digit. Evaluation embeds $\mathcal A$. If it embeds $\mathcal A[\zeta]$,
all orders are zero. Otherwise $x_\zeta$ has a minimal polynomial over
$\operatorname{Frac}(\mathcal A)$, generating the kernel there by
univariate division.

The rings $\mathcal A$ and $\mathcal A[\zeta]$ are unique factorization
domains \cite[Tag~0BC1]{stacks-project}, so irreducible elements of
$\mathcal A[\zeta]$ are prime \cite[Tag~034T]{stacks-project}. Clear
denominators and remove the greatest common divisor of the coefficients
to obtain $\Psi\in\mathcal A[\zeta]$ primitive of positive
$\zeta$-degree. It is irreducible in $\mathcal A[\zeta]$, since in a
factorization one factor has $\zeta$-degree zero, because $\Psi$ is
irreducible over $\operatorname{Frac}(\mathcal A)$, and that factor
divides every coefficient of $\Psi$. If $F\in\mathcal A[\zeta]$ vanishes
at $x$, then $\eta F\in(\Psi)$ for some nonzero $\eta\in\mathcal A$, and
$\Psi\nmid\eta$ by degree. The kernel in $\mathcal A[\zeta]$ is
therefore $(\Psi)$.

\emph{Step 2.} We reduce to $\Psi$ and show that its low positive jets
vanish. Write $F=\Psi^a C$ with $\Psi\nmid C$. Then
$o_x(F)=a\,o_x(\Psi)$ and $\deg_w F\ge a\deg_w\Psi$, so consider
$e=o_x(\Psi)>0$. For $0<w(I)<e$, the jet $D_I\Psi$ belongs to
$\mathcal A[\zeta]$ by lower closure and vanishes at $x$. It is
divisible by $\Psi$ and has strictly smaller weight degree, so it is
zero as a polynomial.

\emph{Step 3.} We show that $\deg_w\Psi<pe$ is impossible. For any tuple
$z$ over $K$ put $\tau_z U(X)=U(X+_W z)$ and $\Delta_z=\tau_z-1$. By
associativity and commutativity, $D_I$ commutes with $\tau_z$, so every
iterate $\Delta_z^j\Psi$ still has all those low positive jets identically
zero. For any such iterate $U$,
\[
\Delta_z U=\sum_{w(I)\ge e} z^I D_I U,\qquad
\deg_w\Delta_z U\le\deg_w U-e.
\]
If $\deg_w\Psi<pe$, then $\Delta_z^p\Psi=0$. In the algebra of $K$-linear
operators on $K[X]$, the binomial identity in characteristic $p$ gives
$\Delta_z^p=\tau_z^p-1=\tau_{p\cdot_W z}-1$.

By Lemma~\ref{wt:digits} and perfectness of $K$, the sums $p\cdot_W z$
range over all tuples with zero base digits. Any two tuples over $K$
with the same bases differ by such an increment, by triangular addition.
Hence $\Psi$ agrees on $K^b$ with the polynomial obtained by setting
all positive digits to zero. This is an equality of polynomials, by
infinitude of $K$ and the univariate root bound applied successively,
contradicting the positive $\zeta$-degree.
\end{proof}

Iterating Lemma~\ref{wt:det}, with Lemma~\ref{wt:one} forcing each
intersection to be nonzero, removes the positive digits one at a time.

\begin{lemma}\label{wt:steps}
Under the hypotheses of Theorem~\ref{wt:E}, put
\[
t=rm=b-r,\quad \gamma=N\theta,\quad R=(t+1)N,\quad
\delta=\gamma/R=\theta/(t+1).
\]
Starting at $J_0=\mathcal B$, delete one highest remaining positive digit
of a row at each step, ending at the bases $J_t$. For $1\le j\le t+1$ let
$\mathcal D_j$ consist of \emph{all} disc data with
$G_d(Q)\le\gamma\sigma-j\delta\rho$. For each $0\le s\le t$ there is
a nonzero $F_s\in K[J_s]$ of type $(u_s,e_s)$ on $\mathcal D_{s+1}$ with
$u_s,e_s>0$ and $u_s/e_s\le(R+2)^{s+2}$.
\end{lemma}

\begin{proof}
Take $F_0=Q$, of type $(\gamma,\delta)$ on $\mathcal D_1$, with ratio
$R$. For $1\le s\le t$ suppose the assertion holds for $s-1$, and
consider the finite family
\[
\mathcal G_s=\{D_I Q:w(I)<s\delta\}.
\]

We first show that the ideal of $\mathcal G_s$ meets $K[J_s]$
nontrivially. Otherwise it would remain proper on inverting all nonzero
elements of $K[J_s]$, since clearing denominators would otherwise put
such an element in the ideal. Take a maximal ideal containing the
localized ideal (the union of a chain of proper ideals is proper, so
Zorn's lemma applies). The residue field contains
$\operatorname{Frac}(K[J_s])$, and the images $x$ of the digits give a
common zero with algebraically independent $J_s$ coordinates.

We have $o_x(Q)\ge s\delta$, so the trivial-norm datum with $\sigma=0$
and $\rho=1$ belongs to $\mathcal D_s$. Thus $o_x(F_{s-1})\ge e_{s-1}$, and
Lemma~\ref{wt:one} gives
\[
p e_{s-1}\le p\,o_x(F_{s-1})\le\deg_w F_{s-1}\le u_{s-1}.
\]
This contradicts $u_{s-1}/e_{s-1}\le(R+2)^{s+1}\le\kappa<p$, which holds
since $t+1\le b$ and $R\le bN$.

The intersection is therefore nonzero. On $\mathcal D_{s+1}$, every
generator has degree at most $\gamma-w(I)$ and, by \eqref{wt:two},
\[
G_d(D_I Q)\le\gamma\sigma-((s+1)\delta-w(I))\rho
\le\gamma\sigma-\delta\rho.
\]
Use the common type $(\gamma,\gamma/R)$ in Lemma~\ref{wt:det} with $s$
omitted digits. This gives ratio at most $R(R+2)^{s+1}\le(R+2)^{s+2}$.
The polynomial $F_{s-1}$ serves only to show that the intersection is
nonzero. As the new determinant uses jets of $Q$, its ratio bound
depends only on $R$ and $s$.
\end{proof}

Once only base digits remain, a Frobenius root converts the ratio bound
into an absolute degree bound.

\needspace{6\baselineskip}
\begin{lemma}\label{wt:root}
Over the perfect field $K$, let $0\ne F\in K[X_0]$ have type $(u,e)$,
$u,e>0$, on any family of disc data. Some nonzero base polynomial has
type $((b+2)u/e,1)$ on that family.
\end{lemma}

\begin{proof}
Choose $q=p^j>e$ and $a=\lfloor(b+2)q/e\rfloor$. Then
\[
(b+1)q<(b+2)q-e\le ae\le(b+2)q.
\]
Division of each exponent by $q$ and perfectness give
\[
F^a=\sum_{\nu\in\{0,\ldots,q-1\}^r} X_0^\nu E_\nu(X_0)^q.
\]
Choose $\mu$ of greatest total degree among remainders with $E_\mu\ne0$.
Base addition is ordinary. In the coefficient at increment $\mu$, padded
by zeros in the other digits, no nonconstant increment from a $q$-th
power fits. A contributing remainder must dominate $\mu$ componentwise,
hence equal it by maximality, giving $D_\mu(F^a)=E_\mu^q$. Consequently
\[
\deg_w E_\mu^q\le au-|\mu|,\qquad
G_d(E_\mu^q)\le au\sigma-(ae-|\mu|)\rho.
\]
Thus $E_\mu^q$ has type $(au,ae-|\mu|)$. Since
$|\mu|\le r(q-1)\le bq$, the second parameter is at least $q$.
Taking the exact root gives type $(au/q,1)$, and $au/q\le(b+2)u/e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wt:E}]
Apply Lemma~\ref{wt:root} to $F_t$ from Lemma~\ref{wt:steps}. On
$\mathcal D_{t+1}$ the resulting $E\ne0$ has type $(\kappa,1)$, since
\[
(b+2)(R+2)^{t+2}\le(bN+2)^{t+3}\le(bN+2)^{b+2}
\]
by $t\le b-1$. Weight degree on base digits is ordinary degree.
Lemma~\ref{wt:jets} puts every datum in \eqref{wt:low} satisfying its
premises into $\mathcal D_{t+1}$, because $(t+1)\delta=\theta$. Taking
the constant increment coefficient gives
$\ell(E(x_0))\le G_d(E)\le\kappa\sigma-\rho$.

All choices of certificates, bases and remainders can be fixed using only
the input polynomial, the field and the integer parameters, so that one
$E$ serves for all data. The generic points serve only to show that the
intersections are nonzero. For $m=0$ there are no deletions, and the
root argument applies directly to $Q$.
\end{proof}

\begin{remark}\label{wt:effective}
For $K=\overline{\mathbb F}_p$ with input coefficients in a finite
field, the polynomial $E$ is computed by a terminating procedure.
Increase the cofactor weight bound in Lemma~\ref{wt:det} and solve
finite linear systems. Set all outside-dependent coefficients of the
combination to zero, and in turn prescribe one possible retained monomial
coefficient to be one. Existence of the intersection ensures termination.
Linear systems over the coefficient field that are solvable over an
extension are solvable over that field, by row reduction. For $t>0$ only
the last certificate is needed to compute $F_t$. Basis selection uses
rational function arithmetic, and inverse Frobenius on a field of order
$p^f$ is raising to the power $p^{f-1}$.
\end{remark}

\subsection{Ratios of base digits}

In the applications Theorem~\ref{wt:E} is applied to ratios of base
digits of a polynomial that is semi-invariant under scaling of pairs of
rows. We first fix the parameters and the semi-invariance.

\begin{definition}\label{wt:semi}
Let $k,M,d$ be positive integers with $d\ge2k$, and set
\[
s_0=(d-2k)M+1,\quad D_0=dM+1,\quad b_0=k(m+1),\quad
\kappa=(b_0D_0+2)^{b_0+2}.
\]
Take $K=\overline{\mathbb F}_p$ with $p>\kappa$, and put $P=p^m$. Let
$Q$ be a nonzero $K$-polynomial in the digits of $d$ rows of length
$m+1$, of weight at most $MP$ in each row, in which $k$ pairs of rows
$(A_j,B_j)$, $1\le j\le k$, are called \emph{active}. Then $Q$ is
\emph{semi-invariant} with exponents $c_1,\ldots,c_k\in\mathbb Z$ if the
following identity holds on the unit chart. Multiplying each pair
$(A_j,B_j)$ by an independent Witt unit $U_j$, and also multiplying a
specified group of inactive rows by that same unit $U_j$ for each $j$,
the groups being disjoint and possibly empty, while fixing all other
rows, changes $Q$ by the factor $\prod_j U_{j,0}^{c_j}$.
\end{definition}

\begin{corollary}\label{wt:ratio}
Let $Q$ be semi-invariant as in Definition~\ref{wt:semi}, and let $Y>0$
satisfy $2D_0+Y^2-m^{300}-2kM-1\ge2\kappa+1$. There is one nonzero
ordinary polynomial $E$ of degree at most $\kappa$ with the following
property. Let $S,v$ be as in Theorem~\ref{wt:E} and $0\le h<\infty$.
Suppose that at a point of $W_{m+1}(S)^d$, called the center, the rows
$B_j$ are units, $A_j,B_j,B_j^{-1}$ have size at most $h$, and
the jets of $Q$ satisfy
\[
\ell(D_I Q)\le -(Y^2-m^{300})hP\qquad(w(I)<s_0P).
\]
Then at the center
\begin{equation}\label{wt:base-ratios}
\ell\left(E\left((A_{j,0}/B_{j,0})_{j=1}^k\right)\right)\le-h.
\end{equation}
In particular \eqref{wt:base-ratios} holds on $\mathcal T_{s_0}$ when
the stated estimates hold there.
\end{corollary}

\begin{proof}
\emph{Step 1.} We pass to a leading inactive coefficient. Order inactive
digits lexicographically with higher digits first in each row. Let
$\beta$ be the largest inactive exponent with nonzero coefficient
$Q_*(A,B)$.
Inactive translation preserves this leading exponent and its coefficient
by triangularity: replacing a digit by a lower term decreases the
exponent lexicographically. Thus the coefficient at inactive increment
$\beta$ is precisely the active translate of $Q_*$. Since
$w(\beta)\le(d-2k)MP=(s_0-1)P$, all active jets of $Q_*$ of weight $<P$
inherit the displayed decay.

\emph{Step 2.} We write $Q_*$ through ratios. In the unit action, the
leading coefficient comparison instead picks up $U_{j,0}^{w(\beta_j)}$
from the inactive group of $j$, by Lemma~\ref{wt:digits}; here $\beta_j$
is the restriction of $\beta$ to that group. Hence the active character
exponents are $c_j'=c_j-w(\beta_j)$. Restricting to $U_j=[t_j]$
identifies $c_j'$ with the combined weight of each surviving monomial in
the pair, so $0\le c_j'\le2MP$. Substituting $U_j=B_j^{-1}$ in the full identity gives
\[
Q_*(A,B)=\prod_j B_{j,0}^{c_j'}\,Q_{\rm rat}(A/B),\qquad
Q_{\rm rat}(Z)=Q_*(Z,1),
\]
where $1$ denotes the Witt identity in each denominator row. This is an
identity after inverting the base denominators, by the finite inverse
formula of Lemma~\ref{wt:sizes}. Localization of the independent digit
ring is injective, so $Q_{\rm rat}\ne0$, and its weight is at most
$kMP\le D_0P$.

\emph{Step 3.} We bound the jets of $Q_{\rm rat}$ and apply
Theorem~\ref{wt:E}. At the center put $x_j=A_j B_j^{-1}$. The
actual inverse rows give $s_v(x)\le2h$. Distributivity gives
\[
Q_{\rm rat}(x+_W\Xi)=\prod_j B_{j,0}^{-c_j'}\,Q_*(A+_W B\Xi,B).
\]
By separate homogeneity a coefficient at weight $w<P$ uses only
weight-$w$ jets before the substitution, with zero denominator increment;
the factors in $B$ have weight $w$. These factors add at most $wh$ to
the logarithmic bound, and the inverse base powers add at most $2kMPh$.
The log bound is therefore at most $-(Y^2-m^{300}-2kM-1)hP$.

Apply Theorem~\ref{wt:E} with $(r,N,\theta)=(k,D_0,P)$ and
\[
\sigma=2h,\qquad
\rho=(2D_0+Y^2-m^{300}-2kM-1)h\ge(2\kappa+1)h.
\]
The jet bound is $P(D_0\sigma-\rho)$, and $\kappa\sigma-\rho\le-h$.
\end{proof}

The same argument applies more generally. Consider a nonzero ratio
polynomial of weight at most $D_0P$, centers bounded by $Ch$, and jets
of weight $<P$ bounded in log by $-A'hP$, where $C,A'\ge0$. Use
$\sigma=Ch$ and $\rho=(D_0 C+A')h$. The conclusion
\eqref{wt:base-ratios} follows if $A'\ge(\kappa-D_0)C+1$.
\section{Reduction to rigid slices}\label{gp:section}

This section begins the proof of the common-box counter,
Theorem~\ref{ec:main}, by reducing it to slices of tuples that have no
short nonzero velocity.  We count distinct tuples, and multiplicities
enter only at the end.  A single linear measurement removes all short
nonzero velocities on at least half of the distinct tuples, and its
value sorts these tuples into few slices.  If no slice is large, this already bounds
the number of records (Proposition~\ref{gp:alternative}).

A large slice contains one tuple, the anchor, and $k$ further tuples
whose differences from it have logarithms satisfying no short
integral relation.  The $k$ copies of the system at these tuples form
one integral point of a larger system.  A shear, the polynomial change of
variables that adds the equations to their residual coordinates, attaches
a congruence lattice to this point, and we construct a frame for this
lattice, that is, independent lattice vectors attaining its successive
minima.  The differences and the successive
minima belong to the \emph{same} arithmetic point.

\subsection{The input and the parameters}

Fix integers $N\ge1$, $f,r\ge0$ and $D,C,a\ge1$.  Let $F^{\rm in}$ be a
list of at most $r$ integral polynomials in $N$ record variables $x$ and
$f$ shared variables $\sigma$, padded by zero rows to length $r$.  Before
the shared variables are specialized, each row has total degree at most
$D$ and sum of the absolute values of its coefficients at most $C$.

Let $T_0\ge1$ be real.  Fix one $\sigma\in\mathbb Z^f$ with
$|\sigma_i|\le T_0^a$, and one real box with center $(c_i)$ and radii
$1\le B_i\le T_0^a$.  Every member of a finite batch of records is
assigned an actual $x\in\mathbb Z^N$ satisfying
\begin{equation}\label{gp:input}
F^{\rm in}(x,\sigma)=0,\qquad |x_i|\le T_0^a,\qquad |x_i-c_i|\le B_i.
\end{equation}
Write $S$ for the set of distinct assigned tuples.

Let $\mu,B_0\ge0$ be real numbers bounding the multiplicity of each
tuple and, at every $x\in S$, the number of short velocities:
\begin{equation}\label{gp:velocity}
\begin{split}
\Lambda_x&=\{u\in\mathbb Z^N:D_xF^{\rm in}(x,\sigma)u=0\},
\qquad \|u\|_{\mathcal B}=\max_i |u_i|/B_i,\\
\#\{u\in\Lambda_x:\|u\|_{\mathcal B}\le1\}&\le B_0.
\end{split}
\end{equation}
Thus the shared variables are held fixed and every record coordinate is
differentiated.  Selection conditions outside the polynomial list do not
enter $\Lambda_x$, and the velocity box is centered at zero.

An empty batch contributes zero.  Otherwise $\mu\ge1$, and $B_0\ge1$
because zero is a velocity.  For every height the number of records is
at most
\begin{equation}\label{gp:small}
\mu\prod_{i=1}^N(\lfloor 2B_i\rfloor+1),
\end{equation}
since $n$ distinct integers span an interval of length at least $n-1$.
For $N=0$ there is at most one tuple, so the bound is simply $\mu$.  If
finitely many batches cover a selection of records, and each assigned
representative satisfies the hypotheses of its batch, then the sum of
the bounds for the batches bounds the selection.

For the rest of the construction suppose $N\ge1$ and
$S\ne\varnothing$, and use natural logarithms.  Put $T=\lceil
T_0\rceil$, keeping the center and every radius, and set
\begin{equation}\label{gp:parameters}
\begin{aligned}
R&=10^6(2+N+f+r+D+C+a)^6,& K_0&=R^6,& k_0&=10K_0,\\
C_{14}&=1000R^4,& C_0&=R^3,& L&=\log T.
\end{aligned}
\end{equation}
Take any integer $k\ge k_0$ with $L\ge\exp(\exp(C_{14}k))$, and put
\[
U=T^{K_0/k},\qquad q=\lceil T^{1/k}\rceil,\qquad
m=2^{R^4k},\qquad M=m^{100}.
\]
Here $U$ is the norm up to which the slices below are rigid, in the
sense of the next subsection, and $M$ is a degree parameter.

Since $1000\log m\le C_{14}k$, we have $L\ge\exp(m^{1000})$.  In
particular $L\ge k\log 2$, $2\le U\le T$ and
$T^{1/k}\le q\le 2T^{1/k}\le T^{2/k}$.  We shall also use
\[
1000R^{10}k^{10}\le m^{1/100}.
\]
Indeed, the logarithm of the left side is at most
$7+10R+10k\le 27k<R^4k(\log 2)/100$.

\subsection{One linear measurement}

We now choose one integral linear form that separates every short
nonzero velocity from zero, simultaneously for at least half of a family
of lattices.  A system is \emph{rigid up to norm $U$} in given radii if,
with the shared variables fixed, zero is its only integral velocity of
norm at most $U$ in those radii.  Slicing the tuples by the value of the
linear form yields systems rigid up to norm $U$.  Throughout, $B_*=\max_i B_i$ and $\|\cdot\|_{\mathcal B}$
is the norm in \eqref{gp:velocity}.

Let $N\ge1$, $B_i\ge1$ and $U\ge2$, and let $h_0\le N$ be an integer.
Consider a nonempty finite indexed family of subgroups $\Lambda$ of
$\mathbb Z^N$, repetitions allowed, each of rank at most $h_0$ and with
at most $B_0$ points in $\|u\|_{\mathcal B}\le1$.  Put
\[
B=\min\left(B_0,\prod_i(2\lfloor B_i\rfloor+1)\right),\qquad
A=\left\lceil12(2+4\cdot3^{h_0})B U^{h_0}\right\rceil .
\]

\begin{lemma}\label{gp:measurement}
Let $m_i$ be positive integers with $B_*/2\le m_i B_i\le2B_*$.  There
are integers $1\le v_i\le A$ such that the vector $\mathbf a=(a_i)$,
$a_i=m_i v_i$, satisfies, for at least half of the indices of the
family,
\begin{equation}\label{gp:measurement-test}
u\in\Lambda,\quad 0<\|u\|_{\mathcal B}\le U
\quad\Longrightarrow\quad |\mathbf a\cdot u|>B_*U.
\end{equation}
\end{lemma}

\begin{proof}
The ambient integer box is centered at zero, so each $\Lambda$ has at
most $B$ points in $\|u\|_{\mathcal B}\le1$.  Choose the $v_i$
independently and uniformly from $1,\ldots,A$, and say that $u$ fails if
$|\mathbf a\cdot u|\le B_*U$.

\emph{Step 1.} We bound the probability that one vector fails.  Fix $u$
of norm $t\in(0,U]$ and take $i$ with $|u_i|=tB_i$.  Conditional on the
other choices, failure puts $v_i$ in an interval of length
$2B_*U/|m_i u_i|\le4U/t$.  The failure probability is therefore at most
\[
\frac{1+4U/t}{A}\le\frac{5U}{At}.
\]

\emph{Step 2.} We reduce to one vector on each line.  Let $\Lambda$ have
rank $h$.  For each line through the origin meeting $\Lambda$
nontrivially, take a generator, unique up to sign, of
$\Lambda\cap\mathbb R u$.  This intersection is cyclic because $\Lambda$
is discrete, and the generator is primitive in $\Lambda$.  If a multiple of a generator fails, so
does the generator, and its norm is no greater.  It therefore suffices
to sum $5U/(At)$ over the generators of norm $t\in(0,U]$.

\emph{Step 3.} Generators of norm $t\le1$ contribute little.  The first
$\lfloor1/t\rfloor$ positive multiples on each line are distinct points
of the unit ball, disjoint across lines.  Summing once per generator
gives
\[
\sum_{t\le1}t^{-1}\le2\sum_{t\le1}\lfloor1/t\rfloor\le2B.
\]

\emph{Step 4.} We treat generators of norm $t>1$.  For $s\ge1$ take a
maximal subset of lattice points of norm at most $s$ with mutual
distances greater than one.  In the $h$-dimensional real span, disjoint
half-unit balls about these points lie in the ball of radius $s+1/2$, so
volume comparison gives at most $(2s+1)^h$ centers.  Their unit balls
cover the lattice points of norm at most $s$, and each contains at most
$B$ of them, by translation by its lattice center.

For $h\ge2$ we sum over the shells $s/2<t\le s$ with $s=U2^{-j}>1$,
$j\ge0$, retaining only $t>1$:
\[
\sum_{1<t\le U}t^{-1}
\le \sum_{j:\,s>1}(2/s) B(3s)^h
\le 4\cdot3^h B U^{h-1}.
\]
For $h=1$ this sum is at most one, and for $h=0$ no vector fails.

\emph{Step 5.} For positive rank the union bound over generators is
therefore at most
\[
\frac{5U}{A}(2+4\cdot3^h)B U^{h-1}\le\frac5{12}.
\]
Averaging the number of failed indices gives the assertion.
\end{proof}

We apply Lemma~\ref{gp:measurement} to the lattices $\Lambda_x$ of
\eqref{gp:velocity}, with $h_0=N$, and slice the tuples by the value of
the resulting linear form.  This adjoins one record coordinate $z$, the
measured value.

\begin{lemma}\label{gp:slices}
Under \eqref{gp:input}--\eqref{gp:parameters} and the stated range of
$k,L$, let $A$ be as in Lemma~\ref{gp:measurement} with $h_0=N$.  At
least half of the distinct tuples partition into at most
\begin{equation}\label{gp:slicecount}
8NA+2\le 500(N+1)3^N B_0 U^{N+1}
\end{equation}
slices.  Each slice has $N+1$ record coordinates $(x,z)$, $f+N+1$ shared
coordinates and $r+1$ equations.  With the shared coordinates fixed,
zero is the only integral velocity of norm at most $U$ in the radii
$(B_1,\ldots,B_N,B_*)$.  All record and shared entries have absolute
value at most $T^{R/10}$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{gp:measurement} to the family indexed by $S$, using
$m_i=\lceil B_*/B_i\rceil$, so that $B_*\le m_iB_i\le B_*+B_i\le2B_*$.
Keep all successful indices.

\emph{Step 1.} We count the slices.  The image of the original box under
$x\mapsto\mathbf a\cdot x$ has diameter at most $2\sum_i a_i B_i\le
4NAB_*$.  Set $w=\lfloor B_*\rfloor\ge B_*/2$, and divide the real line
into the cells $[c_0,c_0+w)$ with $c_0\in w\mathbb Z$.  Taking floors
also for negative images, the largest and smallest occupied cell indices
differ by at most $4NAB_*/w+1$.  This proves the first count.

For the second bound write $\theta_N=1+12(2+4\cdot3^N)$, so that
$\theta_N\le57\cdot3^N$ for $N\ge1$.  Since $B U^N\ge1$, we have
$A\le \theta_N B U^N$, which gives the second bound in
\eqref{gp:slicecount}.

\emph{Step 2.} Each slice is rigid.  In one cell put
$z=\mathbf a\cdot x-c_0$, so that $0\le z<w$.  Adjoin
$a_1,\ldots,a_N,c_0$ as shared variables, and add the row
\[
z-\sum_i a_i x_i+c_0=0.
\]
This row has degree two and coefficient norm $N+2$, and the value of $z$
is uniquely determined by $x$.  With the shared variables fixed,
$\dot z=\mathbf a\cdot\dot x$.  The bound $|\dot z|\le B_*U$ and
\eqref{gp:measurement-test} force $\dot x=0$, and hence $\dot z=0$.

\emph{Step 3.} We bound the heights.  Put
\[
g=aN+N+\left\lceil\frac{\log(\theta_N3^N)}{\log2}\right\rceil .
\]
Since $B\le3^NT^{aN}$ and $U\le T$, we have $A\le T^g$ and
$a_i\le 2T^{g+a}$.  Using a member of the cell, also
$|c_0|\le(2N+1)T^{g+2a}$.  Thus a common exponent for all entries is
\[
g+2a+\left\lceil\frac{\log(2N+1)}{\log2}\right\rceil
\le aN+7N+6+2a\le R/10.
\]
Indeed $\theta_N3^N\le 2^{6+4N}$ and $2N+1\le 2^{2N}$, and the last
polynomial bound follows from \eqref{gp:parameters}.
\end{proof}

Linking each slice to one of its members replaces the record coordinates
by differences, which lie in a box centered at the origin.  The record
coordinates themselves receive the large radius $T^R$, and the velocity
bounds are unchanged.  The point of the lifted selection attached to a
tuple of the slice is its \emph{linked record}.

\begin{lemma}\label{gp:links}
Each nonempty slice in Lemma~\ref{gp:slices} lifts bijectively to a
selection with $2N+1$ record variables, $f+2N+1$ shared variables and
$r+N+1$ equations.  Its absolute record radii are
\begin{equation}\label{gp:radii}
\mathcal R(x_i)=T^R,\qquad \mathcal R(y_i)=2B_i,\qquad
\mathcal R(z)=B_*.
\end{equation}
With the shared variables fixed, it is rigid up to norm $U/2$ in these
radii.  The shared entries are bounded by $T^{R/10}$, and each
unspecialized row has degree and coefficient norm at most $R$.
\end{lemma}

\begin{proof}
Choose once for the slice the original coordinates $b_i$ of any one
member and adjoin them as shared variables.  Retain $x,z$ and all
previous rows, set $y_i=x_i-b_i$, and impose $y_i-x_i+b_i=0$.  These
links have degree one and norm three and uniquely determine the added
entries.

We have $|x_i|,|b_i|\le T^a$, $|y_i|\le |x_i-c_i|+|b_i-c_i|\le2B_i$,
and $0\le z<B_*$.  Thus the point lies in the box with radii
\eqref{gp:radii} centered at the origin, and all these radii lie in
$[1,T^R]$.

At fixed shared variables $\dot x_i=\dot y_i$.  Hence at norm at most
$U/2$ the original velocities satisfy $|\dot x_i|\le UB_i$ and
$|\dot z|\le UB_*$.  Lemma~\ref{gp:slices} and then the links give
rigidity.  In particular, the large radii on the $x_i$ leave the
velocity bounds of Lemma~\ref{gp:slices} intact.
\end{proof}

If each $\Lambda_x$ already has no nonzero vector of norm at most $U$,
we may instead use all of $S$ as one slice.  Set the $N+1$ shared
measurement variables $a_i,c_0$ equal to zero in the same polynomial system.  Then
$z=0$ and, at fixed shared variables, $\dot z=0$.  This gives the same
height and rigidity bounds for every tuple of $S$, so the linked lift
and the construction that follows apply with unchanged dimensions.

\subsection{Selecting one tuple with separated logarithms}

From a large set of integers we now extract one member, the
\emph{anchor}, and $k$ further members whose log distances from the anchor are bounded below and
satisfy no short integral relation.  The first assertion of the next
lemma is a bisection argument, and the second chooses the log distances
one at a time.

In Lemma~\ref{gp:gaps}, $T\ge2$ is real, $L=\log T$, $a',c>0$ are real,
$k,\kappa\ge1$ are integers, and
\[
D_k=(4\kappa+1)^k,\qquad \eta=(20k\kappa)^{-10k}.
\]
The integer case requires the two inequalities
\begin{equation}\label{gp:packing}
8kD_k\eta\le c,\qquad L>4k(\log2)(D_k+k)/c.
\end{equation}

\begin{lemma}\label{gp:gaps}
From any $n\ge2$ distinct real numbers one can take an anchor among them
and at least $\log n/(2\log2)$ other members whose log distances to it
are pairwise at least $\log2$ apart.  If \eqref{gp:packing} holds, any
set of at least $T^{c/k}$ distinct integers of absolute value at most
$T^{a'}$ contains distinct $x_*,\xi_1,\ldots,\xi_k$ such that, writing
$\tau_j=\log|\xi_j-x_*|$,
\begin{equation}\label{gp:separation}
\begin{split}
\eta L\le\tau_j&\le (a'+1)L,\\
|u\cdot\tau|&\ge\eta L\qquad
(u\in\mathbb Z^k,\ 0<\|u\|_1\le2\kappa).
\end{split}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1.} We prove the first assertion by bisection.  At a step
with $n'\ge2$ members, bisect the interval spanned by their extreme
points.  Keep exactly $\lceil n'/2\rceil$ members of a closed half
containing at least this many, and record the opposite endpoint of the
original interval.  Recompute the extremes and continue until a
singleton $x_*$ remains.  The size drops strictly, but by at most a
factor two, so there are at least $\log n/\log2$ steps.

The endpoint recorded at a step of diameter $\Delta$ has distance in
$[\Delta/2,\Delta]$ from $x_*$, and two steps later the diameter is at
most $\Delta/4$.  Taking the first, third, and so on of the recorded
endpoints proves the first assertion.

\emph{Step 2.} We choose the log distances in the integer case.  By
Step~1 there are at least $cL/(2k\log2)$ candidate logarithms, pairwise
at least $\log 2$ apart.  Choose them in order of the slots
$j=1,\ldots,k$.  Only vectors $u$ whose last nonzero coefficient is at
$j$ give new tests at slot $j$.  There are at most $D_k$ such vectors in
the indicated range, and each excludes an interval of length at most
$2\eta L/|u_j|\le2\eta L$ for the next logarithm.

By the spacing, and counting the candidates already selected, at most
\[
D_k+k+\frac{2D_k\eta L}{\log2}<\frac{cL}{2k\log2}
\]
candidates are excluded.  Indeed the second hypothesis in
\eqref{gp:packing} bounds the first two terms strictly by half the right
side, and the first hypothesis bounds the term proportional to $L$ by
the other half.  This permits all choices.

Unit vectors give the lower bounds in \eqref{gp:separation}, because
distinct integers have distance at least one.  The upper bounds follow
from $2T^{a'}\le T^{a'+1}$.
\end{proof}

The system built below consists of $k$ copies of the linked record and
a single shared block augmented by the anchor, a scalar.  Each copy
receives two more coordinates and one more equation, and each equation
receives one residual coordinate.  The numbers of shared coordinates,
equations and total coordinates, and the degree and relation parameters,
are respectively
\begin{equation}\label{gp:dimensions}
\begin{aligned}
s_{\rm sh}&=f+2N+2,& b_F&=k(r+N+2),\\
d&=k(2N+3)+s_{\rm sh}+b_F,& D_0&=dM+1,\\
b_0&=k(m+1),& \kappa&=(b_0D_0+2)^{b_0+2}.
\end{aligned}
\end{equation}
We use $D_k$ and $\eta$ of Lemma~\ref{gp:gaps} at this $\kappa$.  The
next lemma applies Lemma~\ref{gp:gaps} to one coordinate of a slice
with more than $T^{(N+1)/k}$ distinct tuples.

\begin{lemma}\label{gp:tuple}
If one slice in Lemma~\ref{gp:slices} has more than $T^{(N+1)/k}$
distinct tuples, one fixed coordinate of $(x,z)$ gives an anchor $x_*$
and $k$ projected values $\xi_j$ from that slice satisfying
\eqref{gp:separation} with $a'=R/10$.  In particular $\tau_j\le2RL$.
\end{lemma}

\begin{proof}
The $N+1$ coordinates $(x,z)$ determine the linked record.  The product
of the sizes of these projections bounds the number of records in the
lift of the set of distinct tuples.  Thus one projection has more than
$T^{1/k}$ distinct integers, all bounded by $T^{R/10}$ in absolute
value.

We check both inequalities of \eqref{gp:packing} for $c=1$.  First,
\[
8k D_k\eta\le 8k\left(\frac{5\kappa}{(20k\kappa)^{10}}\right)^k<1,
\]
since the base is less than $1/(8k)$.  Next,
$2k<d\le(5N+r+f+7)k\le Rk$ and $s_{\rm sh}\le R$.  Hence $b_0\le m^2$
and, using $2Rk\le m$, also $D_0\le m^{101}$.  In particular
\[
\begin{aligned}
\log\kappa&\le 2m^2\log(m^{104})\le m^4,\\
\log(12k(D_k+k))&\le\log(24k)+k(\log5+m^4)\le m^6<\log L.
\end{aligned}
\]
Here $D_k\ge k$, $k\le m$ and $m\ge 1000$.  This proves the strict
length requirement.

Apply Lemma~\ref{gp:gaps} and lift each $\xi_j$ to an actual linked
tuple of this slice.  From the anchor we retain only the scalar $x_*$.
\end{proof}

\subsection{Free denominators and the congruence lattice}

We now assemble the $k$ copies into one integral point, attach to each
copy a numerator and a free denominator carrying its gap, and introduce
a congruence lattice of integral velocities.

In copy $j$ let $\xi_j$ also denote the chosen coordinate variable
(possibly $z$).  Append a pair $A_j,B_j^{\rm den}$ with arithmetic
values $\xi_j-x_*$ and $1$, and impose only the additional equation
\begin{equation}\label{gp:pair}
A_j-B_j^{\rm den}(\xi_j-x_*)=0.
\end{equation}
The denominator $B_j^{\rm den}$ is free: it satisfies no other equation,
and its velocity is unrestricted.  The differential of \eqref{gp:pair} at these
values is $\dot A_j-(\xi_j-x_*)\dot B_j^{\rm den}-(\dot\xi_j-\dot
x_*)$.

Let $Z$ consist of all shared variables and all $k$ linked records and
pairs.  Write $F(Z)$ for the $b_F$ rows, namely in each copy the input
rows, the measurement row, the links and \eqref{gp:pair}.  Each row has
total degree and coefficient norm at most $R$, since the pair row has
degree two and norm three.  At the resulting integral point $Z^0$ all
these rows vanish.

In the full $d$ coordinates write
\[
X=(0,Z^0),\qquad \mathscr S(v,Z)=(v+F(Z),Z),\qquad J=DF(Z^0),
\]
where $v$ consists of the $b_F$ residuals and $J$ differentiates
\emph{all} nonresidual variables, shared variables included.  The
inverse of $\mathscr S$ subtracts $F$.

For independent scalars $u_j$, scale both members of pair $j$ and the
residual of \eqref{gp:pair} by $u_j$, fixing all other coordinates.  This
action commutes with $\mathscr S$ and its inverse as polynomial
identities, because each pair row scales by $u_j$ and every other row is
unchanged.  In particular the identities hold for units over any
commutative ring.

With $\mathsf Q=T^{C_0}$ define
\begin{equation}\label{gp:lattice}
\mathcal D=\{(v,w)\in\mathbb Z^{b_F}\times\mathbb Z^{d-b_F}:
v-Jw\in \mathsf Q\mathbb Z^{b_F}\}.
\end{equation}
The map $(v,w)\mapsto v-Jw\pmod{\mathsf Q}$ is onto, as one sees by taking
$w=0$.  Thus $\mathsf Q\mathbb Z^d\subseteq\mathcal D\subseteq\mathbb Z^d$, and
the index and covolume of $\mathcal D$ equal $\mathsf Q^{b_F}$.  The residual part of
$(d\mathscr S^{-1})_X(v,w)$ is $v-Jw$.

We measure velocities in rounded radii.  On each linked record take
\eqref{gp:radii}; on all shared and numerator rows take $T^R$, and on
denominators take one.  For a nonresidual radius $h_i$ let $q^{r_i}$ be
the least integral power of $q$ with $q^{r_i}\ge h_i$, so that $h_i\le
q^{r_i}<qh_i$.  On residual rows put $r_i=-k$.  These exponents
satisfy, and define the norm $\|\cdot\|_q$ by,
\begin{equation}\label{gp:row}
|r_i|\le Rk,\qquad |X_i|\le q^{r_i},\qquad
\|u\|_q=\max_i q^{-r_i}|u_i|.
\end{equation}
Indeed $1\le h_i\le T^R\le q^{Rk}$.  The linked rows were checked in
Lemma~\ref{gp:links}, and the shared entries, including $x_*$, are
bounded by $T^{R/10}$.  The numerators are bounded by $2T^{R/10}\le
T^R$, the denominators equal one, and the residuals vanish.  Denominator
radii remain one after rounding.

The next lemma constructs the ordered frame of successive minima of
$\mathcal D$ with respect to $\|\cdot\|_q$, and compares the sum of
their logarithms with the covolume by Minkowski's second theorem.

\begin{lemma}\label{gp:frame}
There is a nonsingular integral matrix $\mathsf Y$ whose columns
$\mathsf Y_j\in\mathcal D$ successively attain the ordered minima
$e^{t_1}\le\cdots\le e^{t_d}$ in the norm of \eqref{gp:row}, such that
the residual rows of $(d\mathscr S^{-1})_X\mathsf Y$ are divisible by
$\mathsf Q$ and
\begin{align}
q^{-r_i}|\mathsf Y_{ij}|&\le e^{t_j},&
|t_j|&\le(C_0+4R)L,\label{gp:individual}\\
-\log(d!)&\le\sum_j t_j-C_0 b_F L+\sum_i r_i\log q\le0,
&&\label{gp:product}\\
1&\le |\det\mathsf Y|\le d!\,T^{d(C_0+8R)}.&&\label{gp:det}
\end{align}
\end{lemma}

\begin{proof}
\emph{Step 1.} We construct the frame.  Greedily choose a shortest
vector of $\mathcal D$ outside the span of the previous columns; a
choice exists because $\mathcal D$ has full rank and only finitely many
lattice points lie in a bounded box.  At step $j$, any $j$ independent
vectors include one outside that span.  Conversely the first $j$ chosen
vectors are independent and their norms are nondecreasing.  Thus the
columns attain the successive minima.  The normalized entry bound follows
from the norm, and the integrality assertion from \eqref{gp:lattice}.

\emph{Step 2.} We bound the individual minima and the determinant.
Since $q^{|r_i|}\le T^{2R}$, a nonzero integral vector has norm at least
$T^{-2R}$, while the $d$ independent coordinate vectors multiplied by
$\mathsf Q$ have norm at most $T^{C_0+2R}$.  This gives \eqref{gp:individual}.
Expanding the nonzero integral determinant using the entry bounds gives
\eqref{gp:det}.

\emph{Step 3.} We prove the upper bound in \eqref{gp:product} by
Minkowski's second theorem \cite[Theorem~1.3, \S3]{henk-2002}.  The
lattice $\mathcal D$ has full rank, and the closed box $\mathcal
E=\{\|u\|_q\le1\}$ is compact, convex and symmetric about the origin,
with nonempty interior.  Its successive minima for $\mathcal D$ are
$e^{t_j}$, so
\[
2^d\Bigl(\prod_i q^{r_i}\Bigr)\Bigl(\prod_j e^{t_j}\Bigr)
=\operatorname{vol}(\mathcal E)\prod_j e^{t_j}\le 2^d\det\mathcal
D=2^d \mathsf Q^{b_F}.
\]

\emph{Step 4.} For the lower bound, note that the independent columns
generate a finite-index sublattice of $\mathcal D$.  Comparing covolumes
and then expanding the determinant using \eqref{gp:individual} gives
\[
\mathsf Q^{b_F}\le |\det\mathsf Y|\le d!\Bigl(\prod_i q^{r_i}\Bigr)
\Bigl(\prod_j e^{t_j}\Bigr).
\]
Taking logarithms in both steps and using $\log \mathsf Q=C_0L$ proves
\eqref{gp:product}.
\end{proof}

The first $2k$ minima have a large sum, because a short vector of
$\mathcal D$ is determined by its shared and denominator coordinates,
and these take few values.

\begin{lemma}\label{gp:first}
For the frame of Lemma~\ref{gp:frame},
\begin{equation}\label{gp:surplus}
\sum_{j=1}^{2k}t_j\ge K_0L/4,\qquad t_{2k}>0.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1.} Short vectors of $\mathcal D$ are integral velocities.
Let $(v,w)\in\mathcal D$ have norm at most $W=T^{K_0/(2k)}$.  Since
$Wq^{-k}\le T^{1/20-1}<1$, integrality forces $v=0$.  Each entry of
$w$ is at most $qWT^R\le T^{R+3}$ in absolute value.  At $Z^0$, of
supremum norm at most $T^R$, each monomial of degree at most $R$
contributes at most $R T^{R^2}\|w\|_\infty$ to the differential, before
its coefficient.  The row norm bound gives
\[
\|Jw\|_\infty\le R^2 T^{R^2+R+3}<T^{C_0},
\]
since $R^2\le T^{2R}$ and $R^2+3R+3<R^3$.  The congruence now gives
$Jw=0$.

\emph{Step 2.} Such a vector is determined by its shared and denominator
coordinates.  Suppose in addition that all $s_{\rm sh}$ shared and $k$
denominator velocities vanish.  Each linked copy has norm at most $qW$
in its unrounded radii, and
\[
2qW\le T^{(3+K_0/2)/k}\le U.
\]
Lemma~\ref{gp:links} kills all linked velocities, and then the
differential of \eqref{gp:pair} kills every numerator velocity.  Thus a
vector of $\mathcal D$ of norm at most $W$ with vanishing shared and
denominator coordinates is zero.

\emph{Step 3.} We count combinations of the first $2k$ columns.  Put
$V=T^{K_0/(3k)}$ and consider the finite set of combinations
\[
\sum_{j=1}^{2k} h_j\mathsf Y_j,\qquad
h_j\in\mathbb Z,\qquad 0\le h_j\le
\left\lfloor\frac{V e^{-t_j}}{4k}\right\rfloor .
\]
By the triangle inequality, each combination and each difference of two
combinations has norm at most $2kV/(4k)\le V$.  Since $V\le W$, Step~2
shows that projection to the shared and denominator rows is injective on
this set.

Independence and $1+\lfloor x\rfloor\ge x$ give the lower count below.
For the upper count, each shared coordinate has absolute value at most
$T^{R+3}$ and each denominator coordinate at most $V$:
\[
(4k)^{-2k}V^{2k}\exp\left(-\sum_{j\le2k}t_j\right)
\le (3T^{R+3})^R 3^k V^k.
\]
Here $s_{\rm sh}\le R$, and for every real $y\ge1$ at most $3y$
integers have absolute value at most $y$.

\emph{Step 4.} Taking logarithms gives
\[
\sum_{j\le2k}t_j\ge (K_0/3-3R^2)L-k\log3-2k\log(4k)\ge K_0L/4.
\]
Indeed $R((R+3)L+\log3)\le3R^2 L$, the two $k$-terms together are at
most $k^2\le L$ for $k\ge k_0$, and $3R^2+1\le K_0/12$.  Ordering gives
$t_{2k}\ge K_0L/(8k)>0$.
\end{proof}

\subsection{Local data and the resulting alternative}

The frame and the gaps give, at each place of $\mathbb Q$, the local
data to which Theorem~\ref{wt:thmW} is applied in
Section~\ref{ex:section}.  The scales are $T$, used with the inverse
shear $\mathscr S^{-1}$ at the primes dividing $T$, and $q^{-1}$, used at
the real place; they are listed in \eqref{ex:scales}.  The gap entries
$(A_j,B_j^{\rm den},(B_j^{\rm den})^{-1})$ form the second family of
Lemma~\ref{ex:atlas}.  The construction of this section yields the
following alternative.

\begin{proposition}\label{gp:alternative}
Under \eqref{gp:input}--\eqref{gp:parameters} and the indicated domain
for $k,L$, either
\begin{equation}\label{gp:integercount}
\#\{\text{records}\}\le
1000\mu(N+1)3^N B_0\,T^{(N+1)(K_0+1)/k},
\end{equation}
or one rigid slice of more than $T^{(N+1)/k}$ distinct tuples yields
all the data of Lemmas~\ref{gp:tuple}, \ref{gp:frame} and \ref{gp:first}
with the pairs, shear and scales just described.
\end{proposition}

\begin{proof}
If no slice exceeds the threshold, multiply \eqref{gp:slicecount} by
$T^{(N+1)/k}$, then by two for the discarded indices and by $\mu$ for
multiplicities.  This gives \eqref{gp:integercount}.  Otherwise apply
the construction to any one slice above the threshold.
\end{proof}

In particular, suppose that $\log\log\log T_0\ge C_{14}(k_0+1)$.
Choosing $k=\lfloor(\log\log\log T_0)/C_{14}\rfloor$ gives $k\ge k_0$
and $L\ge\exp(\exp(C_{14}k))$.  Since $k$ is at least half the unrounded
value and $\log T\le2\log T_0$, the power of $T$ in
\eqref{gp:integercount} is at most
\[
\exp\left(4C_{14}(N+1)(K_0+1)
\frac{\log T_0}{\log\log\log T_0}\right).
\]

\section{A common auxiliary polynomial for two scales}\label{aux:section}

This section constructs a single nonzero polynomial in the Witt digits of
$d$ rows which, after a power of the scale is cleared, is a polynomial
under each of two different substitutions.  Theorem~\ref{aux:theorem}
provides it at Witt depth $m=2^{R^4k}$ for the shears with matched pairs
described below, together with a character under a unit action.
Theorem~\ref{aux:shifted_thm} and Corollary~\ref{aux:disjoint_cor}
provide it at polynomial depth $m\ge(100d)^8$ for affine and
disjoint-product shears.

Both constructions compare dimensions by weighting monomials
exponentially in a cost.  They differ in the cost of the base digits of
the rows, which is zero in Theorem~\ref{aux:theorem} and positive in
Theorem~\ref{aux:shifted_thm}.  To count conditions in the first
construction we temporarily set one residual row equal to the Witt
unit~$1$.  This makes room for the scale while keeping the number of
rows fixed, and we undo the normalization before imposing any symmetry.  The
second construction sets an auxiliary dummy row equal to $1$ instead.

\subsection{The charts and the required polynomial}

We first fix the parameters, the rows and the shear.  Let $R\ge 10^6$ and
$k\ge 1$ be integers, and put
\[
C_0=R^3,\qquad E_*=2Rk,\qquad m=2^{R^4k},\qquad n=m+1,
\qquad M=m^{100}.
\]
We use $d\le Rk$ independent rows $X=(Y,Z)$.  The residual index set
$\mathcal I$, of size $b_F\ge 1$, indexes $Y$, and its complement
$\mathcal N$ indexes $Z$.

Let $F=(F_i)_{i\in\mathcal I}$ be integral polynomials in $Z$ of ordinary
degree at most $d_F$, where $1\le d_F\le R$.  Among the $Z$ are $k$
disjoint pairs $(A_j,B_j)$ with distinct matched indices $i(j)$ such that
\[
F_{i(j)}=A_j-B_j(x_j-x_*).
\]
The $x_j,x_*$ and all unmatched equations are independent of all pairs.
In particular $d\ge 3k$.  Each $B_j$ is a free row of the construction,
although $B_j=1$ at the arithmetic point.  Fix integers $r_i$ with
$|r_i|\le E_*$ and $r_i=-k$ on $\mathcal I$.

For a prime $p$ we work over $K_p=\overline{\mathbb F}_p$ with
$p$-typical Witt rows of length $n$, and we set $P=p^m$ and $W_0=MP$.  All
operations on rows, including evaluation of $F$, are Witt operations.
Digit $a$, for $0\le a\le m$, has weight $p^a$ and energy $ap^a$.

Weight and energy extend additively to monomials.  A Laurent exponent of
the scale base $U_0$ is counted with its sign, so that this exponent
contributes zero energy.  The weight of a nonzero polynomial is the
maximum of its monomial weights, and a row weight counts that row only.
All weight bounds are termwise and thus hold also for the zero polynomial.

We write
\[
\mathscr S(Y,Z)=(Y+_W F(Z),Z),\qquad U^e w=(U^{e_i}w_i)_{i=1}^d.
\]
Take the following data, with $U$ an independent scale row and $w$ a
list of $d$ independent rows:
\begin{equation}\label{aux:charts}
\begin{array}{c|c|c|c}
&\mathscr S_e&e&d_e\\ \hline
\text{finite}&\mathscr S&C_0\mathbf 1_{\mathcal I}
&(-C_0 b_F+2C_0+2)M\\
\text{infinite}&\mathrm{id}&(-r_i)_i
&(-\sum_i e_i+4Rk+2)M\\
\text{trivial}&\mathrm{id}&0&0
\end{array}
\end{equation}
Charts are indexed by name, so two charts with the same exponent list
are distinct.  In the finite chart the residual input to $Q$ is
$U^{C_0}w_i+_W F_i(w_{\mathcal N})$, in which the scale multiplies the
row before the translation by $F_i(w_{\mathcal N})$.

The polynomial is also to transform by a character under a unit action
on the matched triples.  For Witt units $u=(u_1,\ldots,u_k)$, let $g_u$
multiply each triple $(A_j,B_j,Y_{i(j)})$ by its own unit $u_j$ and fix
the other rows.  For a polynomial $Q$ in the digits of $X$, the cleared
chart expression of a chart $e$ in \eqref{aux:charts} is defined by
\[
\mathcal A_e(U,w)=U_0^{d_eP}Q\bigl(\mathscr S_e(U^e w)\bigr).
\]
Its ring and its weight include all scale and chart digits.

\begin{theorem}\label{aux:theorem}
For the data above and every prime $p\nmid C_0 k$ there is a nonzero
scalar polynomial $Q$ in the digits of $X$ over $K_p$, of weight at most
$W_0$ separately in each row, such that every chart in
\eqref{aux:charts} satisfies
\begin{equation}\label{aux:regular}
\mathcal A_e(U,w)\in K_p[U,w],\qquad \operatorname{wt}(\mathcal A_e)\le m^{110}P,
\end{equation}
and such that for some integers $\lambda_j$ one has the formal identity
\begin{equation}\label{aux:character}
Q(g_u X)=\left(\prod_{j=1}^k u_{j,0}^{\lambda_j}\right)Q(X),
\qquad 0\le\lambda_j\le 3W_0.
\end{equation}
In particular $Q$ is invariant under $g_u$ when all $u_{j,0}=1$.
\end{theorem}

\subsection{Filtrations under substitution}

Weight and energy are controlled under Witt operations by the following
digit calculus.  Lemma~\ref{aux:transfer} then applies it to the chart
substitutions.

\begin{lemma}\label{aux:digits}
In characteristic $p$, digit $a$ of a sum or difference has joint
weight $p^a$, and digit $a$ of a product has weight $p^a$ separately
in each operand.  For $l\in\mathbb Z$, every monomial occurring in
$(U^l)_a$ has signed $U$-weight $lp^a$, with denominators only powers
of $U_0$.
Every monomial of digit $a$ of an expression built from rows by these
operations and constants has energy at most $ap^a$, also when a unit
input row is inverted.  For $a\ge1$, digit $a$ of the product with a
fixed unit $u$ is $u_0^{p^a}x_a$ plus terms in the earlier digits of $x$.
For $l\ge1$ we have
\[
(x^l)_a=l x_0^{(l-1)p^a}x_a+R_{a,l}(x_0,\ldots,x_{a-1}),
\]
so the coefficient of $x_a$ vanishes if $p\mid l$.
\end{lemma}

\begin{proof}
\emph{Step 1: sums and differences.}  By Lemma~\ref{wt:digits} the
Witt operations are integral polynomials in the digits, digit $a$ of a
sum or difference (a sum with a negation) is homogeneous of weight
$p^a$ in the inputs together, and digit $a$ of a product has weight $p^a$ separately in each operand.
A monomial of joint weight $p^a$ involves only digits of index at most
$a$, so its energy is at most $ap^a$.  This proves the energy bound for
sums and differences. Lemma~\ref{wt:digits} also gives the fixed-unit
formula for multiplication by a fixed row.

\emph{Step 2: products.}  Write $T_i(t)$ for the row supported at $i$
with entry $t$, or zero if $i>m$.  By ghosts $x=\sum_i T_i(x_i)$ in the
Witt ring.  In characteristic $p$,
\[
T_i(s)T_j(t)=T_{i+j}(s^{p^j}t^{p^i}).
\]
In fact the universal ghosts agree at indices $a\ge i+j$ and differ by
a multiple of $p^{i+j}$ at smaller indices, so they agree modulo
$p^{a+1}$ at each $a$.  Inductively the earlier digits, equal modulo
$p$, contribute equally modulo $p^{a+1}$ to the ghost $g_a$ of
Lemma~\ref{wt:digits}, because $A\equiv B\pmod p$ implies
$A^{p^j}\equiv B^{p^j}\pmod{p^{j+1}}$.  This leaves $p^a$ times the
digit difference, which proves the identity after reduction modulo~$p$.

The nonzero digit of $T_i(s)T_j(t)$ has energy $(i+j)p^{i+j}$.  Summing
these products gives the energy bound for a general product, since
substituting terms of at most the energy of each digit cannot increase
monomial energy.  At $a\ge1$, applying the fixed-unit formula of
Lemma~\ref{wt:digits} with either factor fixed shows that the terms of
$(xy)_a$ using the new digits are exactly $y_0^{p^a}x_a+x_0^{p^a}y_a$.
Induction on $l$ gives the power formula.

\emph{Step 3: inversion.}  For $l=0$ and $a>0$ the assertion on
$(U^l)_a$ is vacuous.  Put $[t]=T_0(t)$.  The product rule just
proved gives $([t]x)_a=t^{p^a}x_a$ and shows that the ideal of rows of
base zero has $(m+1)$st power zero.  Thus for $L=[U_0^{-1}]U-1$,
\[
U^{-1}=[U_0^{-1}]\sum_{j=0}^m(-L)^j.
\]
This proves the denominator and energy assertions for inversion.
Replacing $U$ by $[t]U$ multiplies $U^l$ by $[t^l]$, and comparing
powers of the independent invertible variable $t$ gives the signed
homogeneity.  Composition now gives the energy assertion, since
constants have energy zero.
\end{proof}

For the rest of the proof of Theorem~\ref{aux:theorem} we write $W=W_0$.
Let $\mathcal V$ be the span of the monomials satisfying the $d$ separate
row caps $W$.  The shear can move weight from the residual rows to the
other rows, and the next lemma bounds this transfer.

\begin{lemma}\label{aux:transfer}
For an input basis monomial of $\mathcal V$, first expand its pullback
by $\mathscr S_e$ in unscaled rows.  Write $t_i$ for the row weights of
any term in this expansion.  In the finite chart,
\begin{equation}\label{aux:deficit}
0\le t_i\le W\quad(i\in\mathcal I),\qquad
D_*=b_F-\sum_{i\in\mathcal I}t_i/W,\qquad
\sum_{i\in\mathcal N}t_i\le |\mathcal N|W+d_F D_* W.
\end{equation}
In the other charts all $t_i\le W$.  After replacing the rows by
$U^e w$, the $w_i$-weights remain $t_i$ and the signed scale weight is
$\sigma=\sum_i e_i t_i$.  Energy has not increased.
\end{lemma}

\begin{proof}
Digit $a$ of a Witt monomial of ordinary degree $l$ has total variable
weight at most $lp^a$ by separate homogeneity, also for repeated factors.
Constant coefficients carry no variable weight.  Joint homogeneity for
sums gives the bound $d_Fp^a$ for digit $a$ of $F_i$.  In each digit of
$Y_i+_W F_i$ we split the joint weight between the two summands.  Across
the input monomial, at most $b_FW-\sum_{i\in\mathcal I}t_i$ is assigned
to the second summands, and each unit of it contributes at most $d_F$
to the other rows.  This proves \eqref{aux:deficit}.  The identity shear does not
transfer weight.  The remaining assertions follow from
Lemma~\ref{aux:digits} applied to the scaling and to the whole composition.
\end{proof}

\subsection{Counting monomials by energy}

We count monomials with an exponential weight in their energy, at the
rate given by the harmonic number $H_m=\sum_{a=1}^m 1/a$.  For counting
only, we give a monomial of energy $t$ the mass $\exp(-H_mt/W)$.  We have
$M\ge4m$, $H_m\le m$ and
\begin{equation}\label{aux:depth}
h:=H_m/d\ge \log(m+1)/d\ge (\log 2)R^3>512+64\log R,
\end{equation}
where the last inequality follows from $\log R\le R$ and $R\ge10^6$.

Consider one row with unrestricted exponents in its positive digits
$1,\ldots,m$.  After normalizing the mass of these exponent tuples to a
probability, let $Z'$ be the positive-digit weight divided by $W$.  Put
$c=\exp(-6)/2$.

\begin{lemma}\label{aux:row}
The mass of all unrestricted exponent tuples in digits $1,\ldots,m$ of one
row is
\[
\mathcal Z=\prod_{a=1}^m (1-\exp(-H_map^a/W))^{-1}.
\]
Moreover
\[
\mathbb E\exp(H_m|Z'-1|/4)\le4,\qquad
\Pr\{Z'\le1-1/(2H_m)\}\ge \exp(-6).
\]
Including the base digits, the mass of the basis of $\mathcal V$ is at
least $(c W\mathcal Z/H_m)^d$.
\end{lemma}

\begin{proof}
\emph{Step 1: the exponential moment.}  Summing geometric series gives
$\mathcal Z$.  For independent mean-one exponentials $E_a$, the exponents
$\lfloor WE_a/(H_map^a)\rfloor$ have exactly this normalized law by
their geometric tails.  Consequently
\[
S_m=\sum_{a=1}^m E_a/a,\qquad
0\le S_m/H_m-Z'\le W^{-1}\sum_{a=1}^m p^a\le 2/M.
\]
For $|t|\le1/4$, integration of the exponential densities gives
\[
\log\mathbb E\exp(t(S_m-H_m))
=\sum_{a=1}^m\sum_{l\ge2}\frac{(t/a)^l}{l}
\le\frac{t^2}{2(1-|t|)}\sum_{a=1}^m a^{-2}\le\tfrac43 t^2,
\]
using $\sum a^{-2}\le 1+\int_1^\infty x^{-2}\,dx$.  Adding the bounds
at $t=\pm1/4$ and allowing for the rounding error gives at most
$2\exp(1/12+H_m/(2M))<4$ for the claimed absolute moment.

\emph{Step 2: the lower tail.}  For $x\ge0$ we have
$\Pr\{S_m\le x\}=(1-\exp(-x))^m$.  This holds for $m=1$, and convolution
with the density of $E_m/m$ gives the induction step
\[
\int_0^x m e^{-my}(1-e^{y-x})^{m-1}\,dy
=\int_{e^{-x}}^1 m(v-e^{-x})^{m-1}\,dv
\]
by $v=e^{-y}$.  At $x=H_m-1/2$ we have $u=e^{-x}\le e^{-1/2}<2/3$ and
$mu\le e^{1/2}m/(m+1)<2$.  Hence $m\log(1-u)\ge-mu/(1-u)\ge-6$.
Rounding down gives the asserted probability for $Z'$.

\emph{Step 3: the base digits.}  For each positive-digit tuple the number
of allowed base exponents is $\max(0,1+\lfloor W(1-Z')\rfloor)$, which is
at least $W/(2H_m)$ on the event of Step~2.  Multiplying its expectation
by $\mathcal Z$ and taking the $d$th power proves the input bound.  The
unrestricted law is applied to the positive digits only, and the cap
enters through the count of base exponents.
\end{proof}

\subsection{The common kernel}

We impose the regularity conditions after normalizing one residual row.
Fix one $i_0\in\mathcal I$.  In each nontrivial chart we expand
$Q(\mathscr S_e(U^e w))$ without the clearing factor and set
$w_{i_0}=1=(1,0,\ldots,0)$.  This leaves $s=d-1$ ordinary rows and one
scale row.

In each output monomial write $Z_i$ for the positive-digit weight divided
by $W$ in remaining row $i$, and $Z_U$ for the analogous scale quantity.
Write $\beta$ for the exponent of $U_0$, so that $\sigma=\beta+WZ_U$.
The proof uses the quantities
\[
D_+=\sum_{i\ne i_0}(1-Z_i)_+,\qquad
\mathcal B=\{D_+>1\}\cup\{Z_U>2\},\qquad x_+=\max(x,0).
\]
For each chart we project the normalized expansion onto the coordinates
in $\mathcal B$ occurring in the union of the supports of the input basis
images.  The direct sum of the two maps on the same domain $\mathcal V$,
with the chart labels kept distinct, is denoted $\Psi$.  We also put
\[
B=\exp(1)(d_F+2),\qquad J=8(C_0+2R+1).
\]

\begin{lemma}\label{aux:support}
Every element of $\ker\Psi$ satisfies \eqref{aux:regular} as regards
polynomiality with $w_{i_0}=1$ in both charts.  For fixed positive-digit
exponents, the possible tuples of the $s$ ordinary base exponents in
each chart number at most
\[
\left(\frac{B W(1+D_+)}s\right)^s.
\]
The sum over the two charts of the numbers of possible $\beta$ is at
most $Jd^2W$.
\end{lemma}

\begin{proof}
\emph{Step 1: regularity.}  We use any contributing term of
Lemma~\ref{aux:transfer} before the specialization.  For $i\ne i_0$ we
have $t_i\ge WZ_i$.  Since the omitted residual contributes at most one to
$D_*$ in the finite chart, we have
\[
0\le D_*\le1+D_+,\qquad
\beta=C_0(b_F-D_*)W-WZ_U.
\]
Outside $\mathcal B$ this gives $\beta\ge(C_0 b_F-2C_0-2)W=-d_eP$.
At infinity, $\sum_i(W-t_i)\le W(1+D_+)$ and
\[
\beta=W\sum_i e_i-\sum_i e_i(W-t_i)-WZ_U
\ge W\bigl(\textstyle\sum_i e_i-2E_*-2\bigr)=-d_eP
\]
outside $\mathcal B$.  Since only $U_0$ can have negative exponent, this
proves the regularity assertion for either sign of the clearing shift.

\emph{Step 2: base exponents.}  In the finite chart the sum of the
remaining ordinary base exponents is at most
\[
sW+d_FD_*W-W\sum_{i\ne i_0} Z_i
\le W\{D_++d_F(1+D_+)\}=:L_0.
\]
At infinity the same bound holds without the $d_F$ term.  There are
$\binom{\lfloor L_0\rfloor+s}{s}$ nonnegative integer $s$-tuples with
sum at most $L_0$.  Since
$\log(s!)\ge\int_1^s\log x\,dx$, this is at most $(\exp(1)(L_0+s)/s)^s$,
which gives the stated bound as $W\ge H_m\ge d$.

\emph{Step 3: the exponent $\beta$.}  The intervals for $\sigma$ are
$[0,C_0b_FW]$ and $[-E_*dW,E_*dW]$, respectively.  At fixed positive
exponents the intervals for $\beta$ are their translates by $-WZ_U$.
Their integer counts sum to at most $C_0b_FW+2E_*dW+2\le Jd^2W$, since
$k\le d$.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}\label{aux:kernel}
With the above caps, depth and charts, $\ker\Psi\ne0$.
\end{lemma}

\begin{proof}
The kernel of $\Psi$ is nonzero because the conditions it imposes have
smaller total mass than the input monomials.

\emph{Step 1: the bad event.}  For the output count we use $d$
independent copies of the unrestricted positive-digit law of
Lemma~\ref{aux:row}, one of them for $U$.  Then
$\mathbb E\exp(H_mD_+/4)\le4^s$.  Since $s\le H_m/8$, we have
$(1+D_+)^s\le\exp(sD_+)$, and on $D_+>1$ we can multiply this last bound
by $\exp(H_m(D_+-1)/8)\ge1$.  The resulting expectation on this event is
at most $4^s\exp(-H_m/8)$.  Independently of $D_+$,
$\Pr\{Z_U>2\}\le4\exp(-H_m/4)$ by the absolute moment bound.  Thus
\[
\mathbb E\bigl[(1+D_+)^s\mathbf 1_{\mathcal B}\bigr]
\le 5\cdot4^s\exp(-H_m/8).
\]

\emph{Step 2: the mass ratio.}  Base digits carry no energy.  By
Lemmas~\ref{aux:row} and~\ref{aux:support}, the ratio of the total mass
of the two lists of output coordinates to the total input basis mass is
bounded by
\begin{align*}
&\frac{\mathcal Z^d Jd^2 W(BW/s)^s\,5\cdot4^s\exp(-H_m/8)}
{(c W\mathcal Z/H_m)^d}\\
&\hspace{12mm}\le 5Jd^2 H_m(4/c)^d(BH_m/s)^s\exp(-H_m/8).
\end{align*}
Here the relation $s+1=d$ is essential for the cancellation of $W$.

\emph{Step 3: the numerical bound.}  Since $d/s\le2$,
$\log(d^2H_m)=3\log d+\log h$ and $3\log d\le3d$, the logarithm of the
last bound is at most
\[
d(K_*+2\log h-h/8),\qquad
K_*=\log(5J)+3+\log(4/c)+\log(2B).
\]
Indeed $J\le16R^3$ and $B\le6R$, so
$K_*\le9+\log(7680)+4\log R<18+4\log R$.
By \eqref{aux:depth}, $h\ge\max(512,16(K_*+1))$.
For $h\ge512$ we have $2\log h\le h/16$, by the value at the endpoint and
the derivatives.  The logarithm of the ratio is therefore at most $-d$.

\emph{Step 4: from mass to dimension.}  At each real cutoff $t\ge0$, the
span of the input monomials of energy at most $t$ maps into the direct sum
of the two output coordinate spans through the same energy.  Indeed
Lemma~\ref{aux:transfer} applies, and setting a row to $1$ cannot increase
energy.  If $\Psi$ were injective, the input count through $t$ would be
at most the sum of the two output counts through $t$ for every $t$.  We
integrate against $(H_m/W)\exp(-H_mt/W)\,dt$ from zero to infinity.  Each
monomial of energy $t_0$ contributes exactly $\exp(-H_mt_0/W)$, which
contradicts the strict inequality of Step~3.  Hence the inequality
fails at some cutoff, and $\ker\Psi\ne0$.
\end{proof}

\subsection{Restoring the row and imposing the unit action}

We now remove the normalization $w_{i_0}=1$, and then choose $Q$ so that
it transforms by a character under the unit action.

\begin{lemma}\label{aux:restore}
In either nontrivial chart, if $p\nmid a$ for $a=e_{i_0}>0$, then
polynomiality of the cleared expression with $w_{i_0}=1$ implies its
polynomiality for independent $w$, with the same shift.
\end{lemma}

\begin{proof}
Localize $K_p[w]$ at $w_{i_0,0}$ and adjoin $v_0$ satisfying
$v_0^a=w_{i_0,0}$.  Both maps are injective, because the first ring is a
domain and the monic extension is free on $1,v_0,\ldots,v_0^{a-1}$ by
division.  Now $v_0$ is a unit.  We solve $V^a=w_{i_0}$ successively for
the remaining digits of $V$.  The coefficient of $v_l$ at digit $l\ge1$
is the unit $a v_0^{(a-1)p^l}$ by Lemma~\ref{aux:digits}, and the
construction is independent of $U$.  In the normalized polynomial we
substitute
\[
U'=UV,\qquad w'_i=V^{-e_i}w_i,
\qquad w'_{i_0}=1.
\]
These are polynomial in $U$ over the extension.

Since $(U')^e w'=U^e w$ and $U'_0=U_0v_0$, the resulting polynomial
equals $v_0^{d_eP}$ times the full cleared expression in the Laurent
ring.  This factor is invertible for either sign of the shift.  All
coefficients of negative powers of $U_0$ thus vanish after extension,
hence already over $K_p[w,U_1,\ldots,U_m]$ by injectivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{aux:theorem}]
\emph{Step 1: a nonzero stable subspace.}  Let $\mathcal L\subset\mathcal V$
be the subspace defined by full cleared polynomiality in both nontrivial
charts.  Lemmas~\ref{aux:support}--\ref{aux:restore} show that it is
nonzero, since $a=C_0$ or $k$.  The trivial chart imposes no condition.
Multiplying rows by fixed units preserves the separate caps by
Lemma~\ref{aux:digits}.  The action $g_u$ commutes with the shear,
because both terms of the matched equation acquire the same factor $u_j$
and the unmatched equations are fixed.  It also commutes with each
scaling.  Consequently the cleared expression for $Q\circ g_u$ is the one
for $Q$ with $w$ replaced by $g_u w$, a polynomial substitution for fixed
units.  Thus $\mathcal L$ is stable under every $g_u$.

\emph{Step 2: the character.}  Order the capped monomials
lexicographically, with higher digits before lower digits in each row.
By triangularity, substitution by $g_u$ takes each monomial to a nonzero
multiple of itself plus smaller monomials, since at the first variable
replaced by lower digits its exponent decreases.  Let $L$ be the first
monomial for which the span through $L$ meets $\mathcal L$ nontrivially.
The intersection is a line, since taking the coefficient of $L$ is
injective there by minimality, and it is stable under every $g_u$.  We
choose a nonzero $Q$ on this line.

The multiplier on $L$ is $\prod_j u_{j,0}^{\lambda_j}$, with $\lambda_j$
the sum of the three row weights of $L$ in the $j$th triple.  This proves
the bounds on $\lambda_j$ and \eqref{aux:character} for all units over
$K_p$.  The equality is polynomial in the unit and input digits and holds
on a product of infinite subsets of $K_p$.  Iterating the univariate root
bound proves the formal identity, which is also valid over $K_p$-algebras
with nilpotents.

\emph{Step 3: the weights.}  It remains to bound the weight in the full
chart variables.  By \eqref{aux:deficit} the finite $w$-weight is at most
$[d+(d_F-1)b_F]W$, and the cleared scale weight is at most
$C_0b_FW+d_eP=(2C_0+2)W$.  At infinity the $w$-weight is at most $dW$,
and the cleared scale weight is at most
\[
\sum_i e_i(t_i-W)+(2E_*+2)W\le[(d+2)E_*+2]W.
\]
These signed computations bound genuine polynomial weights by restoration.
The trivial chart has weight at most $dW$.  Using $d\le Rk$, $d_F\le R$
and $m\ge R^4k$, we bound the three total weights divided by $W$ by
\[
\max\{R^2k+2R^3+2,\ Rk+(Rk+2)2Rk+2\}
\le 10(Rk)^3\le m^{10}.
\]
This proves \eqref{aux:regular}.
\end{proof}

\subsection{Coefficients after an increment substitution}

The following lemma bounds the weights of the coefficients of the
polynomial $Q$ of Theorem~\ref{aux:theorem} after an increment
substitution.

\begin{lemma}\label{aux:frame}
For $Q$ as in Theorem~\ref{aux:theorem}, a $d$-by-$d$ Witt matrix
$\mathsf Y$ and independent increment rows $\zeta$, every coefficient
\[
G_I=[\zeta^I]Q(X+_W\mathsf Y\zeta)
\]
in the ordinary increment digits is a polynomial over $K_p$ in the
original point and frame digits of weight at most $2dMP$.
\end{lemma}

\begin{proof}
Digit $a$ of each product $\mathsf Y_{ij}\zeta_j$ has total weight
$2p^a$ by separate homogeneity.  By joint homogeneity of addition,
digit $a$ of the entire substituted row has weight at most $2p^a$.
The total input cap is $dMP$, and extracting a coefficient discards
only nonnegative increment weight.  No inverse chart occurs here.
\end{proof}

\subsection{Polynomial Witt depth via a shifted digit-cost filtration}\label{aux:shifted}

The exponential Witt depth $m=2^{R^4k}$ in Theorem~\ref{aux:theorem} is
forced by the zero-base-cost harmonic filtration analyzed in
Section~\ref{lim:section}.  Assigning energy zero to base digits leaves
fluctuations of size $\Theta(1/H_m)$ in the normalized row weights.
When the shear is affine-linear, or built from disjoint monomial
products, one can instead assign a positive cost to ordinary base digits
while keeping zero base cost on the scale variable and on an auxiliary
dummy row.  This reduces the required Witt depth from exponential to
polynomial in $d$.  Remark~\ref{lim:shifted-barrier} explains why the
filtration does not extend directly to overlapping products, such as the
multiplication tables of Section~\ref{fld:section}.

The setting is as follows, and the values of $m$, $M$, $P$ and $W$ below
replace those of the previous subsections.  Let $d\ge2$ be the number of
genuine rows, with $b\ge1$ residual rows.  Let
$\mathscr S(Y,Z)=(Y+_W F(Z),Z)$, where every component $F_i$ is an
integral affine-linear polynomial in $Z$.  Take the two signed scale
charts
\[
\begin{array}{c|c|c}
&\mathscr S_e&e_i\\ \hline
f&\mathscr S&C_0\mathbf 1_{\rm res}\\
\infty&\mathrm{id}&-r_i
\end{array}
\]
with integers $C_0\ge18$ and $k\ge1$, where $r_i=-k$ on residuals and
$r_i\ge0$ elsewhere.  We write $e_f$ and $e_\infty$ for the two exponent
vectors, and set
\[
m\ge(100d)^8,\qquad M=m^2,\qquad P=p^m,\qquad W=MP.
\]

\begin{theorem}\label{aux:shifted_thm}
For every prime $p$ there exists a nonzero scalar polynomial $Q$ over
$K_p=\overline{\mathbb F}_p$ of weight at most $W$ separately in each
genuine row such that
\[
U_0^{(-C_0b+C_0+20)W}Q\bigl(\mathscr S(U^{e_f}w)\bigr)
\qquad\text{and}\qquad
U_0^{(-\sum_i e_{\infty,i}+k+20)W}Q(U^{e_\infty}w)
\]
are polynomials in all scale and chart digits.
\end{theorem}

\begin{proof}
We first choose the shift.  Write $\theta=H_m/4$, where
$H_m=\sum_{j=1}^m 1/j$.  The continuous function
$a\mapsto\sum_{j=0}^m (a+j)^{-1}$ decreases strictly from $\infty$ to $0$
on $(0,\infty)$, so a unique $a>0$ satisfies
\begin{equation}\label{aux:shift-a}
\sum_{j=0}^m\frac{1}{a+j}=\theta\left(1-\frac{1}{4d}\right).
\end{equation}
Moreover $a\ge\sqrt m$, since
\[
\sum_{j=0}^m\frac{1}{\sqrt m+j}
\ge\int_0^{m+1}\frac{dx}{\sqrt m+x}
=\log\left(1+\frac{m+1}{\sqrt m}\right)
\ge\frac12\log m\ge\frac{1+\log m}{4}\ge\theta.
\]

We assign digit $j$, for $0\le j\le m$, of every genuine row the cost
$(a+j)p^j$.  We introduce one independent dummy row $D$ of weight cap
$4W$ with unshifted cost $jp^j$ at digit $j$, and assign the scale row
$U$ the same unshifted cost $jp^j$.  In particular $U_0$ and $D_0$ have
cost zero.

\emph{Step 1: preservation of the filtration.}
By Lemma~\ref{aux:digits}, digit $j$ of a Witt sum or difference has
joint weight $p^j$ and unshifted energy at most $jp^j$, so its shifted
cost is at most $(a+j)p^j$.  Integer Witt constants carry zero variable
cost, so multiplication by a fixed integer and addition of an integer
constant do not increase shifted cost.

Consider the product of a genuine row $X$ with a scale power $U^e$,
$e\in\mathbb Z$.  Every monomial in its digit $j$ has $X$-weight exactly
$p^j$ and unshifted energy at most $jp^j$, because negative powers invert
only $U_0$, whose cost is zero.  So its total shifted cost is at most
$ap^j+jp^j=(a+j)p^j$.  Likewise $\operatorname{cost}((UD)_j)\le jp^j$.
Because every $F_i$ is affine-linear, both chart substitutions, extended
by $D\mapsto UD$, preserve this shifted cost filtration.

\emph{Step 2: concentration of the genuine row weights.}
We give each monomial the mass $\exp(-\theta\,\operatorname{cost}/W)$.
Under the normalized unrestricted law on one genuine row, the digit
exponents are independent with representation
\[
A_j=\left\lfloor\frac{W E_j}{\theta(a+j)p^j}\right\rfloor
\qquad(0\le j\le m),
\]
where $E_0,\ldots,E_m$ are independent mean-one exponentials.  The
normalized row weight $Z=W^{-1}\sum_{j=0}^m A_j p^j$ satisfies
\[
0\le S-Z\le W^{-1}\sum_{j=0}^m p^j\le\frac{2}{M},
\qquad S:=\sum_{j=0}^m\frac{E_j}{\theta(a+j)}.
\]

By \eqref{aux:shift-a}, $\mathbb E[S]=1-1/(4d)$.  Using $a\ge\sqrt m$,
\[
\operatorname{Var}(S)=\frac{1}{\theta^2}\sum_{j=0}^m\frac{1}{(a+j)^2}
\le\frac{1}{\theta^2}\left(\frac{1}{a^2}+\frac{1}{a}\right)
\le\frac{2}{\theta^2\sqrt m}.
\]
Since $2/M=2/m^2\le 1/(8d)$, the event $|S-\mathbb E[S]|\le 1/(8d)$
implies $1-1/(2d)\le Z\le 1$.  By Chebyshev's inequality and a union
bound over all $d$ genuine rows, every row simultaneously satisfies
$1-1/(2d)\le Z_i\le 1$ except on probability at most
\[
\epsilon=\frac{128d^3}{\theta^2\sqrt m}.
\]
Writing $\mathcal Z_a$ for the unrestricted one-row mass, we find that
the capped genuine input space, where all $Z_i\le 1$, has mass at least
$(1-\epsilon)\mathcal Z_a^d$.

\emph{Step 3: the dummy row and the scale row.}
The dummy row $D$ has cap $4W$ and cost $jp^j$.  Its weight factor
$\exp(-\theta jp^j/W)=\exp(-H_mjp^j/(4W))$ is therefore precisely the
harmonic law of Lemma~\ref{aux:row} at cap $4W$, with $4M\ge 4m$.  Let
$\mathcal Z_U$ be its unrestricted positive-digit mass, which is also the
unrestricted positive-digit mass of $U$, since $U$ has the same cost.
Lemma~\ref{aux:row} gives dummy input mass, including the base digit, at
least
\[
\mu_D\ge\frac{4cW}{H_m}\mathcal Z_U,\qquad c=\frac{e^{-6}}{2}.
\]
For the scale row $U$, the positive-digit normalized weight $Z_U$ has
$Z_U/4$ distributed as $Z'$ in Lemma~\ref{aux:row} at cap $4W$.  Hence
$\mathbb E[\exp(H_m|Z_U/4-1|/4)]\le 4$, and Markov's inequality yields
\[
\Pr\{Z_U>16\}=\Pr\{Z_U/4-1>3\}\le 4e^{-3H_m/4}.
\]

\emph{Step 4: normalization by the dummy row.}  In this step the dummy
row is set equal to $1$, and every genuine residual row stays free.  We
extend both charts by
$D\mapsto UD$ and specialize the output dummy row to
$w_D=1=(1,0,\ldots,0)$.  Consider an output monomial with genuine row
weights $t_i$, positive scale weight $w_+=WZ_U$ and scale-base exponent
$\beta$.  By the signed $U$-homogeneity of $(U^e w,UD)$ we have
\[
\beta=\sum_{i=1}^d e_i t_i+t_D-w_+,\qquad 0\le t_D\le 4W,
\]
where $t_D$ is the input dummy weight.  In the finite chart, each unit of
$Y_i$-weight assigned to $U^{C_0}w_i$ carries $U$-weight $C_0$, while
$F_i(w_{\mathcal N})$ carries $U$-weight $0$.  Hence for fixed genuine
output exponents and fixed positive scale exponents there are at most
$4W+1$ possible values of $\beta$.

We project the normalized expansion in each chart onto the output
monomials for which either $t_i/W\notin[1-1/(2d),1]$ for some $i$ or
$Z_U>16$, and we form the direct sum of the two projections, one for each chart.

Under
the unrestricted mass $\mathcal Z_a^d\mathcal Z_U$, the forbidden
coordinates have total mass at most
$2(4W+1)\mathcal Z_a^d\mathcal Z_U(\epsilon+4e^{-3H_m/4})$.  Dividing by
the input mass lower bound $(1-\epsilon)\mathcal Z_a^d \mu_D$ and using
$4W+1\le 5W$ gives a ratio at most
\[
\frac{5H_m}{2c(1-\epsilon)}\bigl(\epsilon+4e^{-3H_m/4}\bigr).
\]

For $m\ge(100d)^8$ and $d\ge2$ we have $H_m\ge8\log(100d)$,
$\epsilon=2048d^3/(H_m^2\sqrt m)\le 2048/(10^8 d H_m^2)$ and
$e^{-3H_m/4}\le(100d)^{-6}$, so this ratio is strictly below
$10^{-3}<1$.  The finite input support has finitely many distinct real
costs.  As in Lemma~\ref{aux:kernel}, integrating the cumulative
cost-cutoff dimension inequalities against
$(\theta/W)\exp(-\theta t/W)\,dt$ therefore yields a nonzero
common-kernel polynomial $\widetilde Q(X,D)$ with genuine row caps $W$ and
dummy cap $4W$.

\emph{Step 5: the signed shifts.}
For every surviving normalized output monomial, $t_i\in[(1-1/(2d))W,W]$
for all $i$ and $w_+\le 16W$.  In the finite chart,
$\sum_{i\in{\rm res}}t_i\ge b(1-1/(2d))W\ge(b-1)W$, which gives
$\beta\ge(C_0(b-1)-16)W$.  In the infinite chart we have $e_{\infty,i}=k>0$
on residuals and $e_{\infty,i}\le0$ on the other rows, so
\[
\sum_{i=1}^d e_{\infty,i}t_i
=\sum_{i=1}^d e_{\infty,i}W-\sum_{i=1}^d e_{\infty,i}(W-t_i)
\ge\Bigl(\sum_{i=1}^d e_{\infty,i}-k\Bigr)W,
\]
which gives $\beta\ge(\sum_i e_{\infty,i}-k-16)W$.

\emph{Step 6: restoration of $D$.}  We restore $D$ by the unit-chart
substitution $U'=UD$, $w'_i=D^{-e_i}w_i$, $w'_D=1$, as in
Lemma~\ref{aux:restore}.  Because $D$ has scale exponent $1$, this
substitution is defined over $K_p$ itself, for every prime $p$.  Finally, we
order the dummy digits lexicographically with higher digits first, and
let $Q(X)$ be the nonzero coefficient of the largest occurring dummy
monomial $D^J$ in $\widetilde Q(X,D)$.  Since $w(J)\le 4W$ and
multiplication of $D$ by $U$ acts triangularly with diagonal multiplier
$U_0^{w(J)}$, comparison of the leading $D$-monomials shifts each clearing
exponent by at most $4W$.  This yields the stated polynomiality with
shifts $(-C_0b+C_0+20)W$ and $(-\sum_i e_{\infty,i}+k+20)W$.
\end{proof}

The same conclusion holds when the shear is built from products over
disjoint blocks of rows.

\begin{corollary}\label{aux:disjoint_cor}
Partition the nonresidual variables into disjoint nonempty blocks $I_j$
and set $P_j(X)=\prod_{i\in I_j}X_i$.  Suppose every shear component $F_i$
is an integral affine-linear combination of the $P_j$ and of additional
singleton rows disjoint from these blocks.  Then both signed scale
polynomiality conclusions of Theorem~\ref{aux:shifted_thm} hold for the
resulting nonlinear shear at depth $m\ge(100d')^8$, where $d'$ is the
number of residuals, blocks and singleton rows.
\end{corollary}

\begin{proof}
We apply Theorem~\ref{aux:shifted_thm} in formal variables $Z_j$
representing $P_j$, assigning $Z_j$ the infinite-chart exponent
$e'_j=\sum_{i\in I_j}e_{\infty,i}\le0$ and finite-chart exponent $0$, and
then substitute $Z_j=P_j(X)$.  Because the blocks $I_j$ are pairwise
disjoint and each $P_j$ is multi-affine, the substitution preserves the
individual cap $W$ on every genuine row.  It is injective, as one sees by
setting all but one row in each block to the Witt unit $1$.  It respects
both scale actions, since $P_j(U^eX)=U^{e'_j}P_j(X)$ with unchanged total
infinite exponent.
\end{proof}
\section{Propagation of vanishing}\label{ex:section}

This section proves that the standard coefficients of the auxiliary
polynomial of Section~\ref{aux:section}, up to a fixed order, are small
along a chain given by Theorem~\ref{wt:thmW}
\cite{lsernau-abc-lean,fang-tang-2026} (Section~\ref{wt:section}).  We
verify the hypotheses of Theorem~\ref{wt:thmW} for two families of charts
together, so that a single chain serves both.  The first family compares
the auxiliary polynomial with the frame given by the graph construction,
and on the chain it bounds the coefficients of the polynomial in this
frame.  Exchanging the frame for coordinate columns one column at a time
then bounds every standard coefficient in the required range
(Proposition~\ref{ex:extrapolation}).  The second family is used in
Section~\ref{ec:section}, at the stage $s_0$ where this section ends.

\subsection{Parameters}

Throughout this section $R\ge 10^6$, $k\ge 10K_0$ and $T\ge2$ are
integers, where
\[
K_0=R^6,\quad C_0=R^3,\quad m=2^{R^4 k},\quad n=m+1,
\quad M=m^{100},\quad C_6=m^{10}.
\]
We assume $L=\log T\ge\exp(m^{1000})$.  For $q=\lceil T^{1/k}\rceil$
we then have
\[
L/k\le\log q\le L/k+\log 2\le2L/k.
\]
The integer $T$ is the one denoted by $T'$ in \eqref{ec:start}; in
particular, the final choice there rounds the original real parameter
up.

The dimensions are those of \eqref{gp:dimensions}, with the links and
residuals included:
\[
b_F=k(r+N+2),\qquad d=k(2N+3)+f+2N+2+b_F,\qquad 2k<d\le Rk.
\]
With this enlarged count $d$ we set
\begin{equation}\label{ex:parameters}
\begin{aligned}
D_0&=dM+1, &\kappa&=(knD_0+2)^{kn+2}, &\eta&=(20k\kappa)^{-10k},\\
s_0&=(d-2k)M+1, &s&=s_0+1, & A&=m^{105},\\
H&=m^{120}L, &Y&=m^{1000}(20k\kappa)^{20k}, &\nu&=(s+3)^2An .
\end{aligned}
\end{equation}

\subsection{The linked graph and its frame}

We work with the linked graph of Section~\ref{gp:section} and with the
data given by Lemmas~\ref{gp:tuple}, \ref{gp:frame} and~\ref{gp:first}
for a slice with more than $T^{(N+1)/k}$ distinct tuples.  The integral graph has $b_F$ residual
rows, an integral polynomial tuple $F$ of $b_F$ components on the other
rows, and the shear
\[
\mathcal S(y,Z)=(y+F(Z),Z).
\]
Let $D_F,N_F\in[1,R]$ be upper bounds on the total degree and on the
coefficient $\ell^1$-norm of each component, respectively.  The
integral point $X=(0,Z)$ satisfies $F(Z)=0$.

The active variables are $2k$ distinct nonresidual rows, grouped in
pairs $(A_j,B_j)$, where $B_j$ is the denominator in \eqref{gp:pair}.
The pairs have distinct matched residual indices $i(j)$ with
\[
F_{i(j)}(Z)=A_j-B_j(x_j-x_*).
\]
Here $x_j$ is the chosen projection coordinate of record $j$ (possibly
the measurement coordinate), and $x_*$ is shared.  Both lie outside all
pairs, and every unmatched component of $F$ is a polynomial in
nonresidual variables outside all pairs.  These are conditions on the
formal variables.

Since $F_{i(j)}$ is homogeneous of degree one in its own pair, the
shear commutes with simultaneous scaling of each pair and its matched
residual.  The residual itself is inactive for coefficient extraction.
As in \eqref{gp:pair}, $B_j$ is a free variable, both at the Witt point
and in the derivative.  At the integral point $A_j\ne0$,
$B_j=1$, and
\[
\tau_j=\log|A_j|,\qquad
|u\cdot\tau|\ge\eta L\quad
(0\ne u\in\mathbb Z^k,\ \|u\|_1\le2\kappa).
\]

The integral frame $\mathsf Y=(\mathsf Y_1,\ldots,\mathsf Y_d)$ has
nonzero determinant, and for each column the residual part of
$(d\mathcal S^{-1})_X\mathsf Y_j$ is divisible by $T^{C_0}$.  There are
integers $|r_i|\le 2Rk$, equal to $-k$ on the residual rows, and reals
$t_1\le\cdots\le t_d$ such that
\begin{equation}\label{ex:frame}
\begin{aligned}
|X_i|&\le q^{r_i}, & |\mathsf Y_{ij}|&\le q^{r_i}e^{t_j},\\
|t_j|&\le(C_0+4R)L, & \sum_{j\le 2k}t_j&\ge K_0L/4,\\
\sum_{j=1}^d t_j&\le C_0 b_F L-\sum_i r_i\log q+d\log 2 .
\end{aligned}
\end{equation}
The first bound in \eqref{ex:frame} bounds $X_i$ itself, with the radii
\eqref{gp:radii}, and the coordinates $b_i$ of the fixed tuple of
Lemma~\ref{gp:links} enter the comparison polynomials as variables.

\subsection{Charts and the auxiliary polynomial}

We index charts by their data, using $e$ as a short index.  For each of
the three charts $f$, $\infty$ and $*$, the following table lists the
shear $\mathcal S_e$, the row exponent vector $e$, the arithmetic scale
$U$ and the integer shift $d_e$.  Here $r_{\rm vec}=(r_i)_{i=1}^d$ and
$\mathbf 1_{\rm res}$ is the residual indicator vector.
\begin{equation}\label{ex:scales}
\begin{array}{c|cccc}
&\mathcal S_e&e&U&d_e\\ \hline
f&\mathcal S&C_0\mathbf 1_{\rm res}&T&(-C_0b_F+2C_0+2)M\\
\infty&\mathrm{id}&-r_{\rm vec}&q^{-1}&(\sum_i r_i+4Rk+2)M\\
*&\mathrm{id}&0&1&0
\end{array}
\end{equation}
The shifts $d_e$ are independent of the prime $p$, which is chosen
later, while the auxiliary polynomial $Q$ below depends on $p$.

For every prime $p>\max(\kappa,C_0,2Rk)$ put $P=p^m$ and
$K_p=\overline{\mathbb F}_p$.  Slot $a$ of a $p$-typical Witt row of
length $n$ has weight $p^a$ ($0\le a\le m$), and $w(I)$ denotes the sum
of these weights, counted with the multiplicities of a digit monomial
of exponent $I$.

The matching above, together with $b_F\ge1$, $D_F\le R$ and the stated
restrictions on $d$ and the $r_i$, gives the graph hypotheses of
Theorem~\ref{aux:theorem}; the strict cutoff on $p$ gives $p\nmid C_0k$.
With exactly $M=m^{100}$, \eqref{aux:regular} and \eqref{aux:character}
then give a single nonzero $K_p$-polynomial $Q$ in the digits of the $d$
rows, of weight at most $MP$ in each row, such that for $e=f,\infty$ the
expressions
\begin{equation}\label{ex:regular}
\mathcal A_e(U,w)=U_0^{d_eP}Q\bigl(\mathcal S_e(U^e w)\bigr),
\qquad U^e w=(U^{e_i}w_i)_i,
\end{equation}
are polynomials in the independent digits of $U$ and $w$.  Their total weight in the scale and chart
digits is at most $m^{110}P$.  For $e=*$ the expression is simply
$Q(w)$.  The operations inside the argument of $Q$ are Witt operations,
and the prefactor $U_0^{d_eP}$ is a scalar.

The same $Q$ may be taken to transform by $\prod_j u_{j,0}^{\lambda_j}$,
$0\le\lambda_j\le3MP$, when independent Witt units $u_j$ multiply the
triples consisting of $A_j$, $B_j$ and the residual of their paired
equation.  We fix this choice of $Q$ for the
elimination of the inactive rows (Section~\ref{ec:section}).

\subsection{The simultaneous atlas}

We apply Theorem~\ref{wt:thmW}, with the parameters $(n,s,A,Y,H)$ of
\eqref{ex:parameters}, to the rational atlas (Definition~\ref{wt:atlas})
described below; Lemma~\ref{ex:atlas} verifies that it is admissible
(Definition~\ref{wt:admissible}).  In family $j$ we write $z_{jcu}$ for the entries of chart $c$,
$\lambda_{jc}$ for its multiplier, $\tau_{ju}$ for the weights and
$\gamma_j$ for the bound.  Let $p$, $S$, $\pi$, $\xi$ and the sets
$\mathcal T_i$ be as in Theorem~\ref{wt:thmW}, so that at every
$(v,h)\in\mathcal T_i$ all extended rows have size $s_v\le h$.  By
Definition~\ref{wt:passes}, an element $G\in S$ passes the test of
family $j$ on $\mathcal T_i$ if for every chart $c$ of that family, every
$(v,h)\in\mathcal T_i$ and all $\alpha,b\ge0$
\begin{equation}\label{ex:test}
\bigl(s_v(z_{jcu}(\xi))\le\alpha\tau_{ju}+b\ \text{for all }u\bigr)
\ \Longrightarrow\quad
\log v\bigl(\lambda_{jc}(\xi)_0^P G\bigr)
\le P(\alpha\gamma_j+Y^2b).
\end{equation}
If $G$ has a representative of total digit weight at most $Y^2P$ in the
extended point digits and passes this test on $\mathcal T_i$ with $i<s$,
then $\log v(G)\le-Y^2hP$ on $\mathcal T_{i+1}$ and $\pi(G)=0$.

The ordinary variables are $X$, the $d^2$ frame entries and two scale
values $T$ and $q$.  The listed inverses are those of the two scales,
of $\det\mathsf Y$ and of all $B_j$.  In particular the scale $U=q^{-1}$
of the chart $\infty$ is an extended row with actual inverse $q$, and
each signed power of a scale is a monomial in the ordinary scale or in
its listed inverse.

The weights of the first family are built from the frame exponents
$t_j$ of \eqref{ex:frame}.  Set
\[
c=t_{2k},\quad \rho_j=(t_j-c)_+,\quad s_j=c+\rho_j,
\quad \gamma=M\sum_j\rho_j+s_0c=M\sum_{j>2k}t_j+c .
\]
Indeed $2kc\ge K_0L/4>0$ by \eqref{ex:frame}, and sorting gives the
identity, ties included.

The first family uses the three charts of \eqref{ex:scales}, with
\begin{equation}\label{ex:entries}
U,\qquad w=U^{-e}\mathcal S_e^{-1}(X),\qquad
\dot w_j=U^{-e}(d\mathcal S_e^{-1})_X\mathsf Y_j,\qquad
\lambda_e=U^{d_e+2C_6} .
\end{equation}
The weights are $0$ on the scale, $0$ on each point entry and $s_j$ on
each entry of column $j$, and the bound is $\gamma$.  Thus $U$ itself is
tested at weight zero.  All three entry lists have length $1+d+d^2$,
including that of the chart $*$, where $U=1$.

The second family has two charts.  Both entry lists have length $3k$ and
test $(A_j,B_j,B_j^{-1})_{j=1}^k$ at weights $(\tau_j,0,0)_{j=1}^k$,
with multipliers $1$ and $\prod_j A_j$, respectively, and bound
\[
\gamma_*=\sum_j\tau_j-\beta_*,\qquad \beta_*=\eta L/(8\kappa).
\]

\begin{lemma}\label{ex:atlas}
For the graph and parameters above, these two families satisfy the
hypotheses of Theorem~\ref{wt:thmW}, with respective surpluses
\[
-(d_f+2C_6)L-(d_\infty+2C_6)\log q-\gamma\ \ge ML,
\qquad \beta_* .
\]
\end{lemma}
\begin{proof}
\emph{Step 1.} We choose the charts of the first family and compute its
surplus.  At primes dividing $T$ select $f$: there the sheared residuals
are zero and the differential residuals are divisible by $T^{C_0}$,
while all other entries, including $T$, are integral.  At every other
finite prime, divisors of $q$ included, select $*$.  At infinity select
$\infty$.  Then $q^{-1}\le1$ and $U^{-e_i}=q^{-r_i}$, so
\eqref{ex:frame} bounds the point entries by $1$ and the entries of
column $j$ by $e^{t_j}\le e^{s_j}$.  The selected multipliers are
nonzero, as Theorem~\ref{wt:thmW} requires.
Since the sum of $\log|T|_l$ over the primes $l\mid T$ is $-L$, the
surplus is the first expression in the lemma.

\emph{Step 2.} We bound the first surplus from below.  Substituting the
shifts from \eqref{ex:scales} and the value of $\gamma$ rewrites it as
\begin{align*}
&M\left(C_0b_F L-\sum_i r_i\log q-\sum_{j>2k}t_j\right)-c\\
&\hspace{8mm}-\bigl((2C_0+2)M+2C_6\bigr)L
-\bigl((4Rk+2)M+2C_6\bigr)\log q .
\end{align*}
By \eqref{ex:frame} the parenthesis on the first line is at least
$K_0L/4-d\log 2$, since the entire rounded volume sum cancels.  Using
$d\log 2\le L$, $c\le(C_0+4R)L$, $C_6\le M$ and $k\log q\le2L$, we find
that the surplus is at least
\[
\begin{aligned}
&ML\bigl(K_0/4-1-(C_0+4R)-(2C_0+4)-(8R+8)\bigr)\\
&\qquad=ML(K_0/4-3C_0-12R-13)\ge ML.
\end{aligned}
\]

\emph{Step 3.} We treat the second family.  Use the multiplier $1$ at the
finite places and the product $\prod_jA_j$ at infinity.  Integrality,
$B_j=1$ and $A_j\ne0$ give admissibility, and the logarithmic sum is
$\sum_j\tau_j$, so the surplus is $\beta_*$.  Moreover $\tau_j\ge\eta L$
by separation and integrality, so $\gamma_*>0$.

\emph{Step 4.} We bound degrees and coefficient norms.  Put
$D_1=D_F+\max(C_0,\max_i|r_i|)$.  For any component $F_i$,
\[
\sum_l\|\partial_l F_i\|_1\le
\sum_\mu |[Z^\mu]F_i|\sum_l\mu_l\le D_F N_F .
\]

Multiplying each differentiated monomial by one frame variable restores
at most its original degree.  Thus, before scaling, the inverse shear
and its differential applied to a column have degree at most $D_F$ and
norm at most $1+D_FN_F$, and scaling adds only one monomial factor.
Including the determinant, the other inverse definitions and the
multipliers, the bounds for the degrees and for the norms are
\[
\max\{d,k,1,D_1,|d_f+2C_6|,|d_\infty+2C_6|\},\qquad
\max\{d!,1+D_FN_F\},
\]
respectively.  Here $d,k,R,C_0,2Rk\le m$ by the definition of $m$, while
$D_1\le m^2$ and $|d_e|+2C_6\le m^{105}$ by \eqref{ex:scales}.  Since
$d!\le 2^{d^2}$, the two bounds are at most $Y$ and $2^Y$.

\emph{Step 5.} We bound heights, weights and the width.  The ordinary
heights are at most $(C_0+8R)L$ by \eqref{ex:frame} and
$|r_i|\log q\le4RL$.  All weights and absolute bounds are at most
$(dM+2)(C_0+8R)L\le H$, using also $0\le\tau_j\le4RL$ from the absolute
numerator bounds.  Counting the ordinary and inverse rows, the two
families, the fixed overhead and the five chart lists as in
\eqref{wt:range}, we find the width
\begin{align*}
&(d+d^2+2)+(k+3)+(2+2)+3(1+d+d^2+2)+2(3k+2)\\
&\hspace{12mm}=4d^2+4d+7k+22\le m\le A .
\end{align*}
Indeed $d\le Rk$ and $m\ge(2^{Rk})^8\ge(Rk)^8$, since $R^4k\ge8Rk$.

\emph{Step 6.} We verify the numerical margins.  The simultaneous
margins, including those needed for the descent, are
\begin{equation}\label{ex:margins}
\begin{aligned}
Y&\ge\max(A,256n),\qquad s_0\le m^{102},\qquad s<A,\\
Y^2&>\max\{m^{500},2dM,m^{110}+s_0+4C_6,4k+4,\\
&\hspace{19mm}m^{300}+2kM+2\kappa+2,\ m^{120}/M,\ 8\kappa m^{120}/\eta\}.
\end{aligned}
\end{equation}
Indeed $Y^2=m^{2000}(20k\kappa)^{40k}$ and
$\eta^{-1}=(20k\kappa)^{10k}$, while $d,k\le m$.  In particular both
surpluses exceed $H/Y^2$.  Finally $kn\le m^2$ and $D_0\le m^{102}$ give
$\log\kappa\le(m^2+2)\log(m^{104}+2)\le m^4$.  Thus $\log Y\le m^7$
and $\nu\le m^{320}$.  Since $m\ge2^{12}$ and $H\ge L$, the height
threshold $H\ge Y^{2^{35}\nu}$ follows by Remark~\ref{wt:height}, applied
with these bounds on $\nu$ and $\log Y$.
\end{proof}

We apply Theorem~\ref{wt:thmW} once, to both families, with cutoff
$\max(\kappa,C_0,2Rk)$, and choose $Q$ by Theorem~\ref{aux:theorem} at
the resulting prime.  All
tests below use the same prime, algebra, evaluation map, extended point
and sequence of sets.  From now on the rows denote the coordinates of
the Witt point.  Of the relations at the arithmetic point, only the
listed inverse identities are assumed at the Witt point, where they hold
by Theorem~\ref{wt:thmW}.

\subsection{Size and degree under the changes of variables}

At a pair $(v,h)$ we may work over the valued fraction field of
$S/\ker v$, as in the proof of Lemma~\ref{wt:sizes}.

For polynomials in increments $Z$ we also use the log Gauss norm
\[
\log\|\textstyle\sum_I a_I Z^I\|_{\boldsymbol\omega}
=\max_I\left(\log v(a_I)-\sum_j w(I_j)\omega_j\right),
\]
where $I_j$ is the exponent block in row $j$ and the $\omega_j$ are real
radius parameters.  The slot log radii are $-p^a\omega_j$.  Coefficient
convolution gives submultiplicativity and the maximum inequality, so
substitution of polynomials bounded by the assigned radii does not
increase the norm.  We write $s$ with a norm subscript for the
corresponding maximum of normalized slot logs.

The first lemma bounds the scale of a chart of the first family, and its
inverse, at a pair where the premise of the test holds.

\begin{lemma}\label{ex:scale}
For a chart of the first family and a pair satisfying the premise of
\eqref{ex:test}, let $b\ge0$ be least feasible at fixed $\alpha$.  With
$\ell=\log v(U_0)$ and $g=2b-\ell$, one has
\[
b\le D_1h,\qquad \max(b,|\ell|)\le g\le(2D_1+1)h,
\qquad s_v(U^{-1})\le(n-1)b-n\ell\le ng .
\]
\end{lemma}
\begin{proof}
By the slot weights of Lemma~\ref{wt:digits} and the ultrametric
inequality, as in Lemma~\ref{wt:sizes}, for either norm the log row size
of a Witt sum is at most the maximum of the sizes of the summands, and
that of a product is at most the sum.  Integer Witt constants have size at
most zero, as their digits lie in the prime field.

Each entry in \eqref{ex:entries} other than the multiplier has degree at
most $D_1$ on the extended rows.  Hence $D_1h$ is feasible, since all
weights are nonnegative.  The minimum is the maximum of zero and the
entry sizes minus their respective weighted allowances $\alpha\tau_{ju}$.
The listed inverse gives $\ell\ge-h$, the scale test gives $\ell\le b$,
and the extended bound gives $\ell\le h$.  Together these give the
two bounds on $g$.

More generally, let $V$ be a row with $s_v(V)\le B$ and finite
$l=\log v(V_0)$.  Over the valued fraction field $V$ is a unit, and
Lemma~\ref{wt:sizes}, whose bound increases with $s_v(V)$, gives
\begin{equation}\label{ex:inverse}
s_v(V^{-1})\le-l+(n-1)(B-l).
\end{equation}
Apply it to $U$ with $B=b$ and use $b\ge0$.
\end{proof}

Next we bound the weights of the coefficients of $Q$.  Define the
standard and frame coefficients by the ordinary digit expansions
\[
Q(X+_W Z)=\sum_J D_JQ(X) Z^J,\qquad
Q(X+_W\mathsf Y\zeta)=\sum_I G_I\zeta^I ,
\]
and for each chart $e$ put $N_e=D_F(1+\max_i|e_i|)dM+|d_e|$.

\begin{lemma}\label{ex:degrees}
The coefficients $D_JQ(X)$ and $G_I$ have $K_p$-polynomial
representatives in the original extended point digits of total weights
at most $dMP$ and $2dMP$, respectively.  With the frame fixed the total
increment weight is at most $dMP$.  Moreover \eqref{ex:regular} has
polynomial digit weight at most $N_eP$, and $N_e\le m^{110}$.
\end{lemma}
\begin{proof}
In slot $a$ the standard translate has weight $p^a$; with variable frame
and increments the weight is at most $2p^a$, by the separate product
weights.  With the frame fixed the weight is again $p^a$.  Applying the row
caps and extracting coefficients in the universal digit identities over
$K_p$ proves the two representative bounds, as in Lemma~\ref{aux:frame}.
The bound $2dMP$ in the original variables is the weight bound that
\eqref{ex:test} requires of $G_I$.  In particular, at every
pair, $\log v(D_JQ(X))\le dMPh$.

For the formal scale, the geometric series in the proof of
Lemma~\ref{wt:sizes} expresses inverse digits as Laurent polynomials whose
denominators are powers of $U_0$.  Under $U\mapsto[u]U$, for an
indeterminate unit $u$, where $([u]x)_a=u^{p^a}x_a$ by the proof of
Lemma~\ref{wt:sizes}, the inverse digit in slot $a$ scales by
$u^{-p^a}$.  Comparing powers of $u$, every monomial of that digit has
signed weight $-p^a$ (counting the exponent of $U_0$ with sign).

By separate homogeneity, every monomial in slot $a$ of $U^{e_i}w_i$ has
signed weight $(1+e_i)p^a$.  The shear raises the upper bound to at most
$D_F(1+\max_i|e_i|)p^a$, by expansion into products and sums.  Apply the
total cap $dMP$ and allow $|d_e|P$ for the prefactor.  Only now use the
polynomiality in \eqref{ex:regular} to conclude the ordinary digit-weight
bound.  The numerical estimate follows from $D_F,\max_i|e_i|,d\le m$ and
$|d_e|\le m^{105}$.
\end{proof}

\subsection{Clearing one order}

The extrapolation proceeds by induction on the order of the standard
coefficients.  Write $a_j(I)=w(I_j)/P$ and $a(I)=\sum_j a_j(I)$.  The
assertion at stage $t$ is
\begin{equation}\label{ex:induction}
\log v(D_JQ(X))\le-(Y^2-m^{300})hP
\quad ((v,h)\in\mathcal T_t,\ w(J)<tP).
\end{equation}
We call an index $I$, and the frame coefficient $G_I$, light if $I$
satisfies \eqref{ex:light} below.  The next lemma shows that, under this
assertion, the light frame coefficients pass the test of the first family.

\begin{lemma}\label{ex:clear}
Let $0\le t<s_0$ be an integer and suppose \eqref{ex:induction} holds.
Then every $G_I$ with
\begin{equation}\label{ex:light}
a(I)<t+1,\qquad \sum_j a_j(I)\rho_j\le M\sum_j\rho_j
\end{equation}
passes \eqref{ex:test} for the first family at stage $t$.
\end{lemma}
\begin{proof}
The representative is admissible by Lemma~\ref{ex:degrees} and
\eqref{ex:margins}.  Fix an arbitrary pair in $\mathcal T_t$, a chart
and feasible $\alpha,b$.  If $h=0$, every extended digit has norm at
most one, so the polynomial representative of $\lambda_{e,0}^P G_I$ has
norm at most one, and the test holds because $\gamma\ge0$.  Otherwise
decrease $b$ to its least feasible value, which only strengthens the
required bound.  With $g$ as in Lemma~\ref{ex:scale} put
\[
\delta=C_6g,\qquad \omega'=\delta+m^{150}h,
\qquad m^{150}h\le \omega'\le2m^{150}h,
\]
the last inequality holding since $g\le m^3h$.

Over the valued Witt ring the maps
\[
\psi(X)=U^{-e}\mathcal S_e^{-1}(X),\qquad
\psi^{-1}(w)=\mathcal S_e(U^e w)
\]
are mutually inverse, and $w=\psi(X)$.  We compare two substitutions in
the increment digits.  All expansions of the shear in this argument are
ordinary polynomial expansions over the Witt ring.

\emph{Step 1.} We pass from the frame to chart increments.  Assign the
row $\zeta_j$ the radius parameter $\delta+b+\alpha s_j$.  Then
\begin{equation}\label{ex:forward}
\psi(X+_W\mathsf Y\zeta)-_W w
\quad\text{has log Witt Gauss size at most }-\delta .
\end{equation}
The terms linear over the Witt ring are $\sum_j\dot w_j\zeta_j$, of size
at most $-\delta$ by the premise.  Only the finite graph chart has
higher terms.  There the nonresidual coordinates are unscaled, so by the
point and linear tests, in these coordinates, $X$ has size at most $b$
and $\mathsf Y\zeta$ has size at most $-\delta$.

Every higher
term in the residual part comes from $-U^{-C_0}F$ with at least two such
nonresidual increments.  Its size is at most
\[
C_0ng+D_F b-2\delta\le-\delta,
\]
using $b\le g$ and $C_0n+D_F\le C_6$.  This proves \eqref{ex:forward}.

\emph{Step 2.} We pass from chart to standard increments.  At common
radius parameter $\omega'$ for $Z$, each row of $\psi^{-1}(w+_W Z)-_W X$
has size at most $m^{10}h-\omega'$.  Indeed the actual rows $U,U^{-1}$ have size
at most $h$, and $s_v(w)\le b\le m^2h$.  Each term has at least one
increment after the subtraction, so its size is at most
$D_F(\max_i|e_i|+m^2)h-\omega'\le m^{10}h-\omega'$.

\emph{Step 3.} We bound the chart expansion by convexity.  Hold $U,w$
fixed and put
\[
f_e(\omega)=P^{-1}\log\|\mathcal A_e(U,w+_W Z)\|_{(\omega,\ldots,\omega)} .
\]
Unless $f_e$ is identically $-\infty$, it is nonincreasing and convex,
being a maximum of affine functions of nonpositive slope.  Polynomiality
and Lemma~\ref{ex:degrees} give $f_e(0)\le N_e b$, since
$s_v(U),s_v(w)\le b$.

At $\omega'$ we use the standard expansion at $X$ and Step~2.  For $t\ge1$,
the contributions of $w(J)<tP$ and $w(J)\ge tP$ to the normalized log
norm are bounded, respectively, by
\begin{align*}
&-(Y^2-m^{300})h+|d_e|h,\\
&(dM+|d_e|)h-t(\omega'-m^{10}h).
\end{align*}
The first bound uses \eqref{ex:induction} and $\omega'\ge m^{10}h$; the
second uses the full coefficient bound and the increment weights.  Both
include the prefactor, since $|\ell|\le h$.

For $t=0$ the bound below follows from monotonicity and $\delta\ge0$,
so let $t\ge1$. Both bounds are at most $-(t-1)\omega'$, because
$Y^2-m^{300}-|d_e|\ge 2m^{102}m^{150}$ and
$dM+|d_e|+t m^{10}\le m^{150}$ by \eqref{ex:margins}.  Interpolating
with coefficient $\delta/\omega'$ at the second endpoint gives
\[
f_e(\delta)\le N_e b-(t-1)\delta .
\]

\emph{Step 4.} We conclude.  Substitute \eqref{ex:forward} for $Z$ in
the chart expansion.  By the inverse identities the result is
$U_0^{d_eP}Q(X+_W\mathsf Y\zeta)$.  By \eqref{ex:light},
$\sum_j a_j(I)s_j\le s_0c+M\sum_j\rho_j=\gamma$.  Extracting the
coefficient and restoring the remaining scale power gives
\begin{align*}
P^{-1}\log v(\lambda_{e,0}^P G_I)
&\le f_e(\delta)+\sum_j a_j(I)(\delta+b+\alpha s_j)+2C_6\ell\\
&\le \alpha\gamma+(N_e+s_0)b+2\delta+2C_6\ell\\
&=\alpha\gamma+(N_e+s_0+4C_6)b\le\alpha\gamma+Y^2b .
\end{align*}
Here $a(I)<t+1\le s_0$ leaves at most $2\delta$ after interpolation, and
$\delta=C_6(2b-\ell)$ cancels the base log.  This proves the test for
every chart, including the chart with $U=1$.
\end{proof}

\subsection{Changing the frame at the new stage}

Once the light frame coefficients are cleared, the frame is exchanged
for coordinate columns one column at a time, which recovers the standard
coefficients of the next order.

\begin{lemma}\label{ex:exchange}
Fix $0\le t<s_0$ and a pair with the extended row bounds and inverse
identities.  If $\log v(G_I)\le-Y^2hP$ for all indices in
\eqref{ex:light}, then at this pair every $w(J)<(t+1)P$ satisfies
\[
\log v(D_JQ(X))\le -Y^2hP+d^2Mm^4hP .
\]
\end{lemma}
\begin{proof}
Work over the valued fraction field as before.

\emph{Step 1.} We fix the order of the exchanges.  Initially the base
log of the frame determinant is at least $-h$, by its listed inverse.
Use current weights $\rho_j$, initially $(t_j-c)_+$, and call an index
light if it satisfies \eqref{ex:light} with these weights.  Choose an
unprocessed column $i$ of largest remaining weight, breaking ties
arbitrarily, and expand the current base determinant along this column.
Since each entry has base log at most $h$, some cofactor has log at
least the current determinant log minus $h$.  Replace column $i$ by the
corresponding coordinate column.  The new determinant has that cofactor
as base, so it is a Witt unit by \eqref{ex:inverse}.  In particular this
column cannot duplicate an earlier coordinate column.

\emph{Step 2.} We bound the inverse frame.  At every step the frame
entries retain size at most $h$, the determinant has size at most $dh$,
and its base log is at least $-(d+1)h$.  For the current frame $C$, the
cofactor formula and \eqref{ex:inverse} therefore bound the log size of
each entry of $C^{-1}$ by
\[
\bigl((d-1)+(d+1)+(n-1)(2d+1)\bigr)h
\le n(2d+1)h\le m^4h .
\]

\emph{Step 3.} We bound the effect of one exchange.  If the new column is
$a$ and $u=C^{-1}a$ in the old frame, the exact substitution from new
increments to old ones is
\[
\zeta_i=u_i\zeta'_i,\qquad
\zeta_j=\zeta'_j+_W u_j\zeta'_i\quad(j\ne i).
\]
Every slot $l$ is homogeneous of total increment weight $p^l$.  In a
slot from column $j\ne i$ that weight is distributed between $j$ and
$i$.  Since processed weights are zero and $\rho_i\ge\rho_j$, no
monomial decreases its $\rho$-weighted order.  Thus, before the weights
change, a new light coefficient uses only old light coefficients of
exactly the same total order.  At unit radii the substituted rows have
log Gauss size at most $m^4h$.  By the total increment bound $dMP$ of
Lemma~\ref{ex:degrees}, valid for any fixed frame, one exchange raises
the log norms of the light coefficients by at most $dMPm^4h$.

\emph{Step 4.} We reset the weight of the new column.  The new column
affects just one row of the translate.  In that row each slot $l$ has
weight at most $p^l$ in $\zeta'_i$, so the row cap of $Q$ gives
$a_i(I)\le M$ for each nonzero coefficient.  Only now reset $\rho_i$ to
zero; this reduces the right side of the light inequality by $M\rho_i$,
with the old weight.  A nonzero coefficient that is light after the
reset was light before it, since restoring the old weight increases the
left side by at most $M\rho_i$.  This also covers a zero weight.

Iterate until all weights are zero.  The frame is then a permutation of
the coordinate columns, and every index of order below $t+1$ is light.
Summing these $d$ increases proves the assertion.
\end{proof}

The two lemmas combine into the extrapolation in the first family.

\begin{proposition}\label{ex:extrapolation}
For the simultaneous atlas above, every chain given by
Theorem~\ref{wt:thmW} at the stated cutoff and every auxiliary
polynomial satisfying the row caps and \eqref{ex:regular} satisfy
\eqref{ex:induction} for $0\le t\le s_0$.  In particular on
$\mathcal T_{s_0}$ one has
\[
\log v(D_JQ(X))\le -(Y^2-m^{300})hP\qquad(w(J)<s_0P).
\]
\end{proposition}
\begin{proof}
At $t=0$ the assertion is vacuous.  At stage $t<s_0$ apply
Lemma~\ref{ex:clear} and then the test implication \eqref{ex:test} of
Theorem~\ref{wt:thmW}.  On $\mathcal T_{t+1}$ all light coefficients
now have log norm at most $-Y^2hP$.  Apply Lemma~\ref{ex:exchange}
separately at each of these new pairs, with its own $h$ and determinant
inverse.  Since $d^2Mm^4\le m^{300}$, this proves the assertion at stage
$t+1$.
\end{proof}

We record the properties of $Q$ and of the chain used in
Section~\ref{ec:section}.  The inactive rows have total weight at most
$(d-2k)MP=(s_0-1)P$ in each monomial of $Q$.  Thus any inactive exponent
in its support leaves room for every active increment of weight strictly
below $P$.

For the chosen $Q$ we retain the full unit character
\eqref{aux:character}.  The rows $B_j$ are Witt units with bounded
inverses at the new pairs, so division by them is defined.  Since
$s_0<s$, the evaluation test of the second family remains available on
this same chain.
\section{The common-box equation counter}\label{ec:section}

This section proves the common-box equation counter, Theorem~\ref{ec:main}.
It bounds the number of integral zeros of a polynomial system in a box by a
bound $B_0$ for the number of short integral velocities at each zero, times
a loss $\exp(C\log T/\log\log\log T)$ with an explicit constant $C$. The last subsection
proves Theorem~\ref{ec:disjoint_thm}, a counter with
double-logarithmic loss for systems that couple disjoint monomial products.

The arithmetic input of the counter is the Witt-clearing theorem,
Theorem~\ref{wt:thmW} \cite{lsernau-abc-lean,fang-tang-2026}, which we
apply once, to two families of charts on one common chain. The elimination
step is Theorem~\ref{wt:E}. The argument is that of
Sections~\ref{gp:section}--\ref{ex:section}: we compress the equation list
to at most $N$ rows and then run it with the parameters
\eqref{ec:parameters} below. This gives explicit exponents and the
uniform bound \eqref{ec:allheight}, valid at all heights $T\ge2$, whose
only prefactor is $\mu B_0$.

We write $E_j$ for the $j$-fold iterate of the exponential function and
$\log^{\circ j}$ for the $j$-fold iterate of the natural logarithm, so that
$\log^{\circ2}x=\log\log x$ and $\log^{\circ3}x=\log\log\log x$, and for
every real number $x\ge1$ we put
\begin{equation}\label{ec:Phi}
\Phi_j(x)=\frac{\log x}{\log^{\circ j}(\max\{x,E_j(1)\})},\qquad \Phi=\Phi_3.
\end{equation}
Thus $\Phi(x)=\log x/\log\log\log x$ for $x\ge e^{e^e}$, and
$\Phi(x)=\log x$ for $1\le x<e^{e^e}$. We put $T_*=E_3(1)=e^{e^e}$. Then
$e^{w\Phi(t)}=t^{w/\log\log\log(\max\{t,T_*\})}$ for every real $w$. For
dyadic bins and for exponents we write the base-two
logarithm of $X$ as $\log X/\log 2$. For $X\ge1$
the number of powers $2^i\le X$ with integer $i\ge0$ is
$1+\lfloor\log X/\log 2\rfloor$, and $X\le T^{\lceil\log X/\log 2\rceil}$
whenever $T\ge2$.

We now fix the data of the counter. Fix integers $N\ge1$, $f,r\ge0$ and
$D,C,a\ge1$. Let $F$ be a list of at most $r$ integral polynomials in a
block $X$ of $N$ variables and a block of $f$ variables, each of total
degree at most $D$ and coefficient $\ell^1$-norm at most $C$ before
specialization. We call the variables of the second block shared
variables. For $T\ge1$ fix one $y\in\mathbb Z^f$ with $|y_j|\le T^a$,
one real center $(c_i)$ and radii $1\le B_i\le T^a$. Let a finite multiset
of records give tuples $x\in\mathbb Z^N$ with
\[
F(x,y)=0,\qquad |x_i|\le T^a,\qquad |x_i-c_i|\le B_i.
\]
The tuples given by records are the selected tuples. We assume that at
most $\mu$ records give each tuple and that at every selected tuple
\begin{equation}\label{ec:vel}
\#\{u\in\mathbb Z^N:D_XF(x,y)u=0,\ |u_i|\le B_i\}\le B_0,
\qquad \mu,B_0\ge0.
\end{equation}
The velocity box in \eqref{ec:vel} is centered at zero and has the same
radii $B_i$ as the record box.

Condition \eqref{ec:vel} involves only the Jacobian of the equations.
Orderings, residue conditions and height inequalities may select the
zeros, but they do not enter \eqref{ec:vel}. A varying coordinate must
therefore be differentiated, unless the batches in which it is fixed are
counted separately. For example, $X-y=0$ has only the zero velocity with
$y$ fixed, but letting the shared variable $y$ run over $1\le y\le T$
gives $\lfloor T\rfloor$ distinct tuples.

The proof works with an integer height $T'\ge T$ and an integer number
$k$ of copies such that
\begin{equation}\label{ec:start}
k\ge10K_0,\qquad L=\log T'\ge\exp(\exp(ck)),\qquad
q=\lceil (T')^{1/k}\rceil ,
\end{equation}
where $K_0$ and $c$ are the constants of the following definition.

\begin{definition}\label{ec:constants}
For the data above put
\[
\begin{aligned}
R&=1000(N+f+2)(a+D+2)+\left\lceil\frac{\log(2+2NrC)}{\log 2}\right\rceil,&
K_0&=128R^2,\\
J&=\lceil 256R(10+\log R)\rceil,\qquad c=24J,&
T_c&=E_3\bigl(c(10K_0+1)\bigr),\\
A_c&=2000(N+1)3^N,\qquad Q_c=4c(N+1)(K_0+1),&
Q^\#&=N(a+3)c(10K_0+1).
\end{aligned}
\]
\end{definition}

\begin{theorem}\label{ec:main}
Let the records be as above and satisfy \eqref{ec:vel}, with the
constants of Definition~\ref{ec:constants}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item If $1\le T<T_c$, there are at most $\mu\prod_i(\lfloor2B_i\rfloor+1)$
records, and for $N=0$ at most $\mu$.
\item We have
\begin{equation}\label{ec:bound}
\#\{\text{records}\}\le \mu A_c B_0\exp\!\big(Q_c\Phi(T)\big)
\qquad(T\ge T_c),
\end{equation}
and, uniformly,
\begin{equation}\label{ec:allheight}
\#\{\text{records}\}\le \mu B_0\exp\!\big(Q^\#\Phi(T)\big)
\qquad(T\ge2).
\end{equation}
For $1\le T<T_c$, \eqref{ec:bound} also holds with $T$ replaced by $T_c$
on the right.
\end{enumerate}
\end{theorem}

\subsection{Reduction, equation compression and choice of parameters}

The proof of Theorem~\ref{ec:main} first compresses the system to at most
$N$ equations and splits the tuples into rigid slices. It then shows, by
the auxiliary-polynomial argument of the following subsections, that each
rigid slice has at most $(T')^{(N+1)/k}$ distinct tuples.

Discard the empty case. Then $\mu,B_0\ge1$, the latter because $u=0$ is
counted. Work first with distinct tuples. If $r\le N$ keep $F$ unchanged.
If $r>N$, compress the equation list as follows. Choose an $N\times r$
matrix $M_1$ with independent uniform integer entries in
$\{0,\ldots,2N\}$. At any selected tuple $x$, let $t=\operatorname{rank}
D_XF(x,y)\le N$. Some $t\times t$ minor of $M_1 D_XF(x,y)$ is a nonzero
polynomial of total degree $t$ in the entries of $M_1$: projecting onto
$t$ linearly independent rows of $D_XF(x,y)$ shows that it is not
identically zero.

By the multivariate polynomial zero bound on a finite product grid, this
minor vanishes with probability at most $t/(2N+1)<1/2$. Averaging over
$M_1$ yields a single integral matrix that retains at least half of the
distinct tuples and satisfies $\ker(M_1 D_XF(x,y))=\ker D_XF(x,y)$ at every
retained tuple. Replace $F$ by $M_1 F$ on this retained set; this
retention of half of the tuples accounts for one factor~$2$ in $A_c$.
Padding with zero equations gives a list of $r'\le N$ polynomials of
degree at most $D$ and coefficient $\ell^1$-norm at most $2NrC\le 2^R$.
We put $D_F\coloneqq\max(D,2)$, so that $D_F\le R/500$ and $R\ge1000$.

Fix integers $T'$ and $k$ as in \eqref{ec:start}. In particular $L/k\le\log
q\le 2L/k$, since $L/k\ge\log 2$. Lemma~\ref{gp:slices}, applied with the
common translated box, fixed integral shared variables, absolute bounds $(T')^a$ and
\eqref{ec:vel}, retains at least half of the compressed distinct tuples in
at most
\begin{equation}\label{ec:slices}
500(N+1)3^N B_0\,(T')^{(N+1)K_0/k}
\end{equation}
slices. The height bound in Lemma~\ref{gp:slices} holds because
$aN+7N+6+2a\le R/10$, as $R\ge1000(N+f+2)(a+D+2)$.

The additional record of a slice is $z=\sum_i a_i x_i-c'$, where
$a_i,c'$ are integral shared variables; it satisfies $0\le z<B_*\coloneqq\max_i B_i$.
The enlarged system has $r'+1\le N+1$ equations of degrees at most $D_F$
and coefficient $\ell^1$-norms at most $2^R$ (the measurement row has norm
$N+2\le 2^R$), and all values and radii are bounded in absolute value by
$(T')^{R/10}$. With the shared variables held fixed, its integral
differential kernel in the radii $(B_i,B_*)$ dilated by
$U_{\rm rig}=(T')^{K_0/k}$ is zero.

As in Lemma~\ref{gp:links}, fix one tuple of a nonempty slice and add its $x$-block $b$ as shared variables. Add record rows
$y'_i=x_i-b_i$ with these $N$ link equations, and use absolute radii
$(T')^R,2B_i,B_*$ on $x_i,y'_i,z$, respectively. This lift is bijective:
$|y'_i|\le |x_i-c_i|+|b_i-c_i|\le2B_i$, and the original absolute bounds
cover $x$. Since $\dot x_i=\dot y'_i$ at fixed shared variables, rigidity
holds in the new radii after dilation by $U_{\rm rig}/2$.

The construction uses $k$ copies, one further shared anchor, two extra
rows and one extra equation per copy, and one residual row per equation. Before
choosing the copies put
\begin{equation}\label{ec:parameters}
\begin{aligned}
b_F&=k(r'+N+2), & d&=k(2N+3)+f+2N+2+b_F,\\
C_0&=2R^2, & m&=2^{Jk},\qquad n=m+1,\\
M&=m^2, & C_6&=m^2,\\
D_0&=dM+1, & b_0&=kn,\\
\kappa&=(b_0D_0+2)^{b_0+2}, & \eta&=(20k\kappa)^{-10k}.
\end{aligned}
\end{equation}
Since $r'\le N$, we have $2k<d\le(4N+5)k+f+2N+2\le Rk$ and
$s_{\rm sh}=f+2N+2\le R/100$. We will use
\begin{equation}\label{ec:slack}
1000R^{10}k^{10}\le m^{1/100},\qquad
\log L\ge e^{ck}\ge m^{24}.
\end{equation}
Indeed $J\ge 256R(10+\log R)$, $k\ge 10K_0=1280R^2$ and $R\ge1000$ give
$100(\log 1000+10\log R+10\log k)<(\log 2)Jk$, and $c=24J$ with $e>2$
gives $e^{24Jk}>2^{24Jk}=m^{24}$. Consequently $b_0\le m^2$,
$D_0\le m^3$ and $\log\kappa\le(m^2+2)\log(m^5+2)\le m^4$.

We call a rigid slice oversized if it has more than $(T')^{(N+1)/k}$
distinct tuples.  An oversized rigid slice gives the following data, in
which the denominator rows $B^{\rm den}_j$ are written $B'_j$.

\begin{lemma}\label{ec:data}
Assume \eqref{ec:start}--\eqref{ec:slack}, and that the rigid slice above
has more than $(T')^{(N+1)/k}$ tuples. Then there are an integral point
$X=(X_{\rm res},Z)$ in $d$ rows with $X_{\rm res}=0$ and a list $\mathcal
F(Z)$ of $b_F$ integral polynomials of degrees at most $D_F\le R/500$ and
coefficient $\ell^1$-norms at most $2^R$ vanishing there. Among the
nonresidual rows are disjoint pairs $(A_j,B'_j)$ of values
$(x_j^\circ-x_*,1)$ for a common projected coordinate and anchor, and
$\tau_j=\log|x_j^\circ-x_*|$ satisfies
\begin{equation}\label{ec:gaps}
\eta L\le\tau_j\le2RL,\qquad |u\cdot\tau|\ge\eta L
\quad(0<\|u\|_1\le2\kappa,\ u\in\mathbb Z^k).
\end{equation}
\end{lemma}

\begin{lemma}\label{ec:frame}
In the situation of Lemma~\ref{ec:data}, put $\mathcal S(V,Z)=(V+\mathcal
F(Z),Z)$. There are exponents $r_i\in\mathbb Z$, with $r_i=-k$ on
residuals and $0\le r_i\le Rk$ elsewhere, a nonsingular integral frame
$\mathsf Y$ and reals $t_1\le\cdots\le t_d$ such that $(d\mathcal
S^{-1})_X\mathsf Y$ has residual entries divisible by $(T')^{C_0}$ and
\begin{equation}\label{ec:minima}
\begin{aligned}
&|r_i|\le2Rk,\quad |X_i|\le q^{r_i},\quad |\mathsf Y_{ij}|\le q^{r_i}e^{t_j},\quad
|t_i|\le(C_0+4R)L,\\
&\sum_{j\le2k}t_j\ge K_0L/4,\qquad
\sum_{j=1}^d t_j\le C_0 b_F L-\sum_i r_i\log q+d\log 2.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{ec:data} and~\ref{ec:frame}]
\emph{Step 1.} We prove \eqref{ec:gaps}. The $N+1$ entries $(x,z)$ determine the lift, so one projection has more
than $(T')^{1/k}$ integers of absolute value at most $(T')^{R/10}$.
In Lemma~\ref{gp:gaps} take $c_*=1/k$, $a'=R/10$, $D_k=(4\kappa+1)^k$.
Its two size conditions hold:
\[
8k^2D_k\eta\le 8k^2\left(\frac{5\kappa}{(20k\kappa)^{10}}\right)^k<1,
\qquad L>4k^2(\log 2)(D_k+k),
\]
since $\log(12k^2(D_k+k))\le m^6<\log L$ by \eqref{ec:slack}. This gives
\eqref{ec:gaps}, since $a'+1\le2R$.

\emph{Step 2.} We construct the point and the equations. Take actual
lifts of the selected projected entries and make $x_*$ a shared
variable. In
copy $j$ append
\[
A_j-B'_j(x_j^\circ-x_*)=0,
\]
where $x_j^\circ$ denotes the projection variable and $B'_j$ is a free
row. The resulting equations are $\mathcal F$, and each pair occurs
only in its own appended equation. Use radius one on $B'_j$ and $(T')^R$
on shared variables and $A_j$, round nonresidual radii up to powers of $q$, and
assign residual radius $q^{-k}$. This proves Lemma~\ref{ec:data}.

\emph{Step 3.} We prove Lemma~\ref{ec:frame}. The proofs of Lemmas~\ref{gp:frame} and~\ref{gp:first} apply verbatim to
the lattice \eqref{gp:lattice} with $\mathsf Q=(T')^{C_0}$ at the parameters
\eqref{ec:parameters}. For congruence rigidity, if $(v,w)\in\mathcal D$ has
norm at most $W=(T')^{K_0/(2k)}\le(T')^{1/20}$, then $Wq^{-k}<1$ forces
$v=0$ and $\|w\|_\infty\le(T')^{R+3}$. The coefficient norm bound
$2^R\le(T')^R$ and the degree bound $D_F\le R/500$ then give
\[
\|Jw\|_\infty\le 2^R D_F (T')^{R D_F+3}<(T')^{2R^2}=(T')^{C_0},
\]
forcing $Jw=0$. For the first minima, $V=(T')^{K_0/(3k)}$ and
$s_{\rm sh}\le R$ yield
\[
\sum_{j\le2k}t_j\ge (K_0/3-3R^2)L-k\log 3-2k\log(4k)
\ge (K_0/3-3R^2-1)L\ge K_0L/4,
\]
since $K_0=128R^2$. This establishes \eqref{ec:minima}.
\end{proof}

\subsection{One arithmetic atlas for both comparisons}

For the rest of the rigid argument suppose that the slice is oversized,
and put
\begin{equation}\label{ec:atlasbudget}
\begin{aligned}
s_0&=(d-2k)M+1, &s&=s_0+1, & A&=m^4,\\
H&=m^{120}L, &Y&=m^{1000}\eta^{-2}, &\nu&=(s+3)^2An .
\end{aligned}
\end{equation}
The atlas has the ordinary rows $X,\mathsf Y,T',q$, where the last two
denote variables with the indicated values, and adjoins inverses of
$T',q,\det\mathsf Y$ and of the $k$ rows $B'_j$. All of these inverses are
defined. Signed powers mean monomials in these entries.

The first family is given by the following table, in which $U$ is the
chart scale, $e$ is a row exponent vector and $r_{\rm vec}=(r_i)_i$:
\[
\begin{array}{c|c|c|c}
U&e&\mathcal S_e&d_e\\ \hline
T'& C_0\mathbf 1_{\rm res}&\mathcal S&(-C_0b_F+2C_0+2)M\\
q^{-1}&-r_{\rm vec}&\mathrm{id}&(\sum_i r_i+4Rk+2)M\\
1&0&\mathrm{id}&0
\end{array}
\]
Let $a_f,a_\infty$ denote $d_e+2C_6$ in the first two rows, respectively.
In each chart we take the entries and the multiplier
\begin{equation}\label{ec:charts}
U,\quad w=U^{-e}\mathcal S_e^{-1}(X),\quad
\dot w_j=U^{-e}(d\mathcal S_e^{-1})_X\mathsf Y_j\ (1\le j\le d),
\qquad \lambda=U^{d_e+2C_6}.
\end{equation}
Powers act row by row, and $\mathsf Y_j$ is column $j$ of $\mathsf Y$.

Test the scale itself and every center entry at weight zero, and every
component of column $j$ at weight $s_j'=\max(t_j,t_{2k})$. By
\eqref{ec:minima}, $t_{2k}>0$. The common bound of the first family is
\[
\gamma=M\sum_j(t_j-t_{2k})_++s_0t_{2k}
=M\sum_{j>2k}t_j+t_{2k}.
\]

The second family has two charts with identical entries and weights
\begin{equation}\label{ec:second}
(A_j,B'_j,(B'_j)^{-1})_{j=1}^k,\qquad (\tau_j,0,0)_{j=1}^k.
\end{equation}
Their multipliers are $1$ and $\prod_j A_j$, with common bound
$\gamma_*=\sum_j\tau_j-\beta_*$, where $\beta_*=\eta L/(8\kappa)$.
In particular $\gamma_*>0$.

\begin{lemma}\label{ec:checks}
With Lemmas~\ref{ec:data} and~\ref{ec:frame} and \eqref{ec:atlasbudget},
the preceding
atlas meets the rational clearing hypotheses of Theorem~\ref{wt:thmW},
in particular $H\ge Y^{2^{35}\nu}$. The two surpluses are at least $ML$
and exactly $\beta_*$, respectively. In addition, \eqref{ex:margins}
holds at the parameters of \eqref{ec:parameters} and
\eqref{ec:atlasbudget}.
\end{lemma}

\begin{proof}
At primes dividing $T'$ use the first row of the table, at the remaining
finite places use the identity chart, and at infinity use $U=q^{-1}$.
As in Step~1 of the proof of Lemma~\ref{ex:atlas}, all entry bounds hold
and all chosen multipliers are nonzero. The atlas has the same shifts and
the same bound $\gamma$ as there, and \eqref{ec:minima} is
\eqref{ex:frame}. Step~2 of that proof uses only \eqref{ex:frame},
$d\log 2\le L$, $t_{2k}\le(C_0+4R)L$, $C_6\le M$ and $k\log q\le2L$, all of
which hold here. It shows that the first surplus is at least
\[
ML(K_0/4-3C_0-12R-13)=ML(26R^2-12R-13)\ge ML,
\]
since $C_0=2R^2$ and $K_0=128R^2$. In the second family the surplus is
$\sum_j\tau_j-\gamma_*=\beta_*$.

The rows, inverses and chart lists are those of Section~\ref{ex:section},
so the width is $4d^2+4d+7k+22$, as in Step~5 of the proof of
Lemma~\ref{ex:atlas}. It is at most $m\le A$ because $d\le Rk$ and
\eqref{ec:slack}. Ordinary logarithmic heights are at most $(C_0+8R)L$,
and all weights and both bounds have absolute value at most
$(dM+2)(C_0+8R)L\le H$ by \eqref{ec:gaps} and \eqref{ec:minima}.

The inverse-defining polynomials have degrees at most $d$ and norms at
most $d!\le 2^{d^2}$. Differentiating one equation of degree at most $D_F$
and norm at most $2^R$ gives sum of partial coefficient norms at most
$D_F 2^R$, so first-family entries have degrees at most $D_F+1+C_0+2Rk$
and norms at most $1+R2^R\le 2^{2R}$. All multipliers are monomials of
degree at most $k+(C_0d+2C_0+2dRk+4Rk+4)M+2C_6\le m^4$. Hence all degrees
in the atlas are at most $Y$, and all its norms are at most $2^Y$.

Now $s_0=(d-2k)M+1\le m^3$, $s=s_0+1<A=m^4\le Y$ and $256n\le Y$, which
is the first line of \eqref{ex:margins}. For the second line we have
\begin{equation}\label{ec:reserve}
Y^2=m^{2000}\eta^{-4},\qquad \eta^{-1}=(20k\kappa)^{10k}\ge 20k\kappa.
\end{equation}
By \eqref{ec:reserve}, $d,k\le m$ and $\log\kappa\le m^4$, all the
bounds there hold, and both surpluses exceed $H/Y^2$. Finally, we have
\[
\begin{aligned}
\nu&=(s+3)^2An\le(2m^3)^2 m^4(2m)=8m^{11}\le m^{12},\\
\log Y&\le 1000\log m+20k(\log(20k)+m^4)\le m^7.
\end{aligned}
\]
Since $m\ge 2^{10^6}$, we have
\[
2^{35}\nu\log Y\le 2^{35}m^{19}<m^{23}<m^{24}\le\log L\le\log H,
\]
verifying \eqref{wt:range} in Theorem~\ref{wt:thmW}.
\end{proof}

\subsection{The chain and the strict jet range}

Prescribe the cutoff $\max\{\kappa,C_0,2Rk\}$. By Theorem~\ref{wt:thmW},
applied once using Lemma~\ref{ec:checks}, there are one prime $p$
strictly above this cutoff, a commutative $K_p=\overline{\mathbb
F}_p$-algebra $S$, a unital $K_p$-map $\pi:S\to K_p$, one extended point
in length-$n$ Witt rows over $S$ satisfying the listed inverse identities,
and sets $\mathcal T_i$ of pairs $(v,h)$. Here $v$ is a multiplicative
ultrametric seminorm trivial on $K_p^\times$. Writing $\ell_v=\log v$ and
$\log0=-\infty$, every extended row $W$ satisfies
\[
s_v(W):=\max_{0\le l<n}p^{-l}\ell_v(W_l)\le h,\qquad 0\le h<\infty.
\]
From here on row names in seminorms refer to this point.

Put $P=p^m$. Slot $l$ has weight $p^l$, extended additively to monomials
with multiplicity, and $w(I)$ denotes the weight of the exponent $I$. For
$i<s$ let $G$ be the value of a $K_p$-polynomial of weight at most $Y^2P$
in the extended point digits. The test for one family of bound $\Gamma$
requires that, for all $\alpha,b\ge0$, every chart of that family with
entries $Z_u$, weights $\theta_u$ and multiplier $\lambda$, and every
pair $(v,h)\in\mathcal T_i$ of the chain, we have
\begin{equation}\label{ec:clear}
\big(\forall u,\ s_v(Z_u)\le\alpha\theta_u+b\big)
\quad\Longrightarrow\quad
\ell_v(\lambda_0^P G)\le P(\alpha\Gamma+Y^2b).
\end{equation}
Passing gives $\ell_v(G)\le-Y^2hP$ on $\mathcal T_{i+1}$ and
$\pi(G)=0$. The same chain serves both families of charts and every
such test.

The first family yields an auxiliary polynomial whose low jets are small
on $\mathcal T_{s_0}$.

\begin{lemma}\label{ec:jets}
For this point and chain there is a nonzero $K_p$-polynomial $Q$ in the
digits of the $d$ rows, of weight at most $MP$ separately in each row,
such that for independent Witt units $u_j$ the simultaneous action on
$A_j,B'_j$ and the residual of their appended equation multiplies $Q$ by
$\prod_j u_{j,0}^{\chi_j}$ for integer exponents $\chi_j$. On
$\mathcal T_{s_0}$ the jets $D_IQ(X)=[Z^I]Q(X+_W Z)$ satisfy
\begin{equation}\label{ec:low}
\ell_v(D_IQ(X))\le-(Y^2-m^{300})hP\qquad(w(I)<s_0P).
\end{equation}
\end{lemma}

\begin{proof}
The proof of Theorem~\ref{aux:theorem} applies verbatim at the parameters
\eqref{ec:parameters}. Indeed $M=m^2\ge4m$, $p\nmid C_0k$,
$J_{\rm aux}=8(C_0+2R+1)\le 24R^2$ and $B=e(D_F+2)\le 6R$, so
$K_*=\log(5J_{\rm aux})+3+\log(4/c)+\log(2B)<19+3\log R$, while
\[
h=\frac{H_m}{d}\ge\frac{Jk\log 2}{Rk}\ge 256(\log 2)(10+\log R)>512+64\log R
\ge\max\{512,16(K_*+1)\}.
\]
This produces the nonzero $K_p$-polynomial $Q$ with row caps $MP$,
unit character \eqref{aux:character}, and cleared polynomiality
\eqref{aux:regular} of total weight at most $10(Rk)^3 MP\le m^{12}P\le
m^{110}P$.

Similarly, the proofs of Lemmas~\ref{ex:scale}--\ref{ex:exchange} and
Proposition~\ref{ex:extrapolation} apply verbatim at \eqref{ec:parameters}
and \eqref{ec:atlasbudget}: $C_6=m^2\ge C_0 n+D_F$ (since $2R^2\le
m^{1/100}$), $N_e\le m^{10}\le m^{110}$, $g\le mh$, $\delta=C_6g\le m^3h$,
$\omega'=\delta+m^{150}h\in[m^{150}h,2m^{150}h]$,
$dM+|d_e|+tm^{10}\le m^{15}\le m^{150}$, $d^2Mm^4\le m^8\le m^{300}$,
and $2dMP\le Y^2P$ by Lemma~\ref{aux:frame} and \eqref{ex:margins},
which holds here by Lemma~\ref{ec:checks}.
Iterating \eqref{ec:clear} for the first family through stages $0$ to
$s_0-1$ gives \eqref{ec:low}.
\end{proof}

\subsection{Elimination of the inactive rows}

We now eliminate the $d-2k$ inactive rows. This reduces \eqref{ec:low} to
a bound for one polynomial in the $k$ ratios $A_{j,0}/B'_{j,0}$.

\begin{lemma}\label{ec:active}
Under Lemma~\ref{ec:jets}, the extended inverse identities and size bounds,
and Lemma~\ref{ec:checks}, there is one nonzero polynomial
$E\in K_p[Z_1,\ldots,Z_k]$ of ordinary degree at most $\kappa$ such that
\begin{equation}\label{ec:E}
\ell_v\!\left(E\big((A_{j,0}/B'_{j,0})_{j=1}^k\big)\right)\le-h
\qquad ((v,h)\in\mathcal T_{s_0}).
\end{equation}
\end{lemma}

\begin{proof}
We apply Corollary~\ref{wt:ratio}, whose proof extracts the leading
inactive coefficient, writes it through the ratios $A_j/B'_j$ and applies
Theorem~\ref{wt:E}. The integers $s_0,D_0,b_0=kn,\kappa$ of
Definition~\ref{wt:semi} are those of \eqref{ec:parameters} and
\eqref{ec:atlasbudget}, with Witt depth $m$ and rows of length $n=m+1$.
The prime $p$ lies strictly above $\kappa$, and $P=p^m$. The polynomial
$Q$ of Lemma~\ref{ec:jets} has weight at most $MP$ in each row, and the
active pairs are $(A_j,B'_j)$. The group of inactive rows attached to the
pair $j$ is the residual row of its appended equation; these groups are
disjoint. The unit identity of Lemma~\ref{ec:jets} reads
\begin{equation}\label{ec:quotient}
Q\big((u_jA_j,u_jB'_j,u_j\,{\rm res}_j)_{j=1}^k,\ \ldots\big)
=\prod_j u_{j,0}^{\chi_j}\,Q,
\end{equation}
where ${\rm res}_j$ is that residual row and the remaining rows are
fixed. By \eqref{ec:quotient}, $Q$ is semi-invariant with exponents $\chi_j$.

The inequality $2D_0+Y^2-m^{300}-2kM-1\ge2\kappa+1$ holds because
$Y^2>m^{300}+2kM+2\kappa+2$ by \eqref{ex:margins} and
Lemma~\ref{ec:checks}. At the chain point the
rows $B'_j$ are units with their inverses among the extended rows, and
$s_v(W)\le h$ for every extended row $W$. The seminorm $v$ is a seminorm
in the sense of Section~\ref{wt:section}, and \eqref{ec:low} is the jet
hypothesis of Corollary~\ref{wt:ratio}. Its conclusion
\eqref{wt:base-ratios} is \eqref{ec:E}, with one polynomial $E$, independent of $S$, $\pi$, $\xi$ and
$(v,h)$, valid at every $(v,h)\in\mathcal T_{s_0}$.
\end{proof}

\subsection{Separated-height transfer and the rigid estimate}

The second family transfers the separation \eqref{ec:gaps} of the
logarithms $\tau_j$ to the chain. Combined with \eqref{ec:E}, it shows
that the constant $1$ passes the test at stage $s_0$, which is impossible.

\begin{lemma}\label{ec:transfer}
Assume \eqref{ec:gaps}, the conclusion of Lemma~\ref{ec:active}
(including $E\ne0$ and $\deg E\le\kappa$), the extended row bounds and inverse
identities, and $Y^2\ge k+1$. Then $G=1$ passes \eqref{ec:clear} for the
second family at $i=s_0$.
\end{lemma}

\begin{proof}
The weight is zero, and the chart of multiplier one passes since
$\gamma_*>0$. A failure for the product chart at some $(v,h),\alpha,b$
would give finite $l_j=\ell_v(A_{j,0})$ and
\[
l_j\le\alpha\tau_j+b,\qquad |\ell_v(B'_{j,0})|\le b,\qquad
\sum_j l_j>\alpha\Big(\sum_j\tau_j-\beta_*\Big)+Y^2 b .
\]
The two-sided bound uses both denominator entries in \eqref{ec:second}.
Summing the upper bounds gives $(Y^2-k)b<\alpha\beta_*$, so $\alpha>0$
and $b\le\alpha\beta_*$. Subtracting the other $k-1$ upper bounds from
the strict inequality gives $l_j>\alpha\tau_j-\alpha\beta_*$. Thus the
ratio logarithms $l'_j=l_j-\ell_v(B'_{j,0})$ satisfy
\[
|l'_j-\alpha\tau_j|\le2\alpha\beta_*,\qquad
2h\ge l'_j\ge\alpha(\eta L-2\beta_*)>0.
\]

In particular a failure forces $h>0$. Distinct monomials in $E$ have
exponent difference $u$ with $0<\|u\|_1\le2\kappa$. Their log norms,
including nonzero coefficients of norm one, differ in absolute value by
at least
\[
\alpha\eta L-4\kappa\alpha\beta_*=\alpha\eta L/2>0.
\]
There is therefore a unique largest term, and its log norm is
nonnegative, also when $E$ is constant. The sum has that norm: apply the
ultrametric inequality also to the largest term, written as the sum minus
all the others. This contradicts \eqref{ec:E} with $h>0$.
\end{proof}

\begin{proposition}\label{ec:rigid}
Let $T'\ge T$ and $k$ satisfy
\eqref{ec:start}. If at every selected tuple the kernel in \eqref{ec:vel}
is zero even with the radii $(T')^{K_0/k}B_i$, then there are at most
$2(T')^{(N+1)/k}$ distinct tuples, and at most $(T')^{(N+1)/k}$ if
$r\le N$.
\end{proposition}

\begin{proof}
An oversized rigid slice would give Lemmas~\ref{ec:data}--\ref{ec:transfer}
on one chain. As $s_0<s$, clearing $1$ forces $\pi(1)=0$, which is
impossible for a unital map to a field. Thus every measured slice of the
compressed system has at most $(T')^{(N+1)/k}$ distinct tuples. This
rigid estimate also holds for an already rigid compressed system with
dilation $U_{\rm rig}$: set $a_i=c'=0$ in the
measurement equation, which gives $z=0$ and $\dot z=0$ at fixed shared variables,
and keep radius $B_*$ on $z$. When $r>N$, the factor~$2$ from
equation compression gives the stated bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ec:main}]
\emph{Step 1.} We prove \eqref{ec:bound}. By the proof of
Proposition~\ref{ec:rigid}, every measured slice of the compressed system
has at most $(T')^{(N+1)/k}$ distinct tuples. By half-retention in both
compression and slicing, \eqref{ec:slices} and a single application of
multiplicity,
\[
\#\{\text{records}\}\le\mu A_c B_0 (T')^{(N+1)(K_0+1)/k}.
\]

For $T\ge T_c$ take $T'=\lceil T\rceil$ and $k=\lfloor\log\log\log T/c\rfloor$.
Then $k\ge10K_0$, $k\ge\log\log\log T/(2c)$ and $ck\le\log\log\log T$, giving
\eqref{ec:start}. Since $\log T'\le2\log T$, this proves \eqref{ec:bound}.

\emph{Step 2.} We prove \eqref{ec:allheight}. If $2\le T<T_c$, then every
tuple lies in the box of radii $B_i\le T^a$, so
\[
\#\{\text{records}\}\le\mu(3T^a)^N\le\mu B_0 T^{N(a+2)}
\le\mu B_0\exp\!\bigl(N(a+2)c(10K_0+1)\Phi(T)\bigr),
\]
because $3\le T^2$ and $\log\log\log(\max\{T,E_3(1)\})\le c(10K_0+1)$ for
$T<T_c$. For $T\ge T_c$, we have
\[
Q^\#-Q_c\ge\bigl(N(a+3)(10K_0+1)-4(N+1)(K_0+1)\bigr)c\ge 30NcK_0,
\]
since $N,a\ge1$ and $K_0\ge128\cdot10^6$. As $\log A_c\le 8+2N$ and
$\Phi(T)\ge\Phi(T_c)>1$, the extra exponent absorbs $A_c$ in
\eqref{ec:bound}, which proves \eqref{ec:allheight}.

\emph{Step 3.} The remaining assertions are elementary. Increasing the
height parameter alone does not change the box or the velocity count,
which proves the last claim of (ii). An interval of length $2B_i$ contains
at most $\lfloor2B_i\rfloor+1$ integers, and there is only one empty
tuple; this proves (i).
\end{proof}

\begin{remark}\label{ec:simple-gap}
One may also omit the free denominators $B'_j$ and append directly the
$k$ affine gap rows $A_j-x_j^\circ+x_*=0$. Then $2k$ is replaced by $k$
throughout, $s_0=(d-k)M+1$, the active coefficient after inactive
extraction is directly a polynomial in the $k$ rows $A_j$, and
Theorem~\ref{wt:E} applies without taking ratios or imposing a unit
character. For disjoint-product shears (Corollary~\ref{aux:disjoint_cor})
combined with this simple-gap construction, the shifted-cost depth
$m=(100Rk)^8$ yields $k\asymp_R(\log\log T)^{1/192}$. A direct counting
argument in Section~\ref{ec:disjoint} reaches the full double logarithm
for the same class.
\end{remark}

\subsection{Uniform sums and integral encoding}

This subsection sums Theorem~\ref{ec:main} over finitely many batches and
encodes systems over a number field as integral systems.

Suppose that for $t\ge t_0\ge1$ a count is bounded by a finite sum
$\sum_i M_i\#\{\text{records in batch }i\}$ with $M_i\ge0$, where each
batch is as in Theorem~\ref{ec:main} with $N_i\ge1$, multiplicity
$\mu_i$, velocity bound $B_{0,i}$, height parameter $T_i$ and constants
$A_{c,i},Q_{c,i},T_{c,i}$.

\begin{lemma}\label{ec:batch}
Suppose that the actual or padded
parameters $T_i\ge T_{c,i}$ satisfy, uniformly,
\[
T_i\le H_b t^u,\quad Q_{c,i}\le Q_b,\quad
\sum_i M_i\mu_i A_{c,i}B_{0,i}\le S g(t)e^{W_b\Phi(t)},
\]
where $H_b,u\ge1$ and $Q_b,S,W_b,g(t)\ge0$. Then the count is at most
\[
S e^{Q_b\Phi(H_b)}g(t)\exp\big((W_b+uQ_b)\Phi(t)\big).
\]
\end{lemma}

\begin{proof}
Below $T_*$, $\Phi(t)=\log t$. Above it the derivative with respect to
$\log t$ has the sign of $\log\log\log t-1/\log\log t>0$, and the formulas agree
at $T_*$. The denominator is nondecreasing, so for $x,y,u\ge1$,
$\Phi(xy)\le\Phi(x)+\Phi(y)$ and $\Phi(x^u)\le u\Phi(x)$.
Apply \eqref{ec:bound} with $\Phi(T_i)\le\Phi(H_b)+u\Phi(t)$ and sum
over the batches.
\end{proof}

The weights $M_i$ arise, for example, as follows. If a batch represents
each assigned object by at least $a_i'>0$ distinct tuples and each tuple
serves at most $b_i'$ objects, counting incidences in both orders gives
$M_i=b_i'/a_i'$ for the distinct tuple set. Such conversions must precede
the uniform sum, because a polynomial height bound for each batch does
not bound the number of batches.

For finite lists of graphs we use the following setup. Take a fixed
finite list of integral systems indexed by $j$, with no shared variables and
positive record dimensions. For $t\ge T_g\ge1$ assume that each object
has a chosen integral representative determining it, which is a zero of
its assigned system in one of at most $P_j'(1+\log t)^{u_j}$ listed
origin-centered boxes for that system. Each radius is between $1$ and
$D'_j t^{e_j}$, where $D'_j\ge1$. At each selected representative the
full integral kernel in the same radii has cardinality at most $J_j
t^\lambda e^{w_j\Phi(t)}$ for a common $\lambda\in\mathbb R$, with
$P_j',u_j,e_j,J_j,w_j\ge0$.

Compute the constants of Theorem~\ref{ec:main} for the actual systems
with $a_j=1+\lceil e_j\rceil$. For a nonempty list put
\[
\begin{aligned}
T_0&=\max\{2,T_*,T_g,\max_j D'_j,\max_j T_{c,j}\},\\
A'&=\sum_j P'_jJ_jA_{c,j},\qquad Q'=\max_j(Q_{c,j}+w_j+2u_j).
\end{aligned}
\]

\begin{corollary}\label{ec:graphs}
In the setup above, the count for $t\ge
T_0$ is at most $A't^\lambda e^{Q'\Phi(t)}$. An empty list contributes
zero.
\end{corollary}

\begin{proof}
Assign overlaps once, so $\mu=1$. The centered boxes give absolute
containment, since $D'_jt^{e_j}\le t^{a_j}$. For $x=\log t\ge e^e$,
$\log(1+x)\le2\log x$ and $(\log x)\log\log x\le(\log x)^2\le x$;
the last inequality follows by maximizing $z^2e^{-z}$ for $z\ge0$.
Thus $\log(1+\log t)\le2\Phi(t)$. Summing \eqref{ec:bound} gives the
claim, taking the maximum of the exponents incurred together.
\end{proof}

For a number-field system on integral variables, first substitute
$z_i=\sum_l z_{il}\beta_l$ in a fixed integral basis, extract all basis
coefficients and clear fixed nonzero denominators. Expansion gives the
integer degrees and coefficient norms. Substitution in the dual numbers
over the field shows that taking the linear coefficient commutes with
basis extraction and fixed denominator clearing. Thus the expanded
Jacobian kernel is exactly the integral-coordinate solution of the
original differential equations, with every varying block included. The
covering and velocity estimates must concern those same expanded boxes.

\subsection{A double-logarithmic counter for coupled disjoint products}\label{ec:disjoint}

When the equations couple disjoint monomial product blocks through
arbitrary affine relations, an elementary packing and divisor argument
reaches the optimal double-logarithmic loss directly, in
Theorem~\ref{ec:disjoint_thm} below.

Partition $\{1,\ldots,N\}$ into $q$ nonempty blocks $I_1,\ldots,I_q$,
and set
\[
P_j(x)=\prod_{i\in I_j}x_i\quad(1\le j\le q),\qquad
F(x)=A P(x)-c
\]
for an integral matrix $A$ and an integral vector $c$. Let $1\le B_i\le
T^a$ for $1\le i\le N$, with $a\ge1$ and $L=\log T\ge e^{16}$. Consider a
finite multiset of records giving integer tuples $x\in\mathbb Z^N$ with
$F(x)=0$ and $|x_i|\le B_i$, with multiplicity at most $\mu$, and with at
most $B_0$ integral velocities $u\in\mathbb Z^N$ satisfying $DF(x)u=0$
and $|u_i|\le B_i$ at every selected tuple.

\begin{theorem}\label{ec:disjoint_thm}
In this setting the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item If every selected tuple has all coordinates nonzero, then
\begin{equation}\label{ec:disjoint-bound}
\#\{\text{records}\}\le
\mu B_0\,2^N[2(N+1)+1]^q
\exp\!\left(N(1+2aN\log 2)\frac{L}{\log L}\right).
\end{equation}
\item Without the nonzero-coordinate assumption, the same bound holds
with an extra factor $2^N$ on the right-hand side.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1.} We bound the number of product tuples. For \textup{(i)},
discard the empty case and put $H_j=\prod_{i\in I_j}B_i$. Let $\mathcal
P\subset\mathbb Z^q$ be the set of distinct product tuples $P(x)$
attained by selected records. Every $y\in\mathcal P$ satisfies $Ay=c$ and
$|y_j|\le H_j$. Choose any one selected record $x$, and set
\[
\mathcal V=\prod_{i=1}^N\{0,1,\ldots,\lfloor B_i\rfloor\},
\qquad \mathcal R=A\,DP_x(\mathcal V).
\]
Then $|\mathcal V|\ge\prod_{i=1}^N B_i=\prod_{j=1}^q H_j$. If two points
$v,v'\in\mathcal V$ have the same image under $A\,DP_x$, then $v-v'$ is
an integral velocity in the kernel of $DF(x)=A\,DP_x$ with
$|v_i-v'_i|\le B_i$. Hence every fiber has size at most $B_0$, giving
\[
|\mathcal R|\ge\frac{1}{B_0}\prod_{j=1}^q H_j.
\]

For each $r\in\mathcal R$ select one representative $u_r\in\mathcal V$
with $A\,DP_x(u_r)=r$. The translates $\mathcal P+DP_x(u_r)$ are pairwise
disjoint, since applying $A$ gives $c+r$. Because $|x_i|\le B_i$ and
$|u_{r,i}|\le B_i$, each component satisfies
\[
|(DP_x u_r)_j|
=\left|\sum_{i\in I_j}u_{r,i}\prod_{l\in I_j\setminus\{i\}}x_l\right|
\le |I_j|H_j\le N H_j.
\]
Thus all translates lie inside the integer box
$\prod_{j=1}^q [-(N+1)H_j,(N+1)H_j]$, which contains at most
$[2(N+1)+1]^q\prod_{j=1}^q H_j$ points. Comparing cardinalities yields
\[
|\mathcal P|\le [2(N+1)+1]^q B_0.
\]

\emph{Step 2.} We bound the fibers of $P$ by a divisor bound. Above a
fixed nonzero product tuple $y\in\mathcal P$, in each block $I_j$ the
first $|I_j|-1$ entries are signed divisors of $y_j$ and the last entry is
uniquely determined. Hence the number of distinct tuples $x$ with
$P(x)=y$ is at most
\[
\prod_{j=1}^q\bigl(2\tau(|y_j|)\bigr)^{|I_j|-1}
\le 2^N\prod_{j=1}^q \tau(|y_j|)^{|I_j|-1},
\]
where $\tau$ is the divisor function.

We bound $\tau(n)$ for every positive integer $n\le T^{aN}$ by the
explicit form of Wigert's theorem due to Nicolas and Robin
\cite[Th\'eor\`eme~1]{nicolas-robin-1983}: for every integer $n\ge3$,
\[
\log\tau(n)\le 1.538\,(\log 2)\,\frac{\log n}{\log\log n}.
\]
The function $x/\log x$ is increasing for $x\ge e$, and $1.538\log
2<1.07$. Hence for $16\le n\le T^{aN}$, using $\log n\le aNL$ and
$aN\ge1$,
\[
\log\tau(n)\le 1.07\,\frac{aNL}{\log(aNL)}\le 1.07\,aN\frac{L}{\log L}
\le(1+2aN\log 2)\frac{L}{\log L}.
\]
For $n<16$ we have $\log\tau(n)\le\log6<L/\log L$, because $L\ge e^{16}$.
Thus $\log\tau(n)\le(1+2aN\log 2)L/\log L$ for all $1\le n\le T^{aN}$.
Since
$\sum_j(|I_j|-1)=N-q\le N$, multiplying by $|\mathcal P|$ and $\mu$ proves
\eqref{ec:disjoint-bound}.

\emph{Step 3.} We prove \textup{(ii)}. Partition the selected tuples into
at most $2^N$ strata according to the exact subset $S_0\subseteq
\{1,\ldots,N\}$ of zero coordinates. Delete the coordinates in $S_0$, let
$U_{\rm unc}$ be the set of surviving coordinates belonging to blocks that
meet $S_0$, and let $R_{\rm rem}$ be the union of the remaining $q'\le q$
blocks disjoint from $S_0$. On this stratum, $F(x)$ depends only on the
coordinates in $R_{\rm rem}$, so every partial derivative with respect to
$U_{\rm unc}$ vanishes identically.

Padding zero-coordinate velocities by zero shows that the velocity kernel
splits as a direct sum $\mathbb Z^{U_{\rm unc}}\oplus\ker DF_{\rm
rem}(x_{\rm rem})$, whence
\[
B_0\ge B_{0,\rm rem}\prod_{i\in U_{\rm unc}}(2\lfloor B_i\rfloor+1),
\]
where $B_{0,\rm rem}$ is the kernel count in the box on $R_{\rm rem}$.
Since the coordinates in $U_{\rm unc}$ have at most
$\prod_{i\in U_{\rm unc}}(2\lfloor B_i\rfloor+1)$ choices in their box,
applying \textup{(i)} to the $q'\le q$ remaining blocks (or using the
trivial bound $\mu B_0$ if $q'=0$) and summing over the at most $2^N$
strata proves \textup{(ii)}.
\end{proof}

\section{Counting number fields by ramification support}\label{fld:section}

In this section we bound the number of extensions of given degree of a
number field whose ramification lies over a given set of rational primes.
From this bound we deduce estimates for norm-discriminant fibers, a weak
form of Malle's conjecture and the $\ell$-torsion in class groups
(Theorem~\ref{fld:main}). The proof uses the Witt-clearing theorem,
Theorem~\ref{wt:thmW} \cite{lsernau-abc-lean,fang-tang-2026}, only through the equation
counter of Theorem~\ref{ec:main}, which results from the argument of
Sections~\ref{gp:section}--\ref{ex:section}. We also prove a direct relative bound
over a base field $K$, which applies the vanishing-chain theorem of
\cite{lsernau-abc-lean} over $K$ itself, and bounds at
the double-logarithmic scale for nilpotent extensions and for towers of $p$-extensions.

We count subfields of one fixed $\overline{\mathbb Q}$ containing the
specified base, with no conditions at infinity. The $n$ embeddings of a
separable degree-$n$ extension $L/K$ give $n/|\operatorname{Aut}_K L|$
images, since two embeddings have the same image just when they differ by
precomposition with an automorphism. Thus all upper bounds below also
hold for isomorphism classes.

The basic count is over all fields ramified only at a fixed set of
rational primes, with no condition on the discriminant at those primes.
An entire relative norm fiber then lies in one such count. For torsion,
the unramified extensions of a field $F$ all lie in counts with support
$R_F$.

\subsection{Notation and the main theorem}

Write $\Delta_F=|\operatorname{disc}(F/\mathbb Q)|$,
$R_F=\operatorname{rad}\Delta_F$ and
$D(L/K)=\mathrm N\mathfrak d_{L/K}$, the absolute norm of the relative
discriminant ideal in $\mathcal O_K$. Radicals of positive integers or
of nonzero integral ideals take each prime factor once, with the empty
product equal to $1$.

We use $E_j$, $\log^{\circ j}$, $\Phi_j$ and $\Phi=\Phi_3$ as in
\eqref{ec:Phi}. For $j=2,3$ the functions $\Phi_j$ are nondecreasing.
Indeed, for $t=\log x$ the upper
branch is $t/h(t)$ with $h=\log$ or $h=\log\log$, and $h(t)\ge1\ge th'(t)$
there; the lower branch is $t$, and the two values agree at the join.
The denominators are nondecreasing, so for $x,y,u\ge1$,
\begin{equation}\label{fld:phi}
\Phi_j(xy)\le\Phi_j(x)+\Phi_j(y),\qquad \Phi_j(x^u)\le u\Phi_j(x).
\end{equation}

Fix an absolute degree $d\ge2$. The following constants depend only on
$d$:
\begin{align*}
L_d&=\operatorname{lcm}(1,2,\ldots,d),\qquad D_d=L_d\operatorname{rad}(L_d),\\
N&=d^3+d^2,\quad f=1,\quad r=d^4+d^2+d^3,\quad a_0=4,\\
R&=1000(N+f+2)(a_0+3+2)+\left\lceil\frac{\log(2+2Nr(d^3+1))}{\log 2}\right\rceil,\\
K_0&=128R^2,\quad J=\lceil 256R(10+\log R)\rceil,\quad c=24J,\\
Q^\#&=N(a_0+3)c(10K_0+1),\qquad H_d=2^{d(d+1)}[d(d+1)]^d,\\
G_d'&=\bigl(1+2D_d d^{7/2}H_d^8\bigr)^{d^2},\qquad C_d'=Q^\#+d,\\
A_d'&=\max\Bigl\{d(3H_d^{12})^N,\; dG_d'[2(d+2)]^d\Bigr\}.
\end{align*}
Here $R$, $K_0$, $J$, $c$ and $Q^\#$ are the constants of
Theorem~\ref{ec:main} for the system \eqref{fld:system} below, which has
$N$ moving variables, $f$ shared variable, at most $r$ equations of
degree at most $3$ and coefficient sums at most $d^3+1$, in a box of
exponent $a_0$. Take $A_1'=1$ and $C_1'=0$.

For positive squarefree $m$ let $U_d(m)$ count the embedded degree-$d$
fields $E/\mathbb Q$ with $R_E\mid m$; for an arbitrary positive integer
modulus the same condition uses its radical. We bound this count by an
explicit nondecreasing function $U_d^*(x)$ of real $x\ge1$, the
\emph{envelope}, with $U_1^*(x)=1$. For a base field $K$ and an integer
$n\ge1$ put $d=[K:\mathbb Q]n$ and set
\begin{equation}\label{fld:envelope}
\begin{aligned}
U_d^*(x)&=A_d'\exp(C_d'\Phi(x)),\\
W_{K,n}(m)&=U_d^*(\operatorname{lcm}(R_K,m)),\qquad B=W_{K,n}(1).
\end{aligned}
\end{equation}

For the torsion bounds, write $h_\ell(F)=|\operatorname{Cl}(F)[\ell]|$,
where $\operatorname{Cl}(F)[\ell]$ is the subgroup of the ordinary ideal
class group of $F$ consisting of the classes of order dividing $\ell$.
For integers $b,\ell\ge1$ put, with $\varphi$ Euler's totient,
\begin{align*}
\mathcal T_{b,\ell}(x)&=1+\sum_{1<r\mid\ell}\varphi(r)U_{br}^*(x),\\
P_{b,\ell}&=1+\sum_{1<r\mid\ell}\varphi(r)A_{br}',\qquad
Q_{b,\ell}=\max(\{0\}\cup\{C_{br}':1<r\mid\ell\}).
\end{align*}

For the Malle bounds, suppose $n\ge2$. For an extension $L/K$ of degree
$n$ let $G_L$ be the Galois group of its normal closure over $K$, acting
on the $n$ embeddings of $L$ over $K$, up to permutation isomorphism.
For a nontrivial transitive $G\le S_n$ set
\[
i(g)=n-\#\{\text{cycles of }g\},\qquad a(G)=\min_{1\ne g\in G}i(g),
\]
counting fixed points as cycles. For an integer $1\le a\le n-1$ and real
$X\ge1$ put $Y=X^{1/a}$ and
$\mathcal F_{K,n,a}(X)=\{L:D(L/K)\le X,\ a(G_L)\ge a\}$.

\begin{theorem}\label{fld:main}
Let $K$ be a number field and $n\ge1$ an
integer, put $d=[K:\mathbb Q]n$, define $W_{K,n}$ and $B$ by
\eqref{fld:envelope}, and in
\textup{(i)--(iii)} let $L$ run over the extensions of $K$ with $[L:K]=n$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item For every nonzero integral ideal $\mathfrak m$ of $K$, including
$(1)$,
\begin{equation}\label{fld:support}
\#\{L:\operatorname{rad}\mathfrak d_{L/K}\mid\mathfrak m\}
\le W_{K,n}(\operatorname{rad}(\mathrm N\mathfrak m))
\le B\exp(C_d'\Phi(\mathrm N\operatorname{rad}\mathfrak m)).
\end{equation}
\item For every positive integer $D$,
\begin{equation}\label{fld:fiber}
\#\{L:D(L/K)=D\}\le W_{K,n}(\operatorname{rad}D)\le B e^{C_d'\Phi(D)},
\end{equation}
and the same bounds hold for the number of $L$ with
$\operatorname{rad}D(L/K)\mid\operatorname{rad}D$.
\item If $n\ge2$, then for every integer $1\le a\le n-1$ and real $X\ge1$,
\begin{equation}\label{fld:malle}
\#\mathcal F_{K,n,a}(X)\le
\sum_{\substack{1\le m\le Y\\m\ \mathrm{squarefree}}} W_{K,n}(m)
\le \lfloor Y\rfloor U_d^*(R_KY)
\le B\lfloor Y\rfloor e^{C_d'\Phi(Y)}.
\end{equation}
\item For every number field $F$ of degree $b$ over $\mathbb Q$ and every
integer $\ell\ge1$,
\begin{equation}\label{fld:torsion}
h_\ell(F)\le\mathcal T_{b,\ell}(R_F)
\le P_{b,\ell} e^{Q_{b,\ell}\Phi(R_F)}
\le P_{b,\ell}e^{Q_{b,\ell}\Phi(\Delta_F)}.
\end{equation}
\end{enumerate}
\end{theorem}

Theorems~\ref{intro:thmA} and~\ref{intro:thmB} of the introduction follow
from parts~(i)--(iii) and part~(iv) of Theorem~\ref{fld:main}, with
$C_d=C_d'$ and $A_d=A_d'$. Each assertion holds for every field in its
range. For a finite set of
allowed primes in (i), take for $\mathfrak m$ their ideal product. Since
(ii) bounds the whole norm fiber, fixing a discriminant ideal, a
signature or further local conditions in the fiber gives the same bound.
In (iii), the choice $a=a(G)$ bounds $N_K(G,X)$, the number of $L$ with
$D(L/K)\le X$ and $G_L$ permutation isomorphic to $G$, and the choice
$a=1$ bounds the number of all extensions of degree $n$ with
$D(L/K)\le X$.

The norm fiber is empty for a nonpositive or nonintegral value, and the
relative cutoff count is zero for $X<1$. For $n\ge2$ no action qualifies
if $a>n-1$. In degree one over $K$ there is only $K$, with relative
discriminant $(1)$, and $a(G)$ is defined only for nontrivial $G$. Also $h_1(F)=h_\ell(\mathbb Q)=1$.

\subsection{Local trace and the scaled inverse}

We first prove $U_d(m)\le U_d^*(m)$ for every positive squarefree $m$.
The argument applies to every field $E$ of
degree $d$, normal or not. Throughout, $O=\mathcal O_E$, $q=L_dm$ and $Q$
is the trace matrix in an integral basis of $O$. We begin with the local
structure of $O$ and the support of the discriminant.

\begin{lemma}\label{fld:local}
For any extension of number fields the relative discriminant is supported
exactly at the finite primes of the base that ramify. In the absolute case,
write $pO=\prod_i\mathfrak p_i^{e_i}$, $k_i=O/\mathfrak p_i$ and
$f_i=[k_i:\mathbb F_p]$. Each factor $O/\mathfrak p_i^{s e_i}$ of
$O/p^sO$ is free of rank $n_i=e_if_i$ over $\mathbb Z/p^s$ for $s\ge1$.
Modulo $p$ the trace of $u\in O$ is
\[
\sum_i e_i\operatorname{Tr}_{k_i/\mathbb F_p}(\bar u_i).
\]
\end{lemma}
\begin{proof}
The support criterion is \cite[Ch.~III, Cor.~(2.12)]{neukirch-1999}: a
prime ideal of the base is ramified in the extension if and only if it
divides the discriminant.

For the remaining assertions recall that $O$ is
a Dedekind domain \cite[Ch.~I, Thm.~(3.1)]{neukirch-1999} with an
integral basis over $\mathbb Z$. More generally, the integral closure of
the localization of the base at a finite prime is free over it, since
that localization is a principal ideal domain
\cite[Ch.~I, Prop.~(2.10)]{neukirch-1999}. The argument below uses only
this freeness, so it applies verbatim over a relative base, with
$\mathbb Z/p^s$ and $\mathbb F_p$ replaced by the quotients of the base
ring by powers of the prime.

By the Chinese remainder theorem, $O/p^sO=\prod_i O/\mathfrak p_i^{se_i}$.
Each quotient $\mathfrak p_i^j/\mathfrak p_i^{j+1}$ is a
one-dimensional $k_i$-vector space, since no ideal lies strictly between
$\mathfrak p_i^{j+1}$ and $\mathfrak p_i^j$. Since $v_{\mathfrak p_i}(p)=e_i$,
the factor $O/\mathfrak p_i^{se_i}$ reduces modulo $p$ to
$O/\mathfrak p_i^{e_i}$, which has dimension $e_if_i=n_i$ over
$\mathbb F_p$. Lift an $\mathbb F_p$-basis of this reduction to
$O/\mathfrak p_i^{se_i}$. By Nakayama's lemma over the local ring
$\mathbb Z/p^s$ the lifts generate, giving surjections
$(\mathbb Z/p^s)^{n_i}\to O/\mathfrak p_i^{se_i}$. Their product is a
surjection $(\mathbb Z/p^s)^{d}\to O/p^sO\simeq(\mathbb Z/p^s)^d$, as
$\sum_in_i=d$, between finite sets of the same size. It is therefore
bijective, and so is each factor.

Since $O$ is free over $\mathbb Z$, the trace of $u$ reduced modulo $p$
is the trace of multiplication by $u$ on $O/pO$, which is the sum of its
traces on the factors $O/\mathfrak p_i^{e_i}$. On each factor the
filtration by the powers of $\mathfrak p_i$ has $e_i$ successive
quotients, each one-dimensional over $k_i$, on which $u$ acts by
$\bar u_i$. This gives the trace formula. Finally, the trace form of the
separable extension $k_i/\mathbb F_p$ is nondegenerate
\cite[Ch.~I, Prop.~(2.8)]{neukirch-1999}.
\end{proof}

At primes $p>d$ dividing $m$, the radical of the reduced trace form
carries a second pairing, obtained by dividing the trace by $p$.

\begin{lemma}\label{fld:divided}
If $R_E\mid m$, then $Z=qQ^{-1}$ is integral and $|\det Q|\le q^d$.
For $p\mid m$, $p>d$, the radical $J_p$ of $Q\bmod p$ in $O/pO$ is the
nilradical and equals the image of $C_p=pQ^{-1}$ reduced modulo $p$.
On $J_p$ the pairing
\[
b(x,y)=\operatorname{Tr}_{E/\mathbb Q}(\tilde x\tilde y)/p\pmod p
\]
is well-defined, symmetric, perfect and balanced:
$b(ax,y)=b(x,ay)$ for $a\in O/pO$.
\end{lemma}
\begin{proof}
Take $u$ in the trace dual of $O$. At $p\nmid m$ invertibility modulo
$p$ gives $p$-integrality of $u$. At $p\mid m$ put $s=1+v_p(L_d)$.
Suppose $v_{\mathfrak p_i}(u)\le-se_i$ and put $v=p^su$. Choose $y\in O$
so that $vy$ equals $1$ modulo $\mathfrak p_i^{se_i}$ and $0$ modulo
$\mathfrak p_j^{se_j}$ at every other $j$ above $p$. Indeed, approximate
$v^{-1}$ at $i$ to precision $se_i-v_{\mathfrak p_i}(v)$ and impose
divisibility of $y$ to order $\max(0,se_j-v_{\mathfrak p_j}(v))$ elsewhere
above $p$. Local residues lift since elements outside the prime are units
modulo its powers, and the conditions are coprime.

Thus $vy$ is integral over $p$, i.e.\ in $O\otimes\mathbb Z_{(p)}$
(denominators at other primes can be cleared by an integer prime to $p$).
Its trace modulo $p^s$ is $n_i$ by Lemma~\ref{fld:local}, yet
$p^s\operatorname{Tr}(uy)$ vanishes there. This is impossible since
$1\le n_i\le d$ implies $v_p(n_i)\le v_p(L_d)<s$. Consequently $qu\in O$.

The dual basis gives the columns of $Q^{-1}$, proving integrality of $Z$;
$|\det Z|\ge1$ gives the determinant bound.

For $p>d$ dividing $m$, all $e_i$ are units modulo $p$, so the trace
formula identifies $J_p$ with the product of the maximal ideals of the
residue factors. Since $v_p(q)=1$, $C_p$ is $p$-integral. We have
$QC_p=pI$, and if $x$ lifts a radical vector then $C_p(Qx/p)=x$.
This proves the image assertion. Changing either lift in $b$ has no
effect since the other argument is in the radical; balance and symmetry
follow by multiplication. Finally $b(x,C_p z)=x^t z\bmod p$ for all
$x\in J_p$ and all columns $z$, proving perfection.
\end{proof}

\subsection{The equations and their integral tangents}

We record an integral basis of $E$ by its multiplication table together
with the scaled inverse $Z$ of its trace matrix. Let $\mu_{ij}^l$ be the
entries of a variable bilinear multiplication and $M_i$ its left
multiplication matrices, $(M_i)_{lj}=\mu_{ij}^l$. Define
$Q(\mu)_{ij}=\operatorname{tr}(M_iM_j)$; at a field table this is the
trace matrix of products. The moving variables are $(\mu,Z)$. For each
fixed scale tuple, masks $w_{ij}^l\in\{0,1\}$ are fixed in advance and
enter as the linear equations $\mu_{ij}^l=0$, so that $q$ is the only
shared variable ($f=1$). The system is
\begin{equation}\label{fld:system}
M_iM_j=\sum_h\mu_{ij}^h M_h,\qquad Q(\mu)Z=qI,\qquad
\mu_{ij}^l=0\ \ (w_{ij}^l=1).
\end{equation}

The first equations express associativity. Before specialization of $q$
there are $N=d^3+d^2$ moving variables, $f=1$ shared variable and at most
$r=d^4+d^2+d^3$ scalar equations, of total degree at most three. Their
coefficient sums in absolute value are at most $2d$, $d^3+1$ and $1$,
respectively, by expanding the matrix products and traces. The next lemma
describes the integral tangent vectors to this system at a field table.

\begin{lemma}\label{fld:tangent}
At the multiplication table of an integral basis of $E$ with $R_E\mid m$
and $Z=qQ^{-1}$, each integral velocity $(V,\dot Z)$ annihilated by the
linearizations of the first two equations of \eqref{fld:system}, with
$q$ fixed, determines injectively an operator $A\in\operatorname{End}_{\mathbb Q}E$
with
\begin{equation}\label{fld:transport}
\begin{aligned}
V(x,y)&=xA(y)+yA(x)-A(xy),\\
\dot Z&=-AZ-ZA^t,\qquad D_d A\in\operatorname{Mat}_d(\mathbb Z).
\end{aligned}
\end{equation}
Matrices act on columns in the given basis.
\end{lemma}
\begin{proof}
\emph{Step 1.} We construct $A$. Let $u_i$ be the basis and $u_i^*$ its
trace dual. Under the splitting $E\otimes\mathbb C=\mathbb C^d$ by
embeddings, the inverse trace tensor $\sum_i u_i\otimes u_i^*$ is
$\sum_s e_s\otimes e_s$, where $e_s$ are the coordinate idempotents.
Indeed the trace pairing becomes the dot product without conjugation.

The splitting follows by choosing a rational linear combination
separating the embeddings (avoid finitely many proper subspaces), then
factoring its degree-$d$ polynomial into distinct linear factors. The
tensor therefore multiplies to $1$, and multiplication by $x$ on either
tensor factor has the same effect. Put $A(y)=\sum_i u_i V(u_i^*,y)$
and substitute $z=u_i^*$ into linearized associativity
\[
zV(x,y)-V(zx,y)+V(z,xy)-V(z,x)y=0,
\]
multiply by $u_i$ and sum. The tensor identities give the first formula
in \eqref{fld:transport}, and Lemma~\ref{fld:divided} shows that $qA$ is
integral.

\emph{Step 2.} We compute $\dot Z$. Over $\epsilon^2=0$ the variation is
the pullback of multiplication by $S=I+\epsilon A$, namely
$S^{-1}((Sx)(Sy))$. The varied left multiplication by $x$ is
$S^{-1}M_{Sx}S$, so taking traces of products gives $\dot Q=A^tQ+QA$.
Now $\dot QZ+Q\dot Z=0$ yields the stated $\dot Z$. Both velocities are
recovered from $A$, proving injectivity.

\emph{Step 3.} We show that $A$ has no pole at a prime $p>d$ dividing
$m$. Put $B_p=pA\bmod p$. Multiplying the first formula by $p$ shows that
$B_p$ is a derivation on $O/pO$. Since $Z=(q/p)C_p$ with $q/p$ a unit at
$p$, the second gives $B_pC_p+C_pB_p^t=0\bmod p$. Thus $B_p$ preserves
$J_p$ and is skew for the divided pairing: for $x\in J_p$,
\[
b(B_px,C_pz)+b(x,B_pC_pz)=(B_px)^t z-x^tB_p^t z=0.
\]

Derivations kill idempotents $e$ since $1-2e$ is a unit and annihilates
their derivative. Hence we can work on one factor $O/\mathfrak p_i^{e_i}$.

There the image of the $p^h$-power map for $p^h\ge e_i$ is a coefficient
field: the map kills the maximal ideal and induces an automorphism of the
residue field. Choose $h\ge1$ so the derivation kills this copy of $k_i$.
Successively lifting residues in powers of the uniformizer $t$ gives the
algebra $k_i[t]/(t^{e_i})$ (the dimensions agree). If $e_i>1$, for
$1\le j<e_i$ and $u\in k_i$ skewness and balance give
\[
0=b(B_pt,ut^j)+b(t,jut^{j-1}B_pt)=(j+1)b(B_pt,ut^j).
\]
Here $B_pt\in J_p$ and $j+1\le d<p$. Different factors are orthogonal
by balance with their idempotents. Perfection now gives $B_pt=0$;
if $e_i=1$ the factor is already the coefficient field. Thus $B_p=0$,
removing the possible pole.

\emph{Step 4.} At $p\le d$ the integrality of $qA$ bounds the
$p$-adic valuation of the denominator of $A$ by
$v_p(L_d)+v_p(m)\le v_p(L_d)+1=v_p(D_d)$ (since $m$ is squarefree), and
every prime in the denominator divides $q$. This proves
\eqref{fld:transport}.
\end{proof}

The inverse matrix equation $Q(\mu)Z=qI$ is used in Step~3. The
derivation condition alone allows $t\mapsto t$ in $k_i[t]/(t^{e_i})$ for
$2\le e_i<p$; the skewness calculation excludes it.

\subsection{Counting many bases in one box}

To apply Theorem~\ref{ec:main} we choose, for each field, many integral
bases whose tables lie in a common box, with few integral tangents at
each. The next lemma reduces a basis by successive minima and then
shears it. It produces nondecreasing powers of two $S_i\ge1$, which we
call a \emph{scale tuple}.

\begin{lemma}\label{fld:basis}
Suppose $d\ge2$, $R_E\mid m$ and $T\ge\max(m,H_d^3)$. There are
nondecreasing powers of two $S_i\ge1$ with $S_i\le qH_d$ for each $i$,
$\prod_i S_i\le T^{d+1}$, and at least
\[
M=\prod_{i<j} S_j/S_i
\]
distinct ordered integral bases of $O$ whose embedding matrices $U$
(embeddings in rows) satisfy
\begin{equation}\label{fld:rowcol}
\|U_{\cdot i}\|_2\le H_d S_i,\qquad
\|(U^{-1})_{i\cdot}\|_2\le H_d/S_i.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1.} We reduce a basis. Use all embeddings, with the Euclidean
norm on the real space in $\mathbb C^d$ defined by conjugate-pair
conditions. The Hermitian inner products on it are real. The lattice
covolume is $|\det U|$ by the Gram determinant, and
$|\det U|=\sqrt{|\det Q|}$ since $Q=U^t U$, with no conjugation in the
latter identity.

Choose a shortest nonzero vector, then a shortest nonzero vector in the
orthogonal projection modulo the vectors already chosen, lifting at each
step. Indeed, a shortest vector is primitive and extends to a basis by
integer Euclidean operations. The projections of the remaining basis
vectors then form a lattice basis of the projected lattice. Induction thus
produces a basis of the original lattice. Subtract integer multiples of
earlier vectors in reverse order from each lift to make its coefficients
along earlier Gram--Schmidt vectors at most $1/2$ in absolute value; each
subtraction leaves later coefficients unchanged.

Let $\lambda_i$ be the orthogonal lengths. Then $\lambda_1\ge1$ since a
nonzero integer of $E$ has nonzero integral norm. The projection of
vector $i+1$ at stage $i$ has squared length between $\lambda_i^2$ and
$\lambda_{i+1}^2+\lambda_i^2/4$, hence $\lambda_{i+1}\ge\sqrt3\lambda_i/2$.
Round $\max_{j\le i}\lambda_j$ up to a power of two $S_i$. Then
$S_i\le2^{d+1}\lambda_i$ by the ratio bound, and the original columns
have lengths at most $d S_i$. Since $L_d\le d!\le H_d^{1/2}$, we have
$q=L_dm\le H_d^{1/2}T\le T^{7/6}$, so
\[
\prod_i S_i\le2^{d(d+1)}|\det U|
\le2^{d(d+1)} q^{d/2}\le T^{d+1},
\]
using Lemma~\ref{fld:divided} and $2^{d(d+1)}\le H_d\le T^{1/3}$.

\emph{Step 2.} We shear the reduced basis. Independently add to each
original column $j$ a sum of original columns $i<j$ with integer
coefficients in $[0,S_j/S_i)$. These are $M$ distinct unimodular changes,
and each resulting column has length at most $d(d+1)S_j$. For the
resulting $U$ the cofactor formula bounds the norm of inverse row $i$ by
the product of the other column norms divided by $|\det U|$: the squared
cofactor norm is the Gram determinant of the remaining columns by
expansion in minors, at most the product of squared lengths by orthogonal
projection. Thus the row norm is at most $[d(d+1)]^{d-1}2^{d(d+1)}/S_i$,
proving \eqref{fld:rowcol}.

\emph{Step 3.} We bound each scale. Since $U Q^{-1}=(U^{-1})^t$, the
$i$-th row of $U^{-1}$ is the embedding vector of the trace-dual basis
element $u_i^*$. By Lemma~\ref{fld:divided}, $qu_i^*\in O\setminus\{0\}$,
so its house and hence its Euclidean norm are at least $1$. Thus
$1/q\le\|(U^{-1})_{i\cdot}\|_2\le H_d/S_i$, giving the individual scale
bound $S_i\le qH_d$.
\end{proof}

All bases with a given scale tuple fit in one box. Fix $d,m,T$ as in
Lemma~\ref{fld:basis} and a scale tuple from that lemma, use the single
shared variable $q=L_dm$, and define the masks
\[
b_{ij}^l=H_d^3S_iS_j/S_l,\qquad w_{ij}^l=\mathbf 1_{\{b_{ij}^l<1\}}.
\]
We use the zero-centered box with radii $\max(1,\lfloor b_{ij}^l\rfloor)$
for the table and $qH_d^2$ for every entry of $Z$.

\begin{lemma}\label{fld:batch}
Take any finite selection of distinct
records $(\mu,Z)$ arising from the bases of Lemma~\ref{fld:basis} with
the fixed scale tuple. These records are integral solutions of
\eqref{fld:system} in the box above. The number of integral velocities in
the same box annihilating the moving-variable Jacobian at each selected
record is at most $G_d' M$, including zero. Then
the number of selected records is at most $G_d' M\exp(Q^\#\Phi(T))$.
\end{lemma}
\begin{proof}
\emph{Step 1.} The records lie in the box. In embedding space
multiplication is coordinatewise with bilinear norm at most one. Applying
\eqref{fld:rowcol} to both input columns and an inverse row gives
$|\mu_{ij}^l|\le b_{ij}^l$. Entries with bound below one vanish by
integrality; these are precisely the imposed masks. Also
$Z=qU^{-1}(U^{-1})^t$ has entries at most $qH_d^2$ in absolute value,
integral by Lemma~\ref{fld:divided}. Associativity and the trace equation
hold by construction. Because $T\ge\max(m,H_d^3)$ and $q\le T^{7/6}$, the
individual scale bound $S_i\le qH_d$ gives
\[
b_{ij}^l\le H_d^3(qH_d)^2=H_d^5 q^2\le T^{5/3+7/3}=T^4,
\qquad qH_d^2\le T^{11/6}\le T^4,
\]
so all shared values, record coordinates and radii are at most
$T^{a_0}=T^4$.

\emph{Step 2.} We count velocities. For a velocity in the stated box, the
masks give $V_{ij}^l=0$ whenever $b_{ij}^l<1$, so $|V_{ij}^l|\le b_{ij}^l$
in all entries. For two unit vectors in complex embedding coordinates the
triangle inequality and \eqref{fld:rowcol} give
\[
\|V\|\le\sum_{i,j,l}(H_d/S_i)(H_d/S_j)b_{ij}^l H_d S_l=d^3H_d^6.
\]
In the split formula $A(y)=\sum_s e_sV(e_s,y)$ of Lemma~\ref{fld:tangent},
the $d$ summands have disjoint coordinate supports, so
$\|A(y)\|_2^2\le d\|V\|^2\|y\|_2^2$, and therefore
$\|A\|_2\le\sqrt d\|V\|\le d^{7/2}H_d^6$. Returning to the integral
basis by an inverse row and a column gives
$|A_{ij}|\le d^{7/2}H_d^8 S_j/S_i$. The denominator $D_d$ and injectivity
conclusions of Lemma~\ref{fld:tangent} now give at most
\[
\prod_{i,j}\big(1+2D_d d^{7/2}H_d^8 S_j/S_i\big)
\le G_d'\prod_{i,j}\max(1,S_j/S_i)=G_d' M
\]
velocities.

\emph{Step 3.} Apply the all-height bound \eqref{ec:allheight} of
Theorem~\ref{ec:main} at $T\ge H_d^3\ge2$ with
$(N,f,r,D,C,a)=(d^3+d^2,1,d^4+d^2+d^3,3,d^3+1,4)$, $\mu=1$ and
$B_0=G_d'M$. This gives the claimed record bound, also valid for the
empty selection.
\end{proof}

Summing over scale tuples gives the absolute support bound.

\begin{proposition}\label{fld:absolute}
For $d\ge2$ and every positive squarefree
$m$,
\[
U_d(m)\le A_d'\exp(C_d'\Phi(m))=U_d^*(m).
\]
Also $U_1(m)=1$.
\end{proposition}
\begin{proof}
\emph{Step 1: large moduli.} Consider first $m\ge H_d^3$ and take $T=m$.
Take any finite selection of the embedded fields, and choose one
representative per rational isomorphism class therein. Assign the scales
of Lemma~\ref{fld:basis} once per representative and take all $M$ bases
there constructed. A table determines the rational algebra by its
structure constants. For a single isomorphism class $E$ with
$a_E=|\operatorname{Aut}_{\mathbb Q}E|$, there are $d/a_E$ embedded
fields and at least $M/a_E$ distinct records among its $M$ bases, so the
automorphism order cancels exactly.

Hence for each scale tuple the selected field count is at most $d/M$
times the number of distinct records in that batch. By
Lemma~\ref{fld:batch} it is at most $d G_d' e^{Q^\#\Phi(m)}$, with $M$
cancelling before summation. There are at most
$1+(d+1)\log m/\log 2\le 2(d+2)\log m$ choices of each scale
$S_i\le qH_d\le m^{3/2}$.

Since $d\ge2$ implies $m\ge H_d^3\ge 2304^3>E_3(1)$, we have
$v=\log\log m>e$, so $v\log v\le v^2\le e^v=\log m$, hence
$\log\log m\le\Phi(m)$ and $(\log m)^d\le e^{d\Phi(m)}$. Summing over at
most $[2(d+2)\log m]^d$ scale tuples gives
\[
U_d(m)\le dG_d'[2(d+2)]^d\exp\bigl((Q^\#+d)\Phi(m)\bigr)\le U_d^*(m).
\]

\emph{Step 2: small moduli.} Now suppose $m<H_d^3$ and apply
Lemma~\ref{fld:basis} at $T=H_d^3$. Every isomorphism class has at least
one integral basis whose multiplication table and $Z$-entries lie in
$[-T^4,T^4]=[-H_d^{12},H_d^{12}]$. There are at most $(3H_d^{12})^N$
such integral tuples and at most $d$ embedded fields per isomorphism
class, giving
\[
U_d(m)\le d(3H_d^{12})^N\le A_d'\le U_d^*(m).
\]
The bound is uniform over finite selections, so $U_d(m)$ is finite.
Finally $U_1(m)=1$ since the only field of degree one is $\mathbb Q$.
\end{proof}

\begin{remark}\label{fld:constants-size}
Since $R=O(d^3)$, $K_0=O(d^6)$ and $c=O(d^3\log d)$, we obtain
\[
C_d'=O(d^{12}\log d),\qquad \log A_d'=O(d^5+d^4\log d),
\]
using $\log H_d=O(d^2+d\log d)$. In particular, $A_d'$ is at most
exponential in a polynomial in $d$. Table~\ref{fld:const-table} lists
approximate values of the exponent $C_d'$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rr@{}}
\toprule
Absolute degree $d$ & Exponent $C_d'$ \\
\midrule
$2$ & $3.55\times 10^{25}$ \\
$3$ & $1.95\times 10^{27}$ \\
$7$ & $2.43\times 10^{31}$ \\
$10$ & $1.55\times 10^{33}$ \\
\bottomrule
\end{tabular}
\caption{Approximate values of the exponent $C_d'$ in Theorem~\ref{fld:main}.}\label{fld:const-table}
\end{table}
\end{remark}

\subsection{Relative discriminants, inertia and cyclic quotients}

The relative assertions of Theorem~\ref{fld:main} reduce to the absolute
count through the tower formula for discriminants, and the Malle bound
through a lower bound for the discriminant exponent at a ramified prime.

\begin{lemma}\label{fld:transfer}
For $[L:K]=n$ one has
\begin{equation}\label{fld:tower}
\Delta_L=\Delta_K^n D(L/K),\qquad
R_L=\operatorname{lcm}(R_K,\operatorname{rad} D(L/K)).
\end{equation}
Let $n\ge2$, let $\mathfrak p$ be a finite prime of $K$ ramified in $L$,
let $I$ be the inertia group at a prime above $\mathfrak p$ in the
normal closure, and let $\Omega$ be the set of $K$-embeddings of $L$.
Then
\begin{equation}\label{fld:inertia}
v_{\mathfrak p}(\mathfrak d_{L/K})\ge n-\#(I\backslash\Omega)
\ge a(G_L).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1: the tower formula.} For the tower
$\mathbb Q\subset K\subset L$ the transitivity of discriminants
\cite[Ch.~III, Cor.~(2.10)]{neukirch-1999} gives
\[
\mathfrak d_{L/\mathbb Q}=\mathfrak d_{K/\mathbb Q}^{\,n}\,
\mathrm N_{K/\mathbb Q}(\mathfrak d_{L/K}).
\]
The ideal $\mathrm N_{K/\mathbb Q}(\mathfrak d_{L/K})$ is generated by
$D(L/K)$, and taking positive generators gives the first equality in
\eqref{fld:tower}. The second follows by taking supports.

\emph{Step 2: inertia.} Write $M'$ for the normal closure. Its Galois
group acts transitively on the primes above $\mathfrak p$
\cite[Ch.~I, Prop.~(9.1)]{neukirch-1999}, so they share one ramification
index $e$. Some of them lie over a ramified prime of $L$, and
ramification indices multiply in towers, so $e>1$. The residue fields are
finite, hence the inertia group $I$ has order $e$
\cite[Ch.~I, Prop.~(9.6)]{neukirch-1999}.
The group $\operatorname{Gal}(M'/K)$ acts on $\Omega$ transitively, by
extension of embeddings, and faithfully, because the conjugates of $L$
generate $M'$.

\emph{Step 3: the discriminant exponent.} For a relative basis at
$\mathfrak p$, which exists by \cite[Ch.~I, Prop.~(2.10)]{neukirch-1999},
the embedding matrix has integral entries at the given prime of $M'$. Rows in each inertia orbit coincide after reduction, by
the definition of inertia. The transpose times the matrix is the trace
matrix, so its reduced rank is at most the orbit count; extension of
residue fields does not change rank. A matrix of reduced rank $s$ over a
discrete valuation ring has determinant valuation at least $n-s$: lift
invertible row operations making $n-s$ rows zero modulo the prime, then
factor a uniformizer from each such row. Finally the cycles of any
nonidentity element of $I$ refine the inertia orbits, proving
\eqref{fld:inertia}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fld:main}, parts \textup{(i)--(iii)}]
If every finite prime ramified in $L/K$ divides $\mathfrak m$, then
$\operatorname{rad}D(L/K)\mid\operatorname{rad}(\mathrm N\mathfrak m)$.
In the norm fiber its value is exactly $\operatorname{rad}D$. In each
case \eqref{fld:tower} puts all fields inside a single absolute support
count in degree $d$, bounded by Proposition~\ref{fld:absolute}. For the
separated bounds use $\operatorname{lcm}(R_K,m)\le R_K m$,
\eqref{fld:phi} and
$\operatorname{rad}(\mathrm N\mathfrak m)\le\mathrm N\operatorname{rad}\mathfrak m$.

For $L\in\mathcal F_{K,n,a}(X)$, each rational prime dividing $D(L/K)$
has a ramified base prime above it, by Lemma~\ref{fld:local}. Its norm
exponent is at least $a$ by \eqref{fld:inertia} and the positive residue
degree weights. Hence for $m=\operatorname{rad}D(L/K)$,
$m^a\mid D(L/K)$ and $m\le Y$. Group by this exact radical, including
$m=1$, and use the support bound $W_{K,n}(m)$ once per group.

Each summand is at most $U_d^*(R_KY)$ because the envelope $U_d^*$ is
nondecreasing. There are at most $\lfloor Y\rfloor$ summands, and
\eqref{fld:phi} gives the final inequality. For an absolute cutoff
$\Delta_L\le X_0$, substitute $X=X_0/\Delta_K^n$ by \eqref{fld:tower},
using the empty range if $X<1$.
\end{proof}

For the torsion bound we pass from $\ell$-torsion classes to cyclic
unramified extensions through class field theory.

\begin{proof}[Proof of Theorem~\ref{fld:main}, part \textup{(iv)}]
\emph{Step 1: the Hilbert class field.} For any number field $F$, take
the unit modulus with empty real part and the trivial subgroup of its ray
class group. There are no sign conditions on principal generators, so the
group is the ordinary $\operatorname{Cl}(F)$. The corresponding ordinary
Hilbert class field $H_F/F$ is abelian, unramified at every finite prime,
and splits every real place of $F$ completely (for existence see
\cite[Ch.~III, \S\S15--22, Satz~23]{takagi-1920}; for Artin reciprocity
$\operatorname{Cl}(F)\simeq\operatorname{Gal}(H_F/F)$ see
\cite[pp.~356--361]{artin-1927} and \cite[Ch.~VI]{neukirch-1999}).
We work with $H_F$ inside our fixed algebraic closure. The counts
$U_{br}$ impose no condition at infinity and so include subfields of $H_F$.

\emph{Step 2: cyclic quotients.} Let $V_r$ count cyclic degree-$r$
subextensions of $H_F/F$, with $V_1=1$. The group
$\operatorname{Cl}(F)$ is finite \cite[Ch.~I, Thm.~(6.3)]{neukirch-1999}
and therefore, by \cite[Thm.~1.54]{milne-gt}, a direct sum of cyclic groups.

A summand of order $u$ has $\gcd(u,\ell)$ elements
killed by $\ell$ and the same number of homomorphisms to
$\mathbb Z/\ell\mathbb Z$, by choosing the image of a generator.
Equivalently, by Pontryagin duality
$\operatorname{Cl}(F)\simeq\operatorname{Hom}(\operatorname{Cl}(F),\mathbb Q/\mathbb Z)$,
for every $r\ge1$ the exact-order count satisfies
\[
\#\{x\in\operatorname{Cl}(F):\operatorname{ord}(x)=r\}=\varphi(r)V_r.
\]
Indeed a character of exact order $r$ is determined by its kernel (which
corresponds by Galois theory to a cyclic degree-$r$ subextension of
$H_F/F$) together with one of the $\varphi(r)$ embeddings of its quotient
into $\mathbb Q/\mathbb Z$. Summing over divisors $r\mid\ell$ (or
equivalently grouping homomorphisms into $\mathbb Z/\ell\mathbb Z$ by
kernel) gives
\begin{equation}\label{fld:quotients}
h_\ell(F)=\#\operatorname{Hom}(\operatorname{Cl}(F),\mathbb Z/\ell\mathbb Z)
=\sum_{r\mid\ell}\varphi(r)V_r.
\end{equation}
For instance $h_4=1+V_2+2V_4$.

\emph{Step 3: the bound.} Each subfield $H$ counted by $V_r$ is
unramified at finite primes over $F$, so \eqref{fld:tower} gives
$[H:\mathbb Q]=br$, $\Delta_H=\Delta_F^r$ and $R_H=R_F$. These are
distinct embedded fields, so Proposition~\ref{fld:absolute} gives, for
every $r>1$,
\[
V_r\le U_{br}(R_F)\le U_{br}^*(R_F).
\]
Summing gives \eqref{fld:torsion}
by the definitions and monotonicity. For $F/K$ of relative degree $n$,
apply this with $[F:\mathbb Q]=[K:\mathbb Q]n$ and
$R_F=\operatorname{lcm}(R_K,\operatorname{rad}D(F/K))$.
\end{proof}

\subsection{Effective powers, moments and lower bounds}

The loss $e^{C\Phi(x)}$ is smaller than every power of $x$, with an
explicit threshold. For $C\ge0$ and $\delta>0$ put
$Z(C,\delta)=E_3(\max\{1,C/\delta\})$.

\begin{corollary}\label{fld:consequences}
Keep the notation and ranges of
Theorem~\ref{fld:main}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item In \eqref{fld:support}, \eqref{fld:fiber} and \eqref{fld:torsion},
any separated factor $e^{C\Phi(x)}$ may be replaced by
$e^{C\Phi(Z(C,\delta))}x^\delta$, and by $x^\delta$ for
$x\ge Z(C,\delta)$; the prefactors $B$ and $P_{b,\ell}$ remain.
\item For $\varepsilon>0$ put $Z_0=Z(C_d',a\varepsilon)$. Then
$\#\mathcal F_{K,n,a}(X)\le B e^{C_d'\Phi(Z_0)}X^{1/a+\varepsilon}$ for
$X\ge1$, and the factor $e^{C_d'\Phi(Z_0)}$ may be dropped
for $X\ge Z_0^a$.
\end{enumerate}
\end{corollary}
\begin{proof}
Above the threshold $C/\log\log\log x\le\delta$; below it use monotonicity
and $x^\delta\ge1$. For Malle apply this at $Y=X^{1/a}$ with
$\delta=a\varepsilon$. For bounded degrees and orders one may take finite
maxima of the constants, retaining $R_K$ when the base varies.
\end{proof}

The same bounds control moments of torsion over families of fields, and
torsion of composite order through prime orders.

\begin{corollary}\label{fld:moments}
Keep the notation and ranges of
Theorem~\ref{fld:main}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item For all real $X\ge1$, real $t>0$ and integers $\ell\ge1$,
\begin{align*}
\sum_{L\in\mathcal F_{K,n,a}(X)} h_\ell(L)^t
&\le\lfloor Y\rfloor U_d^*(R_KY)\mathcal T_{d,\ell}(R_KY)^t,\\
\sum_{\substack{[F:\mathbb Q]=2\\\Delta_F\le X}} h_\ell(F)^t
&\le 2\lfloor X\rfloor\mathcal T_{2,\ell}(X)^t.
\end{align*}
\item For every number field $F$, with $b=[F:\mathbb Q]$,
\[
h_\ell(F)\le\prod_{p^e\parallel\ell}
\big(1+(p-1)U_{bp}^*(R_F)\big)^e.
\]
\end{enumerate}
\end{corollary}
\begin{proof}
By \eqref{fld:tower} and $m\le Y$ in the proof of \eqref{fld:malle}, all
fields in that sum satisfy $R_L\le R_KY$, so the first moment inequality
follows by multiplication. In a quadratic field the determinant of the
embedding matrix of an integral basis is nonzero and changes sign under
conjugation, so generates that field; its square is the signed
discriminant. There are at most two fields per absolute discriminant.
Since $R_F\le\Delta_F\le X$, applying \eqref{fld:torsion} to at most
$2\lfloor X\rfloor$ fields gives the bound for both signs together.

Finally, on each cyclic summand of order $u$,
$\gcd(u,\ell)=\prod_{p^e\parallel\ell}\gcd(u,p^e)$ and
$\gcd(u,p^e)\le\gcd(u,p)^e$. Multiply and apply \eqref{fld:torsion} at
each prime order.
\end{proof}

The next proposition proves the double-logarithmic bound for quadratic
fields and shows that this scale is attained in three problems. Let $m_t$ be the product of the first $t$
odd primes, $F_t=\mathbb Q(\sqrt{-m_t})$ and $D_t=\Delta_{F_t}^2$, and
put $V(D)=\#\{E:[E:\mathbb Q]=4,\ \Delta_E=D\}$.

\begin{proposition}\label{fld:benchmarks}
For positive squarefree $m$,
\[
U_2(m)\le 2\exp(2\log(2)\Phi_2(m)).
\]
For $t\ge64$ and every even positive $\ell$,
\[
U_2(2m_t)=2^{t+2}-1,\qquad V(D_t)\ge2^{t-1}-1,\qquad
h_\ell(F_t)\ge2^{t-1}.
\]
Divide the logarithms of the three counts by $\Phi_2(2m_t)$,
$\Phi_2(D_t)$ and $\Phi_2(\Delta_{F_t})$, respectively. The resulting
limit inferiors are at least $\log 2$, $(\log 2)/2$ and $\log 2$.
\end{proposition}
\begin{proof}
\emph{Step 1: quadratic fields.} Each quadratic field is
$\mathbb Q(\sqrt s)$ for a unique signed squarefree integer $s\ne1$: take
the square class of the signed discriminant; equal fields require the two
square roots to be rational multiples by taking trace-zero parts. For
$x+y\sqrt s$ with $x,y\in\mathbb Q$, integrality is equivalent to
integral trace and norm. Thus $2x$ and $s(2y)^2$ are integral, hence so
is $2y$ by squarefreeness. The congruence $(2x)^2\equiv s(2y)^2\pmod4$
gives a basis $1,(1+\sqrt s)/2$ if $s\equiv1\pmod4$, and $1,\sqrt s$
otherwise. The discriminants are $s$ and $4s$, respectively. Consequently
$U_2(m)\le2^{1+\omega(m)}$ with $\omega$ the number of distinct prime
factors, and for $2m_t$ all signed divisors except $1$ work, giving the
equality.

\emph{Step 2: the support bound.} Set $w=\log m$ and $r=\omega(m)$. If
$w\le e$, then $r\le w/\log 2\le2\Phi_2(m)$. For $w\ge e$ and
$r\le e\sqrt w$ use $\log w/\sqrt w\le2/e$ (the maximum is at $e^2$) to
get $r\le2w/\log w$. Otherwise the distinct primes give
$w\ge\log(r!)\ge r\log r-r+1>r(\log w)/2$ by integration. This proves
the support upper bound.

\emph{Step 3: the class group of $F_t$.} Write $m=m_t$. For $p\mid m$ the
ideal $\mathfrak p_p=(p,\sqrt{-m})$ in $F_t$ squares to $(p)$: its square
is contained in $(p)$ and contains $p^2,m$ of gcd $p$. Thus its norm is
$p$, and by unique factorization the product of all these ideals is
$(\sqrt{-m})$ since the squares agree. If a proper nonempty subproduct
were principal, so would its complement be. Choose the smaller norm
$1<u\le\sqrt m$. A generator would give $u=(x^2+my^2)/4$ with integers
$x,y$ by the bases just computed. If $y\ne0$ this is at least
$m/4>\sqrt m$; if $y=0$ the generator is a rational integer, impossible
since $u>1$ is squarefree.

Thus the only nonzero relation over $\mathbb F_2$ is the full product.
This gives $2^{t-1}$ classes killed by two, hence by every even $\ell$.
By \eqref{fld:quotients} at $\ell=2$ there are at least $2^{t-1}-1$
distinct quadratic subextensions of the Hilbert class field over $F_t$.
They are unramified at finite primes, and \eqref{fld:tower} places them
all in the stated quartic fiber. This also rules out a bound depending
only on the two degrees in \eqref{fld:support} at the unit ideal.

\emph{Step 4: the scale.} Take $N'=\lceil4t\log t\rceil$. The largest
term of the binomial expansion gives
$\binom{2N'}{N'}\ge4^{N'}/(2N'+1)\ge2^{N'}$ for $N'\ge3$. Its
$p$-valuation is $\sum_{j\ge1}(\lfloor2N'/p^j\rfloor-2\lfloor N'/p^j\rfloor)$
by counting multiples, with each summand zero or one. Each prime thus
contributes at most $2N'$, so the number of primes at most $2N'$ is at
least $N'\log 2/\log(2N')>t+1$ for $t\ge64$. Indeed $2N'\le t^2$
since $t-8\log t-2/t$ is positive and increasing there.

Hence $\log(t!)\le\log m_t\le t\log(2N')$, giving $\log m_t\sim t\log t$
by the integral bound for the factorial. Now $m_t\le\Delta_{F_t}\le4m_t$
gives $\Phi_2(2m_t)\sim\Phi_2(\Delta_{F_t})\sim t$ and
$\Phi_2(D_t)\sim2t$. Taking logarithms proves the assertions.
\end{proof}

\subsection{Direct relative counting over a number field}\label{fld:relative}

The absolute envelope $U_{bn}^*(\operatorname{lcm}(R_K,m))$ in
Theorem~\ref{fld:main} has large-height exponent $O((bn)^{12}\log(bn))$.
Applying the vanishing-chain theorem
\cite[\texttt{WittVanishing.\allowbreak Atlas.\allowbreak exists\_vanishingChain} and
\texttt{inVanishingRange\_top}]{lsernau-abc-lean} directly over the base field $K$, as in Remark~\ref{fld:hypWK} below, reduces the base-degree dependence of the exponent from $b^{12}$ to $b^4$
and removes $R_K$ from the argument of $\Phi$. The count works with a free
$\mathcal O_K$-submodule of $\mathcal O_L$ of bounded index in place of
$\mathcal O_L$ itself.

We first state the counter over $K$. Let $b=[K:\mathbb Q]$ and
$\Delta=|\Delta_K|$. Fix an integral basis of $\mathcal O_K$ and an
integer $\mathsf E\ge2$ bounding the maximum absolute row sums of its embedding
matrix and inverse over all embeddings of $K$. Write
$|x|_{\rm h}=\max_\sigma|\sigma x|$ for the house norm and, for radii
$1\le B_i\le T^a$, the box norm
\[
\|x\|_{\mathcal B}=\max_{i,\sigma}|\sigma x_i|/B_i.
\]
For integers $N\ge1$, $f,r\ge0$, $D,C,a\ge1$, set
\begin{equation}\label{fld:Kparams}
\begin{aligned}
R&=1000(N+f+b+1)(a+D+2)+\left\lceil\frac{\log(2+2NrC)}{\log 2}\right\rceil,\\
C_0&=2R^2,\quad K_0=128R^2,\quad J=\lceil 256R(10+\log R)\rceil,\quad c=24J,\\
L_K&=\bigl[100R(1+\log(2\Delta \mathsf E))\bigr]^2.
\end{aligned}
\end{equation}

Let $F$ be a list of at most $r$ polynomials over $\mathbb Z$ in $N$
moving and $f$ shared variables, of total degree at most $D$ and
coefficient $\ell^1$-norm at most $C$. Fix $y\in\mathcal O_K^f$ with
$|y_j|_{\rm h}\le T^a$ and radii $1\le B_i\le T^a$. Let a finite multiset
of records give tuples $x\in\mathcal O_K^N$ with $F(x,y)=0$,
$|x_i|_{\rm h}\le B_i$ and multiplicity at most $\mu$. Suppose that at
every selected tuple at most $B_0$ velocities $u\in\mathcal O_K^N$
satisfy $D_XF(x,y)u=0$ and $\|u\|_{\mathcal B}\le1$.

\begin{remark}\label{fld:hypWK}
The vanishing-chain theorem is stated and proved for every number field
$F$, for atlases over $\mathcal O_F$ and a subring of $\mathcal O_F$ with
a modulus
\cite[\texttt{WittVanishing.\allowbreak Atlas.\allowbreak exists\_\allowbreak vanishingChain}]{lsernau-abc-lean}.
We apply it
with $F=K$ and the full ring of integers $\mathcal O_K$. Its range of
parameters is then given by the range lemma
\cite[\texttt{WittVanishing.\allowbreak inVanishingRange\_top}]{lsernau-abc-lean}
as two lower bounds for the height parameter. For $K=\mathbb Q$ it gives
Theorem~\ref{wt:thmW}.
\end{remark}

\begin{theorem}\label{fld:Kcounter}
In the setting above, for every $T\ge e^{L_K}$,
\begin{equation}\label{fld:Kbound}
\#\{\text{records}\}\le\mu B_0
\exp\!\bigl(bN(a+3)c(10K_0+1)\Phi(T)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Compress $F$ to $r'\le N$ equations $M_1F$ with an integer matrix $M_1$
as in Section~\ref{ec:section} (the multivariate polynomial zero bound on
$\{0,\ldots,2N\}^{Nr}$ holds over $K$ verbatim), retaining at least half
the distinct tuples. Let $T\ge E_3(c(10K_0+1))$ first; below this
threshold, packing algebraic integers in the house box yields
$\#\{\text{records}\}\le\mu(3T^a)^{bN}\le\mu B_0 T^{bN(a+2)}$, which
already gives \eqref{fld:Kbound}. Put $T'=\lceil T\rceil$, $L=\log T'$,
$k=\lfloor\log\log\log T/c\rfloor\ge 10K_0$, $U=(T')^{K_0/k}$, $m=2^{Jk}$,
$M=m^2$, $B_*=\max_i B_i$ and $m_i=\lceil B_*/B_i\rceil$.

\emph{Step 1: a common $\mathcal O_K$-measurement.}
For an $\mathcal O_K$-submodule $\Lambda$ of the velocity space, packing
in its real span gives $N_\Lambda(U)\le(3U)^{bN}B_0$. For $0\ne u\in\Lambda$
with $\|u\|_{\mathcal B}\le U$, set $t_v(u)=\max_i|u_i|_v/B_i$ at each
archimedean place $v$ of local degree $b_v\in\{1,2\}$. The norm of a
nonzero algebraic integer gives $t_v(u)\ge (T')^{-b(a+1)}$. Partitioning
each $t_v$ into dyadic shells $s_v/2<t_v\le s_v$ yields at most $J_1^b$
patterns, where $J_1=4b(a+2)L$.

For a fixed pattern and represented $K$-line with representative $u$, the
lattice-box principle gives at least
$(2^{b+1}\sqrt\Delta)^{-1}\prod_v(U/s_v)^{b_v}$ nonzero multiples
$\alpha u$ ($\alpha\in\mathcal O_K$, $|\alpha|_v\le U/s_v$) in the
enlarged box (when the product is small, the trivial lower bound $1$
suffices). Hence at most
$2^{b+1}\sqrt\Delta\,B_0(3U)^{bN}\prod_v(s_v/U)^{b_v}$ lines occur in
the pattern.

Choose $v_i\in\mathcal O_K$ with uniform integral-basis coordinates in
$\{1,\ldots,A\}$ and set $\ell(x)=\sum_i m_i v_i x_i$. Failure on a line
in the pattern forces $|\ell(u)|_v\le 2B_*U$ for all $v\mid\infty$.
Surrounding each coefficient tuple by a fundamental parallelepiped of the
embedding lattice and integrating along a maximizing coordinate at each
$v\mid\infty$ gives failure probability at most
$[100(N+1)\mathsf E]^{b(N+1)}A^{-b}\prod_v(U/s_v)^{b_v}$. The archimedean factors
$\prod_v(s_v/U)^{b_v}$ cancel in the union bound, so one common row works
on at least half the tuples with $A\le P_K J_1 U^N (B_0')^{1/b}$, where
$P_K=[100(N+1)\mathsf E]^{2(N+1)}(2\Delta)$ and $B_0'=\min(B_0,(3T'^a)^{bN})$.

Binning $\ell(x)$ in integral-basis cubes of integer side
$w=\max(1,\lfloor B_*/\mathsf E\rfloor)$ yields at most
$(10N\mathsf E^3P_KJ_1)^b B_0 U^{bN}$ rigid slices, with bin differences of
house at most $B_*$. For $L\ge L_K$, $\log(10N\mathsf E^3P_KJ_1)\le 2\sqrt L$,
which is absorbed into the final exponent.

\emph{Step 2: a $K$-linear frame.}
We use the simple-gap construction $A_{vj}-S_v(x_{vj}-x_{*,v})=0$ of
Step~3. In the modular lattice
$\mathcal D=\{(v,w)\in\mathcal O_K^d:v-Jw\in (T')^{C_0}\mathcal O_K^{b_F}\}$
of index $(T')^{bC_0b_F}$, let $e^{t_j}$ be the successive $K$-minima in
the rounded house norm. Since $b(j-1)+1$ real-independent vectors span a
$K$-space of dimension at least $j$, Minkowski's second theorem
\cite[Theorem~1.3]{henk-2002} yields the bound
\[
\sum_{j=1}^d t_j\le C_0b_FL-\sum_i r_i\log q
+d\Bigl(\log 2+\frac{\log\Delta}{2b}\Bigr).
\]
Any nonzero element of $(T')^{C_0}\mathcal O_K$ has house at least
$(T')^{C_0}$, giving congruence rigidity as in Lemma~\ref{ec:frame}.
Injectivity of projection onto shared coordinates for combinations
$\sum_{j\le k}\alpha_j\mathsf Y_j$ with $|\alpha_j|_{\rm h}\le Ve^{-t_j}/(4k)$
($V=(T')^{K_0/(3k)}$) yields $\sum_{j\le k}t_j\ge K_0L/4$.

\emph{Step 3: simultaneous gaps at all archimedean places.}
If a rigid slice has more than $(T')^{(N+1)/k}$ distinct tuples, one
coordinate has more than $(T')^{1/k}$ distinct values in $\mathcal O_K$.

For each archimedean place $v$ independently, iteratively cover the
embedded points in $K_v$ by at most $256$ squares of quarter diameter,
retaining a largest piece, to extract an anchor $x_{*,v}$ and $k$
preliminary gap logarithms $\ell_{vj}\in[-b(a+1)L,b(a+1)L]$ satisfying
$|u\cdot\ell_v|\ge\eta L$ for $0<\|u\|_1\le 2\kappa$, where
$\eta=(20bk\kappa)^{-10k}$ and $\kappa=(k(m+1)D_0+2)^{k(m+1)+2}$.

Write $\overline\ell_v=k^{-1}\sum_j\ell_{vj}$ and choose a single real
$t\in[(3b(a+1)+1)L,(3b(a+1)+2)L]$ such that
$|u\cdot(\ell_v-\overline\ell_v\mathbf 1+t\mathbf 1)|\ge\eta L$ for all
$v\mid\infty$ and eligible $u$ with $\sum u_j\ne0$ (the total excluded
measure is at most $2b(4\kappa+1)^k\eta L<L$). Set
$S_v=\lceil\exp(t-\overline\ell_v)\rceil\in\mathbb Z$ and append, for
group $v$, the active equations $A_{vj}-S_v(x_{vj}-x_{*,v})=0$. Then
$\tau_{vj}:=\log|A_{vj}|_v>0$ satisfies $|u\cdot\tau_v|\ge\eta L/2$ and
$kt\le\sum_j\tau_{vj}\le kt+ke^{-L}$ at every $v\mid\infty$.

\emph{Step 4: the vanishing chain.}
Form one first-family atlas per place $v$ (padded to common chain length
$s_0=(d-k)M+1$), and one final family containing a finite chart of
multiplier $1$ and one chart per $v\mid\infty$ with multiplier
$\prod_j A_{vj}$ (placing each group in disjoint zero-padded slots with
weights $\tau_{vj}$ and common bound $\gamma_*=kt-\beta$,
$\beta=\eta L/(32\kappa)$). Since the normalized place weights sum to
one, the mean multiplier surplus is at least $\beta$. The total atlas
width is at most $30b^2(d+1)^2\le m\le A=m^4$.

In the range lemma \cite[\texttt{inVanishingRange\_top}]{lsernau-abc-lean},
the extra number-field terms are $\ell_K^{2^{21}n}$ ($\ell_K=1+\log b$)
and $\phi_K=8\ell_K+(\log\Delta)/b\le 2\sqrt L$ (by $L\ge L_K$), so
$\log L\ge m^{24}$ satisfies both range inequalities. Invoking the vanishing-chain theorem over $K$
\cite[\texttt{exists\_vanishingChain}]{lsernau-abc-lean} once
for all families yields a common chain on which the algebraic auxiliary,
extrapolation and Theorem~\ref{wt:E} elimination produce an eliminant
$E_v$ for each group $v$. The separated-gap transfer clears $G=1$ at
stage $s_0<s$, contradicting $\pi(1)=1$.

Thus every rigid slice has at most $(T')^{(N+1)/k}$ tuples. Multiplying
by the slice count and absorbing the prefactor into
$bN(a+3)c(10K_0+1)\Phi(T)$ yields \eqref{fld:Kbound}.
\end{proof}

We now apply Theorem~\ref{fld:Kcounter} to relative degree-$n$ extensions
$L/K$. Put $N=n^3+n^2$, $f=1$, $r=n^4+n^2+n^3$, $D=3$, $C_{\rm norm}=n^3+1$
and $a=4$, compute $R,K_0,J,c,L_K$ from \eqref{fld:Kparams}, and
define the constants
\[
\begin{aligned}
J_0&=(2n)^{bn}\Delta^n,\qquad H=(8n^2)^{bn}\Delta^n,\\
G&=\bigl(1+2J_0^5(n!)^2\Delta n^4 H^8\bigr)^{bn^2},\qquad
T_b=\max\bigl\{e^{L_K},(2HJ_0n!)^{10}\bigr\},\\
C_{K,n}'&=7b(n^3+n^2)c(10K_0+1)+n,\\
A_{K,n}'&=\max\Bigl\{nJ_0(3T_b^4)^{b(n^3+n^2)},\;
nJ_0 \mathsf E^{b\binom n2}5^n G\Bigr\}.
\end{aligned}
\]

\begin{theorem}\label{fld:rel_main}
Let $K$ be a number field of degree $b$, and let $n\ge2$ be an integer. Then for every positive squarefree integer
$m$,
\begin{equation}\label{fld:rel-bound}
\#\{L/K:[L:K]=n,\ \operatorname{rad}D(L/K)\mid m\}
\le A_{K,n}'\exp\bigl(C_{K,n}'\Phi(m)\bigr).
\end{equation}
Consequently, the first inequalities in \eqref{fld:support} and
\eqref{fld:fiber} hold with $W_{K,n}(\cdot)$ replaced by
$A_{K,n}'e^{C_{K,n}'\Phi(\cdot)}$, and
$\#\mathcal F_{K,n,a}(X)\le\lfloor X^{1/a}\rfloor A_{K,n}'
e^{C_{K,n}'\Phi(X^{1/a})}$.
\end{theorem}

\begin{proof}
\emph{Step 1: a free submodule of bounded index.} Put $q=n!m$. The local
proof of Lemma~\ref{fld:divided} works over $\mathcal O_K$ and gives
$q\mathfrak D_{L/K}^{-1}\subseteq\mathcal O_L$, hence $D(L/K)\le q^{bn}$.
Choose $K$-independent elements $y_1,\ldots,y_n\in\mathcal O_L$ attaining
the successive $K$-minima in the embedding house norm, and round them up
to nondecreasing powers of two $S_1\le\cdots\le S_n$. Grouping the $bn$
real minima into $n$ blocks of size $b$ gives
$\prod_i S_i^b\le 4^{bn}\sqrt{\Delta_L}$. Set
$L_0=\sum_{i=1}^n\mathcal O_K y_i$ and $j=[\mathcal O_L:L_0]$. Comparing
the covolume $\Delta^{n/2}2^{-r_2(L)}\prod_\sigma|\det U_\sigma|$ of
$L_0$ with that of $\mathcal O_L$ and applying Hadamard's inequality to
each $n\times n$ embedding block $U_\sigma$ gives
$j\le(2\sqrt n)^{bn}\Delta^{n/2}\le J_0$, whence $j\mathcal O_L\subseteq L_0$.

\emph{Step 2: bases and the system.} Make independent upper-triangular
changes on $y_1,\ldots,y_n$ with coefficients in $\mathcal O_K$ of house
at most $S_{j'}/S_i$ ($i<j'$), giving at least $\mathsf E^{-b\binom n2}\mathcal M$
bases of $L_0$, where $\mathcal M=\prod_{i<j'}(S_{j'}/S_i)^b$. By the
cofactor bound and
$\prod_\sigma|\det U_\sigma|=j\sqrt{\Delta_L}/\Delta^{n/2}$, every
resulting block satisfies $\|(U_\sigma)_{\cdot i}\|_2\le H S_i$ and
$\|(U_\sigma^{-1})_{i\cdot}\|_2\le H/S_i$.

Write $\mu$ for the multiplication table of $L_0$. Since
$j\mathcal O_L\subseteq L_0$, $C=j\mu$ has entries in $\mathcal O_K$, and
$j y_i^*\in\mathfrak D_{L/K}^{-1}$ implies $qj^2 y_i^*\in L_0$, so
$Z=j^2q Q(\mu)^{-1}$ also has entries in $\mathcal O_K$. Since
$Q(C)=j^2 Q(\mu)$, the pair $(C,Z)$ satisfies the integral system
\[
M_i(C)M_j(C)=\sum_h C_{ij}^h M_h(C),\qquad Q(C)Z=j^4q I,
\]
with the masks fixed as before and the single shared variable $j^4q\in\mathbb Z$.

\emph{Step 3: tangents.} For an integral velocity $(V_C,\dot Z)$, set
$V=V_C/j$. The separability-tensor construction of
Lemma~\ref{fld:tangent} gives $V(x,y)=xA(y)+yA(x)-A(xy)$ and
$\dot Z=-AZ-ZA^t$ with $j^4q A\in\operatorname{Mat}_n(\mathcal O_K)$. At
any prime over $p>n$ with $p\nmid j\Delta$, the divided-pairing skew
derivation argument removes the $p$-denominator, so
$D_j A\in\operatorname{Mat}_n(\mathcal O_K)$ with $D_j=j^5(n!)^2\Delta$.

\emph{Step 4: the count.} The dual-column bound gives $S_i\le Hjq$. For
$m\ge T_b$ take $T=m$: all coordinates, table radii $jH^3 S_iS_j/S_l$,
$Z$-radii $j^2qH^2$ and $j^4q$ are bounded by $T^4$, and $S_i\le T^2$
leaves at most $(5\log T)^n$ scale tuples. Embedding-space tangent
packing with denominator $D_j$ yields at most $G\mathcal M$ velocities.
Partition by $j\le J_0$ and scale tuple and apply
Theorem~\ref{fld:Kcounter}. Cancelling $\mathcal M$ against the at least
$\mathsf E^{-b\binom n2}\mathcal M$ bases (with automorphism cancellation giving
factor $n/a_L\cdot a_L/\mathcal M=n/\mathcal M$) and absorbing
$(\log T)^n$ into $n\Phi(T)$ gives \eqref{fld:rel-bound}.

For $m<T_b$, take $T=T_b$ and count integral tables directly in the box
of radius $T_b^4$: house packing gives at most $(3T_b^4)^{bN}$ tables
per $j\le J_0$, contributing $nJ_0(3T_b^4)^{bN}\le A_{K,n}'$. The
remaining relative assertions follow exactly as in Theorem~\ref{fld:main}.
\end{proof}

As a function of $b=[K:\mathbb Q]$ and $n=[L:K]$,
\[
C_{K,n}'=O\bigl(bn^3(n^3+b)^3\log(n+b)\bigr),
\]
so for fixed $n$ and large $b$ the exponent grows like $b^4\log b$,
compared with $b^{12}\log b$ for the absolute envelope. Because
$A_{K,n}'$ depends on $\Delta_K$ and $\mathsf E$, we combine the two bounds into
\[
\min\Bigl\{A_{bn}'\exp\bigl(C_{bn}'\Phi(\operatorname{lcm}(R_K,m))\bigr),\;
A_{K,n}'\exp\bigl(C_{K,n}'\Phi(m)\bigr)\Bigr\}.
\]
This bound is uniform in varying $K$ (in particular for class-group
torsion) and has the exponent of order $b^4\log b$ at fixed $K$.

\subsection{Double-logarithmic bounds for nilpotent extensions and \texorpdfstring{$p$}{p}-group towers}\label{fld:doublelog}

For extensions with nilpotent normal closure, and for primary class-group
torsion in $p$-group towers, elementary Galois cohomology, Kummer theory
and ambiguous ideal classes give explicit bounds at the
double-logarithmic scale, and a weak Malle bound with polylogarithmic
loss.

For a prime $p$ and a number field $F'$ write
$\rho_p(F')=\dim_{\mathbb F_p}\operatorname{Cl}(F')[p]$ for the $p$-rank of
its class group. Fix a number field $K$ of degree $b$ and an integer
$n\ge2$. Let
$U^{\rm nil}_{K,n}(m)$ count embedded degree-$n$ extensions $L/K$ whose
normal closure over $K$ has nilpotent Galois group and whose finite
ramification lies over rational primes dividing the positive squarefree
integer $m$. Let $\mathcal F^{\rm nil}_{K,n,a}(X)$ be the set of
extensions in $\mathcal F_{K,n,a}(X)$ with nilpotent normal closure. For
each prime $p\le n$ put $F_p=K(\zeta_p)$, and set
\[
H_0=\max_{p\le n}\bigl(\rho_p(F_p)+2b(p-1)\bigr),\qquad
A_{K,n}=2^{n!}(n!)^{H_0},\qquad Z_{K,n}=(n!)^{b(n-1)}.
\]

\begin{theorem}\label{fld:nilpotent}
For every positive squarefree $m$,
\begin{equation}\label{fld:nil-support}
U^{\rm nil}_{K,n}(m)\le A_{K,n}Z_{K,n}^{\omega(m)}
\le A_{K,n}\exp\bigl(2\log Z_{K,n}\,\Phi_2(m)\bigr).
\end{equation}
For every integer $1\le a\le n-1$ and every real $X\ge1$,
\begin{equation}\label{fld:nil-malle}
\#\mathcal F^{\rm nil}_{K,n,a}(X)\le A_{K,n}X^{1/a}
\left(1+\frac{\log X}{a}\right)^{Z_{K,n}-1}.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1: the $p$-rank of $\Gamma$.} Let $\Gamma$ be the Galois group
of the maximal extension of $K$ unramified outside the finite primes
dividing $m$ (with infinity unrestricted), and for each prime $p\le n$
set $r_p=\dim_{\mathbb F_p}\operatorname{Hom}_{\rm cont}(\Gamma,\mathbb F_p)$.
Since $[F_p:K]\mid(p-1)$ is coprime to $p$, restriction to $F_p$ injects
these characters into $F_p^\times/F_p^{\times p}$ by Kummer theory.
Any Kummer class $[\alpha]$ giving an extension unramified outside the
set $S$ of primes of $F_p$ over $mp$ satisfies
$v_{\mathfrak q}(\alpha)\equiv0\pmod p$ for every prime $\mathfrak q\notin S$.

The valuations modulo $p$ on $S$ give a map to $\mathbb F_p^{|S|}$. On its
kernel $(\alpha)=\mathfrak a^p$, and the map to the ideal class
$[\mathfrak a]\in\operatorname{Cl}(F_p)[p]$ has image of dimension at
most $\rho_p(F_p)$. The remaining kernel lies in
$\mathcal O_{F_p}^\times/(\mathcal O_{F_p}^\times)^p$, whose
$\mathbb F_p$-dimension is at most $[F_p:\mathbb Q]\le b(p-1)$ by
Dirichlet's unit theorem (including roots of unity). Since
$|S|\le b(p-1)(1+\omega(m))$, we obtain
\[
r_p\le \rho_p(F_p)+b(p-1)(2+\omega(m))\le H_0+b(n-1)\omega(m).
\]

\emph{Step 2: the support bound.} Every continuous homomorphism from
$\Gamma$ to a finite $p$-group $P$ factors through the maximal pro-$p$
quotient $\Gamma_p$ of $\Gamma$. The Frattini quotient
$\Gamma_p/\overline{\Gamma_p^p[\Gamma_p,\Gamma_p]}$ is dual to
$\operatorname{Hom}_{\rm cont}(\Gamma,\mathbb F_p)$, so $r_p$ elements
lifting a basis generate every finite $p$-group quotient (every proper
subgroup of a finite $p$-group lies in a maximal subgroup of index $p$).
Thus $\#\operatorname{Hom}_{\rm cont}(\Gamma,P)\le|P|^{r_p}$. A finite
nilpotent subgroup $G\le S_n$ is the direct product of its Sylow
$p$-subgroups (all with $p\le n$), and therefore
\[
\#\operatorname{Hom}_{\rm cont}(\Gamma,G)
\le |G|^{H_0+b(n-1)\omega(m)}
\le (n!)^{H_0}Z_{K,n}^{\omega(m)}.
\]

There are at most $2^{n!}$ subgroups of $S_n$, and each embedded field
counted by $U^{\rm nil}_{K,n}(m)$ is the fixed field of the stabilizer of
$1$ under a transitive homomorphism $\Gamma\to G\le S_n$. Summing over
nilpotent subgroups gives the first inequality in \eqref{fld:nil-support},
and $\omega(m)\le 2\Phi_2(m)$ (proved in Proposition~\ref{fld:benchmarks})
gives the second.

\emph{Step 3: the Malle bound.} Put $Y=X^{1/a}$. By
Lemma~\ref{fld:transfer}, every $L\in\mathcal F^{\rm nil}_{K,n,a}(X)$ has
$m=\operatorname{rad}D(L/K)\le Y$. Write $z=Z_{K,n}\in\mathbb Z_{\ge1}$
and let $d_z(m)$ count ordered factorizations of $m$ into $z$ positive
integers. Then $z^{\omega(m)}\le d_z(m)$ prime by prime, and by
induction on $z\ge1$,
\[
\sum_{m\le Y}d_z(m)\le Y\left(\sum_{j\le Y}\frac1j\right)^{z-1}
\le Y(1+\log Y)^{z-1}.
\]
Summing \eqref{fld:nil-support} over squarefree $m\le Y$ yields
\eqref{fld:nil-malle}.
\end{proof}

The second theorem bounds primary torsion in fields whose normal closure
is a $p$-extension, through the $p$-ranks $\rho_p$ along a tower of cyclic
steps.

\begin{theorem}\label{fld:ptower}
Let $p$ be a prime and let $F/\mathbb Q$ be a number field of degree
$p^h$ ($h\ge1$) whose normal closure over $\mathbb Q$ is a $p$-extension.
Then for every integer $e\ge1$,
\begin{equation}\label{fld:ptower-bound}
|\operatorname{Cl}(F)[p^e]|
\le p^{ehp^h(1+\omega(R_F))}
\le p^{ehp^h}\exp\bigl(2ehp^h\log p\,\Phi_2(R_F)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1: one cyclic step.} Consider first any cyclic degree-$p$
extension $E/F'$ with Galois group $G=\langle\sigma\rangle$, let $s$ be
the number of finite primes of $F'$ ramified in $E$, and put
$C=\operatorname{Cl}(E)$. If $[\mathfrak a]\in C^G$, then
$\sigma(\mathfrak a)/\mathfrak a=(x)$ for some $x\in E^\times$ whose
norm $\mathrm N_{E/F'}(x)$ lies in $\mathcal O_{F'}^\times$. Changing $x$ by
a unit of $E$ alters this norm by a norm from $\mathcal O_E^\times$,
defining a homomorphism
$C^G\to\mathcal O_{F'}^\times/\mathrm N_{E/F'}\mathcal O_E^\times$.

Its kernel consists of classes represented by $G$-invariant ideals: if
$\mathrm N_{E/F'}(x)=\mathrm N_{E/F'}(u)$ with $u\in\mathcal O_E^\times$,
then Hilbert's Theorem~90 gives $x/u=\sigma(y)/y$ for some $y\in E^\times$,
making $\mathfrak a/(y)$ invariant.

The target unit quotient is killed by
$p$ and has $\mathbb F_p$-dimension at most $[F':\mathbb Q]$. Inspecting
prime ideal orbits shows that the group of $G$-invariant ideals is
generated by ideals extended from $F'$ together with the ramified primes
of $E$ (one generator above each ramified prime of $F'$, whose $p$-th
power lies in $F'$). Thus
\[
\dim_{\mathbb F_p} C^G[p]\le \rho_p(F')+s+[F':\mathbb Q].
\]

On $V=C[p]$, the operator $\sigma-1$ satisfies $(\sigma-1)^p=\sigma^p-1=0$
in characteristic $p$, so every Jordan block has size at most $p$ and
$\dim_{\mathbb F_p}V\le p\dim_{\mathbb F_p}V^G$, yielding
\[
\rho_p(E)\le p\bigl(\rho_p(F')+s+[F':\mathbb Q]\bigr).
\]

\emph{Step 2: the tower.} In the finite $p$-group
$\operatorname{Gal}(\widetilde F/\mathbb Q)$, any subgroup sits in a
subnormal chain of index-$p$ steps, giving a tower
$\mathbb Q=F_0\subset F_1\subset\cdots\subset F_h=F$ of cyclic degree-$p$
extensions. At step $i$, $[F_{i-1}:\mathbb Q]=p^{i-1}$ and every ramified
prime lies over a rational prime dividing $R_F$, so
$s_i\le p^{i-1}\omega(R_F)$. Writing $r_i=\rho_p(F_i)$, we get
$r_i\le pr_{i-1}+p^i(1+\omega(R_F))$ with $r_0=0$. Dividing by $p^i$ and
summing yields $r_h\le hp^h(1+\omega(R_F))$. Finally, each cyclic summand
of $\operatorname{Cl}(F)$ contributes at most $p^e$ to the $p^e$-torsion,
so $|\operatorname{Cl}(F)[p^e]|\le p^{er_h}$, and $\omega(R_F)\le2\Phi_2(R_F)$
proves \eqref{fld:ptower-bound}.
\end{proof}

\subsection{Comparison with tower-type bounds}\label{fld:comparison}

We compare the envelopes of Theorem~\ref{fld:main} with two explicit
tower-type bounds of
\cite[\texttt{CountsFiveExponentials}, \texttt{countsSixExponentials}]{alpoge-lean-2026}
for the same subfield counts, with the same index threshold $a$. Let
$T_0(z)=z$ and $T_{j+1}(z)=2^{T_j(z)}$. At accuracy $1/(g+1)$, for an
integer $g\ge0$ (and $g\ge d$, and $g\ge\ell$ for torsion, in the
six-level bound), the two multipliers are
\[
\mathcal C_5(g)=T_5(2^{7(u+4)^4}(g+1)^6),\qquad
\mathcal C_6(g)=T_6((g+2)^{27}),
\]
with $u=d$ for field counts and $u=(d+1)\ell$ for torsion in absolute
degree $d$. Write $x$ for the support modulus, discriminant, cutoff or
field discriminant in the respective assertion. After removal of the
leading power, both bounds read $\mathcal C_j(g)x^{1/(g+1)}$, and the
optimal choice of $g$ is governed by Lemma~\ref{fld:optimum}.

\begin{lemma}\label{fld:optimum}
Fix an integer $j\ge3$, real $A,q>0$, $h\ge1$ and an integer $g_0\ge0$.
As $x\to\infty$,
\[
\min_{g\in\mathbb Z,\ g\ge g_0}\left(\log T_j(A(g+h)^q)
+\frac{\log x}{g+1}\right)
\sim (A\log 2)^{1/q}\frac{\log x}{(\log^{\circ j} x)^{1/q}}.
\]
\end{lemma}
\begin{proof}
The first summand tends to infinity with $g$, so a minimum exists.
Write $\lambda=\log 2$. For $z\to\infty$,
$\log^{\circ j}(T_j(z))=\lambda z+O_j(1)$: the first logarithm is
$\lambda T_{j-1}(z)$, and each further logarithm takes
$\lambda T_i(z)+O_j(1)$ to $\lambda T_{i-1}(z)+O_j(1)$ for $i\ge1$.
Set $s_x=(\log^{\circ j} x/(\lambda A))^{1/q}$.

For the lower bound, if the first summand exceeds $\log x$, the sum
already exceeds $\log x/s_x$ eventually. Otherwise iterating logarithms
gives $g+h\le(1+o(1))s_x$ uniformly, since the bounded arguments satisfy
this directly. As $h\ge1$, the second summand alone is at least
$(1-o(1))\log x/s_x$.

For the upper bound, fix $0<\eta<1$ and take
$g=\lfloor(1-\eta)s_x\rfloor$, eventually eligible. Its tower has
$j$-th logarithm $((1-\eta)^q+o(1))\log^{\circ j} x$. But
$\log^{\circ j}(\exp(\sqrt{\log x}))\sim\log^{\circ j} x$ for $j\ge3$: the second
logarithm is half $\log\log x$ and the third changes by an additive
constant. Thus the log of the tower is at most $\sqrt{\log x}$ eventually,
which is $o(\log x/s_x)$ since any fixed power of $\log^{\circ j} x$ is
$o(\sqrt{\log x})$. The other term is asymptotic to
$\log x/((1-\eta)s_x)$. Let $\eta$ decrease to zero.
\end{proof}

It follows that the optimized logarithms of the two losses are asymptotic
respectively to
\[
(2^{7(u+4)^4}\log 2)^{1/6}\frac{\log x}{(\log^{\circ 5} x)^{1/6}},\qquad
(\log 2)^{1/27}\frac{\log x}{(\log^{\circ 6} x)^{1/27}}.
\]
At fixed degree and order the corresponding factors in
Theorem~\ref{fld:main} have logarithm $O_{d,\ell}(1+\Phi(x))$, using
$\Phi(x^{1/a})\le\Phi(x)$ and $\operatorname{rad}x\le x$. This is
of smaller order than both displays, since $(\log^{\circ j} x)^{1/q}=o(\log\log\log x)$ in the two
cases.
\section{Projective arithmetic and conversion to common boxes}\label{pr:main}

This section converts rational points of projective varieties, together
with their tangent data, into integral solutions of polynomial systems in
common boxes, in the form counted by Theorem~\ref{ec:main}. We separate
the arithmetic of a record from the geometric problem of finding one.

The method is geometry of numbers in tangent spaces. A determinant
attached to each subspace bounds short lattice vectors and short bases.
Tangent planes are recorded by Pl\"ucker coordinates and points by
balanced integral representatives, and expansion in an integral basis
then gives integral polynomial systems. All constants below are computable from the indicated
data. The final count uses the Witt-clearing theorem,
Theorem~\ref{wt:thmW} \cite{lsernau-abc-lean,fang-tang-2026}, through Theorem~\ref{ec:main}.

\subsection{Relative determinants}\label{pr:secdet}

Fix a number field $K$ of degree $d$, discriminant $\Delta_K$, ring of
integers $\mathcal O$ and integral basis $\beta_1,\ldots,\beta_d$. We use
one place per complex pair with the ordinary modulus, and weights $d_v=2$
at complex places and $d_v=1$ elsewhere. At a finite prime $\mathfrak p$
a uniformizer has absolute value $(N\mathfrak p)^{-1}$. For $a\in K^*$
the product of the finite absolute values is then $N(a\mathcal O)^{-1}$,
inverse to the weighted product of the archimedean moduli, since both
are determinants of multiplication by $a$.

For $0\ne z\in K^s$ let $I(z)=\sum_i\mathcal O z_i$, and set
\[
H([z])=\frac{\prod_{v\mid\infty}\|z\|_{\infty,v}^{d_v}}{NI(z)},
\qquad h([z])=\frac{\prod_{v\mid\infty}\|z\|_{2,v}^{d_v}}{NI(z)}.
\]
The first norm is the coordinate maximum, and the second is the
Euclidean or Hermitian norm. These relative heights are independent of
scaling, and $1\le H\le h\le s^{d/2}H$, by using a nonzero coordinate
and comparing norms.

Let $V$ be a $K$-space. We give it Hilbert norms at infinity and, at
the finite places, the gauges of full local lattices $\Lambda_v$, which
are standard in a fixed basis for almost all $v$. In a lattice basis a
gauge is the coordinate maximum. Write $\Lambda(V)$ for the set of
rational vectors integral at every finite place, and put
\[
|u|_{\mathrm M}^2=\sum_{v\mid\infty}d_v\|u_v\|_v^2,\qquad
p(V)=\prod_v\|e\|_{\det V,v}^{-d_v}\quad(0\ne e\in\det V),\qquad p(0)=1.
\]
We call $p(V)$ the \emph{price} of $V$. It does not depend on the choice
of $e$, by the product formula.

Exterior powers carry Gram determinant norms, tensor products the
Hilbert tensor norms and Hom spaces the Hilbert--Schmidt norms, with the
corresponding lattice constructions at the finite places. In particular
$p(Kz)=1/h([z])$ in the standard space $K^s$, and for a subspace
$S\subset K^s$ we write $h(S)=1/p(S)$ for its exterior-coordinate height.
The factor $\sqrt 2$ in each real and imaginary row at a complex place
belongs only to the real realization of $|\cdot|_{\mathrm M}$.

Subspaces carry the restricted norms, and quotients the quotient norms,
which are infima over lifts. For $D\subset V$ the corresponding integral
lattices are the intersection and the exact projection, respectively.
The next lemma computes covolumes and records how prices behave under
these constructions. In it, $f:A\to V$ denotes a linear injection with
local operator bounds $C_v>0$, equal to one for almost all $v$, and the
image $fA$ is metrized in $V$.

\begin{lemma}\label{pr:det}
Let $V$ have rank $a$. In the real realization the covolume of
$\Lambda(V)$ is $J_V=|\Delta_K|^{a/2}/p(V)$. For $D\subset V$ and a
line $P$,
\[
p(V)=p(D)p(V/D),\qquad p(V^*)=p(V)^{-1},\qquad
p(\operatorname{Hom}(P,V))=p(V)p(P)^{-a}.
\]
and the injection $f$ satisfies
\begin{equation}\label{pr:inj}
p(A)\le p(fA)\left(\prod_v C_v^{d_v}\right)^{\dim A}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1. Global lattices are determined by their localizations.}
In coordinates, sandwich the prescribed finite lattices between
$b\mathcal O_v^a$ and $b^{-1}\mathcal O_v^a$ for one integer $b>0$.
Modulo the smaller module the conditions are independent prime-power
conditions by Chinese remaindering. Thus the global lattice has the
prescribed localizations, and such lattices are determined by them.

\emph{Step 2. The three identities and \eqref{pr:inj}.} Intersection
with a rational subspace is saturated and commutes with localization
(take kernels of linear equations). The projection also localizes to
the image, which is precisely the unit lattice for the quotient gauge.
Locally, extend a basis of the intersection to a lattice basis. This is
possible by diagonal reduction over the valuation ring, since the
quotient has no torsion. At infinity, split orthogonally. Taking wedges,
duals and tensor products with a line in these frames gives the three
determinant identities. Taking the top exterior power of the injection
gives the norm bound $C_v^{\dim A}$, by volume or minors, which proves
\eqref{pr:inj} in the displayed direction.

\emph{Step 3. The covolume.} In a rational basis with wedge $e$, the
standard real covolume is $|\Delta_K|^{a/2}$. Indeed, for one copy of
$K$ the squared absolute embedding determinant is $|\Delta_K|$ by the
trace pairing, and replacing a conjugate pair of rows by scaled real
and imaginary rows preserves the absolute determinant. A local lattice
with elementary divisors $\pi^{k_i}$ changes the volume by
$(N\mathfrak p)^{\sum k_i}=\|e\|_{\det V,v}$, by indices relative to a
common sublattice. An archimedean change to orthonormal coordinates
contributes $\|e\|_{\det V,v}^{d_v}$, since a complex determinant gives
its squared modulus as real volume. Multiplying these contributions
proves the formula for $J_V$.
\end{proof}

For $D\subset A\subset V$ the map $A/D\hookrightarrow V/D$ is an
isometry, because the lifts of a class in $A/D$ differ by precisely $D$
in either calculation. Quotients taken in stages agree, by iterated
infima.

For an arbitrary subspace $W$, however, the map $W/(W\cap D)\to V/D$ is
in general only contractive. For example, over $\mathbb Q$ the first
unit vector modulo the line spanned by $(N,1)$ has real norm
$(1+N^2)^{-1/2}$, while its own line meets the kernel in zero.

\subsection{Successive minima and full cuts}\label{pr:secfin}

Fix an integer $E\ge2$ bounding the absolute row sums of the matrix
$(\sigma\beta_i)_{\sigma,i}$ over all $d$ embeddings and of its inverse.
Both conversions between basis coefficients and conjugates then
increase the maximum norm by at most a factor $E$. Any larger integer may also serve as
$E$.

Let $V$ have dimension $a>0$, and put $n=da$. Let $t_1,\ldots,t_a$ be
the lengths of successively shortest vectors of $\Lambda(V)$ outside
the $K$-span of their predecessors. The next lemma compares these
minima with the covolume and counts short lattice vectors.

\begin{lemma}\label{pr:pack}
With this notation,
\[
(2\sqrt n)^{-n}\prod_{i=1}^a t_i^d\le J_V\le E^n\prod_{i=1}^a t_i^d,
\qquad
\#\{u\in\Lambda(V):|u|_{\mathrm M}\le R\}
\le\frac{[2(1+n)ER]^n}{J_V}\quad(R\ge t_a).
\]
Rank zero has covolume and count one. A real lattice of dimension
$n>0$ and covolume $J$ has a nonzero vector of length at most
$2\sqrt n J^{1/n}$.
\end{lemma}
\begin{proof}
\emph{Step 1. The short vector.} A cube of side $2J^{1/n}$ has volume
greater than $J$. Integrate the number of its translates covering a
point of a fundamental domain, and take a difference of two lattice
points in one translate.

\emph{Step 2. The upper bound for $J_V$.} Use the $d$ integral-basis
multiples of each chosen vector. They span a full sublattice and have
lengths at most $Et_i$, so the column volume bound applies.

\emph{Step 3. The lower bound for $J_V$.} Orthogonally decompose the
real spans of the successive $K$-spaces into increments of dimension
$d$, and dilate the $i$-th increment by $1/t_i$. A rational lattice
vector first lying in the $i$-th span has length at least $t_i$, since
the rational linear equations of that space test membership also after
extension to the real realization. Since $t_j\le t_i$ for $j\le i$, the
new minimum is at least one. Translates of an open cube of side
$1/\sqrt n$ therefore pack. Integrating over a fundamental domain and
undoing the dilation gives the lower bound with $\sqrt n$, and hence the
stated one with $2\sqrt n$.

\emph{Step 4. The count.} The centered parallelepiped of the sublattice
of Step~2 has radius at most $nER/2$ when $R\ge t_a$. In each coset its
translates at the counted points have disjoint interiors in the cube of
radius $(1+n)ER$. Division by the sublattice volume and summation over
cosets cancel the index.
\end{proof}

The next lemma produces short bases from lower bounds on the prices of
quotients, and bounds the prices of spaces of homomorphisms through the
evaluation estimate \eqref{pr:eval}. In it, $A$ has rank $a>0$, and
$Q$ is a $K$-space with $p(S)\le C$ for every subspace $S\subset Q$,
where $C\ge1$.

\begin{lemma}\label{pr:lists}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $p(A/D)\ge M>0$ for every proper $D\subset A$, there is a
$K$-basis in $\Lambda(A)$ of lengths
$\ll_{K,a} \max_{1\le i\le a} M^{-1/(di)}$.
\item The dual $Q^*$ has an integral spanning list of lengths
$\ll_{K,\dim Q} C^{1/d}$.
\item Every $I\subset\operatorname{Hom}(A,Q)$ has a filtration with each
nonzero successive quotient of rank $i$ satisfying
\begin{equation}\label{pr:eval}
p(\text{quotient})\ll_{K,a,\dim Q} C^i\,p(D)/p(A)
\quad\text{for some }D\subset A\text{ of codimension }i.
\end{equation}
\end{enumerate}
\end{lemma}

For $M\ge1$ the maximum in part (a) is $M^{-1/(da)}$.

\begin{proof}
\emph{Step 1. Part \textup{(a)}.} In the rank-$i$ quotient by the span
already constructed, Lemmas~\ref{pr:det} and~\ref{pr:pack} give a
nonzero integral vector of length at most
\[
2\sqrt{di}\,|\Delta_K|^{1/(2d)}M^{-1/(di)}.
\]
Lift it integrally, and round the component in the previous real span
in the basis of integral-basis multiples of the preceding vectors. The
remaining component there has length at most $dE/2$ times the sum of
their lengths. Recursion gives the asserted bound, with explicit constants.

\emph{Step 2. Part \textup{(b)}.} Every nonzero quotient of $Q^*$ is
isometric to $S^*$ for its annihilator subspace $S\subset Q$, by the
same adapted frames as in Lemma~\ref{pr:det}. Apply part (a) to $Q^*$
with $M=1/C$.

\emph{Step 3. Part \textup{(c)}.} Filter $I$ by the successive kernels
of postcomposition with the forms of part (b), ending at zero. Each
graded piece injects into $A^*$, with finite operator bounds one and
infinite bounds $\ll C^{1/d}$, also after taking the quotient by the
kernel. The induced image is $(A/D)^*$, where $D$ is its annihilator.
Now apply \eqref{pr:inj} to each graded piece. All filtration metrics
are induced, so the factors multiply.
\end{proof}

Two consequences of Lemma~\ref{pr:lists} are used below. First, suppose
that $p(A)>B\ge1$, that $p(D)\le C B^{1-\delta}$ on proper subspaces,
where $0<\delta<1$, and that $Q$ satisfies the standing hypothesis of
Lemma~\ref{pr:lists} with the same fixed $C$. Then for $I\ne0$
\[
p(I)\ll_{K,a,\dim Q,C} B^{1-\delta}/p(A).
\]
Indeed there is at least one factor, and the ratio is at most one. If
$B^\delta\ge C$, take $M=B^\delta/C$ in Lemma~\ref{pr:lists}(a). With field and ranks
fixed this gives lengths $\ll_C B^{-\delta/(da)}$.

Second, let $Z\ge1$, $g>0$ and $h_0\ge0$. If $p(A/D)\gg Z^g$ on all
nonzero quotients and $p(S)\le Z^{h_0}$ on all subspaces of $Q$, the
rank-$i$ bound in \eqref{pr:eval} is $O(Z^{ih_0-g})$. Thus $a h_0<g$
suffices for a uniform bound, and the list in $A$ has lengths
$O(Z^{-g/(da)})$, in particular $O(Z^{-g/(2da)})$.

For a line of height $1/p\ll Z^l$ the cube estimate alone gives a
nonzero integral vector of length $O(Z^{l/d})$. This applies to the
degree-$l$ Veronese line of a point of height $Z$, since its monomials
have maximum at most the $l$-th power locally, up to a fixed Hilbert
factor at infinity.

For $0<t\le1$ the \emph{full cut} $F=F(V,t)$ is the $K$-span of
\emph{all} $u\in\Lambda(V)$ with $|u|_{\mathrm M}\le t$. Put
$n=d\dim V$, choose an integer $N>2nE+2$, and set $c_0=(2N^n)^{-1}$.
The full cut absorbs every short vector, and by the next lemma the
prices of subspaces of $V/F$ are bounded by powers of $t$.

\begin{lemma}\label{pr:cut}
Every nonzero integral vector in $V/F$ has length $>c_0t$. Uniformly in
the metrics,
\begin{align*}
p(J)&\ll_{K,\dim V} t^{-d\dim J}\quad(J\subset V/F),&
p(I)&\ll_{K,\dim V}1\quad(I\subset\operatorname{Hom}(F,V/F)),\\
p(F/D)&\ge t^{-d\dim(F/D)}\quad(D\subset F),&
p(W)&\le p(F)\,p((W+F)/F)\quad(W\subset V).
\end{align*}
In particular $p(W)\le p(F)$ for $W\subset F$, and
$\sup_{W\subset V}p(W)=p(F)\sup_{J\subset V/F}p(J)$.
\end{lemma}
\begin{proof}
\emph{Step 1. The minimum of $V/F$.} Choose a basis of $F$ among the
defining vectors. Given a nonzero integral class, lift it integrally and
take the multiples $0,1,\ldots,N^n$ of the lift. Reduce their orthogonal
$F$-components into the unit coefficient cube for the integral-basis
multiples of the chosen vectors. This cube has dimension at most $n$,
so two reductions fall in the same half-open subcube of side $1/N$.
Their corrected difference is integral outside $F$, with $F$-component
of length $\le nEt/N$. If the class had length at most $c_0t$, the
complementary component would have length at most $t/2$, contradicting
fullness. The argument also works with an empty basis, and there is
nothing to test if the quotient is zero.

\emph{Step 2. The four estimates.} In $J$ the same minimum bound holds,
so the cube estimate and the covolume formula bound $p(J)$. Filter $I$
by the kernels of evaluation on the chosen basis of $F$. Each rank-$i$
piece injects into a subspace of $V/F$, with finite bounds one and
infinite bounds $t$, so its price is $\ll t^{di}t^{-di}$ by
\eqref{pr:inj}. For $F/D$, wedge independent projected generators. The
wedge is finite-integral, and its local archimedean norms are at most
$t^{\dim(F/D)}$. Consequently $p(W\cap F)\le p(F)$. Split $W$ by
$W\cap F$ and use the contraction into $V/F$ on the quotient. Taking
full preimages of the subspaces $J$ gives equality of the suprema.
\end{proof}

Finally, a finite set of lattice vectors is bounded by comparing
determinants, as follows.

\begin{lemma}\label{pr:index}
Let $S$ be a finite subset of a free finite-rank lattice $\Lambda$,
of rational span $W$ and rank $r>0$. Suppose each ordered independent
$r$-tuple in $S$ admits a nonnegative test on bases of $W$, scaling
by $|\det T|^e$ under basis change $T$, $e>0$, at most $D_1$ on that
tuple and at least $D_2>0$ on some basis of $\Lambda\cap W$.
Then $\#S\le3^r(D_1/D_2)^{1/e}$. Rank zero gives at most one.
\end{lemma}
\begin{proof}
Maximize the absolute tuple determinant in saturated lattice coordinates.
It equals the index of the tuple lattice by integer diagonal reduction,
and the test for this tuple bounds it by $(D_1/D_2)^{1/e}$. Replacing
one column at a time shows that coordinates in this tuple basis lie
in $[-1,1]$. In each coset there are at most three choices per coordinate.
\end{proof}

\subsection{Models and Pl\"ucker coordinates of tangent planes}\label{pr:secmod}

At a line $P=Kz\subset K^s$ we give the projective tangent the metric
of $\operatorname{Hom}(P,K^s/P)$. Writing the moving line as a graph
over $P$, an infinitesimal lift $z+\epsilon w$ corresponds to
$z\mapsto w\bmod P$. On products we use orthogonal sums at infinity and
product lattices at finite places, and on a smooth locally closed
subvariety the tangent subspace metric. The maps forgetting retained factors are
contractive.

For $P\subset S\subset K^s$ with $k=\dim S$, Lemma~\ref{pr:det} gives
\begin{equation}\label{pr:cone}
p(P^*\otimes(S/P))=h([z])^k/h(S).
\end{equation}
In particular, if $N/2<h([z])\le N$, $B=h([z])^{1/m}$ and
$h(S)<N^{k-1/m}/D$ with $D>0$, then the right-hand side is $>2^{-k}BD$.
A small cone-span height therefore gives a lower bound for this price.
When $S$ is spanned by integral cone velocities, the radius includes the
chosen representative, so that $P\subset S$; otherwise this inclusion
is checked separately.

Records are taken on working opens of a fixed finite list of
presentations. A \emph{working open} of a presentation is an open on
which the specified rational models, lifts and graphs are regular, the
parameter maps used as smooth maps are smooth onto their stated smooth
image opens, and the specified inverse maps are inverse isomorphisms.

At each record the tangent $V$ is that of the smooth reduced locally
closed stratum in the retained product. We compute it from equations
generating the ideal of the stratum locally, for instance the
multihomogeneous ideal of its reduced closure on the open where the two
agree. These include graph equations, incidence equations and the
equalities of rank charts, and the specified nonzero minors are inverted
there, while a smooth restriction of a stratum carries its own defining
equations.

Images under projections carry the metric of their lifts. Thus for a
projection to $x$, $C\subset U\subset V$ and $I=U\cap\ker dx$, a
selected image $A=dx(C)$ used with the metric of its lifts means
$C/(C\cap I)$ with its quotient metric. For
$D\subset A$ with preimage $C_D$ in $C$ this gives
\[
p(A/D)=p(C/C_D)=p(U/C_D)/p(U/C).
\]
The first equality holds for this quotient metric, and the list and
evaluation estimates use it.

Next we bound the metrics on a fixed model. Consider a fixed closed
projective model in a product of projective spaces, and the bundles
obtained from the coordinate lines and standard spaces by tensor
products, duals, exterior powers, direct sums and constant-rank
subbundle and quotient constructions, with the metrics induced by these
constructions. Maps, bundles and local descriptions are given
algebraically.

\begin{lemma}\label{pr:frames}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Regular bundle maps between such bundles have computable local
operator bounds, equal to one at almost all places. For isomorphisms
both the map and its inverse have such bounds.
\item A projective graph given by a regular map on a locally closed
working piece has height at most a constant times a fixed nonnegative
power of the product of the input projective heights, with a further
polynomial factor in $R\ge1$ for integral affine inputs of conjugate
moduli at most $R$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1. Local frames.} At each place, normalize one largest
coordinate per block to one, so that the other entries have modulus at
most one. The coordinate line frame has norm between one and the
square root of the block size at infinity, and norm one at finite
places. On each of the finitely many normalized affine charts of the
closed model, refine to a finite principal cover $D(g_i)$ with
simultaneous frames adapted to each subbundle step, using pivots and
local splittings, and retain both the adapted change matrices and their
inverses.

Such frames exist by extending a local basis using an invertible minor,
successively through the finitely many constructions.

\emph{Step 2. The cover is effective.} The $g_i$ generate the unit
ideal in the chart ring, since otherwise a maximal ideal would be
missed. Write $1=\sum_i a_i g_i$ there. A finite subcover and such
expressions can equally be found by enumerating the local formulas and
polynomial identities modulo the equations, clearing powers of the
principal denominators. The identity $1=\sum_ia_ig_i$ guarantees that this enumeration terminates
for a cover.

\emph{Step 3. Part \textup{(a)}.} Coefficient sums at infinity and
maxima at finite places bound the $a_i$ on normalized coordinates.
Hence at least one $|g_i|_v$ has a computable positive lower bound,
equal to one at every finite place where the coefficients in the
identity are integral. Use this chart for all needed matrices, whose
entries are polynomials divided by powers of $g_i$. The same coefficient
rule bounds them, with dimension factors at infinity.

Two-sided frame
comparisons pass to subspaces by restriction and to quotients by
infima, and tensor and dual frames give the other comparisons. This
proves part (a), with possible finite losses only at the finitely many
coefficient denominators. In particular a single positive rational
integer clears the finite bounds, by taking large enough powers of the
underlying rational primes.

\emph{Step 4. Part \textup{(b)}.} For a graph we use finitely many chart
tuples of polynomials, homogeneous of common multidegree within each
tuple in the projective inputs and not simultaneously zero on the
respective chart. Indeed, on affine source and target charts write the
coordinates as fractions on principal opens, clear a common denominator,
and homogenize by the nonzero input chart coordinates. The pieces are
quasi-compact. Explicitly, on each affine piece the denominators of
valid formulas give a unit-ideal cover as in Step~2. Clear coefficient
denominators as well.

For a given point, use one applicable tuple at all places. At finite
places the output maximum is at most the product of the input maxima to
the multidegrees. At infinity there are three further factors, the
coefficient sum, a Hilbert dimension factor and $R^\ell$ for affine degree $\ell$.
Multiplying, and taking maxima of constants and degrees, proves the
claim. For affine input alone and sup height this gives $M^d R^{d\ell}$
if $M\ge1$ bounds all archimedean coefficient sums. On a nonproper open
this argument bounds heights but not derivatives in the old metric, so
the graph is retained before a projection bound is used.
\end{proof}

For example, on a smooth projective $X$ embedded by $m(-K_X)$, $m\ge1$,
the specified isomorphism $(\det TX)^{\otimes m}\simeq\mathcal O_X(1)$
gives $p(T_xX)\asymp h(x)^{1/m}$ by the two comparisons of
Lemma~\ref{pr:frames}(a).

Tangent planes are recorded by Pl\"ucker coordinates. Let $M$ be a fixed
product of projective spaces over the fixed field $K$, let $z\in M(K)$,
and let $C\subset T_zM$ be a plane of rank $j$. Write $\pi$ for the
projection of the bundle of $j$-planes in $TM$ to $M$. The block that
records $C$ in the next lemma is called the \emph{mark} of $C$, and a
stratum along which it is recorded is said to be \emph{marked}.

\begin{lemma}\label{pr:marks}
One can record $C$ by a single projective block in addition to $z$, of
Hilbert height
\begin{equation}\label{pr:markheight}
\ll_M \frac{(\prod_i h(z_i))^{kj}}{p(C)}
\end{equation}
for a fixed $k$. In this embedding the vertical differential to
$\operatorname{Hom}(C,T_zM/C)$ and the alternating contact tensor on
$\{v:d\pi(v)\in C\}$ with values in $T_zM/C$ have fixed local bounds as
in Lemma~\ref{pr:frames}. On a marked smooth stratum with old tangent
$V\subset T_zM$ and $C\subset V$, the restricted contact has values in
$V/C$ with its induced metric.
\end{lemma}
\begin{proof}
\emph{Step 1. The embedding.} Take $L=\mathcal O(2,\ldots,2)$, so $k=2$.
The forms $X_i\,dX_j-X_j\,dX_i$ on a factor, multiplied by degree-two
monomials in the other factors, generate $\Omega_M^1\otimes L$. Indeed,
in a chart, divide by the square of the chosen coordinate to get the
differentials of the affine ratios, using nonvanishing squares on the
other factors. Dualizing gives a subbundle $TM\hookrightarrow
L^{\oplus b'}$. After untwisting, record the plane in $K^{b'}$ by its
ordinary Pl\"ucker coordinates.

This is a closed embedding over the base. On each nonzero minor chart a
normalized basis matrix is recovered by minor ratios, the other
coordinates must be its minors, and containment in the subbundle is
given by the quotient equations. These closed conditions on the
covering charts glue. The bundle is smooth by the matrix charts in
local trivializations.

\emph{Step 2. The height.} Apply \eqref{pr:inj} to $C\otimes L_z^{-1}$
and the fixed bundle inclusion. The price of $C\otimes L_z^{-1}$ is
$p(C)(\prod_i h(z_i))^{-kj}$, and the image has price the reciprocal of
the recorded height. This gives \eqref{pr:markheight}.

\emph{Step 3. The contact tensor.} In affine coordinates $(u,v)$ on the
base, write a plane as the graph of $Z_0$. A vertical variation is its
matrix differential $dZ_0$, as a map from the plane to the quotient. It
is obtained intrinsically by differentiating a moving basis modulo the
plane. The annihilating rows on the bundle are $\theta=dv-Z_0\,du$, with
base coordinates pulled back, and their exterior derivatives are
\[
d\theta=-dZ_0\wedge du
\]
on the common kernel give the tensor, with this choice of sign. Indeed,
under a change $\theta\mapsto A\theta$ the term $dA\wedge\theta$
vanishes there. Pairing a vertical vector with another contact vector
thus evaluates minus the variation on the projection of the latter.

The vertical space and the contact kernel are subbundles, since $d\pi$ is
onto. These are regular maps on the smooth projective ambient bundle,
so the fixed-model comparison of Lemma~\ref{pr:frames} applies, also
after projecting away additional record factors.

\emph{Step 4. Restriction to a stratum.} For a local defining function
$f$ of the old stratum, $df$ kills the marked plane along the incidence.
There it is a row combination of the plane annihilators, by the same
pivot chart. Pull back and differentiate: $d(df)=0$ implies that $df$
kills the tensor modulo the plane on contact pairs. The equations cut
out the old tangent, which gives the assertion, and $V/C\subset T_zM/C$
is isometric by nesting. The same argument with nested annihilators
shows that for $C\subset U$ contact for $C$ reduces to contact for $U$
modulo $U$ on pairs projecting into $C$.
\end{proof}

Two consequences are used in forming a finite tree of records. The
first concerns the heights of marks. The full cut $U=F(V,\rho)$ has
$p(U)\ge1$. If $p(U)>B\ge1$ and $p(U/C)\le Z^{h_0}$ for $C\subset U$,
then $p(C)>BZ^{-h_0}$. Thus both marks have polynomial height once the
earlier heights, including $Z$, do. This holds for every $C$, so all
candidates for a least-rank selection have polynomial height.

The first consequence also controls vertical variations. For a vertical
variation of $U$ at a fixed old record the target is
$\operatorname{Hom}(U,V/U)$, which is bounded in price on all subspaces
by Lemma~\ref{pr:cut}. Suppose that $U$ and a subspace $P_0\subset U$
are fixed to first order, and that $P_0\cap I\subset C\subset P_0$ with
$P_0\cap I$ also fixed. Then the remaining plane variation kills
$C\cap I$ and lands in $P_0/C$. It factors boundedly through
$A=C/(C\cap I)$, by taking infima, or alternatively by orthogonal complements and adapted
lattice bases.

Every subspace of $P_0/C\subset U/C$ has price at most $p(U/C)$, since
the further quotient is a quotient of $U$, with price at least one.
Hence the rank-sensitive estimate \eqref{pr:eval} applies, given the
stated gap on all quotients of $A$. At fixed determining coordinates a
regular graph contributes no independent vertical variation, by
differentiating the graph map.

The second consequence concerns the choice of radii along the tree.
Choose a fixed rational $0<\rho\le1$ at a node and retain all its
blocks. If $V'$ is a child tangent, then $0<\rho'\le\rho$ implies that
$U'=F(V',\rho')$ projects into $U$, by contraction on each generator.
This alone suffices on edges requiring only projection.

When the whole plane $U$ is marked, contact on $U'$ takes values in
$V/U$. Clear the finite bounds of Lemma~\ref{pr:marks} by an integer
$D>0$. On two child integral generators the cleared value is integral
and has length at most $c_*(\rho')^2$, for example with $c_*$ equal to
$D\sqrt d$ times an upper bound for the infinite bilinear norms. Choose
$\rho'$ rational and positive with
\[
\rho'\le\rho,\qquad c_*(\rho')^2<c_0(K,\dim V)\rho.
\]
Lemma~\ref{pr:cut} then forces vanishing on generators, and hence on
$U'$. For a simultaneous smaller mark $C$, the contact on the part of
$U'$ projecting into $C$ therefore lands in $U/C$, still bounded by
nesting. These choices are made edge by edge, for fixed formats and
finitely many ranks, taking minima when necessary.

\subsection{Integral representatives and radial fibres}\label{pr:secrep}

Each projective block is stored by one balanced integral representative.
Let $H_0$ denote either $H$ or $h$, with the corresponding norm
$\|\cdot\|_{0,v}$ at infinity. Choose integers
\[
c\ge\max(2,2\sqrt d\,|\Delta_K|^{1/(2d)}),\qquad Q=(c^d)!,
\qquad\text{and put}\qquad c_3=E(2Ec+1).
\]
For a point with $s$ homogeneous coordinates, put
\begin{equation}\label{pr:rad}
F_s=(2\lceil 2EQ\sqrt s\,c_3 c^{d-1}\rceil+1)^d,
\end{equation}
and for a dyadic $P=2^i$, $i\ge0$, put $R_P=\lceil 2EcP^{1/d}\rceil$.

\begin{lemma}\label{pr:rep}
Each point has a deterministically selectable integral representative
$z$ satisfying
\begin{equation}\label{pr:balance}
NI(z)\le c^d,\qquad Q\in I(z),\qquad
c^{1-d} H_0^{1/d}\le\|z\|_{0,v}\le cH_0^{1/d}\quad(v\mid\infty).
\end{equation}
If $P\le H_0<2P$, the integral-basis scalars of $z$ fit the common
radius $R_P$. For a velocity $w$ of integral scalars in the same box,
$Q\partial_z w$ is finite-integral, and
\[
\|\sigma w\|_\infty\le c_3 P^{1/d},\qquad
\|\partial_z w\|_v\le \sqrt s\,c_3 c^{d-1}\quad(v\mid\infty).
\]
There are at most $F_s$ velocities per projective tangent value, and
for $H_0=H$ the factor $\sqrt s$ in $F_s$ can be omitted.
\end{lemma}
\begin{proof}
\emph{Step 1. The representative.} Start from any lift $y$. Scale the
Minkowski embedding of the fractional ideal $I(y)^{-1}$ at each infinite
place by $\|y\|_{0,v}$. Its real covolume is $|\Delta_K|^{1/2}H_0$, by
the ideal index calculation in Lemma~\ref{pr:det}. The cube bound gives
a nonzero multiplier in that ideal yielding an integral $z$ with each
archimedean norm at most $cH_0^{1/d}$. The weighted product of these
norms is $NI(z)H_0\ge H_0$. This gives the index bound, and also the
lower bound, by leaving out one embedding and bounding the other $d-1$.
The index kills $\mathcal O/I(z)$ and divides $Q$.

\emph{Step 2. Deterministic selection.} Enumerate the finite box allowed
by the upper bound and the inverse embedding matrix, and choose the
lexicographically first valid lift. The same procedure enumerates all
points of bounded height, discarding duplicates and checking the actual
height.

\emph{Step 3. The velocity bounds.} The scalar radius and the estimate
on $\sigma w$ follow from the two row-sum bounds and $P\ge1$. At
infinity, divide the Hilbert length of $w$ by the Hilbert length of $z$
to bound the tangent norm. At a finite place the integral line consists
of the $a z$ with $a\in I(z)_v^{-1}$, and $Qa w$ is integral. This
proves the integrality assertion after projection.

\emph{Step 4. The radial fibres.} Two lifts of the same tangent differ
by $\lambda z$ with $\lambda\in K$, so $Q\lambda\in\mathcal O$ and, by
\eqref{pr:balance},
\[
|\sigma\lambda|\le2\sqrt s\,c_3 c^{d-1},
\]
without the square root for sup norms. Relative to one fixed lift, count
the integral coefficients of $Q\lambda$ using the inverse matrix.
\end{proof}

Lemma~\ref{pr:rep} makes the preceding selections effective with
algebraic metric data. Indeed the lattices can be obtained by the finite
congruences in Lemma~\ref{pr:det}, or by intersection and projection of
integral bases. In a real lattice basis, a positive rational lower bound
on the least Gram eigenvalue, for example from the trace of the inverse,
bounds the range of coefficients to enumerate for a closed ball.

We use exact algebraic comparisons for Gram determinants, inclusive
cuts, heights and powers with rational exponents, including ties. Hence
one can enumerate full cuts and, using \eqref{pr:markheight} and
Lemma~\ref{pr:rep}, all eligible planes under the stated tests, checking
incidence and the actual determinant inequalities. Effective uses of
positive exponent gaps require rational choices or certified positive
rational lower bounds.

\subsection{Conversion to integral polynomial systems}\label{pr:secbatch}

We now fix the inputs to the conversion. They consist of a finite list
of systems as on the working opens above, in projective blocks and,
optionally, integral affine coordinates. Assign each object to exactly one system and one
record, also where presentations overlap, and retain the original point
so that the record recovers the object.

All blocks, including freely varying plane marks, are moving variables.
For $T\ge2$ in the range of use, suppose that each block height is at
most $C_H T^u$, with effective $C_H\ge1$ and an integer $u\ge0$, after
enlargement. At fixed $T$ we prescribe one vector of radii about zero
for the entire system and tuple of projective bins. In each block we fix
the height convention of Lemma~\ref{pr:rep} and use its radius. For
$P=2^i\le H_0<2P$ each balanced integral-basis scalar satisfies
\[
|z_{a l}|\le Ec(2P)^{1/d}\le R_P=\lceil 2EcP^{1/d}\rceil .
\]

Every affine integral-basis scalar is required to lie in its prescribed
interval, with radius at least one and an effective polynomial upper
bound in $T$. These intervals are the same for all records, and all
velocity bounds hold in these common boxes. The three presentations used
in the applications are as follows.

In the projective orbit presentation $mL=A-D$, $m\ge1$, use sup heights
for the embedding by $A$ and the base-point-free system of $D$ (possibly
$[1]$), and $H_L=(H_A/H_D)^{1/m}$. The embedding alone recovers the
point. Given the geometric comparison $H_A\le C_H H_L^t$ on the working
open with $t\ge m$, one has $H_D\le C_H H_L^{t-m}$. Both bounds are
therefore polynomial for $H_L\le T$. If $D$ is
recorded, use its graph and differentiate it too. In the open-orbit
application $T$ is the relative height cutoff, $t=mk$ with $k\ge1$, and
only the $A$-block is recorded, and the $D$-map enters only through the
height and the twist.

In affine incidence over the open where projection is an isomorphism,
retain the integral affine point with $\max_\sigma\|\sigma
x\|_\infty\le R=T$. Use $\lceil ER\rceil$ for each affine scalar, both
for values and for velocities. In particular affine velocity conjugates
are bounded by $E(E+1)R$. The
projective inverse graph satisfies the polynomial bound of
Lemma~\ref{pr:frames}. Using one applicable tuple of integral
polynomials at all places, of degree at most $\ell$ and archimedean
coefficient sums at most $M_1$, gives sup height at most
$M_1^d R^{d\ell}$ by integral content. Here the parameter is the radius
$R$ itself.

In the Fano embedding by $m(-K_X)$ use $B=h(x)^{1/m}$ and the given
effective comparisons $b_- B\le H_X\le b_+ B$ with $b_-,b_+>0$. On
$T/2<H_X\le T$ one has $T/(2b_+)<B\le T/b_-$. In particular
$T\ge2b_+B_{\min}$ suffices for a starting requirement $B\ge B_{\min}$.
The earlier graph and mark estimates propagate polynomial bounds through
any fixed finite tree for the selected records passing the stated mark
tests. For the shell one may bound the larger selection given just by these
two comparisons.

We use independent dyadic bins and the scalar radii of
Lemma~\ref{pr:rep}. A \emph{batch} is the set of records of one system
whose blocks lie in given dyadic height bins, so that its records lie in
one common box. In the second form of the next lemma batches are refined
by shares. For a fixed positive integer $q$, the \emph{share} of a
record is the tuple of residues modulo $q$ of the integer scalars of its
system. A refined batch consists of the records with one given share,
and the entries of the share are shared variables of
Theorem~\ref{ec:main}, held fixed in the batch. The equations relating
the scalars to their residues and quotients by $q$ are given in the
proof.

The next lemma converts the records into integral systems. Its input is
the finite list of systems above, with the block heights at most
$C_HT^u$ and the affine scalars in their prescribed intervals. At a
record, $V$ is the tangent space of its stratum, $U=F(V,\rho)$ is the
full cut of radius $\rho$, and $B$ is the Fano parameter above. The product
$\prod_s F_s$ of the fibre bounds \eqref{pr:rad} is taken over blocks,
with repetition. The \emph{box kernel} at a record is the set of integral
solutions of the linearized system in the box of the record, centered
at zero.

\begin{lemma}\label{pr:batch}
There are fixed integer polynomial systems having the records as
distinct integral zeros in centered boxes, with equal record and velocity
radii in each moving scalar, of either of the following forms.
\begin{enumerate}
\item Without shares. The box kernel maps to the tangent space of the
record, keeping the affine velocity coordinates, and each tangent vector
has at most $\prod_s F_s$ preimages. If projection to the affine
coordinates is an isomorphism on the working open, the same bound holds
for each affine velocity alone.
\item For purely projective records and fixed radii $0<\rho\le1$ at the
terminal nodes of the tree of records, with finitely many shares. If
$p(U)\le C_U B$ at each selected record, the box kernel has at
most $GT$ elements, where $G\ge1$ depends only on the systems, the
radii, $C_U$ and $b_-$ (Step~4 of the proof).
\end{enumerate}
\end{lemma}

For effectivity in the second form it suffices to have positive rational
lower bounds on the radii $\rho$ in the division step of the proof.

\begin{proof}
\emph{Step 1. Lifted equations.} Choose the balanced representatives
separately. Use the scheme equations on the working opens, homogeneous
in each projective block. Equivalently, one can homogenize chart
equations and multiply by the corresponding chart monomials to ensure
vanishing outside those charts when they define the reduced closure
there. On every nonzero block chart the lifted space is the product
with a scaling torus, obtained by dividing each block by the chosen
nonzero coordinate and keeping that coordinate separately.

Thus the kernel of the
lifted equations maps into the actual tangent, with precisely the
independent radial directions as the kernel of this projection at the
level of $K$-spaces.

\emph{Step 2. Expansion in the integral basis and the first form.}
Replace each $K$-coordinate by $\sum_i\beta_i z_i$, take coefficients
in the basis and clear fixed denominators. The selected tuples are
integral zeros of all the resulting polynomials. Performing this
substitution over $\mathbb Q[\epsilon]/(\epsilon^2)$ and taking the
coefficient of $\epsilon$ shows that the expanded differential is
exactly the original differential in basis coordinates, with the same
clearing. The box therefore gives the first claim by \eqref{pr:rad}, and
a working inverse determines the graph tangent from the affine velocity.
More generally, any given upper bound on the number of projected
velocity values, multiplied by the radial product, bounds the box
kernel.

\emph{Step 3. Shares.} The second construction, including the choices
of $q$ and $G$, is made only if some system uses it. We call the
systems that use it \emph{linked}. One positive integer $q$ serves for
all linked systems and all heights, chosen below after the terminal
formats and their radii are fixed. In each linked system append, for
every old integer scalar $z$ with old radius $R_z$, the \emph{link}
\[
z=q u_z+r_z,\qquad 0\le r_z<q,\qquad |u_z|\le1+R_z/q.
\]
Use $u_z=\lfloor z/q\rfloor$ and $r_z=z-qu_z$. For every integer $z$ we
have $0\le r_z\le q-1$ and
\[
|u_z|\le (|z|+q-1)/q\le 1+R_z/q .
\]
Only the residue tuple is held fixed in a batch. The old radii are unchanged,
and the new record and velocity radius is $1+R_z/q$.

Differentiation gives $\dot z=q\dot u_z$, so division is integral and
the added velocities are unique. The old homogeneous linear differential
equations still hold after division. Projectivize the divided velocities
and multiply by $Q$ of Lemma~\ref{pr:rep}. The resulting vectors are
finite-integral in $V$ and of Minkowski length at most $C_v/q$, where
one may take
\[
C_v= Q c_3 c^{d-1}\sqrt{d\sum_{\text{blocks}}s}.
\]
Indeed we use the bound $|\dot z|\le R_z$, which holds \emph{before}
dividing. Choose $q$ after fixing the tree, so that $C_v/q\le\rho$ for
every linked format; this choice is independent of $T$.

\emph{Step 4. Packing and the second form.} The $K$-span $W$ of all
these vectors is contained in $U$, and Lemma~\ref{pr:cut} gives
$p(W)\le p(U)$. If
$i=\dim W>0$, the last greedy minimum of $W$ is at most one, because
these vectors span it. By
Lemma~\ref{pr:pack} the number of values is at most $P_i p(W)$, where
\[
P_i=[2(1+di)E]^{di}|\Delta_K|^{-i/2},\qquad P_0=1.
\]
Rank zero gives one projected value. Equality of two projected values
implies equality of the original projective velocities, so
\eqref{pr:rad} still bounds the fibres.

Take for $G$ any integer upper bound for the maximum, over linked
formats and possible ranks, of
\[
\left(\prod_{\text{blocks}}F_s\right)
\max(1,P_i)\max(1,C_U)\max(1,b_-^{-1}).
\]
This proves the second claim, including empty batches. Recoverability
and the one-record selection give multiplicity one in both forms.
\end{proof}

\subsection{Summation over height bins}\label{pr:sum}

We now sum the counter of Theorem~\ref{ec:main} over all batches of
Lemma~\ref{pr:batch}. For a nonempty list, let $J_*$ be the number of
fixed systems, $w_*$ the maximum number of independently binned
projective \emph{blocks} in a system, and $f_*$ the maximum number of
entries of a share. An unlinked system has just the empty share, and if all
systems are unlinked we read $q^{f_*}$ as one.

Compute maxima for the number of moving scalars, the number of
equations, the total degrees and the coefficient $\ell^1$-norms by
expansion \emph{before} specializing shares, including every link
(degree one, norm $q+2$). Use one for the degree and norm bounds if
there are no equations, and positive upper bounds where required.

Choose an integer $a_*\ge1$ bounding heights, scalar sizes, shares and
all radii by $T^{a_*}$ for $T\ge2$. For each bound $C T^u$ take $u+k$ or
larger with $2^k\ge\max(1,C)$, using integral upper bounds for $C$ and
$u$. This works for the added radii, since $1+R_z/q\le2R_z$.

For each system, bin tuple and allowed share there is now one box.
Writing $x$ for all moving scalars, $y$ for this fixed integral share and
$F$ for the expanded equations, including any links, we obtain the
system
\[
F(x,y)=0,\qquad |x_i|\le R_i,\qquad 1\le R_i\le T^{a_*},
\qquad |y_j|\le T^{a_*}.
\]
The tuples are integral and have multiplicity at most $\mu=1$. The
kernel to be counted is the entire set of integral $v$ satisfying
$D_XF(x,y)v=0$ and $|v_i|\le R_i$, with exactly these radii.

Write $\log_2 X=\log X/\log 2$ for the base-two
logarithm. Each bin index has at most
$1+a_*\log_2 T\le(3+2a_*)\log T$ possibilities, so
there are at most $J_* q^{f_*}\big((3+2a_*)\log T\big)^{w_*}$ batches, and the
selection is finite.

Any bin and share combination with no records is skipped, since any
nonnegative kernel bound holds there. For a common full kernel
bound $J\ge0$ we have $J\ge1$ on any nonempty batch, since zero is
counted. The second form of Lemma~\ref{pr:batch} gives $J=GT$, and the
first is used with the separately proved kernel bound for orbits,
including radial fibres. A system with no moving scalars has at most one record per
share, by recovery (the case $N=0$ of Theorem~\ref{ec:main}).

For positive moving dimension, apply Theorem~\ref{ec:main} with
$B_0=J$, using the actual systems and bounding the numerical constants
by monotonicity. Multiply the
single-batch bound $A_c J\exp(Q_c\Phi(T))$ by the number of batches
displayed above. This also covers dimension zero, with $A_c\ge1$ and
$Q_c\ge0$. If there are only such systems, take $A_c=1$ and $Q_c=0$
and omit the application of Theorem~\ref{ec:main}.

For $\log T\ge100$ one may add $w_*$ to $Q_c$ instead of retaining
$(\log T)^{w_*}$. Indeed, for $x=\log T$ one has
$\log\log x\le\log x\le\sqrt x$ by differentiation, hence
$\log x\le x/\log\log x=\Phi(T)$. The starting cutoff is the maximum of
this condition, of all applicable thresholds of Theorem~\ref{ec:main} and
of the geometric starting requirements.
\section{Counting on the whole open orbit}\label{orb:section}

In this section we bound the number of rational points of bounded height
on the open orbit of a group action, first on a smooth projective variety
(Theorem~\ref{orb:main}) and then on an affine cone
(Theorem~\ref{orb:aff}). The exponent is the Fujita invariant of the
height bundle, and only the locus where the infinitesimal action
degenerates is removed.

Both counts apply the common-box theorem
(Theorem~\ref{ec:main}). Its differential input comes from a determinant:
at a point of the orbit, short tangent vectors, the action fields and a
section of a pluri-adjoint bundle give a nonzero rational number, which
is bounded above at infinity and below by the product formula. For
Grassmannians, geometry of numbers gives a direct bound with no subpower
factor (Proposition~\ref{orb:grassmann}).

Let $K$ be a number field of degree $d$, with ring of integers $\mathcal O$.
We use all $d$ complex embeddings $\sigma$ of $K$, including both members
of each conjugate pair. We use the relative sup height $H$ and the function $f$ given by
\[
H([z])=\frac{\prod_\sigma\|\sigma z\|_\infty}
{N(\sum_i\mathcal O z_i)},\qquad
f(T)=\frac{\log T}{\log\log\log T}.
\]
Here $N$ is the norm of fractional ideals, and $f(T)$ equals $\Phi(T)$
for $T\ge E_3(1)$. Rescaling $z$ leaves $H$
unchanged by the norm formula, and any nonzero coordinate shows $H\ge1$.

We now describe the setting of the projective theorem. Let $X/K$ be
smooth, projective and geometrically integral of dimension $n>0$, and let
a smooth algebraic group $G/K$ act on $X$ over $K$ with a geometric open
orbit $U$.

Let $L$ be a big nef line bundle on $X$, given together with
an identification, in additive notation,
\[
L'=mL=A-D,\qquad m\ge1\text{ integral}.
\]
Here $A$ is given by a projective embedding and $D$ by a base-point-free
system defining a morphism to projective space (possibly the constant
block $[1]$). Writing $H_A,H_D$ for the heights of the images under these
two maps, we put
\[
H_L=(H_A/H_D)^{1/m},\qquad
a=\min\{s:[K_X]+s[L]\in\overline{\mathrm{Eff}}^1(X_{\mathbb C})\},
\]
where $\overline{\mathrm{Eff}}^1(X_{\mathbb C})$ is the closure of the
cone of effective numerical divisor classes. We call $a$ the Fujita
invariant of $L$.

\begin{theorem}\label{orb:main}
In this setting, $a$ is nonnegative, rational and computable, and
\begin{equation}\label{orb:proj}
\#\{P\in U(K):H_L(P)\le B\}
\le A_* B^a\exp(C_* f(B))\qquad(B\ge B_*).
\end{equation}
The complement of $U$ is the locus where
$\operatorname{Lie}(G)\otimes\mathcal O_X\to T_X$ has rank less than $n$.
For every integral geometric subvariety of positive dimension meeting $U$,
the pullback of $L$ to a smooth projective resolution is big and nef, and
its Fujita invariant there is at most $a$.
\end{theorem}

Theorem~\ref{orb:main} is Theorem~\ref{intro:thmC} of the introduction.
The affine theorem concerns a cone. Let $C\subset\mathbb A^p_K$ be an
integral homogeneous cone of dimension $h>0$ with a smooth dense
geometric open orbit $V$ of a smooth algebraic group acting linearly over
$K$, and assume that $V$ is stable under nonzero dilations. Let $\omega$
be a nonzero rational top differential over $K$ with
$[t]^*\omega=t^b\omega$ for the dilation $[t]$, regular on a smooth
resolution proper over $C$.

\begin{theorem}\label{orb:aff}
In this setting $b\ge1$, and
\begin{equation}\label{orb:raw}
\#\{0\ne x\in V(K)\cap\mathcal O^p:
\max_\sigma\|\sigma x\|_\infty\le R\}
\le A_* R^{db}\exp(C_*f(R))\qquad(R\ge R_*).
\end{equation}
The points removed from $C$ are those of the singular locus, those of the
smooth part where the action has rank less than $h$, and the origin. In
particular the exponent of the relative box parameter $R^d$ is $b$.
\end{theorem}

In both theorems the constants and the starting cutoff are computable
from exact field data with an integral basis, from equations, action and
chart maps, and from the indicated bundle and coordinate data or linear
representation and form. The geometric hypotheses, including the
extension of $\omega$ in Theorem~\ref{orb:aff}, are assumed, and the
resolution to which $\omega$ extends is not part of the input.
When the weight $b$ is not specified, it is read from the identity
$[t]^*\omega=t^b\omega$ over $K(t)$ at the generic point. For smaller
positive arguments the bounds hold with the argument replaced by the
starting cutoff.

\subsection{The infinitesimal action and generation of sections}

We first identify the open orbit with the full-rank locus of the
infinitesimal action. We then show that twice a line bundle with a
nonzero section is generated by global sections on the orbit.

\begin{lemma}\label{orb:move}
On a smooth geometrically integral variety with a geometric open orbit
as above, the full-rank locus of the infinitesimal action is that orbit,
also for the geometric identity component. In Theorem~\ref{orb:main},
if $M$ has a nonzero geometric section, then $2M$ is generated on $U$
by global sections, over $K$ if $M$ is defined over $K$.
\end{lemma}
\begin{proof}
Work over an algebraically closed field of characteristic zero. The
identity component $G^0$ is irreducible, since the components of a smooth
group are disjoint. For the orbit map $g\mapsto gx$ on $G^0$, the generic
differential rank equals the dimension of the image closure, by taking
a separating transcendence basis of its function field. Translation on
the source and the corresponding automorphism on the target transport
this rank to the identity.

A full-dimensional image contains a nonempty open set by
constructibility, and its translates cover the orbit. Two such orbits
cannot be disjoint. Since $G$ has finitely many components, a
full-dimensional $G$-orbit requires full dimension already for $G^0$.
This proves the first assertion. It descends to $K$: differentiate the
given action in a $K$-basis of the Lie algebra and take the maximal
minors in local tangent frames, or use the ambient coordinates of the
fields on smooth embedded charts. These equations compute the closed
complement.

For the assertion on sections we use
Kleiman~\cite[Theorems~2.5, 4.8 and~5.4]{kleiman-2005}: the Picard functor
here is represented and its identity component is projective. Indeed the
geometric variety is projective, integral and normal, has a point and has
only constants as global functions, universally by flat base change over
the field. Pullback in families defines the morphism
$(g,Q)\mapsto g^*Q-Q$ on $G^0\times(\operatorname{Pic}^0 X)_{\rm red}$.

This morphism maps both $\{1\}\times(\operatorname{Pic}^0X)_{\rm red}$ and
$G^0\times\{0\}$ to zero. The second factor is complete, and both factors
are connected group varieties, hence irreducible, so the product is
irreducible. By the rigidity theorem \cite[Theorem~1.1]{milne-av} the
morphism is identically zero, that is, $G^0$ acts trivially on
$\operatorname{Pic}^0$.

Now $g^*M-M$ lies in $\operatorname{Pic}^0$ by connectedness. Applying
$(g^{-1})^*$ to this difference yields
\[
g^*M+(g^{-1})^*M=2M\quad\text{in the Picard group}.
\]
For $x\in U$ and a nonzero section $s$ of $M$, both $s(gx)\ne0$ and
$s(g^{-1}x)\ne0$ are dense open conditions on $G^0$ by transitivity.
Their intersection gives a product of pullbacks that is nonzero at
$x$. Global sections commute with scalar extension, by the equalizer on a
finite affine cover and flatness. Thus a $K$-basis of sections of $2M$
generates on $U$ when $M$ descends.
\end{proof}

\subsection{Computing the geometric exponent}

The Fujita invariant $a$ is certified by two lists of sections: one bounds the
height $H_A$ by a power of $H_L$ on $U$, and the other is a section of a
pluri-adjoint bundle whose slope is exactly $a$.

\begin{lemma}\label{orb:cert}
In the setting of Theorem~\ref{orb:main} one can compute integers
$k,r>0$, $q\ge0$ and finite lists of $K$-sections of
\[
2(kL'-A),\qquad rK_X+qL',
\]
each with no common zero on $U$, such that $a=mq/r$.
\end{lemma}
\begin{proof}
\emph{Step 1.} We construct the first list. By bigness there is $k$ with
$kL'-A$ effective up to linear equivalence. Indeed along a subsequence
$h^0(kL')\gg k^n$, whereas the restrictions to a fixed general hyperplane of
$A$ span a space of dimension $O(k^{n-1})$: multiply on it by the $k$-th power of a section
of a sufficiently positive twist of $-L'$ avoiding all associated points,
and use the Hilbert polynomial for the resulting very ample powers. This
argument applies also to $L$ itself. Lemma~\ref{orb:move} now gives the
first list.

On any integral curve $C_0$ meeting $U$, every effective divisor has
nonnegative degree, since a section of twice its class can be chosen
nonzero at a point of the curve. By closure the same holds for every
pseudo-effective class. In particular $kmL\cdot C_0\ge A\cdot C_0>0$.

\emph{Step 2.} We show that $a$ exists, is finite and nonnegative, and
treat the case $a=0$. Wedging $n$ infinitesimal fields independent
somewhere gives a nonzero section of $-K_X$. If it is nowhere zero, it
trivializes $K_X$ and $a=0$: indeed $L\cdot A^{n-1}>0$ by the big
decomposition, and pseudo-effective classes pair nonnegatively with
$A^{n-1}$. Otherwise its zero divisor has strictly positive ample degree,
so $a>0$. The minimum defining $a$ exists by closedness and is finite since $L$ is
big (a positive multiple is ample plus effective, and a large enough
ample multiple absorbs $K_X$). By minimality, the adjoint class $[K_X]+a[L]$ is not in the interior of
the cone.

\emph{Step 3.} For $a>0$ we construct a klt boundary in the class of
$aL$, working over $\mathbb C$. Write $L\sim_{\mathbb Q}H+E_0$ with $H$
ample and $E_0\ge0$, using the construction of Step~1. Choose rational
$w>a$. For sufficiently small rational $0<\delta<w$ the pair
$(X,\delta E_0)$ is Kawamata log terminal (klt): on a log resolution the
boundary coefficients in the crepant pullback are $<1$ at zero and vary
linearly. Here we use principalization of an ideal on a smooth
characteristic-zero variety with normal-crossing total divisor
(W{\l}odarczyk~\cite[Theorem~1.0.1]{wlodarczyk-2005}).

The rational class $(w-\delta)L+\delta H$ is ample, since the ample cone
is open and convex and nef classes lie in its closure. Add to $\delta E_0$
a general member of a very ample multiple of this class, divided by that
multiple, taken $>1$. The result $\Delta_w\sim_{\mathbb Q}wL$ is klt.
Indeed the pulled-back free system cuts each smooth normal-crossing
stratum transversely: the universal hyperplane incidence there is a
projective bundle, and its projection to the hyperplane space has smooth
general fibre by generic smoothness in characteristic zero, or misses a
general parameter. Scaling down gives a big effective real boundary
$\Delta=(a/w)\Delta_w\sim_{\mathbb R}aL$, with klt pair and
pseudo-effective real Cartier adjoint.

\emph{Step 4.} We run the minimal model program on $(X,\Delta)$. We use
Birkar--Cascini--Hacon--McKernan~\cite[Theorem~1.2(1), Definitions~3.6.1
and~3.6.6, and Lemma~3.9.3]{bchm-2010}. Over a point the theorem gives a
log terminal model for a projective klt pair with big boundary and
pseudo-effective adjoint, as just constructed.

This model is in particular a weak
log canonical model, so the lemma for a klt pair with big real boundary
gives a contraction $h_0:Y\to S$ of this model onto a projective variety,
with ample real $J$ on $S$. Explicitly, put $D_Y=K_Y+\Delta_Y$, where the
boundary is pushed forward. On a smooth common resolution $p_0:W\to X$,
$u_0:W\to Y$ we have
\begin{equation}\label{orb:model}
p_0^*(K_X+\Delta)=u_0^*D_Y+F_0',\quad
F_0'\ge0\text{ exceptional over }Y,\qquad
D_Y\sim_{\mathbb R}h_0^*J.
\end{equation}

Indeed the model is a birational contraction with nef adjoint, and the
difference in \eqref{orb:model} is effective by negativity in the
definition. Discrepancies on $Y$ increase by the coefficients of that
difference, also on further pullback. The pushed boundary is big as well:
sections of multiples of $\Delta_w$ persist under the contraction, since
each prime divisor downstairs has a strict transform upstairs and the
model is $\mathbb Q$-factorial. Scaling by $a/w>0$ preserves bigness.

\emph{Step 5.} We show $\dim S<n$. Otherwise $h_0u_0$ is dominant and
generically finite. Write $J$ as a positive real combination of very ample
Cartier divisors (by openness and rational approximation in a finite
divisor space).

For one summand $J_1$, the pullbacks of $|jJ_1|$ have
section dimension of order $j^n$ by dominance and the Hilbert polynomial.
Subtract a \emph{fixed} effective divisor in $|p_0^*(lL)|$, for suitable
$l>0$, from these growing pullbacks. The restrictions to it span only $O(j^{n-1})$ dimensions
by the very ample twist argument of Step~1, also on a nonreduced divisor.
Thus for some $j$ we can subtract $p_0^*(lL)$ from $(h_0u_0)^*(jJ_1)$
and retain an effective representative. Keeping the other summands
effective, \eqref{orb:model} and pushforward give an effective real
representative of $K_X+(a-\epsilon)L$ for some $\epsilon>0$,
contradicting the minimality of $a$.

\emph{Step 6.} We find a curve $C_0$ meeting $U$ with $(K_X+aL)\cdot
C_0=0$. Put $s=n-\dim S>0$. The set on $Y$ where $u_0$ is not an
isomorphism has codimension at least two. Indeed at a height-one point of
the normal target the rational inverse extends over the DVR by
properness, hence on a neighborhood by finite presentation, and the
compositions are identities by separatedness. On a general fibre of $h_0$
this bad set has dimension at most $s-2$: discard nondominating
components and subtract $\dim S$ from the dimension of each dominating
component. Likewise, the intersection of that fibre with the complement
of a dense open identified by $u_0,p_0$ with an open of $U$ has dimension
at most $s-1$.

Cut an $s$-dimensional fibre component by $s-1$ general very ample
hyperplanes; for $s=1$ there are no cuts. The cut avoids the first set
and meets the second in dimension at most zero, and it has a curve
component by positivity of the very ample degree. Such a curve lifts
disjointly from $F_0'$ and maps birationally to a curve $C_0$ meeting
$U$. By \eqref{orb:model} and the degree formula,
\[
(K_X+aL)\cdot C_0=0,\qquad
a=-\frac{K_X\cdot C_0}{L\cdot C_0}\in\mathbb Q.
\]

\emph{Step 7.} We construct the second list. By \eqref{orb:model} and
pushforward, $K_X+aL$ has an effective real representative. Keep the
finitely many principal divisors in this real linear equivalence.
Effectivity on the union of supports is a feasible system of rational
linear inequalities in their coefficients, and so has a rational solution
by elimination. Clear denominators, make the coefficient of $L$ divisible
by $m$, and apply Lemma~\ref{orb:move} to obtain the second list.

\emph{Step 8.} We give the stopping tests. Compute the wedge of Step~2
and test its zero set, using its inverse when $a=0$. Otherwise enumerate
in parallel $r,q>0$, covering section lists over $K$, and projective
curve schemes over finite extensions of $K$ in $X$. Require dimension
one, boundary intersection of dimension at most zero, positive
$L'$-degree and degree zero for $rK_X+qL'$ on the one-cycle. The section
gives $a\le mq/r$, and testing pseudo-effectivity against the cycle gives
$a\ge mq/r$. Section lists, also for the first system as $k$ varies, are
found by enumerating chart expressions, checking transition identities,
and deciding by ideal computations whether common zeros on $U$ exist.

\emph{Step 9.} We prove that the enumeration of Step~8 terminates, for
which a complex curve with the properties tested there suffices. Use its homogeneous equations, those for its boundary
intersection, and graded module presentations for the restrictions of
$K_X$ and $L'$ (tensor fixed presentations with the quotient ring).

We preserve the containment identities in $X$ and the Hilbert polynomials of
these schemes and modules. This is possible over a localization of the
finitely generated $\bar K$-algebra of coefficients in $\mathbb C$:
invert the finitely many denominators and leading pivots in Gr\"obner
basis computations, retaining generator identities in both directions and
critical-pair reductions. The standard monomials are then unchanged, and
by the Nullstellensatz a closed point of this nonempty base has residue
field $\bar K$.

The degree of a line bundle on the cycle is the difference of its Hilbert
polynomial and that of the structure sheaf. Indeed by a prime filtration
the point terms cancel, and on integral curves the difference is the
degree independently of twist (pass to the normalization, where the
finite-length quotient cancels, and add or subtract points of a
representing divisor). Thus embedded or isolated points do not affect the
test. The specialized finite data are defined over a finite extension of
$K$, which proves termination.
\end{proof}

\begin{lemma}\label{orb:sub}
The subvariety assertion of Theorem~\ref{orb:main} holds.
\end{lemma}
\begin{proof}
Let $j:Z\to X$ be the indicated resolution followed by inclusion, with
$\dim Z=l>0$. At a general point over $U$ choose a section of the first
list of Lemma~\ref{orb:cert} that is nonzero there. Its restriction shows
that $j^*L$ is big, since $j^*A$ is big: the hyperplane sections of all
degrees on the image pull back injectively and grow like $k^l$ in degree
$k$. Nefness pulls back by the curve degree formula. Where $dj$ has rank
$l$, choose $n-l$ fixed global action fields completing the tangent image
and a section of the second list nonzero there. Contract each canonical
factor with those fields, then pull back the remaining $l$-forms. This
gives a regular nonzero section of $rK_Z+qj^*L'$, which proves the
inequality for the Fujita invariant.
\end{proof}

\subsection{Balanced representatives and a determinant test}

We fix constants attached to the integral basis, choose balanced
representatives of projective points, and then state the two tools of the
proofs: a summation of Theorem~\ref{ec:main} over height bins and a
determinant test for the size of a finite set of tangent vectors.

Let $\beta_1,\ldots,\beta_d$ be the integral basis and let $E\ge1$ be an
integer bounding the absolute row sums of $(\sigma\beta_i)_{\sigma,i}$ and
of its inverse. Let $c\ge2$ be an integer with $2^{-r_2}c^d$ greater than
the covolume of $\mathcal O$ in real and unscaled real-imaginary
coordinates, where $r_2$ is the number of complex pairs. Both integers can
be found with strict upper bounds by algebraic arithmetic.

For each projective point we choose just one integral representative $z$
such that
\begin{equation}\label{orb:bal}
N((z_i)_i)\le c^d,\qquad
c^{1-d}H([z])^{1/d}\le\|\sigma z\|_\infty\le cH([z])^{1/d}.
\end{equation}

Such a $z$ exists. For initial coordinates $z^0$ of content $I$ the
lattice $I^{-1}$ has covolume $\operatorname{covol}(\mathcal O)/NI$. Use
the symmetric box with bounds $cH^{1/d}/\|\sigma z^0\|_\infty$ at real
places and these bounds divided by $\sqrt2$ on each complex real and
imaginary part. Its volume exceeds $2^d$ times that covolume, which gives
a nonzero scalar in $I^{-1}$ by the lattice box principle (two points in
the half-box agree modulo the lattice by volume). The upper bounds follow,
and taking products and using that an integral content has norm at least
one gives the rest. We choose $z$ by a fixed order among the finitely many
possibilities. Put
\[
\begin{gathered}
Q=(c^d)!,\qquad c_2=2Ec,\qquad c_3=E(c_2+1),\\
L_1=2c_3c^{d-1},\qquad F_0=(2\lceil EQL_1\rceil+1)^d.
\end{gathered}
\]

The ideal $(z_i)_i$ contains $Q$, since its index kills the quotient. In
the bin $P\le H([z])<2P$, $P=2^i$, $i\ge0$, give all integral-basis
coordinates of $z$ radius $\lceil c_2P^{1/d}\rceil$. This box contains the
record by \eqref{orb:bal}. A velocity $w$ in the same box satisfies
$\|\sigma w\|_\infty\le c_3P^{1/d}$.

Two short lifts of one projected velocity that differ only by $\lambda z$
in this block satisfy $Q\lambda\in\mathcal O$ and $|\sigma\lambda|\le
L_1$ by \eqref{orb:bal}. Relative to any one lift the integral
coefficients of $Q\lambda$ are bounded by $EQL_1$, so there are at most
$F_0$ lifts. Also, at a maximal coordinate $z_i$, for $t_j=z_j/z_i$,
\begin{equation}\label{orb:ratios}
dt_j(w)=(w_j-t_jw_i)/z_i.
\end{equation}
This has modulus at most $L_1$ at infinity for short lifts. At a finite
place $v$ it lies in $Q^{-1}\mathcal O_v$ for \emph{any} integral lift,
since $Q/z_i$ is locally integral. Maximal coordinates are chosen anew at
each place and embedding.

The summation lemma concerns a set recorded injectively by one such block
of height at most $C_HT^u$, with integers $C_H\ge1$, $u\ge0$, optionally
together with affine integral coordinates of conjugate moduli at most $T$,
given integral-basis radii $\lceil ET\rceil$. All records solve the same
fixed list of polynomial equations over $K$ in these coordinates, and the
differential kernel at a record is taken in the same centered box.

Substitute integral-basis variables in these equations, extract all
basis coefficients and clear denominators. Write $N_0\ge1$ for the
expanded number of variables, $r_0$ for the number of equations, and
$D_0,C_1\ge1$ for integer upper bounds on degree and coefficient
$\ell^1$-norm. Let $C_{\rm vel}\ge1$ be the constant of the bound
$C_{\rm vel}T^\alpha$ on the size of the differential kernel assumed in
Lemma~\ref{orb:batch} below. With $\log_2$ as in
Section~\ref{pr:sum}, put
\begin{equation}\label{orb:batchconst}
\begin{gathered}
C_{\rm bin}=1+C_H+2u,\qquad
e=1+u+\bigl\lceil\log_2((c_2+1)C_H+E+1)\bigr\rceil,\\
M_c=10^6(2+N_0+r_0+D_0+C_1+e)^6,\qquad K_c=M_c^6,\qquad c_0=1000M_c^4,\\
A_*=1000(N_0+1)3^{N_0}C_{\rm bin} C_{\rm vel},\qquad
C_*=4c_0(N_0+1)(K_c+1)+2,\\
T_*=\max\{2,\exp(100),E_3(c_0(10K_c+1))\}.
\end{gathered}
\end{equation}

\begin{lemma}\label{orb:batch}
In this setting, suppose that at every record the full integral
differential kernel has size at most $C_{\rm vel}T^\alpha$, with
$C_{\rm vel}\ge1$ and $\alpha\ge0$. Then the
number of records is at most $A_*T^\alpha\exp(C_* f(T))$ for $T\ge T_*$,
with $A_*$, $C_*$ and $T_*$ as in \eqref{orb:batchconst}.
\end{lemma}
\begin{proof}
Substitution modulo $\epsilon^2$ at a record plus $\epsilon$ times an
increment shows that the integer Jacobian system is exactly the original
differential system for integral increments. For $T\ge2$ there are at most
\[
1+\log_2 C_H+u\log_2 T\le C_{\rm bin}(1+\log T)
\]
bins, and every radius lies between $1$ and $T^e$, by $P\le C_HT^u$ and
$\lceil ET\rceil\le(E+1)T$. In each bin the records are distinct integral
simultaneous zeros in one common centered box. We apply
Theorem~\ref{ec:main} with no shared variables, multiplicity one,
exponent $e$ and kernel bound $C_{\rm vel}T^\alpha$, also for empty
bins. The velocity radii are the record radii, and only selected records
are tested. With the constants \eqref{orb:batchconst} the bin factor is
absorbed, since $\log(1+x)\le2\log x\le2x/\log\log x$ for $x=\log
T\ge100$, as in Section~\ref{pr:sum}.
\end{proof}

The determinant test concerns the following data. Let $\Lambda$ be a
finitely generated additive subgroup of a $K$-space $W$ of dimension $l$,
and $S_0\subset\Lambda$ a finite set of rational rank $s$. Fix a spanning
list of $W$ over $K$ and a nonzero tensor
$\tau\in(\bigwedge^l W^*)^{\otimes r}$, $r>0$. Complete any independent
$s$-tuple from $S_0$ to a rational basis by $\beta_i$ times list
elements, keeping those completing columns fixed when the first $s$
columns vary. In a $K$-basis write $\tau=b_0\eta^{\otimes r}$ for the
coordinate volume $\eta$, and let $U_0$ be the $l\times dl$ matrix of the
columns. Set
\begin{equation}\label{orb:stack}
\mathcal D=\left(\prod_\sigma\sigma(b_0)\right)
\det\begin{pmatrix}\sigma_1 U_0\\ \vdots\\ \sigma_d U_0\end{pmatrix}^{r}.
\end{equation}

\begin{lemma}\label{orb:det}
Suppose $s>0$, $|\mathcal D|\le D_1$ on each chosen tuple, and
$|\mathcal D|\ge D_2>0$ when the tuple is replaced by a basis of
$\Lambda\cap\operatorname{span}_{\mathbb Q}S_0$. Then
$|S_0|\le3^s(D_1/D_2)^{1/r}$. In rank zero $|S_0|\le1$.
\end{lemma}
\begin{proof}
The proposed list spans rationally, and the stacked matrix is invertible:
for the rational basis of $\beta_i$ times coordinate vectors it is a
permuted direct sum of invertible embedding matrices. Changes of $K$-frame
cancel in \eqref{orb:stack}, and Galois permutes the row blocks in a
normal closure, so $\mathcal D^2\in\mathbb Q^*$. Under a rational change $T_0$ of the first $s$ columns of the tuple,
the absolute squared test scales by $|\det T_0|^{2r}$.

The group $\Lambda$ is torsion free and finitely generated, hence a free
lattice of finite rank. Lemma~\ref{pr:index}, applied to the test
$|\mathcal D|^2$ with $e=2r$ and the bounds $D_1^2$ and $D_2^2$, gives
$|S_0|\le3^s(D_1^2/D_2^2)^{1/(2r)}$ and, in rank zero, $|S_0|\le1$.
\end{proof}

To use the test at all places, we expand the determinant by its $d$ row
blocks in each of the $r$ copies. Each copy partitions the columns into
$d$ ordered blocks of size $l$ with the internal order inherited, giving
$(dl)!/(l!)^d$ terms. For a fixed embedding the $r$ resulting minors
times $\sigma(b_0)$ are exactly $\sigma(\tau)$ evaluated on the
corresponding $r$ lists of $l$ vectors. This applies to all columns
independent over $\mathbb Q$. At a rational prime $p$ we use all embeddings into
$\overline{\mathbb Q}_p$ with $|p|_p=p^{-1}$. The same expansion applies
there, and by the ultrametric inequality the number of terms then
contributes no factor to the bound.

\subsection{Proof of the projective bound}

We now prove Theorem~\ref{orb:main}. The first list of
Lemma~\ref{orb:cert} bounds the height of the recorded block, and the
second list, together with the action fields, feeds the determinant test.

\begin{proof}[Proof of Theorem~\ref{orb:main}]
\emph{Step 1.} We set up charts. The assertions on $a$, on the complement
of $U$ and on subvarieties are Lemmas~\ref{orb:move}--\ref{orb:sub}.
Write $x,y$ for lifts of the $A$- and $D$-images. The graph in the
product of projective spaces is closed, since the second map is a
morphism on the embedded projective variety. On $x_i y_j\ne0$ its affine
coordinates are $X_a=x_a/x_i$, $Y_b=y_b/y_j$, and regular functions are
polynomials in these ratios modulo the chart ideal. For the local
expressions below we use integer bounds, at least one, for the sums of
absolute coefficient moduli at every complex embedding, and positive
integer denominators clearing the coefficients into $\mathcal O$. Such
bounds are computable for any finite list by exact arithmetic and upper
rounding.

\emph{Step 2.} We bound $H_A$ by a power of $H_L$. At a rational point of
$U$ choose one nonvanishing section of $2(kL'-A)$ from the first list. In
the frame $x_i^{2(k-1)}y_j^{-2k}$ let $F_H,D_H$ be the polynomial bounds
just described, uniformly in charts and sections. Evaluation in the lifts
gives a single nonzero scalar in $K$. At each place we use maximal
coordinates in both blocks. The polynomial factors have moduli bounded by
$F_H$ at infinity and by $|D_H|_p^{-1}$ over $p$. Multiplying over all
embeddings and all places of $\mathbb Q$, the scalar has product one and
the frame contributes $H_A^{2(k-1)}H_D^{-2k}$, since the finite sup
product is the reciprocal content norm. Hence
\[
1\le(F_HD_H)^d(H_L^{mk}/H_A)^2,
\qquad H_A\le C_H H_L^{mk},\quad C_H=(F_HD_H)^d .
\]

\emph{Step 3.} We set up the records. We use $T=B$ and $u=mk$ in
Lemma~\ref{orb:batch}. We record only the
balanced $x$ and use homogeneous generators of the scheme ideal of the
$A$-embedding, so the recording is injective. The $D$-map enters only
through the twist. Over $x_i\ne0$ the cone is the product of the
dehomogenized chart and $\mathbb G_m$. Its tangent space projects to
$W=T_PX(K)$ at the point $P$ with kernel $Kx$, so each projected value
has at most $F_0$ short lifts.

\emph{Step 4.} We set up the determinant. Let $\Lambda$ be the projection
of the entire integral Jacobian kernel and $S_0$ that of the short
kernel. The group $\Lambda$ is finitely generated, as the image of a
subgroup of a free abelian group of finite rank.

In Lemma~\ref{orb:det} we use the action fields and a section of $rK_X+qL'$ from the second list
that is nonzero at $P$, evaluating its twist in $x,y$. In the frame
$x_i^q y_j^{-q}$ the section has a polynomial expression of
the form
\[
\sum_{I_1,\ldots,I_r} F_{I_1,\ldots,I_r}(X,Y)
dX_{I_1}\otimes\cdots\otimes dX_{I_r},\qquad
dX_I=\bigwedge_{a\in I}dX_a,\quad |I|=n.
\]
Indeed the chart is an open subset of the embedded $A$-chart, so the
$dX_a$ alone generate its cotangent sheaf. On the affine graph chart this
is module generation, which is preserved by exterior and tensor powers.

Expressions are found by solving in these finitely presented modules, or
by enumerating polynomials and testing identities at the generic point.
Denote by $F_\tau,D_\tau$ the bounds for the whole coefficient list of any one
expression, and by $V_1,D_V$ those for each $dX_a(\beta_i W_j)$, with
$W_j$ an action field.

\emph{Step 5.} We bound the determinant above and below. Put
$V_2=\max(V_1,L_1)$ and
$h_v=\prod_\sigma(\|\sigma x\|_v/\|\sigma y\|_v)$ for $v=\infty,p$. By
\eqref{orb:ratios}, all derivative entries on short columns and
completing fields at infinity are bounded by $V_2$. On arbitrary integral
lifts and completing fields over $p$ they are bounded by
$|D_V Q|_p^{-1}$. The block expansion of \eqref{orb:stack} now gives
\[
\begin{aligned}
|\mathcal D|_\infty &\le ((dn)!)^r F_\tau^d V_2^{dnr} h_\infty^q
&&\text{on short tuples},\\
|\mathcal D|_p &\le |D_\tau|_p^{-d}|D_VQ|_p^{-dnr} h_p^q
&&\text{on integral lifts}.
\end{aligned}
\]
Indeed each archimedean wedge contributes at most $n!$ times the
derivative bound to the power $n$, which cancels the internal factorials
in the term count.

A basis of the intersection in Lemma~\ref{orb:det} admits arbitrary
integral lifts by the definition of $\Lambda$. On that basis the product
formula for $\mathcal D^2$ gives an archimedean lower bound equal to the
reciprocal product of the displayed finite upper bounds. Thus the ratio of
upper to lower bounds contains precisely
$(h_\infty\prod_p h_p)^q=(H_A/H_D)^q$, and taking the $r$-th root gives
$H_L^{mq/r}=H_L^a$.

\emph{Step 6.} We conclude. Allowing rank zero separately by $B\ge1$, the
full kernel has size at most $C_{\rm vel}B^a$ with
\[
C_{\rm vel}=F_0\,3^{dn}(dn)!\,(F_\tau D_\tau)^{d/r}(V_2D_V Q)^{dn}.
\]
Lemma~\ref{orb:batch} with $B_*=T_*$ proves \eqref{orb:proj}.
\end{proof}

The same argument gives several variants. For big $L$ not assumed nef, a
given nonzero section of $r_1K_X+q_1L$, with $r_1>0$ and $q_1\ge0$
integral, gives the same count with power $q_1/r_1$: take its $m$-th
power, use Lemma~\ref{orb:move}, and use only bigness for the first list.
In particular big $L=-K_X$ gives power one, which equals the Fujita
invariant of $-K_X$ by intersection with $A^{n-1}$.

For the absolute height $H_L^{1/d}$, replace $B$ by $B^d$, which gives
power $da$. More generally, a given effective comparison
$H_L\le c'(H')^\rho$ with $c',\rho>0$ allows the substitution of
$\max(1,c')B^\rho$ for $B\ge1$, clipped below at $B_*$. In dimension zero,
a geometrically integral smooth projective variety has at most one point.

\subsection{Regular mixed forms on an affine incidence variety}

For the affine theorem the form $\omega$ plays the role of the
pluri-adjoint section. We build a smooth incidence model of the cone on
which the translates of $\omega$, with action fields inserted in some of
its slots, are regular.

\begin{lemma}\label{orb:ext}
In Theorem~\ref{orb:aff}, put $V^\times=V\setminus\{0\}$. In all cases
$b\ge1$. If $C$ is geometrically integral, there is a computable smooth closed
incidence variety $Y\subset C\times\mathbb P^s$, proper over $C$ and
isomorphic over $V^\times$, with dilation acting only on $C$. One can
compute a finite list of weight-$b$ rational top forms over $K$, regular
on $Y$ and without common zero on $V^\times$. For a fixed finite list of
infinitesimal linear action fields, inserting any ordered selection of
these fields in the last slots of any listed form on $V^\times$ gives
a form extending regularly to $Y$, of weight $b$, including when no
slots or all slots are filled.
\end{lemma}
\begin{proof}
\emph{Step 1.} We show that for any dominant map $S\to C$ from a smooth
integral variety, the pullback of $\omega$ is regular. The rational lift
to the given resolution exists at the generic point by birationality. It
extends over each height-one local ring by the valuative criterion for
properness over $C$. Pulling back the regular differential there places
the coefficients in that DVR, since differentials commute with
localization. On each affine trivialization of the locally free sheaf of
differentials of the relevant degree, normality identifies the ring with
the intersection of its height-one localizations. This proves the
assertion, also on a dominant geometric component after scalar extension.

\emph{Step 2.} We construct $Y$ and prove $b\ge1$. Resolve $\mathbb P(C)$
in projective space by a smooth projective $Z$ isomorphic over its smooth
locus (W{\l}odarczyk~\cite[Theorem~1.0.2(b),(c)]{wlodarczyk-2005}:
embedded resolution of a subvariety of a smooth variety over a
characteristic-zero field by smooth centers preserving the original
smooth locus). Directions of $V^\times$ are smooth, since the punctured
cone is locally a product with $\mathbb G_m$. Embed $Z$ in
$\mathbb P^s$. The total space $Y$ of the pullback of
$\mathcal O_{\mathbb P(C)}(-1)$ is the closed incidence of $x$ on the
line specified by a point of $Z$, including $x=0$. Thus $\pi:Y\to C$ is
projective, birational and an isomorphism over $V^\times$, with inverse
given by the direction and its unique lift. This is a smooth source for
the argument of Step~1.

At the generic point of the base use a fibre coordinate $u$ and a nonzero
rational base volume $\eta_0$. A top form of weight $b$ is there
$a_0 u^{b-1}du\wedge\eta_0$ with $a_0$ in the base function field: divide
by $u^{b-1}du\wedge\eta_0$ to get a dilation-invariant function of $u$.
Nonvanishing generically and regularity at the zero section imply $b\ge1$.
This argument works as well on a geometric component where the form is
nonzero, resolving the projective direction component and using the
corresponding component of the given resolution.

\emph{Step 3.} We construct the list of forms. In the geometrically
integral case $\omega$ is now regular and generically nonzero on
$V^\times$. For each geometric group element $g$ its translate
$g^*\omega$ extends to $Y$ by Step~1 applied to $g\pi$, and linearity
preserves the weight. By geometric transitivity their nonvanishing opens
cover $V^\times$, so finitely many suffice. They can be chosen over
$\bar K$ and hence over a common finite extension of $K$.

Extract
coefficients in a $K$-basis of this extension. The rational differentials
and the regular chart modules after extension are scalar extensions of
the original ones, with compatible restriction maps, so every coefficient
form is regular on $Y$ and has the same weight. Simultaneous vanishing of
the coefficients at a geometric point would imply vanishing of the
translates there.

\emph{Step 4.} We insert the action fields. For each descended form
$\eta$, apply Step~1 again, now using $Y$ as the proper resolution
carrying $\eta$, to
\[
G\times Y\longrightarrow C,\qquad (g,y)\longmapsto g\pi(y).
\]
The source is smooth, and on each geometric component this map is
dominant, since each fixed group element already acts by an automorphism. Along
$\{1\}\times Y$ insert the corresponding Lie vectors in the group
directions and take the remaining arguments in the $Y$ directions. This
gives regular forms, and functions when all slots are filled. On
$V^\times$ they are exactly the asserted mixed evaluations, by the chain
rule. Dilation commutes with the action, so the weight is unchanged.

\emph{Step 5.} We make the construction effective. Enumerate embedded
blowup sequences over $K$, computing strict transforms by saturation and
checking smooth centers, avoidance of the original smooth locus and final
smoothness by chart ideals and the Jacobian criterion. The cited
resolution guarantees success. Projective embeddings can be computed by
the graph construction for blowups, using homogeneous ideal generators
made equidegree on projective charts, and Segre embeddings of products.

On a chart $z_i\ne0$ of $\mathbb P^s$, $Y$ is closed in the affine
coordinates $x,t_j=z_j/z_i$, so every regular form there is a polynomial
combination of wedges of $dx_a,dt_j$, by the quotient presentation of
differentials. Enumerate finite lists of rational forms over $K$ with
these polynomial expressions for all their mixed forms, testing
identities and weight at the generic point and testing coverage of the
smooth orbit by elimination in local frames. The existence just proved
ensures termination.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{orb:aff}]
\emph{Step 1.} We identify the counted set. The weight assertion follows
from Lemma~\ref{orb:ext}. Compute the smooth locus by the Jacobian
criterion and the action rank there by minors. Indeed $C$ is
geometrically reduced in characteristic zero, and its geometric
components are Galois transitive by integrality: two complementary
nonempty unions of component orbits would descend and decompose $C$.
Thus every component has dimension $h$, and a smooth geometric point lies
on just one component.

As in Lemma~\ref{orb:move}, the rank is the dimension of the orbit of the
identity component, hence also of the full group orbit, and it is $h$ on
$V$.

Conversely, at rank $h$ the identity-component orbit contains a
nonempty open of the component through the point, by constructibility.
It therefore meets the dense open $V$, so the point belongs to $V$.
Removing also the origin gives exactly $V^\times$.

\emph{Step 2.} We decide geometric integrality before constructing the
incidence model. In $B_0=K[C]$ choose by elimination a maximal
algebraically independent subset $\mathbf t$ of the coordinate functions.
The localization $B_0\otimes_{K[\mathbf t]}K(\mathbf t)$ is a finite
separable field extension of $K(\mathbf t)$, since the remaining
generators are algebraic and the ring is a domain. Compute a vector space
basis by Gr\"obner reduction over $K(\mathbf t)$, and enumerate elements
until the successive powers of one of them span; such an element exists
by the primitive element theorem. Clear denominators in its minimal
polynomial and remove the content, obtaining $P\in K[\mathbf t,Z]$.

After extension of constants the same localization is
$\bar K(\mathbf t)[Z]/(P)$. Indeed inverting nonzero elements of
$K[\mathbf t]$ also inverts every nonzero polynomial in $\bar K[\mathbf
t]$, by taking a product of conjugates over a finite Galois extension.
The map from $B_0\otimes_K\bar K$ to this localization is injective,
since multiplication by each original denominator remains injective by
flatness. Thus geometric integrality is equivalent to irreducibility of
$P$ over $\bar K(\mathbf t)$.

Primitivity persists over $\bar K$: a common irreducible divisor of the
coefficients over $\bar K$ would give, on multiplying its distinct
conjugates normalized to leading coefficient one, a nonconstant common
divisor over $K$. By Gauss's lemma it suffices to test for two
nonconstant factors in $\bar K[\mathbf t,Z]$. Bound both total degrees
by $\deg P$, equate the coefficients of their product to those of $P$,
and try each choice of a positive-degree monomial in each factor whose
coefficient is required to be nonzero, by adjoining an inverse. The
Nullstellensatz and ideal membership of $1$ decide each of these
finitely many systems.

In the non-geometrically-integral case a smooth $K$-point would give a
unique component through it fixed by Galois, contradicting transitivity.
The count is then empty and needs only constants one and cutoff
$\exp(100)$. In the geometrically integral case take $W_j$ from a
$K$-basis of the Lie algebra and apply Lemma~\ref{orb:ext} with all
fields $\beta_iW_j$.

\emph{Step 3.} We bound the height of the recorded direction. Over
$V^\times$ write the inverse of $\pi$ as $x\mapsto(x,[z])$. There is a
finite cover on which $[z]$ is given by tuples of polynomials in $x$ over
$\mathcal O$, not simultaneously zero on the corresponding opens. Indeed
take principal neighborhoods in $C$ inside the inverse images of
projective charts in $V^\times$, express ratios in localized coordinate
rings, clear denominators, and use quasi-compactness. Such tuples can be
found by enumeration, testing incidence where nonzero and coverage by
elimination; uniqueness follows from the isomorphism.

Let $\ell$ bound their degrees and let $M_1\ge1$ be an integer bounding
the sum of coefficient moduli of each polynomial at every embedding. For
an integral $x$ of the specified size use a \emph{single} applicable
tuple at all embeddings. Its content is integral and each conjugate is
bounded by $M_1R^\ell$, and consequently
\[
H([z])\le M_1^dR^{d\ell}.
\]

\emph{Step 4.} We set up the records. In Lemma~\ref{orb:batch} use $T=R$,
$C_H=M_1^d$, $u=d\ell$. Record $x$ itself, with the affine radii there,
and one balanced $z$; this is injective.

Take fixed equations homogeneous
in $z$ for the incidence, defining it scheme-theoretically on $z\ne0$.
For example, homogenize generators on each chart and multiply each by the
chart coordinate: they vanish also off that chart, and generate on it
because the coordinate is invertible there and $Y$ is reduced.

By integral-basis expansion the full differential kernel consists of the
integral pairs $(v,w)$ satisfying these graph differentials. Locally the
lifted incidence is $Y$ times a scaling torus. Since $\pi$ is an
isomorphism here, the projection to $v\in T_x C(K)$ has kernel $(0,Kz)$
before integrality is imposed, and each projected value has at most $F_0$
short lifts. Let
$\Lambda$ be the projection of the whole integral kernel and $S_0$ the
projection of the short one; as before, $\Lambda$ is finitely generated.
Choose a listed top form $\eta$ nonzero at $x$ and complete by the
$\beta_i W_j(x)$ as in Lemma~\ref{orb:det}, with $l=h$ and $r=1$.

\emph{Step 5.} We bound each block evaluation. Let $D_1'$ clear into
$\mathcal O$ all polynomial coefficients of all mixed forms in
Lemma~\ref{orb:ext}, and let $M_2\ge1$ bound the sum of their moduli per
expression, including all wedge terms, at each embedding. Taking positive
integer bounds, set
\[
D_f=D_1'Q^h,\qquad
M_3=M_2h!\max(1,L_1,E(E+1))^h.
\]
In any term of the row-block expansion of \eqref{orb:stack}, put the
completing fields last within each block, which changes only the sign. The
block evaluation is then a mixed form on the graph tangents of the
remaining columns: the lifts give exactly these tangents after quotient
by scaling, since $d\pi$ is invertible there.

At a finite place, $x$ and $v$ are integral for any integral lift, and at
a maximal $z_i$ the $t_j$ are integral and the $dt_j$ on the lifts lie in
$Q^{-1}\mathcal O_v$ by \eqref{orb:ratios}. Thus each block evaluation
lies in $D_f^{-1}\mathcal O_v$. At infinity, for short lifts, dilate by
$1/R$, sending $(x,v)$ to $(x/R,v/R)$ and leaving the ratios and their
derivatives unchanged. The coordinates then have moduli at most one, the
affine derivatives at most $E\lceil ER\rceil/R\le E(E+1)$, and the ratio
derivatives at most $L_1$. Expanding the wedges and restoring the weight
gives a bound $M_3R^b$ per block, also for a function.

\emph{Step 6.} We conclude. There are at most $(dh)!$ terms, so on short
tuples $|\mathcal D|\le(dh)!M_3^d R^{db}$. On a basis of the intersection
in Lemma~\ref{orb:det}, arbitrary integral graph lifts exist. At every
prime of a normal closure each of the $d$ factors of each term satisfies
the finite bound at its induced place. Therefore
$D_f^{2d}\mathcal D^2\in\mathbb Z\setminus\{0\}$ by rational descent,
which gives $|\mathcal D|\ge D_f^{-d}$. Applying the absolute squared
test and taking its square root, then allowing rank zero and multiplying
by the radial bound, gives the full kernel bound $C_{\rm vel}R^{db}$,
where
\[
C_{\rm vel}=F_0\,3^{dh}(dh)!\,(M_3D_f)^d.
\]
Lemma~\ref{orb:batch} with $R_*=T_*$ proves \eqref{orb:raw}.
\end{proof}

\subsection{Rational points of the open orbit}

When the open orbit has a $K$-point, it is a homogeneous space. Let $F$
be the stabilizer of a $K$-point. The orbit is then $G/F$ over $K$: the
orbit map is smooth and surjective by the differential calculation of
Lemma~\ref{orb:move} and geometric transitivity, and its fibre product
with itself is $G\times F$ via $(g,f)\mapsto(g,gf)$, which exhibits the
quotient in the faithfully flat topology.

Theorems~\ref{orb:main} and~\ref{orb:aff} count all rational points of
the geometric orbit subject to the respective height or integrality
conditions, so the stabilizer $F$ may be arbitrary, for instance finite
nonabelian or positive-dimensional reductive. The affine count counts
vectors $x$, and including the origin would add at most one. The zeros of a single form and all thin
subsets of the orbit are counted.

\subsection{Direct counting for Grassmannians}

For Grassmannians, direct geometry of numbers removes the subpower factor
$\exp(C_* f(B))$ altogether, over any fixed number
field.

Let $K$ have discriminant $\Delta_K$ and an integral basis whose
embedding matrix has maximum absolute row sum at most $E\ge1$. Let
$X=\operatorname{Gr}(r,q)$ with $1\le r<q$ and $L=e\mathcal
O_{\mathrm{Pl}}(1)$ with $e\ge1$, so that $-K_X=q\mathcal
O_{\mathrm{Pl}}(1)$ and $a(X,L)=q/e$. Write $H_{\mathrm{Pl}}$ for the
relative Pl\"ucker sup height, so that the height attached to $L$ is
$H_L=H_{\mathrm{Pl}}^e$.

\begin{proposition}\label{orb:grassmann}
For all $T\ge1$,
\[
\#\{V\in\operatorname{Gr}(r,q)(K):H_L(V)\le T\}
\le 2^r(3r^2)^{dqr}E^{d\binom{r}{2}}
\bigl(4^{dr}|\Delta_K|^{r/2}\bigr)^q T^{q/e}.
\]
\end{proposition}
\begin{proof}
\emph{Step 1.} We bound the covolume of the lattice of $V$. Associate to
$V\in\operatorname{Gr}(r,q)(K)$ its saturated $\mathcal O$-module
$\Lambda=V\cap\mathcal O^q$. At each archimedean embedding $\sigma$,
choose a maximal Pl\"ucker coordinate of $V$. The corresponding
coordinate projection identifies $V_\sigma$ with $K_\sigma^r$, and
Cramer's rule bounds every remaining coordinate of a vector in $V_\sigma$
by $r$ times its maximum projected coordinate. In these projected
coordinates the lattice covolume of $\Lambda$ is at most
$|\Delta_K|^{r/2}H_{\mathrm{Pl}}(V)$: evaluating the determinant formula
on a finite-index free submodule cancels the norm of the ideal of maximal
minors against the finite index.

\emph{Step 2.} We choose a reduced basis. Choose $r$ $K$-independent
vectors of $\Lambda$ attaining the successive $K$-minima in the projected
sup norm. Comparing the real successive minima with the $K$-minima and
applying Minkowski's second theorem produces nondecreasing dyadic scales
$S_1\le\cdots\le S_r$, with $S_i=2^{a_i}$ and $a_i\in\mathbb Z_{\ge0}$,
such that
\[
\prod_{i=1}^r S_i^d\le 4^{dr}|\Delta_K|^{r/2}H_{\mathrm{Pl}}(V),
\]
and every chosen vector has ambient house (maximum modulus over all
coordinates and embeddings) at most $rS_i$.

\emph{Step 3.} We count bases at fixed scales. Modifying the $j$-th
vector by adding $\sum_{i<j}c_{ij}$ times the $i$-th vector, with
$c_{ij}\in\mathcal O$ of house at most $S_j/S_i$, produces at least
$E^{-d\binom{r}{2}}\prod_{i<j}(S_j/S_i)^d$ distinct ordered $r$-tuples
spanning $V$, each with $j$-th column of ambient house at most
$r^2 S_j$. Packing algebraic integers in each coordinate, using that
every nonzero algebraic integer has house at least $1$, bounds the number
of possible $j$-th columns at scale $S_j$ by $(3r^2 S_j)^{dq}$.

\emph{Step 4.} We sum over the scales. An ordered independent $r$-tuple
determines $V$. Summing over the dyadic scales with
$X_0=4^{dr}|\Delta_K|^{r/2}T^{1/e}$ gives
\[
\#\{V:H_L(V)\le T\}
\le (3r^2)^{dqr}E^{d\binom{r}{2}}
\sum_{\substack{0\le a_1\le\cdots\le a_r\\ 2^{d\sum a_i}\le X_0}}
2^{dq\sum_{i=1}^r a_i - d\sum_{i<j}(a_j-a_i)}.
\]
Reindex by the total $\sum_{i=1}^r a_i$ and the $r-1$ nonnegative
successive differences $a_{i+1}-a_i$. Each difference carries the
strictly positive penalty $di(r-i)\ge1$ in the exponent, so each of its
geometric series contributes at most $2$, and the geometric series in the
total contributes at most another factor $2$. The sum is therefore at
most $2^r X_0^q$, which proves the proposition.
\end{proof}
\section{Determinant bounds along families of subvarieties}\label{geo:section}

This section proves Theorem~\ref{geo:main}, the determinant bound used
in the recursion of Section~\ref{rec:section}. A record marks planes in
tangent spaces, and a tangent vector of the record can move a marked
plane without moving the underlying point. We therefore measure
determinants on the planes indicated in the record, in the space of
lifts, before projecting them to the tangent space of~the~point.

Suppose that from one marked plane to the next the indicated planes
keep the same image in the point's tangent space, the contact of
each mark vanishes on the next plane, and the planes keep short integral
spanning lists (Definition~\ref{geo:persist}). Then the indicated
directions fill the vertical tangent of a family of subvarieties, and
adjoint sections on it bound the vertical determinant.

If the evaluation of the family is generically finite of degree greater than
one, we keep the rational lift of the point to the family and continue
on the family itself, so that no thin image is deleted. The family
comes from a Veronese span of the parameter of bounded height, and a
logarithmic norm estimate compares the indicated determinant with the
vertical one.

\subsection{Polarized point spaces and determinants}

Let $K$ be a number field of degree $d$. Fix a geometrically integral
projective variety $Z_0\subseteq\gP^{s_0}_K$ of dimension $n>0$ with
hyperplane class $H$, and a positive rational number $\lambda$.

\begin{definition}\label{geo:pointspace}
A \emph{polarized smooth point space over $Z_0$} is a quadruple
$(S,q,M_S,\sigma_S)$, where $S/K$ is a smooth projective geometrically
integral variety of dimension $n$ equipped with a fixed projective
embedding (independent of $q^*H$), $q:S\to Z_0$ is a dominant
generically finite morphism, $M_S=\lambda q^*H$, and, for some integer $r>0$ clearing the denominator of $\lambda$,
\[
\sigma_S\in H^0\bigl(S,r(K_S+M_S)\bigr)
\]
is a nonzero global section.
\end{definition}

For $s\in S(K)$ we retain $x=q(s)\in Z_0(K)$ in the record and use the
fixed target scale
\[
B=h(x)^\lambda.
\]
Here $h$ is the relative projective height (Euclidean at infinity),
also used in Pl\"ucker coordinates. The smooth projective Fano case
with embedding by $m(-K_X)$ ($m\ge1$) is recovered by taking
$S=Z_0=X$, $q=\mathrm{id}$, $H=m(-K_X)$, $\lambda=1/m$, $r=m$, and
$\sigma_S=1$.

We use the projective metric and lattice preliminaries
(Lemmas~\ref{pr:det}, \ref{pr:frames} and~\ref{pr:marks}). For a
subspace $W$, $p(W)$ is the reciprocal product of the norms of a
determinant basis, with complex places counted twice and finite
absolute values normalized by ideal norms. Subspaces and quotients
have induced metrics. Thus $p$ is multiplicative in induced exact
sequences, and an injection with local operator bounds $M_v$ into a
space of the same rank $r'$ gives
\begin{equation}\label{geo:det}
p(\text{source})\le p(\text{target})\bigl(\prod_v M_v\bigr)^{r'}.
\end{equation}
Products here and below include the local multiplicities. The height
of a metrized line bundle at a point is the reciprocal norm product on
its fibre. In particular the height of the dual determinant of $W$ is
$1/p(W)$.

The adjoint data of Definition~\ref{geo:pointspace} survive
generically finite evaluation, of any degree.

\begin{lemma}\label{geo:stability}
Let $g:Y\to S$ be a dominant generically finite morphism from a smooth
projective geometrically integral variety $Y/K$. Set $q_Y=qg:Y\to Z_0$
and $M_Y=g^*M_S=\lambda q_Y^*H$. Then $q_Y$ is dominant and generically
finite, $M_Y$ is big, nef, and semiample, and there is a computable
nonzero section $\sigma_Y\in H^0(Y,r(K_Y+M_Y))$.
\end{lemma}

\begin{proof}
The Jacobian determinant of $dg$ gives $K_Y=g^*K_S+R_g$ with $R_g\ge0$,
whence
\[
r(K_Y+M_Y)=g^*\bigl(r(K_S+M_S)\bigr)+rR_g.
\]
Multiplying $g^*\sigma_S$ by the $r$-th power of the Jacobian section
yields a regular section $\sigma_Y$ nonzero at the generic point. The
positivity properties follow from dominance and generic finiteness.
\end{proof}

\subsection{Records, indicated planes and contact}

Records are on actual smooth locally closed strata of retained products
of projective blocks. They include both the current point $s\in S(K)$
and the original target point $x=q(s)\in Z_0(K)$, and they carry the
induced tangent metrics (orthogonal sum at infinity, product lattice at
finite places). We use the projective Grassmann embeddings for marks.
Write $ds$ for projection to the current point tangent $T_sS$.

At any stage, the \emph{full cut} $U$ is the span in the record tangent
of the finite-integral vectors of Minkowski length at most the chosen
fixed radius, and $I=U\cap\ker ds$. An indicated plane $C\subset U$
with $ds(C)=A$ gives $A$ the metric of $C/(C\cap I)$.

\begin{definition}\label{geo:contact}
A \emph{contact row} for the mark $C$ is a local row of one-forms on
the preceding stratum annihilating $C$, with coefficients allowed to
depend on the mark, pulled back to the marked stratum. The mark $C$ has
\emph{zero contact} on a plane projecting into $C$ if the exterior
derivatives of a frame of these rows vanish on pairs in the plane.
\end{definition}

Zero contact is independent of the frame by the product rule. In graph
coordinates the rows are $dv-Q\,du$, with derivatives $-dQ\wedge du$.

The phase data of the continuation are fixed as follows. Let
$(S,q,M_S,\sigma_S)$ be a polarized smooth point space over $Z_0$, with
fixed target scale $B=h(q(s))^\lambda$. Fix a presented map $c=c(s)$
to a projective block $\gP^{s_1}$, recorded as a graph on the incoming
stratum. On the specified working open of $S$ it is a smooth morphism
of relative dimension $f$ onto a smooth open of its image closure. Put
$Z=h(c)$ and $K_c=\ker dc_s$. Fix $f<a\le n$ and a positive rational
$\gamma$ (a given positive rational lower bound suffices).

\begin{definition}\label{geo:persist}
A \emph{continuation} of the record proceeds by marks, regular graphs
on rank charts and smooth locally closed restrictions. It
\emph{persists} if at consecutive stages the following tests hold.
\begin{enumerate}
\item The indicated planes $C_i\subset U_i$ ($i\ge1$) map into their
immediate predecessors when present, all with the same image
$A\supseteq K_c$ of dimension $a$ under $ds$.
\item Contact of the preceding mark vanishes on the next $C_i$.
\item Each $C_i/(C_i\cap\ker ds)$ in its current metric has a
finite-integral spanning list of lengths $\ll Z^{-\gamma/d}$.
\end{enumerate}
\end{definition}

A \emph{certified exception} is a proper closed subset of $S$ contained
in a computable proper closed union in $S$ whose image under $q$ is a
proper closed subset of $Z_0$. The second
alternative of the theorem returns a new point space, of the following
kind.

\begin{definition}\label{geo:lifted}
Let $A\subseteq T_sS$ have dimension $a$. A \emph{lifted point space
for $(s,A)$} consists of a smooth projective geometrically integral
point space $Y/K$ with a dominant generically finite morphism
$g:Y\to S$ of arbitrary degree $\ge1$, the induced adjoint data
$(Y,qg,g^*M_S,\sigma_Y)$ of Lemma~\ref{geo:stability}, an actual
rational graph lift $y\in Y(K)$ retained in the record with $g(y)=s$,
and a recorded morphism $c_1=f_Y(y)$, smooth onto its smooth image open
of relative dimension $a$ on a working open of $Y$ where $g$ is
\'etale. It is required that $dg_y(K_{c_1})=A$, where
$K_{c_1}=\ker df_{Y,y}$, and that $\ker dy=\ker ds$ on the retained
stratum.
\end{definition}

\begin{theorem}\label{geo:main}
There is an effective bounded continuation with the persistence tests
of Definition~\ref{geo:persist}. For effectively large $Z$ it either
loses a test, gives a certified exception, or
gives, in the final indicated metric,
\begin{equation}\label{geo:exits}
p(A)\ll BZ^{-\kappa}\qquad\text{or}\qquad
p(A)\ll BZ_1^{-\eta},\qquad 1\le Z_1=h(c_1)\ll Z^b .
\end{equation}
In the second case it returns a lifted point space for $(s,A)$ and,
in each such space's own metric,
\begin{equation}\label{geo:every}
p\bigl(D/(D\cap I)\bigr)\ll BZ_1^{-\eta}
\quad(D\subset U,\ ds(D)=A).
\end{equation}
No rational image of a dominant cover is deleted. The universal pair
problems, continuation bounds and rational $b\ge1$, $\eta,\kappa>0$ are
fixed by the presented geometry $(S,q,M_S,\sigma_S,c)$, $a$ and
$\gamma$ alone, before the incoming tower and the list constants. The
comparison constants and threshold may use that tower and the given
effective list bounds.
\end{theorem}

We prove the theorem in steps, with the following convention for every
graph or restriction. We mark the current plane, take the graph and the
indicated smooth stratum containing the lift, and only then form the
full cut and test its indicated plane in that tangent. The cut and list
bounds are numerical tests, made afresh at each stage.

Algebraic incidences involving the new plane are imposed when it is
marked, not on the preceding tangent. In particular, suppose that a
containing plane $U$ is also marked and its contact vanishes on the new
cut. Then contact for $C\subset U$ on directions projecting into $C$ in
that cut takes values in $U/C$, because its projection modulo $U$ is
contact for $U$, by restricting to the rows annihilating $U$. Testing
its vanishing there thus tests the full contact for $C$.

\subsection{A Veronese span of bounded height}

The first step bounds the degree-$l$ Veronese span of the parameter
$c$ along the indicated planes. Put $J=dc_s(A)$ and $j=a-f>0$. Choose
an integer $c_*>2/\gamma$ and then $l\ge1$ with
\[
D_0=2\binom{c_*l+j}{j}<\binom{l+j+1}{j+1}.
\]
Such an $l$ exists, since the left side is a polynomial of degree $j$
in $l$ and the right side one of degree $j+1$. Let $v_l$ denote the
Veronese map.

\begin{lemma}\label{geo:exchange}
On persistence, for effectively large $Z$, within $D_0$ extension
tests one obtains a recorded subspace $E$ in the ordinary degree-$l$
monomial space with
\[
Kv_l(c)\subset E,\quad \dim E\le D_0,\quad h(E)\ll Z^{lD_0},
\quad \dim v_l^{-1}\gP(E)\le j.
\]
Its differential $dE$ vanishes on the indicated plane and on all
subsequent indicated lifts.
\end{lemma}

\begin{proof}
\emph{Step 1.} We construct the chain of subspaces $E_i$. Put
$E_{-1}=0$. Starting with the incoming plane $C_1$, first record the
graph $E_0=Kv_l(c)$ and retest. Write $P_i=C_{i+2}$ for the indicated
plane after recording $E_i$. Mark $P_i$ and form $E_{i+1}\supset E_i$
by taking modulo $E_i$ the span of evaluations of $dE_i(P_i)$ on $E_i$.
This is a rank-chart graph, including the zero-extension test, and it
is followed by a fresh cut and retest even at zero extension.

Put $G_i=E_i/E_{i-1}$. Differentiating containment shows that the
evaluations kill $E_{i-1}$ modulo $E_i$, because the derivatives of its
sections along the projected directions already belong to $E_i$ by the
preceding graph. Thus there are surjections
\[
m_i:P_i\otimes G_i\twoheadrightarrow G_{i+1},
\]
the first factoring in the direction slot through $J$ by the chain
rule.

\emph{Step 2.} We show that the maps $m_i$ factor through symmetric
powers of $J$. For a section $e$ of $E_i$ on the old stratum and an
annihilator matrix $q'$ of $E_{i+1}$ on the marked graph, $q'\,de$ is a
linear combination of the contact rows of $P_i$. Indeed, on the old
tangent it kills the marked plane by construction, and the coefficients
are regular locally by a nonzero frame minor. This is an identity of
forms on the marked stratum, obtained using the tautological plane in
the pullback of the old tangent bundle.

Taking exterior derivatives and evaluating on $u,v\in P_{i+1}$ gives
$(dq'\wedge de)(u,v)=0$, since the rows and their exterior derivatives
vanish there. On $E_{i+1}$, $dq'$ represents minus $q'$ applied to the
Grassmann differential, by differentiating the annihilation identity.
As $de(\bar u),de(\bar v)\in E_{i+1}$, where bars denote the immediate
projections, we obtain
\[
m_{i+1}(u,m_i(\bar v,[e]))=m_{i+1}(v,m_i(\bar u,[e])).
\]

If $m_i$ factors through $J$, taking $u$ over zero in $J$ kills the
right side. The inner values on the left span $G_{i+1}$ because
$P_{i+1}\to J$ is onto. Thus $m_{i+1}$ also factors. Lifting two
arbitrary elements of $J$ in the same plane now interchanges adjacent
direction slots. Iteration gives
\[
\gSym^i J\otimes G_0\twoheadrightarrow G_i,\qquad
g_i:=\dim G_i\le\binom{i+j-1}{j-1}.
\]

\emph{Step 3.} We construct short spanning lists in the layers $G_i$.
The evaluation maps have fixed local bounds, equal to one at almost all
finite places. Indeed the recorded Grassmann differential is projection
to the tangent of a fixed Grassmann block, identified regularly with
$\gH(E_i,\text{ambient}/E_i)$, and the projective frame bounds apply to
this identification and evaluation. The output subspace of the ambient
quotient has its induced metric, equal to that of $E_{i+1}/E_i$ by
taking the same infimum over $E_i$.

Factorization permits infima in both input slots, in particular down to
the current quotient by $P_i\cap\ker ds$. The line $E_0$ has a nonzero
finite-integral vector of length $\ll Z^{l/d}$. Indeed its lattice
covolume is $|\operatorname{disc}K|^{1/2}h(E_0)\ll Z^l$, and a cube of
larger volume has two points equal modulo the lattice, by integration
over a fundamental domain.

Evaluating independent sublists against fresh direction lists and
clearing fixed finite denominators at each step therefore gives
spanning lists in $G_i$ through length $M_i Z^{(l-i\gamma)/d}$, with
$M_i\ge1$ effective. The archimedean estimate uses that each individual
local length is bounded by the Minkowski length.

\emph{Step 4.} We bound the heights and show that a zero extension
occurs. An independent wedge in each layer and the product formula on a
nonzero Pl\"ucker coordinate give
\begin{equation}\label{geo:wedge}
1\le h(E_i)\le \prod_{q=0}^i M_q^{dg_q}
Z^{\sum_{q=0}^i g_q(l-q\gamma)} .
\end{equation}
Through $c_*l$ at most $D_0/2$ dimensions occur, by summing the
binomial bounds of Step~2, and every later dimension contributes less
than $-l$ to the exponent. The first prefix exceeding $D_0$ dimensions
would occur by extension $D_0$ and have exponent at most $-l$. This is
impossible for
\[
Z>\Bigl(\prod_{q=0}^{D_0}M_q^{d\binom{s+l}{l}}\Bigr)^{1/l},
\]
taking maxima over possible prefixes. Hence a zero extension occurs,
and discarding negative terms in \eqref{geo:wedge} proves the height
bound.

\emph{Step 5.} We prove the dimension bound and the vanishing of $dE$.
A geometric inverse-image component of dimension at least $j+1$ would
have $j+1$ algebraically independent coordinate ratios with a common
nonzero denominator coordinate, since the ratios generate its function
field. Their monomials through degree $l$ give at least
$\binom{l+j+1}{j+1}$ independent restricted coordinates after division
by the $l$-th power of that coordinate.
This contradicts $\dim E\le D_0$.

The zero test is imposed on the marked graph, and its differential
assertion on the tested plane persists by the immediate inclusions.
Indeed $dE$ kills the marked plane at zero extension and hence the new
indicated plane.
\end{proof}

\subsection{Reducing the parameters without changing the fibre}

The subspace $E$ of Lemma~\ref{geo:exchange} determines a family of
subvarieties of $S$ through $s$. For the finitely many possible ranks
of $E$, take the universal pairs $(s,E)$ in the working open of $S$
times the Grassmannian satisfying $v_l(c(s))\in\gP(E)$ and the
inverse-image dimension bound of Lemma~\ref{geo:exchange}.

\begin{definition}\label{geo:fibred}
A \emph{fibred model} is a diagram
\[
S\xleftarrow{\ g\ }Y\xrightarrow{\ f_Y\ }C_0
\]
of smooth geometrically integral projective varieties, where $f_Y$ is
surjective and smooth over a dense open $C_0^\circ\subset C_0$ with
geometrically integral generic fibre of dimension $a$, together with a
working open $Y^\circ\subset f_Y^{-1}(C_0^\circ)$ on which $g$ immerses
each fibre of $f_Y$.
\end{definition}

\begin{lemma}\label{geo:pair}
After restrictions with retesting, every persistent pair on a dense
piece admits a rational graph lift $y\in Y^\circ$ to a fibred model,
with $g(y)=s$, such that the indicated directions fill the vertical
tangent. For some $e$, the base maps rationally and generically
finitely onto the Grassmann image of the full degree-$e$ equation
spaces of the embedded generic fibres in the fixed projective embedding
of $S$. For a fixed very ample base embedding,
\begin{equation}\label{geo:base}
H_C=h_{A_C}(f_Y(y))\ll h(E)^{O(1)}\ll Z^b.
\end{equation}
One may make projective birational changes of models respecting the
diagram and require further dense opens. Failures are processed on
lower-dimensional pieces of the original pair problem unless certified
exceptional.
\end{lemma}

\begin{proof}
\emph{Step 1.} We reduce to smooth geometrically integral pieces on
which the indicated directions fill the fibre tangent. The pairs are
constructible, and their fibres over $E$ have dimension at most
$f+j=a$ by smoothness of $c$. Decompose into smooth locally closed
pieces smooth over smooth parameter images. On each irreducible closure
shrink to the smooth loci and the locus of full differential rank onto
the image, then repeat on the complement. Full generic rank follows
from separability in characteristic zero, and the smoothness test is
the Jacobian criterion.

For a $K$-irreducible piece with several geometric components, its
$K$-points lie in the union of intersections of distinct conjugates, a
proper closed set defined over $K$, and we recurse there. Thus we may
work with geometrically integral pieces. Impose the piece on the
record. After taking the cut on this restriction and retesting, the
pair differential on the indicated plane has image $(A,0)$, since $dE$
vanishes there. Thus it maps into the tangent of the actual fibre,
injectively after quotient by the point kernel. Rank $a$ forces
equality of dimensions, so the indicated directions fill this tangent.

\emph{Step 2.} We make the parameter a rational function of the pair.
Fix such a piece $P$ with point projection $p_S:P\to S$ and parameter
projection $p_E:P\to T\subset\gGr$, smooth onto a smooth open
$T^\circ\subset T$ of the parameter image closure $T$. Let $F=K(T)$,
$R=K(P)$, and let $F'$ be the relative algebraic closure of $F$ in $R$.
This is finite separable, because adjoining a transcendence basis to
both fields bounds the degree by the degree of the remaining finite
extension.

Let $\nu:\widetilde T\to T$ be the normalization of $T$ in $F'$. Over a
dense smooth open $T^\circ_1\subset T^\circ$, $\nu$ restricts to a
finite \'etale morphism $\nu^\circ:\widetilde T^\circ\to T^\circ_1$.
On the dense open $P^\circ\subset p_E^{-1}(T^\circ_1)$ where the
rational lift $\tilde p_E:P^\circ\to\widetilde T^\circ$ is regular, the
lifted parameter is a rational function of the pair $(s,E)$.

The generic fibre over $F'$ is geometrically integral since $R/F'$ is
regular (in characteristic zero relative algebraic closure gives
disjointness from finite Galois extensions). Its point map is
birational onto the closure $W\subset S_{F'}$ of its image, since $R$
is generated over $F'$ by point coordinates of $S$. It is an
isomorphism onto an open of $W$ after shrinking. The differential of
$\tilde p_E$ vanishes on the indicated directions by \'etaleness of
$\nu^\circ$.

\emph{Step 3.} We descend the fibre to its equation space. Choose $e$
at least the largest generator degree of the homogeneous ideal of $W$
in the fixed projective embedding of $S$. Define the rational Grassmann
map $\psi:\widetilde T\dashrightarrow T_0\subset\gGr_e$ by sending the
generic point to the entire degree-$e$ equation space $I(W)_e$, with
image closure $T_0$. Let $\widetilde T^\circ_1\subset\widetilde T^\circ$
be an open on which $\psi$ is regular, mapping onto a smooth open
$T_0^\circ\subset T_0$.

Over $K(T_0)$ cut out a projective scheme by the tautological degree-$e$
space. After extension to $F'$ this is exactly $W$ scheme-theoretically:
on any coordinate chart multiply each lower-degree generator by the
requisite power of the invertible coordinate. Thus the scheme is
geometrically integral of dimension $a$ by field extension, and its
full degree-$e$ equations are exactly the tautological space, since the
restriction kernel commutes with field extension. This proves that the
fibre itself descends to $K(T_0)$.

Let $\mathcal W\subset S\times T_0$ be the closure of this generic
family over $T_0$. The rational map from $P$ to $\mathcal W$ is
dominant, by dominance on parameters and on the base-changed generic
fibre.

\emph{Step 4.} We resolve the family and construct the graph lift. We
use projective resolution in characteristic zero, isomorphic over the
smooth locus (W{\l}odarczyk~\cite[Theorems~1.0.1--1.0.3]{wlodarczyk-2005}:
principalization, embedded resolution and desingularization by blowups
of smooth centres). Choose a smooth projective resolution
$\rho_C:C_0\to T_0$, isomorphic over a dense smooth open
$C_0^\circ\subset C_0$ mapping into $T_0^\circ$, and a smooth
projective resolution $Y$ of a projective graph closure of $\mathcal W$
over $C_0$, retaining morphisms $g:Y\to S$ and $f_Y:Y\to C_0$. The base
$C_0$ is birational to $T_0$ and the generic fibre remains
geometrically integral.

Properness gives surjectivity of $f_Y$. Smoothness of the generic fibre
gives smoothness of $f_Y$ over a shrunk dense open $C_0^\circ\subset
C_0$, after removing the proper image of the nonsmooth locus. Let
$Y^\circ\subset f_Y^{-1}(C_0^\circ)$ be a dense open on which $g$
immerses each fibre of $f_Y$, and let $P^{\circ\circ}\subset P^\circ$
be a nonempty open on which the rational graph lift
$\gamma_P:P^{\circ\circ}\to Y^\circ$ is regular and satisfies the
identity $g\circ\gamma_P=p_S$.

On these working opens the lifted directions of $y=\gamma_P(s,E)$ are
vertical of rank $a$ by their $s$-image. The same argument applies
after further birational changes of model, on the opens where they are
isomorphisms.

\emph{Step 5.} We prove the height bound \eqref{geo:base}. On an affine
chart of the finite cover $\nu:\widetilde T\to T$ each of finitely many
coordinate generators satisfies a monic equation with coefficients
regular on a base chart in $E$. For a root $r_0$ of
$r_0^{q'}+\sum_{i<q'}a_i r_0^i=0$, one has
\[
\max(1,|r_0|_v)\le c_v\max\bigl(1,\max_i|a_i|_v\bigr),
\]
with $c_v=1$ at finite places and $c_v=2$ at infinity by the geometric
series. The height of each coefficient is polynomially bounded in
$h(E)$ by homogeneous evaluation, and taking products over the
coordinates bounds the height of the lifted parameter on
$\widetilde T$. Equation spaces and the later base modifications are
rational functions of that parameter on fixed charts. This proves the
height bound \eqref{geo:base}.

\emph{Step 6.} We treat the failures. Pull all required good opens back
to $P$ by the dominant graph maps. Their simultaneous failure set (the
complement of their intersection) is contained in a proper closed
subset of $P$. Stratify that complement anew as original pairs. The
dimension strictly
decreases, and after each restriction the tangent and persistence tests
are taken anew. This proves the assertions on all pieces by induction.
\end{proof}

We classify the evaluation $g:Y\to S$ by the dimension of its image and
domain, treating birational and higher-degree generically finite
evaluations alike. If $g$ is nondominant ($\dim g(Y)<n$), certify the
proper closed image $g(Y)\subsetneq S$, or the proper closure of
$p_S(P)$ when that suffices. Since $q:S\to Z_0$ is projective and
generically finite, $q(g(Y))\subsetneq Z_0$ is proper closed.

Suppose that $g$ is dominant and generically finite, so that $\dim
Y=n$, of \emph{any} degree $\ge1$. The non-\'etale locus of $g$ is a
proper closed subset of $Y$, so its image under $g$ is a proper closed
subset of $S$. We restrict to the dense \'etale working open
$Y_{\mathrm{et}}\subset Y^\circ$ where $dg$ is invertible, and retain
the actual rational graph lift $y=\gamma_P(s,E)\in Y_{\mathrm{et}}(K)$
satisfying $g(y)=s$. We then pass to $Y$ as the new smooth point space,
with adjoint data from Lemma~\ref{geo:stability}.

Failures of working opens on $P$ whose image may still dominate $S$ are
handled by the lower-dimensional original-pair induction of
Lemma~\ref{geo:pair}. The finite union of these proper closed
subsets is proper by integrality of $S$ and $Z_0$. These conventions
apply throughout.

\subsection{The logarithmic norm comparison}

The indicated determinant $p(A)$ is now compared with the determinant
of the vertical tangent of the family, up to a small power of the base
height.

\begin{lemma}\label{geo:log}
One can choose the models in Lemma~\ref{geo:pair} with a rank-$a$
bundle $\gV$ extending the vertical tangent on a dense open and
$\det\gV^*=K_V$, the dual determinant of the saturated vertical
kernel of $df_Y$. For a computable $b_0\ge0$ and any integer $N\ge2$,
finitely many graph blocks on a dense open give, on persistence,
\begin{equation}\label{geo:price}
p(A)\ll_N p(\gV_y)H_C^{a b_0/N} .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1.} We toroidalize $f_Y$. Apply
Abramovich--Denef--Karu~\cite[Theorem~1.1]{adk-2013} to the dominant
morphism $f_Y$ over the characteristic-zero field $K$, with empty
specified closed subset. It gives projective birational modifications
of source and target, nonsingular with strict toroidal embeddings and
toroidal morphism. They are projective since the old models are
projective, and we compose to retain $g$. We use the same letters on
these models.

For the full boundaries the logarithmic tangent map is surjective. In
completed toroidal charts over the algebraic closure, torus character
logarithmic differentials give frames, with constant integer pullback
matrix (the monomial description following Theorem~1.1
of~\cite{adk-2013}). This includes the unit coordinates, whose
logarithmic differentials differ from ordinary coordinate differentials
by units. The rank is full on the target side, since the ordinary
differential has full generic rank by separability, and this persists
under faithfully flat local completion and inversion of the boundary.
Thus some maximal minor is a unit in characteristic zero, and this local
assertion descends from the algebraic closure to $K$.

\emph{Step 2.} We construct $\gV$ and prove the determinant identity.
Let $D_C$ be the target boundary and $D_Y=(f_Y^{-1}D_C)_{\rm red}$.
Both are simple normal crossings: strictness and smooth toric charts
give the assertion for the full boundaries, and $D_Y$ is a subunion.

Removing the other source components enlarges the log tangent while
keeping its image logarithmic, since each pulled-back boundary equation
is a unit times a monomial in the retained equations. Thus there is
an exact sequence of vector bundles
\[
0\longrightarrow\gV\longrightarrow T_Y(-\log D_Y)
\longrightarrow f_Y^*T_{C_0}(-\log D_C)\longrightarrow0 .
\]

At a retained prime a pulled-back base equation is $u z^e$ in the local
DVR, with $u$ a unit and $e>0$. An ordinary vertical derivation
$\partial$ has $e u\partial z=-z\partial u$, so it is logarithmic. At
other primes there is no source log condition. The ordinary kernel is
saturated since its quotient embeds in a bundle. Hence the two kernels
agree in codimension one, giving the asserted determinant identity by
reflexive extension.

\emph{Step 3.} We choose frame charts with bounded local constants.
Choose finite frame charts for the log sequence and ordinary tangents,
with boundary parameters and regular changes of frame. For every source
boundary coordinate $z$ use a target boundary coordinate $t$ whose
pullback it divides, so that $z,t,t/z$ are regular there. We suppress
pullback in the notation. Use homogeneous principal refinements in the
projective model, with all these functions and frame entries given by
homogeneous fractions.

At every place a chart can be chosen on which the relevant regular
coefficients and metric comparisons are bounded by $c_v\ge1$, equal to
one almost everywhere. Indeed, if $P_i$ define the principal opens, the
no-common-zero condition gives, modulo the projective ideal,
$X_j^M=\sum_i Q_{ij}P_i$ for every coordinate and some $M$. At
normalized coordinates and a maximal coordinate $j$, some $P_i$ is
bounded below by an effective local constant, a unit at good finite
places. Clear powers of its denominator for the finite list of regular
entries, including the splitting comparisons and the inverse frame comparisons.

This is the projective frame argument, which is also valid for local
ordinary coordinate differentials on the tangent. Strict simple
crossings allow these charts over $K$, by choosing local equations and
completing their differentials to a frame.

\emph{Step 4.} We record ratio blocks and bound the vertical loss.
Restrict to a dense open where all nonzero rational functions needed as
ratios are defined and nonzero. Record the ordinary model point $y$,
the base point $f_Y(y)$, and, for \emph{all} chart pairs and indices,
the blocks
\[
[1:R],\qquad R=z^q/t^i,\quad 1\le q\le N,\quad 0\le i\le N.
\]

For the locally chosen chart put $T=\log^+(1/|t|_v)$. The number
$-\log|z|_v$ lies within $O(\log c_v)$ of $[0,T]$ by the three regular
functions $z,t,t/z$. For $T>0$ divide its truncation to that interval
by $T$. Two of the $N+1$ multiples numbered $0,\ldots,N$ have
fractional parts in the same one of $N$ equal intervals. Subtraction
gives $q,i$ in the specified ranges with
\[
\bigl|\log|R|_v\bigr|\le T/N+O(N\log c_v),
\]
and for $T=0$ we use $q=1$, $i=0$.

The projective tangent norm controls $|dR|_v/\max(1,|R|_v)^2$ up to a
fixed factor, equal to one at finite places. For vertical vectors
$dt=0$, so $dz/z=q^{-1}dR/R$ has norm at most $c'_{v,N}\exp(T/N)$
times the record norm, absorbing $|q|_v^{-1}$ in constants equal to one
almost everywhere. Ordinary entries use the recorded model tangent.

Taking the product over places, and bounding maxima by products over
the fixed list of base functions, gives vector loss
\[
\ll_N\prod_t h([1:t])^{1/N}\ll_N H_C^{b_0/N}
\]
by the product formula and the fixed homogeneous degrees of those
functions. In particular $b_0$ is fixed before $N$. For a point base
take empty boundaries and $b_0=0$.

\emph{Step 5.} We conclude. On each continuing indicated plane all
model and ratio differentials kill the kernel of $ds$, since they are
functions of the pair $(s,E)$ and $dE=0$ there. Their bounds descend by
infima from the record \emph{with} these blocks. The induced map onto
$\gV_y$ is an isomorphism by the fibre immersion and rank. Applying
\eqref{geo:det} gives \eqref{geo:price}.
\end{proof}

When $g$ is generically finite, the comparison holds for all lifts at
once on the \'etale locus of $g$. Suppose that $g:Y\to S$ in
Lemma~\ref{geo:pair} is dominant and generically finite of arbitrary
degree $\ge1$, on the toroidalized models of Lemma~\ref{geo:log}.
Restrict to a dense open where $g$ is \'etale, $f_Y$ is smooth, the
model, base and logarithmic ratio blocks of Lemma~\ref{geo:log} are
regular, and the graph lift $y$ of the original pair is defined. Let
$V$ be the tangent of the actual retained record stratum after adding
these blocks and imposing the prescribed smooth restrictions,
$U\subseteq V$ its full cut, and $I=U\cap\ker ds$.

\begin{lemma}\label{geo:etale}
If a persistent continuation produces $A\subseteq T_sS$ of dimension $a$ whose
indicated lifts fill $\gV_y$, then on the retained stratum
\[
\ker dy=\ker ds,\qquad (dg_y)^{-1}(A)=\gV_y,
\]
and simultaneously for every $D\subseteq U$ satisfying $ds(D)=A$,
\[
p\bigl(D/(D\cap I)\bigr)\ll_N p(\gV_y)H_C^{a b_0/N}.
\]
\end{lemma}

\begin{proof}
On the retained record stratum the morphism identity $g(y)=s$ holds,
and differentiating it along the stratum gives
\[
dg_y\circ dy=ds.
\]
Since $g$ is \'etale at $y$, $dg_y:T_yY\to T_sS$ is a linear
isomorphism. Hence $\ker dy=\ker ds$. Because the indicated lifts fill
the vertical tangent $\gV_y$ (which coincides with the ordinary
vertical tangent on the working open), we have $dg_y(\gV_y)=A$, and
injectivity of $dg_y$ forces $(dg_y)^{-1}(A)=\gV_y$. Consequently, for
every $D\subseteq U$ with $ds(D)=A$,
\[
dy(D)=\gV_y,\qquad \ker(dy|_D)=D\cap I.
\]

The model point $y$, the base point $f_Y(y)$, and every ratio block
$[1:R]$ of Lemma~\ref{geo:log} are regular functions of $y$ on the
working open. Their differentials therefore kill $D\cap I$. The local operator bounds of Lemma~\ref{geo:log} act on
the retained record tangent and thus descend by infima to the linear
isomorphism $D/(D\cap I)\to\gV_y$, with operator-norm product
$\ll_N H_C^{b_0/N}$. Applying \eqref{geo:det} proves the estimate.
\end{proof}

\subsection{A fixed twist for the saturated vertical canonical class}

The ordinary relative canonical divisor $K_{Y/C_0}$ differs in general
from the dual determinant $K_V$ of the saturated vertical tangent
kernel along multiple fibres. Lemma~\ref{geo:twist} below gives
sections of $tk(K_V+M)$ after a base twist $c_0f_Y^*A_C$ independent of
$t$. The twist must be independent of $t$, because a twist growing
linearly with $t$ would cancel the gain from the adjoint sections. Three valuation and descent lemmas
prepare its proof.

In Lemmas~\ref{geo:val-survive}--\ref{geo:trace-poles}, $f_Y:Y\to C_0$
is a surjective morphism of smooth geometrically integral projective
complex varieties with geometrically integral generic fibre $F$, and
$h_0=\dim C_0>0$. The first lemma shows that the divisorial valuations
of vertical primes survive on a modification of the base, and computes
$K_V$ there.

\begin{lemma}\label{geo:val-survive}
For every original vertical prime divisor $P$ of $Y$, the normalized
restriction of $\operatorname{ord}_P$ to $\mathbf C(C_0)$ is a
divisorial valuation. Only finitely many original vertical primes lie
over the complement of a smoothness open of $f_Y$.

Realize their base
restrictions on a common smooth projective modification $C'\to C_0$,
and resolve the graph upstairs to $Y'\to C'$, unchanged over the
generic fibre. Then every original prime divisor $P$ of $Y$ survives as
a prime divisor on $Y'$, its base restriction is realized by a prime
divisor on $C'$, and the saturated vertical kernel is unchanged at
every original prime.

At each vertical prime $P$ where a base
uniformizer pulls back to $u z^e$ ($u$ a unit, $e\ge1$),
\begin{equation}\label{geo:sat}
K_V=K_{Y'/C'}-(e-1)P\quad\text{at }P
\end{equation}
in the rational identification by relative top forms. At horizontal
primes there is no correction.
\end{lemma}

\begin{proof}
\emph{Step 1.} We show that $\operatorname{ord}_P$ restricts to a
divisorial valuation. At an original vertical prime $P$ of $Y$, the
restriction of $\operatorname{ord}_P$ to $\mathbf C(C_0)$ is nontrivial
because a local function vanishing along the proper image $f_Y(P)$ has
positive order. The residue field of $P$ has transcendence degree
$h_0+\dim F-1$. Over the restricted residue field the increase is at
most $\dim F$, because independent residues lift to elements
algebraically independent over $\mathbf C(C_0)$ (divide any proposed
relation by a coefficient of least valuation and reduce).

Conversely, residue lifts together with an element of positive
valuation are algebraically independent over $\mathbf C$ when the
residues are independent (take the least power of that element). Thus
the base residue transcendence degree is $h_0-1$. Normalizing the graph
of $h_0-1$ base functions lifting a transcendence basis into
$(\gP^1)^{h_0-1}$ yields a proper model whose centre has dimension at
least $h_0-1$, hence a divisor. Its normal local ring is the desired
DVR.

\emph{Step 2.} We show that the original primes survive. The original
vertical primes over the complement of a smoothness open of $f_Y$ are
the divisorial components of a fixed proper inverse image, hence
finitely many. Let $C'\to C_0$ and $Y'\to C'$ be as in the statement.

Proper birational maps to normal models are isomorphisms at the generic
points of prime divisors. Indeed the rational inverse extends over each
height-one DVR by properness, hence on a neighbourhood by finite
presentation, with inverse identities by density. Every remaining
original vertical prime lies over a divisor in the smoothness locus
with multiplicity $e=1$, because a smooth morphism is open of constant
relative dimension and the pullback of a smooth divisor is smooth. So
its base divisor also survives. At every original prime the saturated
vertical kernel is unchanged, because inside the same tangent lattice
it is the intersection with the same generic vertical subspace.

\emph{Step 3.} We compute $K_V$. At a vertical prime $P$ write a base
uniformizer as $u z^e$ with $u$ a unit, and choose base functions
lifting a separating residue transcendence basis. In characteristic
zero their differentials stay independent in the source residue
differentials. Wedging them with
\[
d(u z^e)=z^{e-1}(eu\,dz+z\,du)
\]
shows that the maximal differential minors of $df$ have common order
exactly $e-1$. By diagonalization over the DVR, the determinant of the
image of the tangent map is the pulled-back base tangent determinant
minus $(e-1)P$. Taking determinants gives \eqref{geo:sat}. Horizontal
primes are smooth over the generic point and need no correction.
\end{proof}

A ramified base change removes the correction in \eqref{geo:sat}. In
the setting of Lemma~\ref{geo:val-survive}, adjoin roots of rational
uniformizers for the finite list of bad base divisors on $C'$, of
orders divisible by all corresponding multiplicities $e$. Let $C_2$
resolve the finite normalization of $C'$ in the resulting finite
extension $F_2/\mathbf C(C')$, and let $f_2:Y_2\to C_2$ resolve the
normalization of the main component of $Y'\times_{C'}C_2$, with
$\pi:Y_2\to Y$.

\begin{lemma}\label{geo:dvr-basechange}
The generic fibre of $f_2$ is the scalar extension of $F$. For
\emph{every} extension valuation on $Y_2$ lying over an original
vertical prime $P$ of $Y'$, the base ramification index $b'$ is
divisible by $e$, the source ramification index is $r=b'/e$, the new
vertical multiplicity is $1$, and
\[
(r-1)-(b'-1)=-r(e-1).
\]
Consequently, at \emph{every} extension valuation over every original
prime divisor of $Y$ (vertical or horizontal), the local lattices of
$K_{Y_2/C_2}$ and $\pi^*K_V$ agree identically inside the rational line
of relative top forms.
\end{lemma}

\begin{proof}
\emph{Step 1.} We compute the local branches. Since $Y'$ is unchanged
over the generic fibre of $Y$, geometric integrality and smoothness of
$F$ imply that the generic fibre of $f_2$ is the scalar extension of
$F$. At any extension valuation lying over an original vertical prime
$P$ of $Y'$, valuing the adjoined root shows $e\mid b'$ (automatic when
$e=1$). Work at the base divisor in the finite normalization of $C'$,
where resolution is an isomorphism.

Consider all extension valuations after passing to strict
henselizations and completions. On each branch of the finite free DVR
base extension, the residue extension splits, and the unit in the
parameter expression admits a $b'$-th root by Hensel's lemma. The
branch is obtained by adjoining a $b'$-th root $w$ of the base
uniformizer, of degree $b'$ by the length of the special fibre. Making
these unramified localizations compatibly at the source, using an
embedding of residue closures, transforms the local equation into
$w^{b'}=z^e$ after absorbing a unit.

Since $r=b'/e\in\mathbb Z_{\ge1}$, each local branch has Eisenstein
equation $w^r=\zeta z$ ($\zeta^e=1$) with uniformizer $w$. This
accounts for every extension valuation above $P$. Indeed, locally over
the generic point of the base divisor the base change is finite and
flat with generic algebra a field by geometric integrality, and the
height-one points of its normalization above $P$ survive resolution.

\emph{Step 2.} We compare the top forms. At every extension valuation
over $P$, the source ramification index is $r=b'/e$ and the new
vertical multiplicity is $1$. By the residue-coordinate calculation of
Lemma~\ref{geo:val-survive}, the change of top forms for an index-$r$
map has order $r-1$, so for relative top forms the shift is
$(r-1)-(b'-1)=-r(e-1)$. Comparing with \eqref{geo:sat} proves equality
of the local lattices of $K_{Y_2/C_2}$ and $\pi^*K_V$ at every
extension of $P$.

Horizontal primes undergo only separable field extension and are
unramified, so equality holds there as well.
\end{proof}

The trace from the ramified cover then bounds the poles uniformly in
$t$. In the setting of Lemma~\ref{geo:dvr-basechange}, let
$F_2/F_0=\mathbf C(C_2)/\mathbf C(C_0)$ and let $A_C$ be a very ample
divisor on $C_0$. Fix a basis of $F_2/F_0$ and a rational
trivialization on $C_2$ of a fixed line bundle $\mathcal L_2$. Let
$k>0$ be an integer and $\Theta$ a rational divisor with $k\Theta$
Cartier. Suppose that for each $t\ge1$ we are given a collection of
rational sections of $tk(K_{Y_2/C_2}+\pi^*\Theta)$ whose poles along
all height-one points over $C_2$ come solely from the fixed
trivialization of $\mathcal L_2$, and whose generic restrictions span
the $F_2$-extension of the $t$-fold multiplication image of
$H^0(F,k(K_F+\Theta|_F))$.

\begin{lemma}\label{geo:trace-poles}
Multiplying these sections by the fixed basis of $F_2/F_0$ and taking
the field trace $\operatorname{Tr}_{F_2/F_0}$ to $\mathbf C(Y)$ in a
downstairs frame of $tk(K_V+\Theta)$ produces rational sections
spanning the $t$-fold multiplication image over $F_0$. Their possible
poles along original prime divisors of $Y$ are supported over a fixed
proper closed subset of $C_0$, with pole orders bounded
\emph{independently of $t$}. Consequently there is a single integer
$c_0\ge0$ independent of $t$ such that multiplying by a suitable
nonzero section of $c_0 f_Y^*A_C$ yields global regular sections of
$tk(K_V+\Theta)+c_0 f_Y^*A_C$ for every $t\ge1$.
\end{lemma}

\begin{proof}
Since $\mathbf C(Y)$ is regular over $F_0$, field trace from
$\mathbf C(Y_2)=\mathbf C(Y)\otimes_{F_0}F_2$ to $\mathbf C(Y)$ is
scalar-extension trace. The nondegenerate trace pairing recovers every
coordinate in the chosen basis of $F_2/F_0$, so the traced sections lie
generically in, and span, the $t$-fold multiplication image over $F_0$.

By Lemma~\ref{geo:dvr-basechange}, at every extension valuation over
every original prime divisor $P$ of $Y$, the local frames of
$tk(K_{Y_2/C_2}+\pi^*\Theta)$ and $\pi^*(tk(K_V+\Theta))$ coincide
identically. Hence the only possible poles of the basis-multiplied
sections at extensions of original primes come from the fixed basis of
$F_2/F_0$ and the fixed rational trivialization of $\mathcal L_2$. By
properness and generic finiteness of $C_2\to C_0$, these poles lie
above a fixed proper closed subset $B_0\subsetneq C_0$ independent of
$t$.

The inverse image $f_Y^{-1}(B_0)$ contains only finitely many original
prime divisors of $Y$, and at all extensions of these finitely many
primes the pole orders are bounded by a constant independent of $t$.
Choose a single integer $c_0\ge0$ and a nonzero section of $c_0 A_C$
vanishing to sufficient order on the base images of these finitely
many divisors, using powers of homogeneous equations not identically
zero on $C_0$.

Pulling back clears all poles before taking the trace. Since the trace
of integral elements over a normal DVR is integral, the resulting
sections are regular at every original prime divisor of $Y$, and hence
globally on $Y$ by normality. The common nonzero multiplier does not
alter the generic span of the sections.
\end{proof}

We now state the fixed-twist theorem itself, over the number field
$K$. Let $f_Y:Y\to C_0$ be a projective surjection between smooth
geometrically integral projective varieties over $K$, with
geometrically integral generic fibre $F$. Write $K_V$ for the dual
determinant of the saturated vertical kernel and $A_C$ for a very
ample base class.

\begin{lemma}\label{geo:twist}
Let $M\sim_{\mathbf Q}\Theta\ge0$ be a rational divisor class with
$(F,\Theta|_F)$ geometrically klt. Then for a sufficiently divisible
$k>0$ and some fixed $c_0\ge0$, for every $t\ge1$ there are sections of
\begin{equation}\label{geo:sys}
tk(K_V+M)+c_0 f_Y^*A_C
\end{equation}
whose generic restrictions span exactly the image of multiplication of
$t$ copies of $H^0(F,k(K_F+M|_F))$, over the base function field and
after trivializing the base twist.
\end{lemma}

\begin{proof}
\emph{Step 1.} We reduce to the ramified cover. For a point base take
products directly. Otherwise extend constants to $\mathbf C$, use
$\Theta$ for $M$ (clearing linear equivalences in $k$), and construct
$f_2:Y_2\to C_2$ and $\pi:Y_2\to Y$ via Lemmas~\ref{geo:val-survive}
and~\ref{geo:dvr-basechange}.

\emph{Step 2.} We verify the hypotheses of Fujino's theorem. We apply
Fujino~\cite[Theorem~1.7]{fujino-2022} to $f_2:Y_2\to C_2$. It states
the following. Let $q_2:S_2\to T_2$ be a surjective morphism of complex
projective varieties with $S_2$ normal and $T_2$ smooth of dimension
$h_0$, let $\Delta$ be an effective real divisor with $K_{S_2}+\Delta$
real Cartier and $(S_2,\Delta)$ log canonical over a nonempty open of
$T_2$, let $P_2\sim_{\mathbf R} k(K_{S_2/T_2}+\Delta)$
($k\in\mathbb Z_{>0}$) be a Cartier divisor, and let $H_2$ be a big
free Cartier divisor on $T_2$. Then the sheaves
\[
\bigl((q_{2*}\gO_{S_2}(P_2))^{\otimes t}\bigr)^{**}
\otimes\gO_{T_2}(K_{T_2}+(h_0+1)H_2)
\]
are generically generated by global sections for every $t\ge1$.

Here $S_2=Y_2$ and $T_2=C_2$ are smooth projective, $q_2=f_2$ is
surjective, $H_2$ is very ample, $\Delta=\pi^*\Theta$ is effective
rational, and $P_2=k(K_{Y_2/C_2}+\Delta)$ is Cartier by divisibility
of $k$. Generic geometric klt gives the required log canonical open. On
a separate log resolution (via~\cite[Theorem~1.0.1]{wlodarczyk-2005})
principalize the ideal of $\operatorname{Supp}\Delta$, include the
exceptional divisors in the normal-crossing boundary, remove images of
vertical components, and shrink so that all horizontal intersections
are smooth over $C_2$. The crepant boundary coefficients are then those
on the generic resolution, strictly less than $1$.

Indeed, consider an SNC divisor with coefficients $d_i<1$ on a smooth
chart and a divisorial valuation with boundary-coordinate orders $m_i$.
Pulling back the coordinate top form gives Jacobian order at least
$\sum m_i-1$, so the log discrepancy is at least $\sum(1-d_i)m_i>0$
when some $m_i>0$, and at least $1$ otherwise. Crepant pullback
preserves discrepancies, giving klt, hence log canonicity, over the
resulting open on $(Y_2,\Delta)$.

\emph{Step 3.} We construct the sections over $\mathbf C$. Fix a
rational trivialization of
$\mathcal L_2=\gO_{C_2}(K_{C_2}+(h_0+1)H_2)$ on $C_2$, evaluate the
globally generated tensors from~\cite[Theorem~1.7]{fujino-2022}, and
multiply. Generically their span is the $F_2$-extension of the desired
$t$-fold multiplication image. At every codimension-one point of $C_2$
the direct image $f_{2*}\gO_{Y_2}(P_2)$ is torsion-free and hence free
over the DVR. So reflexive tensor powers coincide with ordinary tensor
powers there, and evaluation followed by multiplication is regular
before trivializing $\mathcal L_2$ (and likewise over the generic
point). Therefore all hypotheses of Lemma~\ref{geo:trace-poles} are
satisfied. It yields a single $c_0\ge0$ independent of $t$ and global
regular sections of \eqref{geo:sys} over $\mathbf C$ with the required
generic span.

\emph{Step 4.} We descend the assertion to $K$. Global sections and the generic-fibre spaces
commute with field extension by the affine cover equalizer and
flatness. Inside the finite-dimensional space of global sections of
\eqref{geo:sys}, membership of the generic restriction in the product
image is a linear kernel over $K$: project to a basis of the generic
quotient, clear denominators, and expand the finitely many resulting
functions in a $K$-basis of their span.

These equations base change because $C_0$ is geometrically integral,
and the generic rank of the restrictions of a kernel basis is unchanged
by extension. Hence a $K$-basis gives the same assertion over $K$.
\end{proof}

\subsection{The two adjoint systems}

The adjoint sections that bound the vertical determinant come in two
forms, according to the dimension of $Y$. Suppose that the evaluation
$g:Y\to S$ of Lemma~\ref{geo:pair} is dominant, on the models of
Lemma~\ref{geo:log}, and put
\[
D'=K_V+g^*M_S.
\]

\begin{lemma}\label{geo:adjoint}
\begin{enumerate}
\item If $\dim Y=n$ (that is, $g$ is generically finite of any degree
$\ge1$), there are positive integers $u,v$ and a nonzero section of
$uD'-v f_Y^*A_C$.
\item If $\dim Y>n$, there are integers $k>0$, $c_0\ge0$ and $w\ge1$,
independent of $t$, such that for every $t\ge1$ a list of sections of
$tkD'+c_0 f_Y^*A_C$ has projective value $z_t$ with successive vertical
derivative layer ranks
\begin{equation}\label{geo:jets}
r_i=\binom{i+w-1}{w-1}\quad(0\le i\le t)
\end{equation}
on a dense open (allowed to depend on $t$).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1.} We construct the wedge sections. On the generic fibre
$F$ over $K(C_0)$, wedge $dg$ on the vertical tangent with its values
on lifts of $n-a$ constant base tangent vectors. Locally these lifts
exist along $F$ by smoothness, and changing lifts adds vertical terms
killed by the wedge. Thus we obtain regular sections
\[
\omega_J\in H^0(F,K_F-g_F^*K_S),
\]
not all zero, since $dg$ has generic rank $n$ by separability and
vertical rank $a$ by the fibre immersion. Pulling back the given
nonzero section $\sigma_S\in H^0(S,r(K_S+M_S))$ yields regular sections
\[
g_F^*\sigma_S\,\omega_J^r\in H^0\bigl(F,r(K_F+g_F^*M_S)\bigr),
\]
at least one of which is nonzero.

\emph{Step 2.} We prove part~(1) when $\dim C_0>0$. Choose an effective
divisor $D_C'$ representing $f_Y^*A_C$. Because $qg:Y\to Z_0$ is
projective and generically finite and $\dim\operatorname{Supp}D_C'\le
n-1$, the image $(qg)(\operatorname{Supp}D_C')$ is a proper closed
subset of $Z_0$. Choose a homogeneous polynomial vanishing on this
image and not identically on $Z_0$. Pulling it back along $qg$, raising
it to a power at least the largest multiplicity of $D_C'$, and clearing
the denominator of $\lambda$ yields an integer $h_1>0$ and an effective
divisor $E'\ge0$ such that
\[
h_1 g^*M_S-f_Y^*A_C\sim E'.
\]

Choose a small rational $0<\epsilon<1/h_1$. Then
\[
M=g^*M_S-\epsilon f_Y^*A_C
\sim_{\mathbf Q}\epsilon E'+(1-h_1\epsilon)g^*M_S
\]
has an effective rational representative geometrically klt on $F$.
Indeed, resolve $\operatorname{Supp}(E'|_F)$ on $F$
(\cite[Theorem~1.0.1]{wlodarczyk-2005}). At coefficient zero the
crepant boundary has nonpositive coefficients by regularity, so small
$\epsilon$ keeps all coefficients strictly below $1$.

Represent the remaining positive rational multiple of $g^*M_S$ by a
general member of a sufficiently divisible free multiple of $q^*H$
pulled back by $g$, scaled to coefficient below $1$. It meets every
boundary stratum on the resolution transversely by generic smoothness
of the universal incidence bundle, and the finitely many open
conditions admit coefficients in $K$ by Zariski density. The same
argument without $E'$ works for $M=g^*M_S$.

The perturbed class $M$ restricts to $g_F^*M_S$ on $F$. Apply
Lemma~\ref{geo:twist} with $k$ divisible by $r$ and the denominators of
$M$. The generic product system is nonzero by the sections
$g_F^*\sigma_S\,\omega_J^r$. We obtain a nonzero global section of
$tkD'-(tk\epsilon-c_0)f_Y^*A_C$, giving $u=tk>0$ and
$v=tk\epsilon-c_0>0$ for all sufficiently large $t$.

For a point base take $g_F^*\sigma_S\,\omega_J^r$ directly, since the
base twist is trivial. If $a=n$, the reduced embedded generic fibre is
all of $S$, so its equation parameter is a point, and the family over
this point is constant.

\emph{Step 3.} For part~(2) we show that the wedge system is
projectively nonconstant. Suppose that $\dim Y>n$ and that the wedge
system $\{\omega_J\}$ on the geometric generic fibre is projectively
constant. Its constant Pl\"ucker ratios then give a constant kernel in
the base tangent of the surjection at the generic point
\[
T_{C_0}\longrightarrow g_F^*T_S/dg_F(T_F),
\]
since the ratios are the maximal minors up to a common factor. Its rank
is $n-a<\dim C_0$, so we may choose a nonzero constant base vector in
the kernel, lift it at the generic point, and subtract a vertical
vector to make $dg$ vanish.

Differentiate each member of a local frame of the full degree-$e$
equation space on the base, evaluated at the embedded point of $S$ in
an affine chart. The coefficient derivative polynomial vanishes
on the generic embedded fibre and hence lies in the same full equation
space. Thus the differential of the base Grassmann map kills the chosen
vector, contradicting generic finiteness and separability in
Lemma~\ref{geo:pair}. Multiplying by the common nonzero section
$g_F^*\sigma_S$ and taking $r$-th powers preserves projective
nonconstancy in characteristic zero.

\emph{Step 4.} We compute the derivative ranks. Apply
Lemma~\ref{geo:twist} to $M=g^*M_S$ with $k$ divisible by $r$. The
complete degree-$k$ generic system is nonconstant, and we let $w\ge1$
be its image dimension. The restriction of the resulting list is the
full product system of order $t$, up to linear coordinate changes and
repetitions over the generic field.

Its order-$i$ vertical derivative spaces have dimensions equal to the
ranks of evaluation into truncated local rings, by Taylor expansion in
characteristic zero. At a general smooth image point choose $w$ affine
coordinate ratios giving regular parameters after centering, with
independent pullback differentials by separability. Their centered
monomials through degree $i\le t$ occur after dividing by the $t$-th
power of a fixed nonvanishing coordinate, span the truncated image ring, and remain independent after
pullback. Successive differences give \eqref{geo:jets} on a dense rank
open.
\end{proof}

\subsection{Proof of the determinant bound}

We now combine the lemmas of this section. The proof treats the two
cases of Lemma~\ref{geo:adjoint} separately and ends with the
effectivity of the construction.

\begin{proof}[Proof of Theorem~\ref{geo:main}]
\emph{Step 1.} We express the adjoint height through the vertical
determinant. After Lemmas~\ref{geo:exchange} and \ref{geo:pair} and the
stated nondominance test we are in one of the two cases of
Lemma~\ref{geo:adjoint}. Use fixed adelic bundle metrics on the
projective models and the log kernel. Because $qg(y)=x$ and
$B=h(x)^\lambda$, the height of $D'=K_V+g^*M_S$ at $y$ is
$\asymp B/p(\gV_y)$ by the determinant identity of
Lemma~\ref{geo:log}.

A nonzero section value bounds the height of its line below by a
positive constant. The projective value of a fixed nonvanishing list
has height at most a constant times the height of its line, using
projective frame bounds as in Lemma~\ref{geo:log}.

\emph{Step 2.} We treat Case~1, where $\dim Y=n$ and $g$ is generically
finite of arbitrary degree $\ge1$. On the nonvanishing open of the
section of $uD'-v f_Y^*A_C$ from Lemma~\ref{geo:adjoint},
\[
1\ll \bigl(B/p(\gV_y)\bigr)^u H_C^{-v},\qquad
p(\gV_y)\ll B H_C^{-v/u}.
\]
Choose $N\ge2$ with $N>2ab_0 u/v$, and restrict to the \'etale working
open of Lemma~\ref{geo:etale}, whose non-\'etale complement in $Y$ has
proper closed image in $S$.

Lemma~\ref{geo:etale} then yields the second exit in \eqref{geo:exits}
and the simultaneous estimate \eqref{geo:every} with $\eta=v/(2u)$. The
lifted point space consists of $(Y,qg,g^*M_S,\sigma_Y)$ from
Lemma~\ref{geo:stability}, the retained rational lift $y\in Y(K)$, and
the phase parameter $c_1=f_Y(y)$ in the $A_C$ embedding, with
$Z_1=H_C$. On the working open $f_Y$ is smooth of relative dimension
$a$ onto its smooth image open, $dg_y(K_{c_1})=A$, and
$\ker dy=\ker ds$. For a point base take the embedding with height one.

\emph{Step 3.} We treat Case~2, where $\dim Y>n$. Choose $t$ with
$bc_0<t\gamma/8$, then $N\ge2$ with $btka b_0/N<t\gamma/8$. Record the
model and ratio blocks, $z_t$ and all its relative derivative spans
through order $t$ on the rank open. Take the cut and retest with all
these blocks retained.

Use this same final indicated plane for every layer. It projects onto
the full vertical tangent by Lemma~\ref{geo:pair}, and its kernel over
$ds$ is killed by these graph differentials. Differentiating the
order-$i$ span along vertical directions and evaluating on its last
layer generates the next layer. Indeed lower derivatives stay in the
span, and the partial derivatives of the order-$i$ derivatives include
every order-$(i+1)$ derivative.

Thus the bounded evaluations in the proof of Lemma~\ref{geo:exchange}
apply, using the fresh list in the final quotient metric. Starting with the line of height $h(z_t)$ gives
integral spanning lists of lengths $\ll(h(z_t)Z^{-i\gamma})^{1/d}$ in
the successive quotients. Wedging as in \eqref{geo:wedge} yields
\[
1\ll h(z_t)^{\sum_{i=0}^t r_i} Z^{-\gamma\sum_{i=0}^t i r_i}.
\]

Since the $r_i$ are nondecreasing, pairing $i$ with $t-i$ gives
$\sum i r_i\ge(t/2)\sum r_i$. Consequently, by Lemma~\ref{geo:log},
\begin{align*}
Z^{t\gamma/2}&\ll h(z_t)
\ll \bigl(B/p(\gV_y)\bigr)^{tk}H_C^{c_0}\\
&\ll \bigl(B/p(A)\bigr)^{tk}Z^{b(c_0+tka b_0/N)} .
\end{align*}
By the choices of $t$ and $N$, each of the two terms $bc_0$ and
$btkab_0/N$ is less than $t\gamma/8$. This leaves $t\gamma/4$ and gives
the first exit with $\kappa=\gamma/(4k)$.

\emph{Step 4.} We show that the construction is effective and
terminates, and we list the data found by enumeration. We use the
projective elimination and frame preliminaries, with exact number-field
arithmetic. Dimension tests on fibres can be made by Gr\"obner bases
over parameter function fields. Record the nonzero leading coefficients
and denominators in the reductions and identities for the bases, so
that the same initial ideals work on that open, and repeat on its
smaller complement.

Smoothness, ranks, graph identities, closure of images, \'etale opens
(via nonvanishing of $\det dg$), and properness of proposed closed
deletions are tests by minors and elimination. Geometric components can
be computed over finite extensions, intersecting conjugates as above.
Alternatively, on integral function-field charts the normalization step
in Lemma~\ref{geo:pair} only needs a primitive element of $F'$ in $R$.
Enumerate elements and irreducible monic relations over $F$ and test
geometric integrality of the remaining generic fibre. In characteristic
zero this last test detects that no relative constants remain.

Such a test can also be made by choosing a separating transcendence
basis and a primitive element over the rational function field,
clearing content, and testing absolute irreducibility of its polynomial
in the variables and primitive element by bounded-degree coefficient
comparison over the algebraic closure of the constant field. Indeed
localization to the generic variables detects all generic components of
the separable extension, and primitivity rules out factors that
involve only the variables.

Use the resulting field generators on charts with denominators inverted
and discriminant nonzero. The embedded generic ideal is obtained by
elimination and homogeneous saturation. Taking its entire degree-$e$
kernel and then its image gives the reduced parameter problem.

Resolutions and toroidalizations are found by enumeration, with no
bound on the number of blowups. Enumerate projective diagrams over $K$
with morphism charts, dense birational inverse charts and commutation
identities. Check smoothness, geometric integrality, boundary component
smoothness and transverse intersections, the reduced inverse-image
support and the logarithmic tangent surjection by local equations and
minors. The proof uses only these consequences of the toroidal
structure. Finite principal covers and local
frames can be enumerated with their no-common-zero and change-of-frame
identities. The existence theorems above ensure that these enumerations terminate.

Dominance and generic finiteness of $g:Y\to S$ are tested directly by
the dimension of $g(Y)$ and $\dim Y=n$, with degree $1$ and degree $>1$
treated alike. On $\dim Y=n$, the \'etale open is cut out by the
Jacobian determinant of $g$. All graph additions to a record use
rational functions on specified regular opens.

In the generically finite case ($\dim Y=n$) enumerate directly the
candidates for the nonzero section with $u,v>0$. In the excess-dimensional case
($\dim Y>n$) compute a base exponent $b$ for this piece by
\eqref{geo:base}. Then enumerate $k,c_0,t,w$ and lists of sections with
$bc_0<t\gamma/8$ and generic ranks \eqref{geo:jets}, $1\le w\le a$.
Regular sections are certified by finite affine trivializations,
regular coefficient expressions and overlap identities, and the rank
tests use differentiation over the base field of functions and minors.

The proof needs only these finite tests. Lemmas~\ref{geo:twist} and \ref{geo:adjoint} guarantee
termination. Compute $b_0$ before $N$, then impose all the required
nonvanishing, \'etale, and rank opens. Recurse on smaller original pair
pieces for their failures. In particular one may use the local $b$ for
each enumeration and take the maximum only in the final height
assertion.

This produces finitely many templates, by strict dimension decrease and
finite branching. Use the maximum of the height exponents and the
minima of the respective positive exponents $\eta$ and $\kappa$ (use
$1$ for an absent case). These choices, the extension cap, and the number of graph and
restriction steps precede the incoming tower. Smooth chart refinements
at a step can be taken in a single choice of stratum.

Only then take maxima of the comparison constants and of the thresholds
in \eqref{geo:wedge} over the actual finite prefixes with their list
bounds. All fixed local products and finite denominator clearings are
effective by the frame certificates. A constant $c$ has $f=n$ and therefore
never enters this continuation.
\end{proof}
\section{Records with bounded tangent determinant}\label{rec:section}

In this section we prove Theorem~\ref{rec:main}. For every rational point
of the source whose image lies off a computable proper closed subset of
the target, the recursion returns a terminal record retaining the point,
whose full tangent cut has reciprocal determinant height at most a
constant times the target scale and whose blocks have polynomially
bounded heights. The record is produced by a finite recursion, each step
of which marks a plane in a tangent space of the record, driven by the
continuation of Theorem~\ref{geo:main}.

Let $K$, $Z_0\subseteq\mathbb P^{s_0}_K$, $n$, $H$ and $\lambda$ be as
in Section~\ref{geo:section}, and fix a presented polarized smooth point
space $(S_0,q_0,M_{S_0},\sigma_{S_0})$ over $Z_0$
(Definition~\ref{geo:pointspace}); write $A_{S_0}$ for the hyperplane
class of the fixed projective embedding of $S_0$. For $s_0\in S_0(K)$ we
retain $x=q_0(s_0)\in Z_0(K)$ and fix the target scale $B=h(x)^\lambda$,
with $h$ the relative Euclidean projective height. The smooth projective
Fano case is the special case described after
Definition~\ref{geo:pointspace}.

The recursion starts anew at each $s_0\in S_0(K)$. It bounds a
determinant on the tangent space of a record retaining $s_0$ and $x$. All implied constants below are computable for the fixed
data and record formats, independently of the rational values of the
blocks.

\subsection{Records and the two bounds to be propagated}

We use the preceding projective preliminaries. A record is a point $z$
of a smooth reduced locally closed stratum $\mathcal M$ in a retained
product of projective blocks. It retains the original target point
$x=q_0(s_0)$, the initial point $s_0$, and the current point $s\in S(K)$
on the current smooth point space $S$. We use the actual stratum on its
working open, with its scheme-defining equations, including the graph and
incidence relations. Write $V=T_z\mathcal M$ with the induced product
metrics (Hilbert direct sums at infinity, product lattices at finite
places), and write $ds:V\to T_sS$ for the differential of the point
projection.

As in Section~\ref{pr:main}, the reciprocal relative determinant height
$p(W)$ is the \emph{price} of $W$, with $p(0)=1$. Norms
on subspaces, quotients and duals are induced, using saturated lattices
and their images at finite places, so $p$ multiplies in induced exact
sequences and satisfies the injection bound \eqref{geo:det} of
Section~\ref{geo:section}.

Take the \emph{full} cut
\[
U=F(V,\rho)=\operatorname{span}_K\{v\in V:
v\text{ finite-integral},\ \|v\|_{\rm Mink}\le\rho\}
\]
at a fixed rational $0<\rho\le1$, and set $I=U\cap\ker ds$.

Recall the full-cut estimates of the projective preliminaries: the integral minimum
in $V/U$ away from zero is at least $c_*\rho$ for an effective $c_*>0$
depending only on $K$ and $\dim V$, and every subspace of
$\operatorname{Hom}(U,V/U)$ has $p\ll1$.

Every rank-$i$ quotient of $U$
has $p\ge\rho^{-di}\ge1$, as one sees by wedging $i$ independent images
of its generating vectors. Consequently for any quotient $Q$ of $U$ and
any $E\subseteq Q$,
\begin{equation}\label{rec:subprice}
p(E)=p(Q)/p(Q/E)\le p(Q).
\end{equation}

The recursion proceeds in phases. A phase stores data
\[
(S,q,M_S,\sigma_S,c,f,t).
\]
Here $(S,q,M_S,\sigma_S)$ is a presented polarized smooth point space
over $Z_0$ (Definition~\ref{geo:pointspace}). The map
$c=c(s)$ is a recorded projective parameter, smooth on the working open
of $S$ onto its smooth image open, with relative dimension $f$, and $t$
is a positive rational number. All prior blocks, including $s_0$ and
$x=q(s)$, are retained, and the target scale $B=h(x)^\lambda$ never
changes.

Put $Z=h(c)\ge1$ and $K_c=\ker dc_s\subset T_sS$, so that $dc=dc_s\circ
ds$ on a record. Within a phase we maintain
\begin{align}
p(J)&\ll 1 &&(J\subseteq I),\label{rec:vertical}\\
p(W_0)&\ll BZ^{-t} &&\big(W_0\subseteq U:\ \dim ds(W_0)\le f
\ \text{or}\ K_c\not\subseteq ds(W_0)\big).
\label{rec:margin}
\end{align}
The second bound is on the lifts themselves. The recursion begins on a
dense open of $S_0$ on which $q_0$ is \'etale onto a smooth open of
$Z_0$; the complement has proper closed image in $Z_0$. We record
$(s_0,x=q_0(s_0))$ and set $S=S_0$, $q=q_0$, $c=x$, $Z=h(x)$, $f=0$,
$t=\lambda$, $K_c=0$ and $I=0$. The only space tested in
\eqref{rec:margin} is then zero, of price $1=BZ^{-\lambda}$.

Within a phase we also use an auxiliary recorded map $y$ into a smooth
ambient variety, retaining the current point $s$ as a projection; $y$ is
not required to be a function of $s$. An admissible space $P_0\subseteq U$
is prescribed by regular formulas on rank charts from the record and the
marked space $U$, and it satisfies
\begin{equation}\label{rec:admissible}
P_0\cap I=U\cap\ker dy.
\end{equation}
Each phase starts with $P_0=U$ and $y=s$. A selection is
\[
C=P_0\cap ds^{-1}(A),\qquad A\subseteq ds(P_0),\qquad a=\dim A.
\]
Thus $C\cap I=P_0\cap I$, and projection $dy(C)\to A$ is an isomorphism.
Whenever a selection is in force, $A$ carries the metric of
$C/(C\cap I)$.

The next lemma selects a space of least rank in an admissible space. Assume
$f<n$, fix rational exponents with $h_f=t$ and $0<h_i<h_{i-1}/2$ for
$f<i\le n$, and write $r'=\dim ds(P_0)$.

\begin{lemma}\label{rec:selection}
Assume \eqref{rec:vertical}--\eqref{rec:admissible}.
\begin{enumerate}
\item If $p(U/P_0)\ll Z^h$ with $h<t$, and $r'\le f$ or
$K_c\not\subseteq ds(P_0)$, then $p(U)\ll B$.
\item If $r'>f$ and $p(U/P_0)\le Z^{h_{r'}}$, there exists a selection of
least rank $a>f$ satisfying
\begin{equation}\label{rec:budget}
p(U/C)\le Z^{h_a}.
\end{equation}
\item Let $C$ be any such least-rank selection, and suppose that
$p(U)>B$ and that $Z$ is sufficiently large. Then $K_c\subseteq A$ and
\begin{equation}\label{rec:gap}
p(A/D)\gg Z^{g_a}\quad(D\subsetneq A),\qquad
g_a=h_{a-1}/2,\qquad \gamma_a=g_a/(2a),
\end{equation}
and $A=C/(C\cap I)$ has a finite-integral spanning list of Minkowski
lengths $\ll Z^{-\gamma_a/d}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Multiplying \eqref{rec:margin} for $P_0$ by the quotient bound gives the
first assertion. In the second, $C=P_0$ satisfies \eqref{rec:budget}, so
a selection of least rank exists. If a selection satisfying
\eqref{rec:budget} missed $K_c$, multiplication for $C$ would give
$p(U)\ll BZ^{h_a-t}<B$ for sufficiently large $Z$.

For $D\subsetneq A$ let $C_D$ be its full preimage in $C$, which is also
its full preimage in $P_0$. If $i=\dim D>f$, minimality gives
$p(U/C_D)>Z^{h_i}\ge Z^{h_{a-1}}$. Otherwise \eqref{rec:margin} and
$p(U)>B$ give $p(U/C_D)\gg Z^t$. By transitivity of induced metrics,
\[
p(A/D)=p(C/C_D)=\frac{p(U/C_D)}{p(U/C)}
\gg Z^{h_{a-1}-h_a}\ge Z^{g_a}.
\]
In particular all nonzero quotients have price at least
$M=Z^{g_a/2}\ge1$ beyond a fixed threshold. Lemma~\ref{pr:lists} in rank
$a$ with this $M$ gives lengths $\ll M^{-1/(da)}$, as claimed.
\end{proof}

\subsection{One marked transition}

A transition marks the current cut and selection, imposes their
incidences, and passes to a smooth stratum of the resulting incidence.
We first describe the child record and then prove the two estimates that
control it: the propagation of \eqref{rec:vertical}--\eqref{rec:margin},
and the contact formula.

Mark both $U$ and $C$ in ambient tangent Grassmann bundles. Impose the
tangent incidences, the defining rank charts for $P_0$ and
\eqref{rec:admissible}, and $P_0\cap I\subseteq C\subseteq P_0$ with the
prescribed ranks. Include the graph of
\[
B_y=dy(C)\subseteq T_yY_{\rm aux},
\]
where $Y_{\rm aux}$ is the smooth ambient target of $y$. This graph is
regular by minors on constant-rank charts. Additional blocks are
regular graphs in the data already specified. We allow further locally
closed conditions and take a smooth stratum containing the lift. The
stratum is defined by these incidences, rank charts, graphs and locally
closed conditions alone.

Let $V'$ be the tangent of this child, $\pi:V'\to V$ the forgetful
differential, $U'=F(V',\rho')$ and $I'=U'\cap\ker ds$, writing also
$ds,dy$ for compositions with $\pi$. In this notation set
\[
N=U'\cap\ker\pi,\qquad H=U'\cap\pi^{-1}C,\qquad Q=U/C,
\qquad q_{\rm cod}=\dim Q.
\]
Contact is taken with the exterior-derivative convention, and $\iota$
denotes the map $Q\to T_yY_{\rm aux}/B_y$ induced by $dy$. For $v$ in the
kernel of $dy$, we write $dB_y(v)$ for the vertical Grassmann variation of
$B_y$ at fixed $y$.

\begin{lemma}\label{rec:edge}
If \eqref{rec:vertical}--\eqref{rec:gap} hold for a selection with
$0<a h_a<g_a$, then for a suitable fixed rational $0<\rho'\le\rho$,
$\pi U'\subseteq U$, every subspace of $N$ has $p\ll1$, and
\eqref{rec:vertical}--\eqref{rec:margin} hold on the child. Moreover
\begin{equation}\label{rec:transport}
\operatorname{codim}_{U'} H\le q_{\rm cod},\qquad p(U'/H)\le p(Q),\qquad
J:=H\cap I'=U'\cap\ker dy.
\end{equation}
The contact of $C$ on $H$ is an alternating tensor
$\omega:\bigwedge^2 H\to Q$ with fixed local bounds, equal to one almost
everywhere. The map $\iota$ is injective, and for $v\in J$, $w\in H$,
\begin{equation}\label{rec:contact}
\iota\omega(v,w)= -dB_y(v)\big(dy(\pi w)\big).
\end{equation}
In particular $\omega(J,J)=0$.
\end{lemma}

\begin{proof}
\emph{Step 1. The quotient assertions and injectivity of $\iota$.} For
any $\rho'\le\rho$, forgetting blocks contracts at every place, so each
generator of $U'$ projects into $U$. The induced injection $U'/H\to Q$
contracts, and \eqref{rec:subprice} proves the two quotient assertions
of \eqref{rec:transport}. If $v\in H\cap I'$, then $\pi v\in C\cap
I=U\cap\ker dy$. Conversely, if $dy(\pi v)=0$ for $v\in U'$, then
$\pi v\in P_0\cap I\subseteq C$. This gives the identity for $J$.
Finally, $dy(u)\in B_y$ for $u\in U$ implies $u\in C+(U\cap\ker dy)=C$,
which proves injectivity of $\iota$.

\emph{Step 2. The variation of $U$.} We show that every subspace of $N$
has $p\ll1$, and first filter $N$ by the kernel $N_0$ of the variation of
$U$ at fixed $z$. This variation maps boundedly into
$\operatorname{Hom}(U,V/U)$ by the projective Grassmann metric
estimates. Indeed it is the variation of the ambient mark with values
restricted to $V/U$, which is isometric in the ambient quotient since
$U\subseteq V$. Thus the quotient of any subspace of $N$ by its
intersection with $N_0$ has $p\ll1$, by the full-cut Hom bound and
determinant comparison.

\emph{Step 3. The variation of $C$ on $N_0$.} On $N_0$ both $P_0$ and
$P_0\cap I$ are fixed to first order, because their rank-chart formulas
use only $z$ and $U$. Hence the variation of $C$ in
$\operatorname{Hom}(C,V/C)$ lands in $P_0/C$ and kills $C\cap I$, and it
induces a bounded injection
\[
N_0\longrightarrow\operatorname{Hom}(A,P_0/C).
\]
The local bound for the ambient vertical variation descends by taking
the infimum over representatives modulo $C\cap I$ (equivalently, by
using the projected lattice at finite places), with only fixed Hilbert
norm factors.

The map is injective because vanishing of this last variation fixes both
marks and the old record. All remaining blocks are graphs, and
restriction adds no kernel.

\emph{Step 4. Dual bases.} For $E=P_0/C$ or $E=Q$, every subspace of $E$
has price at most $Z^{h_a}$ by \eqref{rec:subprice} and
\eqref{rec:budget}. Thus all nonzero quotients of $E^*$ have price at
least $Z^{-h_a}$. The successive quotient cube and rounding argument of
the preliminaries gives a finite-integral $K$-basis of $E^*$ through
lengths $\ll Z^{h_a/d}$. At residual rank $i$ the cube bound is
$\ll Z^{h_a/(di)}$, and lifting and rounding adds at most a fixed
multiple of the sum of the earlier lengths. For $E=0$ we use the empty
list of covectors.

\emph{Step 5. The bound on $N$ and propagation.} Filter any subspace of
$\operatorname{Hom}(A,P_0/C)$ by the successive kernels of
postcomposition with this basis for $(P_0/C)^*$. The common kernel is
zero.

A nonzero graded piece of rank $i$ injects into $A^*$ with local
norm product $\ll Z^{h_a}$, by the length and finite integrality of its
covector and descent to the kernel quotient. The image is $(A/D)^*$ in
induced metrics, where $D\subsetneq A$ is its annihilator. By
\eqref{rec:gap}, the source of this injection therefore has price
\[
\ll Z^{i h_a}\frac{p(D)}{p(A)}\ll Z^{a h_a-g_a}\ll1.
\]
Multiplication over the filtration, and then over the first variation,
proves the asserted bound for every subspace of $N$. For any
$W'\subseteq U'$ we now have
\[
p(W')\le p(W'\cap N)p(\pi W')\ll p(\pi W'),\qquad
ds(W')=ds(\pi W').
\]
This propagates both bounds \eqref{rec:vertical}--\eqref{rec:margin},
using only $\pi U'\subseteq U$. A restriction or graph alone has zero
relative kernel and the same propagation.

\emph{Step 6. Contact tensors on the stratum.} The ambient contact
tensor for a tangent plane in a graph chart with base coordinates
$(u,v)$ and slope matrix $L$ is represented by differentiating the
quotient rows $dv-L\,du$ on their common kernel, giving $-dL\wedge du$. A
change of rows contributes derivative terms times rows vanishing there.
Thus this is a regular quotient-valued tensor on the contact distribution
of the smooth projective ambient Grassmann bundle. The fixed projective
frame estimates of the preliminaries give effective local bounds, equal
to one almost everywhere, also after pullback by projection to retained
blocks.

For a mark $P$ in $V$, its contact on the stratum takes values in $V/P$.
Indeed each defining differential of $\mathcal M$ is a combination of the
annihilating rows, its exterior derivative is zero, and the coefficient
derivatives vanish against the rows on contact directions. The inclusion
of $V/P$ in the ambient quotient is isometric.

\emph{Step 7. The choice of $\rho'$.} Apply Step~6 first to $P=U$. All
of $U'$ is in the contact preimage. After multiplication by a fixed
nonzero integer clearing the finite local bounds, the evaluations on
pairs of integral generators of $U'$ are finite-integral in $V/U$ and
have Minkowski length at most $C_*(\rho')^2$, with the clearing factor
included. Choose a positive rational $\rho'\le\rho$ with
$C_*(\rho')^2<c_*\rho$. The projected minimum then forces the contact of
$U$ to vanish on all pairs, and hence on $U'$. If $V=U$ the vanishing is
automatic.

On $H$ the contact for $C$ projects to that for $U$ modulo $U$, as one
sees by differentiating the inclusion of annihilator rows on their common
contact directions. It therefore lies in $U/C$, which is isometric in
$V/C$, with the asserted bounds.

\emph{Step 8. The contact formula.} Take local coordinates on $\mathcal
M$ and $Y_{\rm aux}$, and full row matrices $e$ and $b$ annihilating $C$
and $B_y$. The old covectors $b\,dy$ kill $C$, so on the marked stratum,
suppressing pullbacks of the old coordinates $z$, one can solve
$b\,dy=L_0 e\,dz$ in the row basis $e$ by minors, with $L_0$ a locally
regular matrix.

Exterior differentiation on $v,w\in H$ gives
\[
db(v)dy(\pi w)-db(w)dy(\pi v)
=L_0(de\wedge dz)(v,w),
\]
since $e\,dz$ kills both arguments. The right side represents
$\iota\omega(v,w)$ in the quotient rows $b$. For $v\in J$ the second
term on the left vanishes. Differentiating $b B_y=0$ on a local frame of
$B_y$ identifies the first term with minus the vertical derivative
evaluated on $dy(\pi w)$ in those rows. This proves \eqref{rec:contact},
and its right side is zero also for $w\in J$.
\end{proof}

When the contact $\omega$ is nonzero, we pass to its common radical,
the intersection of the radicals of all its scalar components. Put
$y^+=(y,B_y)$.

\begin{lemma}\label{rec:radical}
Under the hypotheses of Lemma~\ref{rec:edge}, including $0<a h_a<g_a$,
suppose $ds(H)=A$ and $\omega\ne0$. Let $R=\{v\in H:\omega(v,H)=0\}$.
Then
\begin{align}
\dim ds(R)&<a, & R\cap I'&=U'\cap\ker d y^+,\label{rec:radker}\\
\operatorname{codim}_{U'}R&\le(1+2a)q_{\rm cod}, &
p(U'/R)&\ll Z^{(a+1)q_{\rm cod} h_a}.\label{rec:radprice}
\end{align}
Thus $R$ is admissible for $y^+$ on marking $U'$.
\end{lemma}

\begin{proof}
\emph{Step 1. The rank and the kernel.} If $ds(R)=A$, then $H=R+J$,
contradicting $\omega\ne0$ by isotropy of $J$. Also $dy(\pi H)=B_y$,
because $B_y\to A$ is an isomorphism. On $J=U'\cap\ker dy$,
\eqref{rec:contact} and injectivity of $\iota$ therefore test the entire
vertical derivative of $B_y$. This proves \eqref{rec:radker}. The map
$y^+$ is already recorded, and $R$ is the kernel of
$H\to\operatorname{Hom}(H,Q)$ computed from the vector-valued contact by
minors on marking $U'$.

\emph{Step 2. The scalar radicals.} Here $q_{\rm cod}>0$. Contract
$\omega$ with the $q_{\rm cod}$ basis covectors of $Q^*$ from
Lemma~\ref{rec:edge}, solely for estimation. Write $R_i$ for the scalar
radicals and $2b_i$ for the respective ranks. On $H/R_i$ one obtains a
nondegenerate alternating form. Splitting off a pair with nonzero
pairing and iterating on its orthogonal complement gives the even
dimension and a nonzero $b_i$-fold exterior power.

The image of $J$ in $H/R_i$ is isotropic, so it injects by pairing into
the dual of the quotient by itself, and has dimension at most $b_i$. Its
codimension is at most $\dim H/J=a$, hence $b_i\le a$.

The scalar form
descends in both slots with the same operator bounds, by taking infima.
Its top power is a determinant functional of local norm product $\ll
Z^{b_i h_a}$, including fixed exterior-norm factors. Consequently
\[
p(H/R_i)\ll Z^{b_i h_a},\qquad
p(U'/R_i)=p(U'/H)p(H/R_i)\ll Z^{(1+b_i)h_a},
\]
also for $b_i=0$.

\emph{Step 3. Intersection.} For $D,E\subseteq U'$ the contraction
$D/(D\cap E)\to(D+E)/E$ yields
\[
p(U'/(D\cap E))\le
\frac{p(U'/D)p(U'/E)}{p(U'/(D+E))}.
\]
The denominator is at least one, since $U'$ is a full cut at radius at
most one. Because $R=\bigcap_i R_i$, intersecting in $U'$ gives the price
in \eqref{rec:radprice}, and adding codimensions inside $H$ gives the
bound $q_{\rm cod}+\sum_i 2b_i$ in $U'$.
\end{proof}

\subsection{Applying the continuation theorem}

We apply Theorem~\ref{geo:main} to the phase data
$(S,q,M_S,\sigma_S,c,f,t)$ on its working open, an integer $a$ with
$f<a\le n$ and a positive rational $\gamma$, at sufficiently large $Z$.
The persistence tests are those of Definition~\ref{geo:persist}, and we
use the conclusion of the theorem on persistence. If a test fails, we
keep the actual child for the tests below.

On persistence the theorem yields either a certified exception in $S$,
or one of the following on the current record with final selection $C$:
\begin{enumerate}
\item $p(A)\ll BZ^{-\kappa}$ in the selected lift metric;
\item a lifted point space for $(s,A)$ (Definition~\ref{geo:lifted}),
which we write as $(S_1,q_1=qg,M_{S_1}=g^*M_S,\sigma_{S_1})$, with
$\sigma_{S_1}$ from Lemma~\ref{geo:stability}, with
$g:S_1\to S$, retained lift $s_1\in S_1(K)$ and parameter
$c_1=c_1(s_1)$, satisfying, by \eqref{geo:exits} and \eqref{geo:every},
\begin{equation}\label{rec:alllifts}
1\le Z_1=h(c_1)\ll Z^b,\qquad
p\bigl(D/(D\cap I)\bigr)\ll BZ_1^{-\eta}
\quad(D\subseteq U,\ ds(D)=A).
\end{equation}
\end{enumerate}
The constants $b\ge1$ and $\eta,\kappa>0$ depend only on
$(S,q,M_S,\sigma_S,c)$, $a$ and $\gamma$, as in Theorem~\ref{geo:main}.

In the second outcome the phase changes its base and point space. The
next lemma shows that both bounds survive the change. Suppose that
\eqref{rec:vertical}, \eqref{rec:budget}, \eqref{rec:gap} and
\eqref{rec:alllifts} hold, and that the second outcome gives
$(S_1,q_1,M_{S_1},\sigma_{S_1},c_1)$ with $g:S_1\to S$ \'etale at the
retained lift $s_1$, $g(s_1)=s$ and $dg_{s_1}(K_{c_1})=A$. Put
$I_1=U\cap\ker ds_1$.

\begin{lemma}\label{rec:change}
In this situation assume $g_a>h_a$. Then:
\begin{enumerate}
\item $I_1=I$, so the vertical bound \eqref{rec:vertical} survives
unchanged with the same induced metrics.
\item The lifted margin \eqref{rec:margin} holds with
\[\begin{aligned}
&(S,q,M_S,\sigma_S,c,f,Z,t)\ \text{replaced by}\ (S_1,q_1,M_{S_1},\sigma_{S_1},c_1,a,Z_1,t_1),\\
&\qquad\qquad t_1=\min\{\eta,(g_a-h_a)/b\}>0,
\end{aligned}\]
retaining the original target scale $B=h(x)^\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $g(s_1)=s$ on the retained stratum and $dg_{s_1}$ is a linear
isomorphism on the \'etale open, $dg_{s_1}\circ ds_1=ds$ forces
$\ker ds_1=\ker ds$. Hence $I_1=U\cap\ker ds_1=U\cap\ker ds=I$, which
proves the first claim with no change in induced metrics.

For the second claim, let $W_0\subseteq U$ satisfy $\dim ds_1(W_0)\le a$
or $K_{c_1}\not\subseteq ds_1(W_0)$. Since $dg_{s_1}$ is an isomorphism
mapping $K_{c_1}$ onto $A$, we have $K_{c_1}\not\subseteq ds_1(W_0)$ if
and only if $A\not\subseteq ds(W_0)$.

\emph{Case A: $K_{c_1}\not\subseteq ds_1(W_0)$.} Then
$A_0:=ds(W_0\cap C)\subsetneq A$. The quotient of $W_0\cap C$ by its
point kernel contracts into $A_0$ with the subspace metric from
$C/(C\cap I)$, while $W_0/(W_0\cap C)$ contracts into $U/C$. By
\eqref{rec:vertical}, \eqref{rec:subprice}, \eqref{rec:budget},
\eqref{rec:gap}, and \eqref{rec:alllifts} for $C$ (which gives $p(A)\ll
B$),
\[
p(W_0)\ll p(A_0)p(U/C)
=\frac{p(A)}{p(A/A_0)}p(U/C)
\ll BZ^{h_a-g_a}\ll BZ_1^{-(g_a-h_a)/b}.
\]

\emph{Case B: $K_{c_1}\subseteq ds_1(W_0)$ and $\dim ds_1(W_0)\le a$.}
Then $ds_1(W_0)=K_{c_1}$, and hence $ds(W_0)=A$. Apply
\eqref{rec:alllifts} directly to $W_0$ and multiply by $p(W_0\cap
I)\ll1$ from \eqref{rec:vertical}:
\[
p(W_0)=p(W_0\cap I)\,p\bigl(W_0/(W_0\cap I)\bigr)\ll BZ_1^{-\eta}.
\]
Combining both cases gives $p(W_0)\ll
BZ_1^{-t_1}$ for $t_1=\min\{\eta,(g_a-h_a)/b\}>0$.
\end{proof}

\subsection{Termination with fixed radii}

The recursion involves exponents, templates, cutting radii, incoming list
constants and height cutoffs. We construct them in four stages, starting
from $(S_0,q_0,M_{S_0},\sigma_{S_0})$, and then show that each stage
depends only on the earlier ones.

In stage~(1), the algebraic-template and exponent data, we start from
the current phase data $(S,q,M_S,\sigma_S,c,f,t)$ and the dimension $n$,
with $D_{\rm flag}$ as in the proof of Theorem~\ref{rec:main}. We set
$h_f=t$ and, for $a=f+1,\ldots,n$ in turn, define $g_a=h_{a-1}/2$ and
$\gamma_a=g_a/(2a)$. Theorem~\ref{geo:main} constructs the finite
universal pair problems, smooth stratifications, continuation bounds and
rational outputs $(b,\eta,\kappa)$. Then $h_a$ is chosen satisfying
\eqref{rec:choice}, which fixes $t_1=\min\{\eta,(g_a-h_a)/b\}$ and the
finitely many next-phase templates $(S_1,q_1,M_{S_1},\sigma_{S_1},c_1,a,t_1)$
with $a>f$. Unrolling this finite recursion produces the finite tree of
smooth locally closed record formats and certified proper closed
exceptions.

In stage~(2) we choose positive rational full-cut radii $0<\rho\le1$ edge
by edge from the root, where $\rho=1$, using the projected-minimum
inequality $C_*(\rho')^2<c_*\rho$ of Lemma~\ref{rec:edge}. In stage~(3)
we propagate along each branch the determinant constants in
\eqref{rec:vertical}--\eqref{rec:margin}, the gap constants in
\eqref{rec:gap}, and the spanning-list constants of
Lemma~\ref{rec:selection}. In stage~(4) we enlarge the lower cutoffs on
$Z$ (and $Z_1$) along the tree to absorb the thresholds of
Theorem~\ref{geo:main} for the list constants of stage~(3), the radical
constants of Lemma~\ref{rec:radical}, and every strict exponent
comparison $CZ^{-\epsilon}<c'$. The bounded-scale stop constants and
$C_{\rm end}$ are computed last from these thresholds.

\begin{lemma}\label{rec:quantifiers}
The four stages are well defined in this order. The outputs of
stage~\textup{(1)} depend only on the presented geometry and $n$, and the
data of Theorem~\ref{geo:main} are constructed from $(S,q,M_S,\sigma_S,c)$
and $(a,\gamma_a)$ alone, before $h_a$ is chosen and before any cutting
radius or numerical threshold. The radii of stage~\textup{(2)} depend only
on the format dimensions and projective frame bounds of each edge. The
constants of stage~\textup{(3)} depend only on the incoming determinant
constants, frame bounds, fixed dimensions and radii, and on no downstream
height threshold. In particular, the constants of
stages~\textup{(2)--(4)} neither alter the exponent inequalities of
stage~\textup{(1)} nor require rebuilding any geometric template.
\end{lemma}

\begin{proof}
Each cover or base transition in stage~(1) strictly increases $f$
($f_1=a>f$, $0\le f\le n$), and each rank drop within a phase strictly
decreases $a$ ($f<a'\le a-1$). Hence the tree of algebraic templates and
exponent schedules constructed in stage~(1) is finite and depends only on
the presented geometry and $n$. In particular $D_{\rm flag}$ depends only
on $n$, and Theorem~\ref{geo:main} produces its universal problems and
rational $(b,\eta,\kappa)$ before the incoming tower and list constants.

With the finite tree fixed, stage~(2) inspects only the ambient block
dimensions and projective frame constants (Lemmas~\ref{pr:frames}
and~\ref{pr:marks}) along each edge to pick a finite list of positive
rational radii. Stage~(3) then propagates the implied constants of
Lemmas~\ref{rec:selection}, \ref{rec:edge}, \ref{rec:radical},
and~\ref{rec:change} downwards from the root by finite recursion. This is
possible because the radius and frame bounds at every node are already
fixed and no incoming list constant depends on a later $Z$ cutoff.

Stage~(4) chooses the finite collection of height thresholds to satisfy
the finitely many strict inequalities $CZ^{-\epsilon}<c'$ and the
thresholds of Theorem~\ref{geo:main} for the already determined list
constants, and computes the bounded-$Z$ stop constants thereafter.
\end{proof}

We now state and prove the main result of the section, for the point
space $(S_0,q_0,M_{S_0},\sigma_{S_0})$ fixed at the start of the section.
The proof uses only the projective preliminaries and
Theorem~\ref{geo:main}.

\begin{theorem}\label{rec:main}
One can compute a finite tree of smooth locally closed projective-block
record formats $\mathcal M$ with fixed rational full-cut radii
$0<\rho\le1$, a constant $C_{\rm end}\ge1$, and a single computable proper
closed subset $E\subsetneq Z_0$, with the following property. For every
$s_0\in S_0(K)$ with $q_0(s_0)\notin E$, the procedure returns a rational
terminal record $z=(z_j)_j\in\mathcal M(K)$ retaining both $s_0$ and
$x=q_0(s_0)$, satisfying
\[
p\big(F(T_z\mathcal M,\rho)\big)\le C_{\rm end}B,\qquad
h(z_j)\le c_{\mathcal M,j}(2h(x))^{e_{\mathcal M,j}}
\quad\text{for every block }j,
\]
with computable $c_{\mathcal M,j}\ge1$ and integers $e_{\mathcal M,j}\ge0$
for each terminal format.
\end{theorem}

\begin{proof}
\emph{Step 1. Initial height control.} We first bound the height of
$s_0\in S_0(K)$ in its fixed projective embedding $A_{S_0}$. Because
$q_0:S_0\to Z_0$ is projective and generically finite, $q_0^*H$ is big.
Choose an effective divisor representing $A_{S_0}$. Its image in $Z_0$ is
a proper closed subset, and pulling back a homogeneous equation vanishing
on this image to a sufficient power yields an effectively computable
integer $k_0>0$ and a nonzero global section of $k_0 q_0^*H-A_{S_0}$.

The image under $q_0$ of the zero locus of this section is a proper
closed subset of $Z_0$. Away from it, the projective frame bounds of
Lemma~\ref{pr:frames} give $h_{A_{S_0}}(s_0)\ll h(x)^{k_0}$. We include
this proper closed image, as well as the image of the non-\'etale locus
of $q_0$, in the proper closed union $E\subsetneq Z_0$ of the theorem.

\emph{Step 2. Node stops.} At every node we stop if $p(U)\le B$. If
$f=n$, we apply \eqref{rec:margin} to $U$ itself. A bounded $Z$ also
permits a stop. To see this, split $U$ by $dc$. The kernel of $dc$ in $U$
has point image in $K_c$ and is bounded by \eqref{rec:margin}, and the
quotient contracts into the recorded projective tangent space at $c$.

A rank-$i$ subspace there with $i>0$ is $P^*\otimes(S'_0/P)$, with $P$
the point line and $S'_0$ its lifted $(i+1)$-space in the coordinate
space. Its price is $Z^{i+1}/h(S'_0)\le Z^{i+1}$ by the point-line twist
and Pl\"ucker height, and is one in rank zero. Thus a fixed upper bound
for $Z$ gives an effective constant times $B$.

\emph{Step 3. The codimension bound.} For the remaining steps fix the
integers
\[
d_0=n,\qquad d_{i+1}=(1+2n)d_i+n,\qquad D_{\rm flag}=d_n.
\]
It bounds $q_{\rm cod}=\dim(U/C)$ within a phase. At entrance the
selection is saturated in $U$ over the current point, so $q_{\rm cod}\le
n$. Transport to $H$ does not increase codimension. A common radical
multiplies the previous bound by at most $1+2n$, and selecting inside
either admissible space adds at most $n$ by saturation there. As shown
in Step~5, these increases occur only with a strict drop of the selected
point rank, which happens at most $n$ times in a phase.

\emph{Step 4. The choice of exponents.} We choose the exponents of each
phase starting with $h_f=t\in\mathbf Q_{>0}$. In increasing order $a=f+1,\ldots,n$ we form
$g_a=h_{a-1}/2$ and the positive rational speed $\gamma_a=g_a/(2a)$. We
compute the universal problems of Theorem~\ref{geo:main} for
$(S,q,M_S,\sigma_S,c)$ and $a,\gamma_a$, and only then choose rational
$h_a>0$ so that
\begin{equation}\label{rec:choice}
4(n+1)(D_{\rm flag}+1)h_a<g_a,\qquad
h_a<\kappa\quad\text{for every applicable first outcome}.
\end{equation}
We take $h_a$ to be half the minimum of the upper bounds, using just the
first inequality if there is no first outcome. We use positive rational
lower bounds for $\eta$ and $\kappa$ and a rational upper bound $b\ge1$
for the growth exponent. In particular $0<a h_a<g_a$, independently of
future ambient ranks. These choices are independent of the point and of
the incoming lifts.

\emph{Step 5. One transition within a phase.} At entrance $P_0=U$ has
quotient price one, and Lemma~\ref{rec:selection} either stops or
provides a least-rank selection. At entrance and after every strict rank
drop we start a fresh continuation for the selected rank, with its
chosen exponents and a new chain of layers. Theorem~\ref{geo:main}
applies, because the phase map $c$ is smooth on its working open of $S$, $f<a\le n$, and
Lemma~\ref{rec:selection} gives $K_c\subseteq A$ and the required
finite-integral spanning list with speed $\gamma_a$. Hence $\dim
dc_s(A)=a-f$.

At each prescribed step, including layer extensions, pair restrictions,
model and ratio graphs and relative jet computations, we follow the
convention stated after Theorem~\ref{geo:main}: we mark the present
$U,C$ with their incidences and the $B_y$ graph, add the prescribed
restrictions and regular graphs, and only then stratify and take the cut
$U'$ of Lemma~\ref{rec:edge}. Relations involving $U'$ itself are
imposed on marking $U'$ on the following transition.

Unless the construction gives a proper closed exception in $S$, we
apply the node stops on this child. In particular, before reselecting we
have $p(U')>B$ and $Z$ above the required thresholds. Put $a'=\dim
ds(H)$. Then $ds(H)\subseteq A$, and $p(U'/H)\le p(U/C)$ with constant
one. The following tests exhaust the possibilities.
\begin{enumerate}
\item If $a'<a$, take $P'_0=H$ and keep $y$. This is admissible by
\eqref{rec:transport}, with $p(U'/H)\le Z^{h_a}$. If the image has
dimension at most $f$ or misses $K_c$, stop by the lifted margin.
Otherwise $h_a<h_{a'}$ and $H$ satisfies \eqref{rec:budget} at $a'$, so
we reselect at a strictly lower rank and start the continuation of the
new selection.
\item If $a'=a$ and $\omega\ne0$, take $P'_0=R$ and $y^+=(y,B_y)$, by
Lemma~\ref{rec:radical}. Its point rank $r'$ is strictly smaller than
$a$. Using the current inductive codimension bound and
\eqref{rec:choice},
\[
p(U'/R)\ll Z^{(a+1)q_{\rm cod} h_a},\qquad
(a+1)q_{\rm cod} h_a<g_a<h_{a-1}\le t.
\]
Again the low or missing image gives a stop. Otherwise the strict
inequality absorbs the fixed constant for large $Z$, since
$h_{r'}\ge h_{a-1}$. Thus $R$ satisfies \eqref{rec:budget}, and reselecting from $R$
strictly lowers the rank of the selection.
\item If $a'=a$ and $\omega=0$, take $P'_0=H$ with $y$ unchanged. It
satisfies \eqref{rec:budget} at $a$ by \eqref{rec:transport}. Retest least rank
there; if it drops, start the lower-rank continuation. Otherwise the only
saturated full-image choice in $H$ is $C'=H$ itself. Now $\pi
C'\subseteq C$, $ds(C')=A$, and the preceding contact vanishes on $C'$.
Lemma~\ref{rec:selection} gives a fresh finite-integral spanning list in
$C'/(C'\cap I')$ of lengths $\ll Z^{-\gamma_a/d}$ in this quotient's own
metric. This proves persistence for the immediate transition. This case
includes $q_{\rm cod}=0$.
\end{enumerate}
These tests also prove the codimension induction of Step~3, since on the
only same-rank transition $q_{\rm cod}$ cannot increase. They apply
throughout the model construction.

\emph{Step 6. The end of a continuation.} If there is no drop or stop,
the bounded continuation of Theorem~\ref{geo:main} ends in a certified proper closed
exception in $S$ or in one of its two estimates. In the first estimate,
at its final selection,
\[
p(U)=p(U/C)p(C\cap I)p(A)\ll B Z^{h_a-\kappa}\ll B.
\]
In the second estimate, Theorem~\ref{geo:main} returns a lifted point
space with retained lift $s_1$ and parameter $c_1$ as in the second
outcome above. Lemma~\ref{rec:change} propagates both the
vertical bound \eqref{rec:vertical}, unchanged since $I_1=I$, and the
lifted margin \eqref{rec:margin} with $t_1>0$.

We then reset the auxiliary map to $y=s_1$ and $P_0=U$, which is
immediately admissible since $P_0\cap I_1=U\cap\ker ds_1$, without
discarding any prior blocks (including $s_0$ and $x$). We reapply the
node stops with $Z_1$, including the case $Z_1=1$ for every value
of~$B$.

\emph{Step 7. Termination and the exceptional set.} Every generically
finite transition that changes the base or point space satisfies
$f_{\rm new}=a>f_{\rm old}$, while $0\le f\le n$. Consequently at most
$n$ cover or base transitions occur along any branch, independently of
the degrees or complexity of the covers $S_1\to S$, and within each phase
at most $n$ strict rank drops occur. Between changes we have the uniform
continuation bounds of Theorem~\ref{geo:main}, including the descents on
original pair strata. Hence the unrolled tree of rank and chart
possibilities is finite.

Every certified exception on a current point space $q:S\to Z_0$ has
computable proper closed image in $Z_0$. Taking the union over the
finite tree yields a single computable proper closed subset
$E\subsetneq Z_0$, by integrality of $Z_0$.

We carry out the parameter construction in the four-stage order of
Lemma~\ref{rec:quantifiers}, which fixes all algebraic templates,
positive rational radii, determinant constants and height thresholds,
and the final constant $C_{\rm end}$.

\emph{Step 8. Heights of records.} Consider only records produced by the
procedure, including their prefixes. For the two free marks we have
$p(U)\ge1$ and, before choosing the least rank, for \emph{every}
candidate of rank $a$ over the current point satisfying
\eqref{rec:budget},
\[
p(C)=p(U)/p(U/C)>BZ^{-h_a}.
\]
Indeed we mark only after the stop $p(U)\le B$ has been ruled out.

For a rank-$j$ mark $P$, \eqref{pr:markheight} bounds its block height by
a fixed multiple of $(\prod_i h(z_i))^{kj}/p(P)$ in terms of the
preceding blocks, including the block of height $Z$. A mark of rank
zero has height bounded by a constant. All other blocks have polynomial height by homogeneous
evaluation on fixed regular charts (Lemma~\ref{pr:frames}). This includes
every new point-space lift $s_1$ on a generically finite cover, which is a
regular graph of the actual pair on a specified chart. Inducting from
$h(x)\ge1$ and the initial bound $h_{A_{S_0}}(s_0)\ll h(x)^{k_0}$, and
rounding growth powers upwards, gives $h(z_j)\le c_{\mathcal
M,j}(2h(x))^{e_{\mathcal M,j}}$ for every block $j$.

\emph{Step 9. Computability.} After finding the full cut by inclusive
lattice enumeration, one can enumerate the candidates of each point rank
in a finite box, using the bound of Step~8 for all candidates satisfying
\eqref{rec:budget} and the integral representatives of
Lemma~\ref{pr:rep}. We test the marked incidences, the full preimage
condition and the inclusive inequality \eqref{rec:budget} exactly. Norm and determinant tests use algebraic numbers and rational
exponents, so ties may be settled by a fixed enumeration order.
\end{proof}

At a terminal record of Theorem~\ref{rec:main}, any
subspace of the full cut has price at most $C_{\rm end}B$ by
\eqref{rec:subprice}. Section~\ref{fan:section} uses the theorem in this
form, for boxed velocities that span a subspace of the full tangent
cut.

\clearpage
\section{An effective count on smooth Fano varieties}\label{fan:section}

In this section we prove Theorem~\ref{fan:main}, an upper bound for the
number of rational points of bounded anticanonical height on a smooth
Fano variety, off its strict higher-threshold locus $V_>$. The proof
uses the Witt-clearing theorem, Theorem~\ref{wt:thmW} \cite{lsernau-abc-lean,fang-tang-2026},
which enters only through the count of integral points in common boxes,
Theorem~\ref{ec:main}. The constants do not depend on any upper bound
for the prime $p$ given by Theorem~\ref{wt:thmW}. We then make the bound explicit for complete intersections and del Pezzo
surfaces, and we describe the generically finite covers of del Pezzo
surfaces with equal threshold.

The recursion of Section~\ref{rec:section} starts at the point being
counted. It can introduce many auxiliary coordinates, but at a terminal
record we need to bound just one Jacobian kernel, with \emph{all} those
coordinates allowed to move. Lemma~\ref{fan:kernel} arranges that every
velocity in the counting box projects, after a fixed rescaling, into the
terminal cut.

\subsection{Heights and the main theorem}
Let $K$ be a presented number field of degree $d$, with ring of integers
$\mathcal O$ and discriminant $\Delta_K$, and fix an integral basis
$\omega_1,\ldots,\omega_d$. We use the projective arithmetic of
Section~\ref{pr:main}. For a nonzero vector $z$ over $K$ put
\[
\mathfrak a(z)=\sum_i\mathcal O z_i,\qquad
h([z])=\frac{\prod_{v\mid\infty}\|z\|_{2,v}^{d_v}}{N\mathfrak a(z)},
\qquad d_v=1\ \text{or}\ 2
\]
at real or complex places, respectively. This is the relative height
with Hilbert norms at infinity and sup norms at the finite places. It is
at least one, by the product formula applied to a nonzero coordinate.
All heights of auxiliary projective blocks, including exterior
coordinates, are normalized in the same way. As in
Section~\ref{ec:section}, we use the iterates $E_j$ and $\log^{\circ j}$ of
\eqref{ec:Phi}, and the constant $T_*$ and the function $\Phi$ given by
\[
T_*=E_3(1),\qquad
\Phi(T)=\frac{\log T}{\log\log\log(\max\{T,T_*\})}\quad(T\ge1).
\]

Let $X/K$ be smooth, projective and geometrically integral, of dimension
$n>0$, with $L=\det T_X=-K_X$ ample. We are given projective equations
for $X$ and an embedding $X\hookrightarrow\mathbb P^{s-1}$ with
$\mathcal O_X(1)\simeq L^{\otimes m}$ for an integer $m\ge1$, together
with this bundle identification. For $x\in X(K)$ put
$B=B(x)=h(x)^{1/m}$. As height we use $H_X=B$, or any height $H_X$ with
given effective bounds
\begin{equation}\label{fan:comparison}
0<b_-\le b_+,\qquad b_-B(x)\le H_X(x)\le b_+B(x)\quad(x\in X(K)).
\end{equation}

For an integral subvariety $Y\subseteq X_{\overline K}$ of positive
dimension, let $q:R\to Y$ be a smooth projective resolution and put
$L_R=q^*(L|_Y)$. As in Section~\ref{conc:geometry}, the Fujita invariant
$a(Y,L)$ is the infimum of the real $z$ for which $K_R+zL_R$ is
pseudoeffective. The strict higher-threshold locus is the union
\[
V_{>}
=
\bigcup_{\substack{Y\subseteq X_{\overline K}\text{ integral}\\
\dim Y>0,\ a(Y,L)>1}} Y .
\]

By Section~\ref{conc:geometry}, using
Lehmann--Tanimoto~\cite[Definition~3.1 and Theorem~3.3]{lehmann-tanimoto-2017},
Boucksom--Demailly--P\u{a}un--Peternell~\cite[Corollary~0.3]{bdpp-2013}
and~\cite{bchm-2010}, $V_{>}$ is a computable proper closed subset of
$X$ defined over $K$. Put
\[
\Omega=X(K)\setminus V_{>}(K).
\]

\begin{theorem}\label{fan:main}
Let $X$, $H_X$ and $\Omega$ be as above.
There are computable positive $C_1,C_2,C_{\rm all},T_0$, with
$T_0\ge T_*$, such that
\begin{align}
\#\{x\in\Omega:T/2<H_X(x)\le T\}
&\le C_1 T\exp(C_2\log T/\log\log\log T) &&(T\ge T_0),\label{fan:shell}\\
\#\{x\in\Omega:H_X(x)\le T\}
&\le C_{\rm all} T\exp(C_2\Phi(T)) &&(T\ge1).\label{fan:all}
\end{align}
No rational image of a dominant cover is deleted. The exceptional set
$V_{>}$ is fixed independently of $T$ and of any prescribed power loss,
and no successive-minimum condition is imposed on $x$.
\end{theorem}

Theorem~\ref{fan:main} contains Theorem~\ref{intro:thmD} of the introduction, which is the case $H_X=B$ of \eqref{fan:all}.

\subsection{Polarized point spaces and terminal systems}
We prove Theorem~\ref{fan:main} in two stages. First we establish an
effective triple-logarithmic count for an arbitrary generically finite
morphism carrying a nonzero pluricanonical adjoint section
(Theorem~\ref{fan:adjoint-count}). Then we descend in dimension over the
residual closed locus, using the nonvanishing of adjoint sections at the
endpoint $a(Y,L)\le1$ (Lemma~\ref{fan:nonvanish}).

We use the price $p$ and the full cut $F(V,\rho)$ of
Section~\ref{rec:section}, with Hilbert metrics at infinity and induced
metrics on subspaces and quotients; the squared Minkowski length is the
sum of the local squared lengths with weights $d_v$ at infinity.

If $P=Kz$ represents $x$ and $S$ is the affine cone
tangent at $z$, then $T_xX=P^*\otimes(S/P)$. Since $p(P)=1/h(x)$ and
$p(S)=1/h(S)$ in exterior coordinates, it follows that
\[
p(T_xX)=h(x)^{n+1}/h(S).
\] On a
smooth Fano variety embedded by $m(-K_X)$, the projective bundle
comparison of Lemma~\ref{pr:frames} applies to
$(\det T_X)^{\otimes m}\simeq\mathcal O_X(1)$ in both directions, so
that $p(T_xX)^m\asymp h(x)$ effectively.

We now fix the data of the general count. Let
$Z_0\subseteq\mathbb P^{s_0}_K$ be a presented geometrically integral
projective variety of dimension $n>0$ with hyperplane class $H$. Let
$q_0:S_0\to Z_0$ be a projective dominant generically finite morphism
from a presented smooth geometrically integral projective variety
$S_0/K$, with a fixed projective embedding $A_{S_0}$. Let $\lambda>0$ be
rational, and suppose that $H^0(S_0,r(K_{S_0}+\lambda q_0^*H))\ne0$ for
some integer $r>0$ clearing the denominator of $\lambda$.

The strata below lie in products of projective spaces. Their tangent
spaces carry the metric induced from the retained product, given by
orthogonal sums at the infinite places and by product lattices at the
finite places.

\begin{lemma}\label{fan:systems}
In this setting one can compute equations for a proper closed subset
$E\subsetneq Z_0$ and a finite family of smooth reduced locally closed
strata $M_\ell$ in products of projective spaces over $K$, each
retaining $s_0$ and $x=q_0(s_0)$ as its first two blocks, together with
effective $P_{\min}\ge1$, $A_\ell\ge1$, rational $0<\rho_\ell\le1$,
constants $c_{\ell j}\ge1$, and integers $e_{\ell j}\ge0$, with the
following property. For each $s_0\in S_0(K)$ with $q_0(s_0)\notin E$
and $h(q_0(s_0))\ge P_{\min}$, one may select one $w=(w_j)_j\in
M_\ell(K)$ above $s_0$ such that
\begin{equation}\label{fan:leaf}
h(w_j)\le c_{\ell j}\bigl(2h(x)\bigr)^{e_{\ell j}},\qquad
U=F(T_wM_\ell,\rho_\ell),\qquad p(U)\le A_\ell h(x)^\lambda.
\end{equation}
\end{lemma}

\begin{proof}
Find a nonzero global section
$\sigma_{S_0}\in H^0(S_0,r(K_{S_0}+\lambda q_0^*H))$ over $K$ by
enumerating positive multiples $r$ clearing the denominator of $\lambda$
and checking finite chart presentations; existence guarantees
termination. Apply Theorem~\ref{rec:main} to
$(S_0,q_0,\lambda q_0^*H,\sigma_{S_0})$ over $Z_0$, with target scale
$B=h(x)^\lambda$. Theorem~\ref{rec:main} returns a single computable proper closed subset
$E\subsetneq Z_0$, which contains the image of the non-\'etale locus of
$q_0$ and off which $h_{A_{S_0}}(s_0)\ll h(x)^{k_0}$ (Step~1 of its
proof), and a finite tree of smooth reduced locally closed record strata
$M_\ell$ retaining $s_0$ and $x=q_0(s_0)$, with fixed rational full-cut
radii $0<\rho_\ell\le1$.

Take $P_{\min}\ge1$ to be the maximum of the required initial-scale
cutoffs, or $1$ if none is needed. The polynomial height bounds on all
graph blocks, including every new point-space lift $s_1$ on a
generically finite cover, and on all free marks follow from
Theorem~\ref{rec:main} via Lemma~\ref{pr:frames} and
\eqref{pr:markheight}. This yields \eqref{fan:leaf}. Exact algebraic
tests on inclusive lattice balls and normalized integral representatives
(Lemma~\ref{pr:rep}) select one record per $s_0$, independently of any outer cutoff $P$.
\end{proof}

\subsection{Integral equations and the two boxes}
In this subsection we write the strata of Lemma~\ref{fan:systems} as
systems of integer polynomial equations of the kind counted by
Theorem~\ref{ec:main}, and we bound their boxed differential kernels.

For a leaf $\ell$ of Lemma~\ref{fan:systems} write $b_j$ for the number
of homogeneous coordinates in block $j$, suppressing $\ell$ when it is
fixed. Take multihomogeneous generators of the reduced ideal of the
closure of $M_\ell$ in the product, including the relations of the
retained graphs. The stratum is open in its closure. Thus at a selected
tuple the projectivized solutions of the linearized equations belong to
$T_wM_\ell$: in a chart with a nonzero reference coordinate in each
block, divide by those coordinates over the dual numbers and
dehomogenize. Thus only these equations contribute rows to the Jacobian
matrix of the linearized system.

Consider the matrix $(\sigma(\omega_i))_{\sigma,i}$ formed with all $d$
embeddings. Fix an integer $F_K\ge1$ bounding the absolute row sums of
its inverse. As in Lemma~\ref{pr:pack}, take an integer
$E_K\ge\max\{2,F_K\}$ bounding the absolute row sums of the matrix
itself. Thus the coefficients of $a\in K$ in the basis are bounded by
$F_K\max_\sigma|\sigma(a)|$. By Lemma~\ref{pr:rep}, choose a common
integer $c\ge2$ such that each block has a deterministic integral
representative $z_j$ with
\begin{equation}\label{fan:normal}
N\mathfrak a(z_j)\le c^d,\qquad
c^{1-d}h(w_j)^{1/d}\le\|z_j\|_{2,v}\le c h(w_j)^{1/d}
\quad(v\mid\infty).
\end{equation}
These bounds persist when $c$ is enlarged, and for $d=1$ the lower bound follows from
the integral ideal norm. Set $D_K=(c^d)!$. Then
$D_K\mathfrak a(z_j)^{-1}\subseteq\mathcal O$, since the order of
$\mathcal O/\mathfrak a(z_j)$ annihilates it.

For each block choose one bin $2^{q_j}\le h(w_j)<2^{q_j+1}$ with
$q_j\in\mathbb Z_{\ge0}$. With $S_j=2^{q_j/d}$, the lower bound
in~\eqref{fan:normal} is at least $c^{1-d}S_j$. Write each entry of
$z_j$ in the fixed basis, and denote any of the resulting integer
scalars by $z$. Set
\begin{equation}\label{fan:box}
R_z=R_j=2 F_K c S_j,\qquad
|z|\le F_K c\,2^{1/d}S_j\le R_j,\qquad R_j\ge1.
\end{equation}
Clear fixed denominators in the equations and expand the outputs in the
same basis, using the integral multiplication table. This gives fixed
integer polynomials. Expansion commutes with evaluation over the dual
numbers, so the vanishing of their derivatives gives the original
$K$-linearized equations on the reassembled velocity.

For a positive integer $m_*$ to be fixed below, append to each scalar
$z$ a new integer unknown $v_z$ and one shared coordinate $r_z$, with
\begin{equation}\label{fan:link}
z-m_*v_z-r_z=0,\qquad 0\le r_z<m_*,\qquad
R_{v_z}=1+R_z/m_*.
\end{equation}
The condition $0\le r_z<m_*$ restricts the range of the shared
coordinates and is not among the equations. Signed Euclidean division
gives the unique pair $(v_z,r_z)$, which satisfies $|v_z|\le(|z|+m_*-1)/m_*\le R_{v_z}$.

One batch fixes the leaf system, all bin indices and, as shared values,
\emph{only} the residues. All scalar and link unknowns, including the
coordinates of every intermediate cover lift, are moving variables with
record boxes centered at zero of the stated radii. Their velocities
range over the boxes about zero with exactly the same radii.

\begin{lemma}\label{fan:kernel}
In the setting of Lemma~\ref{fan:systems}, there are a single effective
choice of $m_*$ and an effective $G\ge1$ with the following property.
For $P\ge1$, at every selected tuple satisfying \eqref{fan:leaf} and
$h(x)\le P$, the differentiated system with shares fixed has at most
$G P^\lambda$ integral solutions in the velocity boxes described above.
\end{lemma}

\begin{proof}
\emph{Step 1.} We attach a tangent vector of the stratum to each boxed
velocity. By~\eqref{fan:link}, $\dot z=m_*\dot v_z$. For the
reassembled $\dot z_j$, let the projected velocity in block $j$ be the
map
\[
Kz_j\longrightarrow K^{b_j}/Kz_j,\qquad
z_j\longmapsto D_K\dot z_j/m_*\pmod {Kz_j}.
\]
The integral lattice in the line is $\mathfrak a(z_j)^{-1}z_j$. Since
$\dot z_j/m_*$ has integral entries, the clearing by $D_K$ makes this
map finite-integral. By homogeneity, the linearized equations and the
common scaling, these maps together form a single tangent vector of the
actual stratum. Its finite integrality is for the induced lattice.

\emph{Step 2.} We choose $m_*$ so that all projected velocities lie in
$U$. At each infinite place, before dividing or clearing, the scalar
bounds give $\|\dot z_j\|_{2,v}\le\sqrt{b_j}\,d E_K R_j$. Put
\[
\Lambda_j=2\sqrt{b_j}\,d E_K F_K c^d,\qquad
C_{v,\ell}=D_K\Big(d\sum_j \Lambda_j^2\Big)^{1/2}.
\]
The local projective norm before scaling is at most
$\|\dot z_j\|_{2,v}/\|z_j\|_{2,v}\le \Lambda_j$. Hence the combined
Minkowski length after scaling is at most $C_{v,\ell}/m_*$, by the
boxes for $\dot z$ themselves. Choose an integer $m_*$ with
\[
m_*>\max_\ell C_{v,\ell}/\rho_\ell,
\]
using rational upper bounds, with empty maximum zero. Thus the $K$-span
$W$ of the scaled images of \emph{all} boxed velocities lies inside $U$
in~\eqref{fan:leaf}.

\emph{Step 3.} We count the projected velocities. Let $i=\dim W$, and
choose $\dim U-i$ independent quotient images of the short generators
of $U$ in $U/W$. Their wedge has finite norms at most one and local
infinite norms at most $\rho_\ell^{\dim U-i}$. Consequently, in the
induced metrics,
\[
p(U/W)\ge\rho_\ell^{-d(\dim U-i)}\ge1,\qquad
p(W)=p(U)/p(U/W)\le A_\ell h(x)^\lambda\le A_\ell P^\lambda.
\]
For $i>0$ the finite-integral lattice in $W$ has real covolume
$|\Delta_K|^{i/2}/p(W)$ in the scaled Minkowski coordinates, and its
vectors of length at most one span $W$ by construction. The lattice
packing estimate of Lemma~\ref{pr:pack} at radius one therefore bounds
the number of distinct projected vectors by $\Pi_i p(W)$, where
\[
\Pi_i=[2(1+di)E_K]^{di}|\Delta_K|^{-i/2}\quad(i>0),\qquad \Pi_0=1.
\]
Indeed, rank zero gives just one image.

\emph{Step 4.} We bound the fibres of the projection. Fix a velocity in
a nonempty fibre. Every other old velocity in that fibre differs from it
in block $j$ by $\theta_j z_j$ with $\theta_j\in\mathfrak a(z_j)^{-1}$.
The two box bounds give $|\sigma(\theta_j)|\le2\Lambda_j$ at all
embeddings. Thus $D_K\theta_j$ is integral with basis coefficients
bounded by $2F_K D_K \Lambda_j$, and the fibre cardinality is at most
\[
M_\ell^{\rm rad}=\prod_j(2\lceil 2F_K D_K \Lambda_j\rceil+1)^d,
\]
where one may round rational upper bounds instead. The link velocities
are uniquely determined by the old ones. Take an integer $G\ge1$
bounding every product
\[
M_\ell^{\rm rad}\max(1,\Pi_i) A_\ell,
\qquad 0\le i\le\dim M_\ell.
\]
This bound holds also for empty selections, and it bounds the entire
boxed kernel.
\end{proof}

\subsection{The adjoint count and descent in dimension}
We now count the points of a generically finite cover that carries an
adjoint section, and deduce Theorem~\ref{fan:main} by descent on the
dimension.

\begin{theorem}\label{fan:adjoint-count}
Let $Z_0\subseteq\mathbb P^{s_0}_K$ be
geometrically integral of dimension $n>0$ with hyperplane class $H$, let
$q_0:S_0\to Z_0$ be a projective dominant generically finite morphism
from a smooth projective geometrically integral variety $S_0/K$, and let
$\lambda>0$ be rational. Suppose that
$H^0(S_0,r(K_{S_0}+\lambda q_0^*H))\ne0$ for some integer $r>0$. Then
there are a computable proper closed subset $E\subsetneq Z_0$ and
computable positive constants $C_1,C_2,C_{\rm all},P_0$, with
$P_0\ge T_*$, such that
\begin{align*}
\#\{s\in S_0(K):q_0(s)\notin E,\ P/2<h(q_0(s))\le P\}
&\le C_1 P^\lambda\exp(C_2\log P/\log\log\log P) &&(P\ge P_0),\\
\#\{s\in S_0(K):q_0(s)\notin E,\ h(q_0(s))\le P\}
&\le C_{\rm all} P^\lambda\exp(C_2\Phi(P)) &&(P\ge1).
\end{align*}
In particular, the same bounds hold for $q_0(S_0(K))\setminus E(K)$.
When $q_0$ is a birational resolution, they bound all of
$Z_0(K)\setminus E(K)$, once the complement of the birational inverse
open is included~in~$E$.
\end{theorem}

\begin{proof}
\emph{Step 1.} We fix the format of the integer systems. Apply
Lemma~\ref{fan:systems} and Lemma~\ref{fan:kernel}. Let $J_*$ bound the
number of fixed leaf systems, and $w_*$ the maximum number of
independently binned projective blocks in one system. Let
$N,f_*,r_*,\delta_*,C_*$ be positive integer upper bounds, respectively, for
the numbers of integer unknowns, shares and equations, the total
degrees, and the coefficient one-norms of the integer polynomials
\emph{before} fixing the shares. These bounds include the links: a
system with $u=d\sum_j b_j$ original scalars has $2u$ unknowns, $u$
shares and $u$ extra equations of one-norm $m_*+2$. We use $1$ for
empty maxima.

Compute an integer $a_*\ge1$ such that, for $P\ge2$, every selected
block height, scalar size, share size and radius is at most $P^{a_*}$.
For this, substitute $h(x)\le P$ into \eqref{fan:leaf}, use
$S_j\le h(w_j)^{1/d}$ in \eqref{fan:box} and $1+R_j/m_*\le2R_j$, and
bound the residues by $m_*$. Each point $s\in S_0(K)$ contributes once,
and the tuple recovers it from its first projective block, so the
record multiplicity of Theorem~\ref{ec:main} is at most $\mu=1$.

\emph{Step 2.} We count the records in one batch. Theorem~\ref{ec:main}
is applied with the format bounds of Step~1, so its constants are
\begin{align*}
R_c&=10^6(2+N+f_*+r_*+\delta_*+C_*+a_*)^6, &K_*&=R_c^6,\\
c_*&=1000R_c^4, &T_c&=E_3(c_*(10K_*+1)),\\
A_c&=1000(N+1)3^N, &Q_c&=4c_*(N+1)(K_*+1).
\end{align*}
In terms of these constants and the integers of Step~1, set
\begin{equation}\label{fan:constants}
\begin{split}
P_0&=\max\{2,2P_{\min},T_c\},\\
C_1&=J_*m_*^{f_*}(3+2a_*)^{w_*} A_c G,\qquad C_2=Q_c+w_* .
\end{split}
\end{equation}
For $P\ge P_0$ the shell $P/2<h(x)\le P$ forces $h(x)>P/2\ge P_{\min}$.
Within each batch, the selected tuples solve the integer equations at
one common integral share and lie in a common centered box with radii
in $[1,P^{a_*}]$. By Lemma~\ref{fan:kernel} their boxed differential
kernels have at most $B_0=G P^\lambda$ elements. Theorem~\ref{ec:main}
therefore gives at most $A_c G P^\lambda\exp(Q_c\Phi(P))$ records in
each batch.

\emph{Step 3.} We sum over the batches to obtain the shell bound. There
are at most $m_*^{f_*}$ share choices. Each block has at most
$1+\lfloor a_*\log P/\log 2\rfloor\le(3+2a_*)\log P$ bins.
For $P\ge T_*$ we have $\log P\le\exp(\Phi(P))$, because $u\log u\le
u^2\le e^u$ for $u=\log\log P\ge e$. Multiplying over systems, shares and
bin tuples proves the shell bound with the constants
\eqref{fan:constants}.

\emph{Step 4.} We prove the cumulative bound. For bounded heights
$h(x)\le P_0$ with $q_0(s)\notin E$, the initial polynomial height bound
$h_{A_{S_0}}(s)\le c_0(2P_0)^{k_0}$ of Theorem~\ref{rec:main}, from the
first block in \eqref{fan:leaf}, places the balanced representative of
$s$ in an explicit finite box. Its cardinality $N_0$ depends effectively
on $P_0,c_0,k_0$ and the ambient dimension of $S_0$. Summing over the
dyadic shells with $P2^{-j}\ge P_0$ ($j\ge0$) yields a geometric factor
at most $(1-2^{-\lambda})^{-1}$, by monotonicity of $\Phi$. This gives
the cumulative bound with
$C_{\rm all}=\lceil(1-2^{-\lambda})^{-1}\rceil C_1+N_0$.
\end{proof}

The descent requires an adjoint section on every subvariety outside
$V_>$. It comes from nonvanishing for klt pairs with big boundary.

\begin{lemma}\label{fan:nonvanish}
Let $X/K$ and $L=-K_X$ be as in Theorem~\ref{fan:main}, and let
$Y\subseteq X_{\overline K}$ be an integral subvariety of positive
dimension with smooth projective resolution $q:R\to Y$ and
$L_R=q^*(L|_Y)$. If $a(Y,L)\le1$, then there is an integer $r>0$ such
that
\[
H^0\bigl(R,r(K_R+L_R)\bigr)\ne0.
\]
If $Y$ is defined over $K$ and geometrically integral, then a nonzero
section exists over $K$ and is effectively computable.
\end{lemma}

\begin{proof}
Since $a(Y,L)\le1$, the divisor class $K_R+L_R$ is pseudoeffective.
Moreover $L_R$ is big and nef, and $mL_R$ is base-point-free. Choose an
integer $k>1$ divisible by $m$ and a general smooth reduced member
$D\in|kL_R|$, allowing several distinct points when $\dim Y=1$. Then
$\Delta=\frac{1}{k}D$ is a big effective $\mathbb Q$-divisor with
$(R,\Delta)$ klt and $K_R+\Delta\sim_{\mathbb Q}K_R+L_R$. By klt
nonvanishing with big boundary
(Birkar--Cascini--Hacon--McKernan~\cite[Theorem~D]{bchm-2010}),
$K_R+\Delta$ is $\mathbb R$-linearly equivalent to an effective
$\mathbb R$-divisor.

Fix the finite support and the finitely many rational functions
occurring in one such $\mathbb R$-linear equivalence. Effectivity then
becomes a feasible system of rational linear equations and inequalities
in the coefficients, which therefore admits a rational solution.
Clearing denominators produces an integer $r>0$ with
$H^0(R,r(K_R+L_R))\ne0$, including at equality $a(Y,L)=1$.

When $Y$ is defined over $K$ and geometrically integral, it has a
resolution $q:R\to Y$ over $K$ by \cite[Theorem~1.0.3]{wlodarczyk-2005}.
Global sections commute with field extension by flatness, so a nonzero
section exists over $K$. It is found effectively by enumerating $r>0$
and checking finite chart presentations of the candidates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fan:main}]
\emph{Step 1.} For every $K$-integral closed subvariety $Y\subseteq X$
we bound $\#\{x\in Y(K)\setminus V_{>}(K):h(x)\le P\}$, and its dyadic
shell counterpart, by downward induction on $r_Y=\dim Y$. There are
three cases.
\begin{enumerate}
\item If $r_Y=0$, then $\#Y(K)\le\deg Y$, which is bounded effectively.
\item If $r_Y>0$ and $Y$ is not geometrically integral, every $K$-point
of $Y$ lies in the union of the pairwise intersections of its distinct
geometric conjugates. This union is a computable $K$-defined proper
closed subset of $Y$ of strictly smaller dimension. We recurse on its
$K$-integral components.
\item If $r_Y>0$ and $Y$ is geometrically integral, test whether
$Y\subseteq V_{>}$. If so, $Y$ contributes no points to
$X(K)\setminus V_{>}(K)$. Otherwise $a(Y,L)\le1$ by the definition of
$V_{>}$. Compute a smooth projective resolution $q:R\to Y$ over $K$
\cite[Theorem~1.0.3]{wlodarczyk-2005}. By Lemma~\ref{fan:nonvanish},
there is a computable integer $r>0$ with
$H^0(R,r(K_R+q^*(L|_Y)))\ne0$.
\end{enumerate}

In the third case, since $H=mL$ we have
$q^*(L|_Y)=\frac{1}{m}q^*(H|_Y)$. Theorem~\ref{fan:adjoint-count}
applies with $Z_0=Y$, $S_0=R$, $q_0=q$ and $\lambda=1/m$. It produces a
computable proper closed subset $E_Y\subsetneq Y$, containing the
complement of the birational inverse open of $q$, and computable
positive constants $C_{1,Y},C_{2,Y},C_{\mathrm{all},Y},P_{0,Y}$ such
that
\begin{align*}
\#\{x\in Y(K)\setminus E_Y(K):P/2<h(x)\le P\}
&\le C_{1,Y} P^{1/m}\exp\bigl(C_{2,Y}\tfrac{\log P}{\log\log\log P}\bigr)
&& (P\ge P_{0,Y}),\\
\#\{x\in Y(K)\setminus E_Y(K):h(x)\le P\}
&\le C_{\mathrm{all},Y} P^{1/m}\exp\bigl(C_{2,Y}\Phi(P)\bigr)
&& (P\ge1).
\end{align*}
Every $K$-integral component of $E_Y$ has dimension strictly less than
$r_Y$, and we recurse on these finitely many components.

All recursive calls remain over the original number field $K$, which
avoids any base change that would inflate the relative height. At each
geometrically integral $Y$ one may decide whether $Y\subseteq V_>$ by
running two enumerations in parallel: one for a negative
movable-intersection certificate via
Boucksom--Demailly--P\u{a}un--Peternell~\cite[Theorem~2.2]{bdpp-2013},
which certifies $a(Y,L)>1$ and hence $Y\subseteq V_{>}$, and the
enumeration of sections in Lemma~\ref{fan:nonvanish}, which certifies $a(Y,L)\le1$. The
output is a finite union of high components contained in $V_{>}$,
outside which the bound holds.

\emph{Step 2.} Since $\dim Y$ drops strictly at every recursive step and
the branching is finite, starting from $Y=X$ produces a finite
collection $\mathcal F$ of pairs $(Y,E_Y)$ and finitely many
zero-dimensional remainders, which together cover
$X(K)\setminus V_{>}(K)$. Take
$C_2'=\max_{Y\in\mathcal F} C_{2,Y}$ and
$P_0'=\max(\{T_*\}\cup\{P_{0,Y}:Y\in\mathcal F\})$.

\emph{Step 3.} We convert to $H_X$ using \eqref{fan:comparison} and
prove the shell bound. The condition $T/2<H_X(x)\le T$ implies
$P_1:=(T/(2b_+))^m<h(x)\le (T/b_-)^m=:P_2$. Choose
\[
T_0=\max\bigl\{T_*,\,2b_+(P_0')^{1/m},\,2b_+,\,b_-\bigr\}.
\]

For $T\ge T_0$, the interval $(P_1,P_2]$ is covered by at most
$k_b=1+\lceil m\log(2b_+/b_-)/\log 2\rceil$ dyadic shells
$(P/2,P]$ with $P_0'\le P\le P_2$. We have
\[
\frac{\log P}{\log\log\log P}
\le m\frac{\log T}{\log\log\log T}+O_{m,b_-}(1)
\qquad(P\le P_2,\ T\ge T_0).
\]
Sum the shell bounds over $Y\in\mathcal F$ and these $k_b$ shells, and
absorb the zero-dimensional points into the leading constant. This
gives \eqref{fan:shell} with computable $C_1,C_2>0$, taking
$C_2=\lceil mC_2'\rceil+1$ and enlarging $T_0$ if needed so that the
additive $O_{m,b_-}(1)$ term is absorbed into $C_1$.

\emph{Step 4.} We prove the cumulative bound \eqref{fan:all}. Choose an
integer
\[
R_0\ge F_K c\max\{1,(T_0/b_-)^{m/d}\},
\]
and set $N_0=(2R_0+1)^{ds}$. By \eqref{fan:normal}, $N_0$ bounds the number of
$x\in X(K)$ with $H_X(x)\le T_0$. Summing \eqref{fan:shell} over the
dyadic shells with upper endpoints $T2^{-j}\ge T_0$ ($j\ge0$) adds at
most $2C_1 T\exp(C_2\Phi(T))$, by monotonicity of $\Phi$. This proves
\eqref{fan:all} with $C_{\rm all}=2C_1+N_0$.
\end{proof}

For every $\varepsilon>0$ the loss factor in \eqref{fan:all} satisfies
\[
\exp(C_2\Phi(T))\le T^\varepsilon\qquad
\text{if }T\ge E_3(\max\{1,C_2/\varepsilon\}).
\]
For the absolute height $H_{\rm abs}=H_X^{1/d}$, the condition
$H_{\rm abs}\le R$ with $R\ge1$ corresponds to $T=R^d$. For $0<T<1$ the
count is bounded by the right side of~\eqref{fan:all} at $T=1$. In
dimension zero, a smooth geometrically integral projective variety is a
single reduced point over an algebraic closure, so it has at most one
rational point.

\subsection{Complete intersections and del Pezzo surfaces}
For complete intersections and del Pezzo surfaces the anticanonical
embedding and the locus $V_>$ can be written down explicitly.

\begin{corollary}\label{fan:ci}
Let $X\subset\mathbb P^{s-1}_K$ be a
smooth geometrically integral complete intersection of positive
dimension, given by a homogeneous regular sequence of degrees $d_i$,
including repetitions and linear equations. Put
$I=s-\sum_i d_i>0$, and let $h_0$ denote the relative hyperplane height
in these coordinates with the \emph{Hilbert} ($\ell^2$) norm at
infinity. Then the set $\Omega$ of Theorem~\ref{fan:main} satisfies
\[
\#\{x\in\Omega:h_0(x)\le R\}
\le C_{\rm all}R^I\exp(C_2\Phi(R^I))\qquad(R\ge1),
\]
with computable constants $C_{\rm all},C_2>0$. The same bound, with
other computable constants, holds for the relative projective sup
height $h_{\mathrm{sup}}$. For $h_0^{1/d}\le R$ or
$h_{\mathrm{sup}}^{1/d}\le R$, the same bounds hold with $R^{dI}$ in
place of $R^I$.
\end{corollary}

\begin{proof}
The conormal sequence has left term $\bigoplus_i\mathcal O_X(-d_i)$,
because the regular sequence generates the conormal module freely in
its local frames and smoothness gives independent differentials. The
Euler sequence gives $\det\Omega^1_{\mathbb P^{s-1}}=\mathcal O(-s)$, by
taking the kernel of the map $\mathcal O(-1)^s\to\mathcal O$ given by
the coordinates. Taking determinants of the conormal sequence yields
$L=-K_X=\mathcal O_X(I)$.

Embed $X$ by all degree-$I$ monomials, once each, so that $m=1$; on
$z_k\ne0$ the ratios $z_jz_k^{I-1}/z_k^I$ recover the original affine
coordinates. At finite places the monomial sup norm is the $I$-th power
of the original sup norm. At infinity, for the Hilbert norm,
\[
\sum_{|\alpha|=I}|z^\alpha|^2
\le \Bigl(\sum_j|z_j|^2\Bigr)^I
=\sum_{|\alpha|=I}\binom{I}{\alpha}|z^\alpha|^2
\le I!\sum_{|\alpha|=I}|z^\alpha|^2.
\]
Thus $h_{\rm Ver}\le h_0^I\le(I!)^{d/2}h_{\rm Ver}$. Hence
Theorem~\ref{fan:main} applies with $H_X=h_0^I$, $b_-=1$,
$b_+=(I!)^{d/2}$, and with $T=R^I$.

If instead the relative projective sup height $h_{\mathrm{sup}}$ is
used, there are $\binom{s+I-1}{I}$ degree-$I$ monomials, so
\[
h_{\mathrm{sup}}^I\le h_{\rm Ver}
\le\binom{s+I-1}{I}^{d/2} h_{\mathrm{sup}}^I,
\]
and Theorem~\ref{fan:main} applies with $H_X=h_{\mathrm{sup}}^I$,
$b_-=\binom{s+I-1}{I}^{-d/2}$, and $b_+=1$.
\end{proof}

Let $X/K$ be a smooth geometrically integral projective del Pezzo
surface of degree $d_X=(-K_X)^2\in\{1,\ldots,9\}$, equipped with a very
ample anticanonical power and height data satisfying
\eqref{fan:comparison}, and let $V_>$ and $\Omega$ be as in
Theorem~\ref{fan:main} for this surface.

\begin{corollary}\label{fan:surface}
The bounds \eqref{fan:shell} and \eqref{fan:all}
hold on $\Omega$, with no thin set deleted, and $V_{>}$ is the following set.
\begin{enumerate}
\item If $d_X\ge2$, then $V_{>}$ is the union of all geometric
$(-1)$-curves on $X$ (possibly empty). For a smooth cubic surface
$X\subset\mathbb P^3_K$ it is the union of the $27$ geometric lines, and
for a smooth complete intersection of two quadrics
$X\subset\mathbb P^4_K$ the union of the $16$ geometric lines. In both
cases $h_0$ and $h_{\mathrm{sup}}$ satisfy \eqref{fan:shell} and
\eqref{fan:all} directly off those lines.
\item If $d_X=1$, then $V_{>}$ is the union of all geometric
$(-1)$-curves and all singular integral geometric members of the
anticanonical pencil $|-K_X|$.
\end{enumerate}
\end{corollary}

\begin{proof}
Since $X$ is a smooth del Pezzo surface, $L=-K_X$ is ample and
Theorem~\ref{fan:main} applies directly. For an integral geometric curve
$C\subset X_{\overline K}$, let $g_C$ be the genus of its normalization
and $e=L\cdot C\in\mathbb Z_{\ge1}$. Its Fujita invariant is
$a(C,L)=(2-2g_C)/e$, so
\[
a(C,L)>1\quad\Longleftrightarrow\quad g_C=0\ \text{ and }\ e=1.
\]
When $L\cdot C=1$, the Hodge index theorem gives $C^2\le 1/d_X$, while
adjunction $2p_a(C)-2=C^2-1$ yields $C^2=2p_a(C)-1\ge-1$.

If $d_X\ge2$, then $C^2\le1/d_X<1$ forces $C^2=-1$ and $p_a(C)=0$. An
integral curve of arithmetic genus zero is smooth and rational, so $C$
is a $(-1)$-curve. Conversely, every $(-1)$-curve has $L\cdot C=1$ and
$g_C=0$. For a smooth cubic in $\mathbb P^3$ or a smooth intersection of
two quadrics in $\mathbb P^4$, Corollary~\ref{fan:ci} gives $I=1$ and
$-K_X=\mathcal O_X(1)$. So the $(-1)$-curves are precisely the $27$ or
$16$ geometric lines, which are computable by imposing the equations on
the universal line in $\operatorname{Gr}(2,4)$ or
$\operatorname{Gr}(2,5)$. Their Galois-invariant union descends to $K$.

If $d_X=1$, then $C^2\le1$ allows $C^2=-1$, a $(-1)$-curve, or $C^2=1$.
In the latter case equality holds in the Hodge index theorem, forcing
$C\equiv L$. Numerical equivalence implies linear equivalence on a del
Pezzo surface. Indeed, for a numerically trivial line bundle $N$,
Riemann--Roch and Kodaira vanishing give $\chi(N)=1$ and $H^2(X,N)=0$,
so $h^0(X,N)\ge1$; an effective divisor of zero ample degree is zero,
hence $N\simeq\mathcal O_X$.

Thus $C\in|-K_X|$ has $p_a(C)=1$, so $g_C=0$ if and only if $C$ is
singular. Every member of $|-K_X|$ is integral, since $L\cdot C=1$ and
$L$ is ample. In characteristic zero the pencil has only finitely many
singular members.
\end{proof}

\begin{remark}\label{fan:deg1-example}
In degree $d_X=1$, deleting only the $(-1)$-curves does not suffice.
Over $\mathbb Q$, the degree-$6$ hypersurface
\[
w^2=z^3-3x^4 z+2x^6+x^5 y+y^6\;\subset\;\mathbb P(1,1,2,3)
\]
is a smooth del Pezzo surface of degree $1$. Indeed, singularities of
the affine cone away from the origin require $w=0$ and $z=\pm x^2$. The
case $x=0$ forces all coordinates to vanish. Normalizing $x=1$ requires
a common zero of $y^6+y+c$ and $6y^5+1$ for $c\in\{0,4\}$, which is
impossible. The weighted ambient stabilizers are trivial on the
hypersurface, including at the points with $x=y=0$, where $z,w\ne0$.

Weighted adjunction gives $-K_X=\mathcal O_X(1)$ and $(-K_X)^2=1$. The
singular anticanonical member $y=0$ has affine equation
$w^2=(z-1)^2(z+2)$, parametrized by $z=t^2-2$, $w=t(t^2-3)$. Its
normalization has anticanonical degree $1$. It therefore contributes
$\asymp T^2$ rational points of anticanonical height at most $T$, even
after removing its finitely many intersections with the $(-1)$-curves
of~$X$.
\end{remark}

\subsection{Equal-threshold covers of del Pezzo surfaces}\label{fan:covers}
We close with two observations on generically finite covers in
dimension two. A dominant generically finite morphism $g:Y\to X$ to a
smooth Fano variety is an \emph{equal-threshold cover} if
$a(Y,g^*(-K_X))=1$. The observations are a shorter direct proof of Corollary~\ref{fan:surface}, and the geometric
classification of the equal-threshold covers of smooth del Pezzo
surfaces.

\begin{remark}\label{fan:surface-short}
In dimension $n=2$, the recursion handles thin covers without the
all-lifts change of point space of Lemmas~\ref{geo:etale}
and~\ref{rec:change}. Permit a stop at the initial record whenever
$p(U)\le C_X B$, where $p(T_xX)\asymp B$. This leaves only the rank-one
cut $\dim U=1$. Hence the selection is the entire cut $C=U$, with
$q_{\rm cod}=\dim(U/C)=0$. On every subsequent marked transition
$H=U'\cap\pi^{-1}C=U'$, so the contact tensor takes values in the zero
space and no passage to a radical is needed. If the point rank drops, $U'$ is
vertical and bounded by \eqref{rec:vertical}.

Otherwise the continuation persists with $C'=U'$. At an excess-dimensional
exit we get $p(A)\ll B$. At any generically finite exit of arbitrary
degree $\ge1$, Lemma~\ref{geo:adjoint}(1) and the indicated-lift
estimate \eqref{geo:price} of Lemma~\ref{geo:log} alone give
$p(A)\ll B H_C^{-\eta}\ll B$, whence $p(U)=p(I)p(A)\ll B$ stops the
branch immediately. Residual curves with $a(C,L)\le1$ carry a nonzero
section of $r(K_{\widetilde C}+L_{\widetilde C})$ on their
normalizations, giving $p(T_c\widetilde C)\ll H_{L_{\widetilde C}}(c)$
off finitely many points. Every full cut is then $0$ or the whole
tangent, so Section~\ref{pr:main} and Theorem~\ref{ec:main} count them
directly.
\end{remark}

For smooth del Pezzo surfaces the equal-threshold covers admit a
complete geometric description. Let $g:Y\to X$ be a dominant
generically finite morphism from a smooth projective geometrically
integral variety to a smooth Fano variety $X$, and put
$L_Y=g^*(-K_X)$. The ramification formula $K_Y+L_Y=R_g\ge0$ gives
$a(Y,L_Y)\le1$, with strict inequality $a(Y,L_Y)<1$ if and only if
$R_g$ is big.

The $b$-invariant $b(K,Y,L_Y)$ over $K$ is the codimension of the
minimal supported face of $\overline{\mathrm{Eff}}^1(Y_K)$ containing
$K_Y+L_Y$.

\begin{theorem}\label{fan:cover-class}
Let $g:Y\to X$ be a dominant generically finite morphism of degree
greater than one between smooth projective geometrically integral
surfaces over $K$, with $X$ del Pezzo and $L_Y=g^*(-K_X)$. Then
$a(Y,L_Y)=1$ if and only if, up to birational modification of $Y$,
there is a fibration $f_0:Y_0\to B_0$ over a curve whose general
geometric fibre $F\simeq\mathbb P^1$ maps birationally and immersively
onto a curve $C\subset X$ with $(-K_X)\cdot C=2$. In this case:
\begin{enumerate}
\item $\kappa(K_Y+L_Y)=1$ and $\kappa(Y)=-\infty$;
\item $b(K,Y,L_Y)=1$;
\item if $d_X=(-K_X)^2\ge3$, then $Y$ is birationally a base change of
a conic pencil on $X$, and a $K$-defined such cover forces
$\rho(X_K)\ge2$, hence strictly smaller $b$-invariant than $X$.
\end{enumerate}
\end{theorem}

\begin{proof}
Work first over $\overline K$ and write $D=K_Y+L_Y=R_g\ge0$. Suppose
$a(Y,L_Y)=1$, so that $D$ is effective and not big.

\emph{Step 1.} We contract the curves on which $D$ is negative. If
$D\cdot E<0$ for an integral curve $E$, then $E$ is a component of $D$,
$E^2<0$, and $K_Y\cdot E<0$ since $L_Y$ is nef. Adjunction
$2p_a(E)-2=E^2+K_Y\cdot E$ forces $E^2=K_Y\cdot E=-1$ and $p_a(E)=0$.
Then $-1+L_Y\cdot E=D\cdot E<0$ gives $L_Y\cdot E=0$, so $g(E)$ is a
point because $-K_X$ is ample. Contracting $E$ by Castelnuovo's theorem
factors $g$ through a smooth surface, with $D=p^*D_1+E$ and
$D_1=K_{Y_1}+L_{Y_1}$ still effective and not big. Repeating lowers the
Picard rank and ends at a smooth surface $Y_0$ with generically finite
$g_0:Y_0\to X$ of the same degree and $D_0=K_{Y_0}+L_0$ effective, nef
and not big.

\emph{Step 2.} We construct a fibration by rational curves. If
$D_0\equiv0$, then $R_0=0$ and $g_0$ is finite \'etale. This
contradicts $\deg g_0>1$: a finite \'etale cover of a smooth Fano
surface is Fano, so $\chi(\mathcal O_{Y_0})=1$, while
$\chi(\mathcal O_{Y_0})=\deg g_0\cdot\chi(\mathcal O_X)=\deg g_0$. Thus
$D_0\not\equiv0$ and $D_0^2=0$, and the Hodge index theorem gives
$D_0\cdot L_0>0$, whence $K_{Y_0}\cdot D_0=-D_0\cdot L_0<0$.

For large $k$, Serre duality gives $H^2(Y_0,kD_0)=0$, and Riemann--Roch
yields $h^0(Y_0,kD_0)\gg k$. Since $D_0$ is not big, $\kappa(D_0)=1$.
Let $M$ be the moving part of $|kD_0|$. Then $D_0\cdot M=0$, so the
Hodge index theorem on $D_0^\perp$ and $M^2\ge0$ give $M^2=0$; hence
$|M|$ is base-point-free. Stein factorization gives a fibration
$f_0:Y_0\to B_0$ with smooth connected general fibre $F$ satisfying
$D_0\cdot F=0$, $F^2=0$, and $L_0\cdot F>0$, since $F$ meets the
quasi-finite open of $g_0$. Adjunction
$2g(F)-2=K_{Y_0}\cdot F=-L_0\cdot F$ forces $F\simeq\mathbb P^1$ and
$L_0\cdot F=2$. In particular $\kappa(Y)=-\infty$.

\emph{Step 3.} We evaluate on $F$. Since $R_0\ge0$ and $R_0\cdot F=0$,
the divisor $R_0$ is vertical and $dg_0$ is invertible along a general
fibre $F$. For $C=g_0(F)$ with normalization $\widetilde C$, the finite
map $F\to\widetilde C$ is unramified, so Riemann--Hurwitz forces
$\widetilde C\simeq\mathbb P^1$ and $\deg(F\to\widetilde C)=1$. This
gives $(-K_X)\cdot C=2$. Conversely, if such a fibration exists, then
$(K_Y+L_Y)\cdot F=-2+2=0$ while $F$ is nef. So
$(K_Y+tL_Y)\cdot F=-2+2t<0$ for $t<1$, giving $a(Y,L_Y)=1$.

\emph{Step 4.} We compute the $b$-invariant. The adjoint fibration
descends to $K$ via complete linear systems and Stein factorization of
$|kD_0|$. Some multiple of $D_0$ is a positive pullback from $B_0$ plus
an effective vertical divisor. Hence every supporting functional of
$\overline{\mathrm{Eff}}^1(Y_K)$ vanishing on $D_0$ vanishes on $F$ and
on every vertical divisor. Since any divisor of degree $0$ on the
generic genus-$0$ fibre is linearly trivial there, the vertical classes
span a hyperplane in $N^1(Y_K)$. Intersection with $F$ is nonnegative
on $\overline{\mathrm{Eff}}^1(Y_K)$ and kills $D_0$. Thus
$b(K,Y,L_Y)=1$.

\emph{Step 5.} We treat degrees $d_X\ge3$. Here the Hodge index theorem
gives $C^2\le 4/d_X<2$, while adjunction gives $C^2=2p_a(C)$; this
forces $C^2=0$ and $p_a(C)=0$. Since $H^1(X,\mathcal O_X)=0$, the exact
sequence for $C\subset X$ gives $h^0(X,\mathcal O_X(C))=2$. This defines
a base-point-free conic pencil $X\to\mathbb P^1$ over $\overline K$,
descending to $K$ when the cover is $K$-defined and then forcing
$\rho(X_K)\ge2$. Finally $Y_0$ is birational to the main component of
$X\times_{\mathbb P^1}B_0$.
\end{proof}

In degrees $d_X=2$ and $d_X=1$, singular image curves of anticanonical
degree $2$ also occur, with $C^2\in\{0,2\}$ for $d_X=2$ and
$C^2\in\{0,2,4\}$ for $d_X=1$.

In higher dimension, equal-threshold covers can increase the
logarithmic power. An example is the degree-$27$ cover of the
Batyrev--Tschinkel cubic bundle in Section~\ref{glob:section}, which
gives the lower bound $B(\log B)^3$. This is compatible with
Theorem~\ref{fan:main}, since $(\log B)^A=o(\exp(C_2\Phi(B)))$ for
every $A\ge0$ and $C_2>0$.
\section{Concentration of rational points and the locus \texorpdfstring{$V_>$}{V>}}\label{conc:main}

In this section we show, with computable constants, that rational points of
bounded height on a projective variety concentrate on subvarieties of large
projective threshold, and we compute the strict higher-threshold locus $V_>$
of a smooth Fano variety. The central result is Theorem~\ref{conc:A6}. It
states that if many $K$-points of height at most $P$ lie on a reduced
closed subset of $\mathbb{P}^s$ of bounded degree, then a fixed proportion
of them lies on a positive-dimensional geometrically integral subvariety of
bounded degree whose threshold exceeds a prescribed value.

The arithmetic input to Theorem~\ref{conc:A6} is the effective truncated
Vojta inequality of OpenAI \cite[Theorem~A]{openai-vojta-2026}, stated as
Theorem~\ref{conc:EV}. From Theorem~\ref{conc:A6} we deduce an
effective bound $T^{1+o(1)}$ with computable modulus off $V_>(K)$
(Subsection~\ref{conc:stages}) and an effective power saving
$T^{1-\delta}$ on any strictly smaller-$a$ cover off a computable proper
closed subset (Proposition~\ref{conc:small-a}). Subsections~\ref{conc:limits}
and~\ref{conc:local} give examples that mark the limits of the method.

The computation of $V_>$ in Subsection~\ref{conc:geometry} is purely
geometric. We bound the degrees of high subvarieties that sweep out $V_>$
densely (Lemmas~\ref{conc:G1}--\ref{conc:G3}), classify the subvarieties of
bounded degree at the endpoint (Lemma~\ref{conc:G4}), and so compute $V_>$
by a terminating algorithm (Theorem~\ref{conc:G5}). This computation
enters the smooth Fano count of Theorem~\ref{fan:main} in
Section~\ref{fan:section}.

\subsection{Heights, thresholds and the concentration theorem}\label{conc:setup}

Throughout Section~\ref{conc:main}, $K$ is a presented number field and
$d=[K:\mathbb{Q}]$, and we work in characteristic zero. We use relative
logarithmic sup heights $h$, in which the finite absolute values are
$|z|_{\mathfrak{p}}=q^{-\operatorname{ord}_{\mathfrak{p}}z}$ with
$q=N\mathfrak{p}$ and the complex moduli are squared. We write $H=\exp h$.
The degree of a reduced closed set is the sum of the degrees of its
geometric components, including components of smaller dimension.

\begin{definition}\label{conc:def-a}
Let $Y\subset\mathbb{P}^s$ be a positive-dimensional geometrically integral
projective variety, let $R$ be a smooth projective resolution of $Y$, and
let $H_Y$ be the pulled-back hyperplane class on $R$. The \emph{projective
threshold} of $Y$ is
\[
a_+(Y)=\inf\{u\ge0:K_R+uH_Y\text{ is pseudoeffective}\},
\]
where a class is pseudoeffective if it lies in the closed effective cone of
numerical divisor classes.
\end{definition}

In the notation of the introduction, $a_+(Y)=\max(0,a(Y,H_Y))$ is the
nonnegative part of the Fujita invariant of $Y$ for the pulled-back
hyperplane class. This is the projective convention of
\cite[\S2]{barreto-price-2026}. By
\cite[Lemma~2.2]{barreto-price-2026} (projective case, empty boundary),
$a_+(Y)$ is the same for all smooth projective resolutions, in particular
unchanged on passing to a higher smooth model, and it equals the infimum of
the rationals $t\ge0$ for which $\ell(K_R+tH_Y)$ has a nonzero section for
some integer $\ell\ge1$ with $\ell t\in\mathbb{Z}$; every rational
$t>a_+(Y)$ belongs to this set, and $a_+(Y)\le\dim Y+1$.

Our arguments follow the method of \cite[\S\S4--5]{barreto-price-2026},
with explicit tracking of effectiveness. The arithmetic input is the
following theorem.

\begin{theorem}[{Effective truncated Vojta inequality \cite[Theorem~A and Lemma~2.1]{openai-vojta-2026}; \cite[\texttt{EffectiveVojta.\allowbreak Solvers.\allowbreak coverage}, \texttt{solve\_correct}, \texttt{prescribed\_correct}]{openai-math-lean}}]\label{conc:EV}
Let $W/K$ be a smooth projective geometrically integral variety of positive
dimension and $N$ a big line bundle on $W$, with heights of $K_W$ and $N$
specified as differences of projective heights of generating systems, and
let $\eta>0$ be rational. Then there exist a proper closed subset of $W$,
the \emph{cut}, and an integer $C$ such that every point of $W(K)$ off the
cut satisfies
\[
h_{K_W}-\eta h_N\le \log|\operatorname{Disc}K|+dC.
\]
The cut and $C$ are computable by a terminating procedure on valid inputs,
and in positive dimension any integer $C$ (for example $C=0$) may be
prescribed by enlarging the cut.
\end{theorem}

The inequality is \cite[Theorem~A, (1.1)]{openai-vojta-2026} with degree
bound $r=1$, empty boundary, and empty finite model support on a projective
closure model ($S=S_0=S_\infty$), multiplied by $d$, which turns the
absolute heights of \cite[\S1.1]{openai-vojta-2026} into our relative
heights. In this case there is
no finite contact term, the point field is $K$, and $d$ times the
logarithmic root discriminant of $K$ is $\log|\operatorname{Disc}K|$. The
heights are presented as in that section, and the last
sentence of \cite[Theorem~A]{openai-vojta-2026} allows the constant to be
prescribed by enlarging the cut. The cut and the constant are found by the
proof search of \cite[Lemma~2.1 and \S2.2]{openai-vojta-2026}. We write
$C_V$ for a nonnegative upper bound on the right-hand side
$\log|\operatorname{Disc}K|+dC$.

In \cite{openai-math-lean},
\texttt{EffectiveVojta.\allowbreak Solvers.\allowbreak coverage} gives an
encoding of the data,
\texttt{EffectiveVojta.\allowbreak Solvers.\allowbreak solve\_correct}
computes the cut and the constant from it,
\texttt{EffectiveVojta.\allowbreak Solvers.\allowbreak prescribed\_correct}
computes the cut for a prescribed constant, and
\texttt{EffectiveVojta.\allowbreak effective\_truncated\_height\_inequality}
combines them.

The main result of this section is the following recursive concentration
theorem.

\begin{theorem}\label{conc:A6}
For integers $s,D\ge1$ and rationals $u\ge0$ and
$0<\rho\le1$, one can compute $C=C(K,s,D,u,\rho)\ge2$ with the following
property. Let $V\subset\mathbb{P}^s_K$ be a reduced closed subset of degree
at most $D$, let $P\ge C$ be real, and let $A\subset V(K)$ be a finite set
of points of height at most $P$ with $|A|\ge P^{u+\rho}$. Then some
positive-dimensional geometrically integral subvariety $Y\subset V$ over
$K$ satisfies
\begin{equation}\label{conc:eq-A9}
\deg Y\le C,\qquad |A\cap Y_{\rm sm}(K)|\ge |A|/C,\qquad a_+(Y)>u.
\end{equation}
The constant $C$ does not depend on the coefficients of $V$.
\end{theorem}

Letting the threshold move with the size of $A$ gives the following form of
Theorem~\ref{conc:A6}.

\begin{corollary}[cf.\ {\cite[Proposition~3.2]{barreto-price-2026}}]\label{conc:A7}
For integers $s,D\ge1$ and rational $0<\gamma\le1$, a
single computable constant $C=C(K,s,D,\gamma)\ge2$ gives
\eqref{conc:eq-A9} with $u$ replaced in the conclusion by
$\log|A|/\log P-\gamma$ and in the size hypothesis by $|A|\ge P^\gamma$.
\end{corollary}

In the moving version we can also return finite constructible parameter
lists for all candidates $Y$, with certified brackets for $a_+(Y)$ of width
at most $\gamma/5$. Subsections~\ref{conc:residue}--\ref{conc:proofA6}
prove Theorem~\ref{conc:A6}, Corollary~\ref{conc:A7} and this assertion
about brackets. Subsection~\ref{conc:single} then constructs the constant
$C$ a second time, at a single degree cap, and bounds it explicitly.

\subsection{Prime mass and transverse residue hyperplanes}\label{conc:residue}

In this subsection we find, among many points of bounded height on a
variety, a prime ideal and a residue hyperplane modulo it into which good
points reduce transversely and span an evaluation space, and we lift that
hyperplane to one of small height. We begin with a lower bound for the
mass of prime ideals with norms in a given range.

Put $U_{\mathbb{Q}}=12$. For $d\ge2$ put
\begin{multline*}
U_K=1+d+\frac{\sqrt{|\mathrm{Disc}(K)|}}{0.36}\,e^{28.2d+5}(d+1)^{5(d+1)/2}
|\mathrm{Disc}(K)|^{1/(d+1)}(\log|\mathrm{Disc}(K)|)^d\\
\cdot\left(\frac{(d+1)^2}{2(d-1)}+0.55d(d+1)+40.31d\right).
\end{multline*}

\begin{lemma}\label{conc:A1}
Let $0<\lambda<\mu$ with $P^\lambda\ge2$, put $\delta=\mu-\lambda$, and
suppose that $\delta\log P\ge4U_K$. Then the sum over nonzero prime ideals
$\mathfrak{p}$ of $\mathcal{O}_K$ counted with multiplicity satisfies
\[
\sum_{\mathfrak{p}:\,P^\lambda < N\mathfrak{p} \le P^\mu}
\frac{\log N\mathfrak{p}}{N\mathfrak{p}}
\ge \frac{\delta\log P}{2}.
\]
\end{lemma}

\begin{proof}
For $d\ge2$ it follows from \cite[Theorem~1, parts~(A1), (A2),
formula~$(\Upsilon)$, and the residue lower bound on p.~3]{garcia-lee-2022}
that
\[
\left|\sum_{\mathfrak{p}:\,N\mathfrak{p}\le x}\frac{\log N\mathfrak{p}}{N\mathfrak{p}}-\log x\right|\le U_K
\]
for $x\ge2$. Here the sum runs over nonzero prime ideals $\mathfrak{p}$ of
$\mathcal{O}_K$, each counted separately, and the residue of the Dedekind zeta function is at least
$0.36232/\sqrt{|\mathrm{Disc}(K)|}$.

For $K=\mathbb{Q}$, put $N=\lfloor x\rfloor$. Primes between $v$ and $2v$
divide $\binom{2v}{v}$, which gives $\sum_{p\le N}\log p\le 4N\log 2$ on
summing over dyadic intervals up to the next power of two. Expanding the
valuations of $N!$ shows that $N^{-1}\log N!$ differs from
$\sum_{p\le N}(\log p)/p$ by at most
$4\log 2+\sum_{j\ge2}\log(j)/(j(j-1))$. The series is at most
$2\sum_{j\ge2}j^{-3/2}\le4$, and comparison with an integral places
$N^{-1}\log N!$ between $\log N-1$ and $\log N$. This suffices for
$U_{\mathbb{Q}}=12$.

In both cases, subtracting the estimates at $x=P^\lambda$ from those at
$x=P^\mu$ gives the lower bound $\delta\log P/2$ of the lemma.
\end{proof}

The next lemma selects the prime ideal and the residue hyperplane. Let
$Y\subset\mathbb{P}^s$ be geometrically integral over $K$ of dimension
$r\ge1$ and degree at most $D$, and let $A$ be a set of $N$ distinct points
in an affine chart on $Y$ of relative height at most $P$. We say that a
prime ideal $\mathfrak{p}$ is \emph{in range} if
$P^\lambda<q=N\mathfrak{p}\le P^\mu$, as in Lemma~\ref{conc:A1}. At each
prime ideal in range some points of $A$ are designated \emph{good}. Good
points have integral affine coordinates, and each distinct reduction of a
good point carries one prescribed $r$-dimensional affine tangent space. A
good point reduces \emph{transversely} into an affine residue hyperplane if
its residue point lies in the hyperplane while its prescribed tangent space
does not.

We suppose that for each $x\in A$ the sum of $\log q$ over the prime ideals
in range at which $x$ is not good is at most $B\log P$. When $r=1$ we also
suppose that there are at most $Jq$ distinct good reductions at each prime
ideal in range. For an integer $e\ge1$ we set
\[
h_0=\binom{s+e}{s},\quad L_0=64h_0^2,\quad n=\lceil512L_0/\delta\rceil,
\quad b=\binom{n+2}{2},\quad \theta=\frac{1}{16\max(b,h_0)^2}.
\]

\begin{lemma}[cf.\ {\cite[Lemma~4.1]{barreto-price-2026}}]\label{conc:A2}
Assume $0<\delta\le1$, the hypotheses of Lemma~\ref{conc:A1}, and
\begin{equation}\label{conc:eq-A1}
\begin{split}
P^\lambda&\ge\max(2b,8h_0,8B/\delta),\qquad
\log P\ge\max\bigl(d\log 2,\,2d\log(b!)/(bn)\bigr),\\
N&\ge\max(2b,2L_0 P^\mu),\qquad N>2JDe P^\mu\quad(r=1\text{ only}).
\end{split}
\end{equation}
Suppose that the zero set of every polynomial of degree at most $\max(n,e)$
not identically zero on $Y$ contains at most $\theta N$ points of $A$. Then
there exist a prime ideal $\mathfrak{p}$ in range and an affine residue
hyperplane over $\mathcal{O}_K/\mathfrak{p}$ such that the good points
reducing transversely into it span the degree-$\le e$ evaluation space of
$Y$ in characteristic zero.
\end{lemma}

\begin{proof}
Write $w_{\mathfrak{p}}=(\log q)/q$ with $q=N\mathfrak{p}$. Since each
point is bad at prime ideals in range of total $\log q$ at most $B\log P$,
and $P^\lambda\ge8B/\delta$, the weighted sum of bad counts satisfies
\begin{equation}\label{conc:eq-A2bad}
\sum_{\mathfrak{p}}w_{\mathfrak{p}}\,\#\{x\in A:x\text{ bad at }\mathfrak{p}\}
\le\frac{BN\log P}{P^\lambda}\le\frac{\delta N\log P}{8}.
\end{equation}

\emph{Step 1.} We treat curves. Let $r=1$. By Lemma~\ref{conc:A1} and
\eqref{conc:eq-A2bad} there is a prime ideal in range with at least $N/2$
good points.

These good points fall into at most $Jq\le JP^\mu$ reduction classes, so
some class has more than $De$ points by \eqref{conc:eq-A1}. Choose a
residue hyperplane through that reduction which is nonzero on the common
tangent direction. B\'ezout bounds by $De$ the intersection of $Y$ with the
zero set of a degree-$e$ polynomial not vanishing identically on $Y$, which
proves the assertion.

\emph{Step 2.} For $r\ge2$ we show that a random sample of $b$ points has
few repeated good reductions. Choose two algebraically independent affine
coordinates; a transcendence basis can be selected from the coordinate
generators. Draw $b$ points without replacement and form the $b$-row
determinant on the monomials of degree at most $n$ in those two
coordinates.

The singularity probability of this determinant is at most $2b\theta$: at the
first dependence a nonzero polynomial annihilating the earlier rows cuts at
most $\theta N$ points, and at least $N/2$ candidates remain.

Let $c_{\mathfrak{p}}$ count the good sampled rows that repeat a previous
good reduction at $\mathfrak{p}$, and set
$S=\sum_{\mathfrak{p}} c_{\mathfrak{p}}\log q$. If the determinant is
nonsingular, then
\[
S\le bn\log P+d\log(b!).
\]
Indeed, subtract the first row of each repeated class from the later rows
at that prime ideal. Good rows had sup norm $1$ there, and the later ones
become at most $q^{-1}$. At the other places use the row sup bounds, with
factorial losses only at infinity, and apply the product formula and
$h(\text{row})\le n\log P$.

If the determinant is singular, we still have $S\le 3\binom{b}{2}\log P$.
Indeed, each colliding pair has a nonzero affine coordinate difference, of
height at most $2\log P+d\log 2$, divisible by all its collision prime
ideals. Since $d\log(b!)\le bn\log P/2$ by \eqref{conc:eq-A1}, we obtain
\[
\mathbb{E}S\le \left(\frac{3bn}{2}+6b\theta\binom{b}{2}\right)\log P\le 2bn\log P.
\]

\emph{Step 3.} We find a prime ideal with many good points in classes that
are not too large. Call a good class at $\mathfrak{p}$ \emph{heavy} if its
size exceeds $N/(L_0 q)$, and write $B_{\mathfrak{p}}$ for the total heavy
population at $\mathfrak{p}$. Given that the $i$-th draw lies in such a
class, the probability of an earlier hit in it is at least
$1-(1-1/(2L_0 q))^{i-1}\ge (i-1)/(4L_0 q)$. Here the remaining class has at
least $N/(2L_0 q)$ members by \eqref{conc:eq-A1}, and
$(i-1)/(2L_0 q)\le 1$. Comparing with the bound for $\mathbb{E}S$ gives
\[
\sum_{\mathfrak{p}} w_{\mathfrak{p}} B_{\mathfrak{p}}\le
\frac{8L_0 bn}{\binom{b}{2}}N\log P=\frac{32L_0}{n+3}N\log P\le\frac{\delta N\log P}{16}.
\]
Together with \eqref{conc:eq-A2bad} and Lemma~\ref{conc:A1}, this shows
that some prime ideal in range has a set $A'$ of at least $N/2$ good
points, none in a heavy class.

\emph{Step 4.} We put the evaluation vectors of $A'$ in isotropic position.
Fix a complex embedding and identify the span of the degree-$\le e$
monomial vectors $v_x$ with $\mathbb{C}^l$, where $l\le h_0$. Every complex
linear hyperplane contains at most $\theta N<|A'|/l$ of the vectors $v_x$
with $x\in A'$. Indeed, ranks are unchanged by field extension, so the
contained vectors satisfy a nontrivial $K$-linear condition on the span.
Under this condition the argument for \cite[(4.8)]{barreto-price-2026} in the proof of
\cite[Lemma~4.1]{barreto-price-2026} (minimizing
$\sum_{x\in A'}\log\|gv_x\|$ over $|\det g|=1$) gives a common
$g\in\operatorname{GL}_l(\mathbb{C})$ such that the unit vectors
$u_x=gv_x/\|gv_x\|$ satisfy
\[
\sum_{x\in A'}u_x u_x^*=\frac{|A'|}{l}\,I.
\]

\emph{Step 5.} We choose the hyperplane at random. For a uniform affine
form over the residue field, let $\Sigma$ be the sum of $u_x u_x^*$ over its
zeros in $A'$, and let $\Sigma'$ be obtained by discarding the
nontransverse terms. The mean of $\Sigma$ is $a_0 I$ with
$a_0=|A'|/(ql)$. Distinct reductions have independent values, and a class
of size $v$ contributes a matrix of Frobenius norm at most $v$ when
selected. Since no class of $A'$ is heavy,
\[
\mathbb{E}\|\Sigma-a_0 I\|_F^2\le q^{-1}\sum v^2\le \frac{N^2}{L_0 q^2}.
\]
Tangency, including incidence, imposes $r+1$ independent linear
conditions, whence
\[
\mathbb{E}\|\Sigma'-a_0 I\|_{\rm op}\le \frac{N}{q\sqrt{L_0}}+\frac{N}{q^{r+1}}<a_0.
\]
Hence some $\Sigma'$ is invertible. The corresponding form is nonconstant,
and the transverse points reducing into its zero set span the required
space.
\end{proof}

The hyperplane of Lemma~\ref{conc:A2} lifts to one of small height. Fix an
integral basis $\{\beta_i\}$ of $\mathcal{O}_K$ and put
$B_K=\max_\sigma\sum_i|\sigma\beta_i|$, the maximum over archimedean
embeddings $\sigma$.

\begin{lemma}\label{conc:A3}
Let $\mathfrak{p}$, of norm $q=N\mathfrak{p}$, and the residue hyperplane be
as provided by Lemma~\ref{conc:A2}, and let $A''$ be the spanning set of
good points reducing transversely into the hyperplane. Let $\Upsilon$ be a
polynomial in $m$ affine point blocks and $s+1$ hyperplane coefficients, of
degree at most $e$ in each point block and in each individual hyperplane
coefficient, not identically zero on $Y_{\rm aff}^m\times\mathbb{A}^{s+1}$.
Then one can choose entries from $A''$ and a lift $\Lambda$ of the residue
equation avoiding $\Upsilon=0$, with
\begin{equation}\label{conc:eq-A2}
h(\Lambda)\le \log q+K_e,\qquad K_e=d\log\bigl(B_K(B_K+e)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Among the combinations of the basis with integer coefficients in
$[0,\lfloor q^{1/d}\rfloor]$, two coincide modulo $\mathfrak{p}$. Their
difference $a\ne0$ lies in $\mathfrak{p}$ and satisfies
$|\sigma a|\le B_K q^{1/d}$ for every archimedean embedding $\sigma$. For
each desired residue take an integral lift $z$, expand $z/a$ in the basis
over $\mathbb{Q}$, and subtract from $z$ the product of $a$ with the basis
combination of the floors. The new lift $z'$ satisfies
$|\sigma z'|\le |\sigma a|B_K$, and the grid $z'+ja$, $0\le j\le e$, yields
\eqref{conc:eq-A2} by integrality.

A polynomial vanishing on the product of these grids vanishes identically
in the coefficient variables, by successive interpolation. The evaluation
span allows replacing one point block at a time by arbitrary points of
$Y_{\rm aff}$. Thus the product of the grid with $(A'')^m$ is not contained
in the zero locus of $\Upsilon$.
\end{proof}

\subsection{Certifying the geometric alternatives}\label{conc:certify}

We now cover the positive-dimensional integral subvarieties of
$\mathbb{P}^s$ of bounded degree by finitely many constructible families,
on each of which the threshold is certified either to exceed $u$ or to be
at most $c$. Let $D\ge1$ be an integer and $0\le u<c$ rationals. A
geometric constructible parameter piece is \emph{high} if every member $Y$
has $a_+(Y)>u$. It is \emph{low} if every member has $a_+(Y)\le c$ and the
generic resolved fibre $R$ has a nonzero section of $\ell(K_R+cH_Y)$ for
some integer $\ell\ge1$ with $\ell c\in\mathbb{Z}$. A piece is
\emph{rational} if it is open in a geometrically integral projective base
$T/K$ defined over $K$ and, when low, has its generic resolution and section
over $K(T)$. We also set
\[
R_D=\binom{s+D}{s},\qquad C_1=DR_D,\qquad C_2=d\log(R_D!).
\]

\begin{lemma}\label{conc:A4}
One can construct finitely many geometric constructible parameter pieces,
each high or low, covering all positive-dimensional integral
$Y\subset\mathbb{P}^s_{\overline{K}}$ of degree at most $D$. Moreover:
\begin{enumerate}
\item[(a)] Finitely many rational pieces cover the $K$-rational
parameters; we call this the rational version of the lemma.
\item[(b)] The parameter $t$ lies in a Pl\"ucker space, and if a finite set
of points of height at most $P$ on $Y$ spans its degree-$D$ evaluation
space, then
\begin{equation}\label{conc:eq-A3}
h(t)\le C_1\log P+C_2.
\end{equation}
\item[(c)] Each piece has a nonempty affine open $\Omega_t$ in the smooth
locus of every fibre, given by a fixed chart and one nonvanishing
polynomial in the base and affine point coordinates; in the rational
version it is smooth of relative dimension $r$ over a smooth open of $T$.
\end{enumerate}
\end{lemma}

In constructing a piece one may impose any further computable nonempty open
condition at the generic point, and treat its complement recursively; the
proof of Lemma~\ref{conc:A4} covers this.

\begin{proof}
\emph{Step 1.} We parametrize the varieties by spans of equations. A
projective integral variety of dimension $r<s$ and degree $D'\le D$ is
set-theoretically cut out by forms of degree $D$. To separate an outside
point, choose a codimension-$(r+1)$ linear space through it missing the
variety; project away from that point and take a general complementary
avoidance space. Project from a hyperplane of this space missing the point
to $\mathbb{P}^{r+1}$. The restriction is finite since it pulls back the
hyperplane to an ample bundle.

The image is a hypersurface of degree at most $D'$, by intersecting with
general hyperplanes, and it misses the projected point. Pull back its
equation and multiply up to degree $D$ by a form nonzero at the point. For
$r=s-1$ take the identity projection, and the whole ambient space needs no
equations. Thus we can take $t$ to be the linear span in the degree-$D$
Veronese space and $Y_t$ the reduced inverse image. Maximal minors on a
basis of evaluation rows give \eqref{conc:eq-A3}, by the product-formula
height bound used in Lemma~\ref{conc:A2}. A $K$-rational spanning set
therefore gives a $K$-rational parameter even if $Y$ was originally
geometric.

\emph{Step 2.} We record the effective tests used in the construction. One
can work on ordinary affine charts with polynomial arithmetic, Gr\"obner
elimination, and quantifier elimination over algebraically closed fields.
For the last operation, a conjunction in one eliminated variable reduces to
common univariate zeros avoiding the product of the inequations. Branch on
leading coefficients in the Euclidean algorithm, and then test whether the
gcd has a root outside that product, that is, whether the gcd fails to
divide the product raised to the degree of the gcd. If all equations are
zero, only nonvanishing of the product as a polynomial is needed.
Disjunction and negation give general elimination.

Closure of a basic locally closed set uses saturation by the inequation,
equivalently elimination of a variable inverting it. The dimension of a
projective set is one less than the least number of hyperplanes with empty
common intersection on it, by successive general hyperplane sections and
the dimension inequality. For equations of degrees $d_i$, the sum of
component degrees is at most $\prod_i\max(1,d_i)$. To see this, intersect
successively, retaining contained components and applying hypersurface
B\'ezout to the others. That inequality follows from the
Hilbert-polynomial difference for multiplication by a nonzero homogeneous
form on an integral component, counting components with multiplicity at
least one.

Thus reducibility can be tested by the existence of two proper closed
subsets covering, each cut out by forms of that product degree: separate
outside points component by component and multiply, using at most the
dimension of the form space many equations. The same tests detect equality
of the prescribed span with the actual span. We may include fibres of
higher degree in the parameter space, since \eqref{conc:eq-A3} and the
later uses of $D$ concern only the original members of degree at most $D$.

\emph{Step 3.} We decompose the parameter space into pieces with smooth
charts. The tests of Step~2 permit decomposition into irreducible closed
supports and opens: over $\overline{K}$, enumerate finite unions of
irreducible subsets using the preceding bounds and tests, and remove
redundancies. Over $K$, group conjugate components into orbits. A
$K$-irreducible but geometrically reducible support has all its rational
points in the union of pairwise intersections of its geometric components,
a proper closed $K$-set, and for the rational version we recurse there.

On each remaining support take a dense open of the prescribed constructible
locus, in the smooth locus of the support, with affine coordinates from a
Pl\"ucker chart. The generic reduced incidence fibre is geometrically
integral by the same tests. Take the closure of this generic fibre in
$T\times\mathbb{P}^s$. After shrinking, its fibres agree set-theoretically
with the required ones, by elimination.

Choose an affine point chart and a nonzero Jacobian minor giving a smooth
open of relative dimension $r$ there. Specifically, at the generic point
choose $s-r$ equations generating the ideal locally with independent point
gradients, localize further so that they generate throughout the open, and
clear denominators. Include the minor, the localizers and the base
restrictions in a product $J(t,x)\ne0$. These operations work in
characteristic zero since the reduced generic fibre is generically smooth.
Shrink so that this open is nonempty in each fibre.

\emph{Step 4.} We run two searches in parallel on a smooth projective
resolution $R$ of the generic fibre. The strong resolution used here and
below is \cite[Theorem~27]{kollar-2007}: any quasi-projective variety over
a field of characteristic zero admits a projective birational morphism from
a smooth variety that is an isomorphism above the smooth locus. All
varieties we resolve are projective over fields of characteristic zero.

Whenever an isomorphism above a specified smooth open is required,
enumerate also the inverse on that entire open, and verify both
compositions there and on its full preimage by finite affine covers and
ideal identities, including after spreading outside a finite set of
primes. One may enumerate projective equations, a morphism and an inverse
on dense opens; checking smoothness, geometric integrality and the inverse
identities suffices for a resolution. The generic function fields and their
finite extensions have effective arithmetic. Alternatively, enumerate
finite algebraic data by equations and split geometric components.

A line bundle, section or isomorphism can be found by enumerating finite
principal affine covers, transition functions and local regular
expressions; verify the cover, the inverses and the overlap identities by
elimination or ideal membership. For $K_R$ use top exterior products of
differentials on Jacobian charts.

The first search is for the low section. If $a_+\le u$, then $c>a_+$, and
such a section exists by \cite[Lemma~2.2]{barreto-price-2026}, as recalled
after Definition~\ref{conc:def-a}. Existence after field extension gives
existence over the generic field by linearity, because sections are the
kernel of the overlap difference on an affine cover, which is preserved by
flat field extension.

The second search runs over finite extensions for a smooth projective
birational modification $\pi:R'\to R$ and $r-1$ very ample divisors $A_i$
with
\begin{equation}\label{conc:eq-A4}
\pi^*(K_R+uH_Y)\cdot A_1\cdots A_{r-1}<0.
\end{equation}
For $r=1$ use the degree on $R$. If $a_+>u$, this search succeeds. To see
this, embed the finitely generated generic field in $\mathbb{C}$ and use
\cite[Definition~1.3(v) and Theorem~2.2]{bdpp-2013}, which identify the
pseudoeffective cone of a smooth complex projective manifold with the dual
of the cone generated by such pushed-forward intersections. The threshold
is unchanged by field extension, as also follows from the section infimum in
\cite[Lemma~2.2]{barreto-price-2026}, and negativity on the cone entails
negativity on a generator.

Conversely, \eqref{conc:eq-A4} certifies $a_+>u$ by closedness and
nonnegative intersection of effective divisors with general very ample
sections. If a further resolution is needed, pull back and perturb each
ample class by a sufficiently small positive multiple of a very ample one,
then clear denominators; negativity is strict.

We make the second test explicit over the generic field. Give the $A_i$ by
projective embeddings, and present an integral multiple of the tested line
bundle as a difference of two very ample bundles by a high common twist.
Such twists exist since on a projective embedding finitely many local
generators on standard charts extend after multiplication by powers of the
missing coordinate (clear denominators on the other charts), and a
generated bundle tensored with a very ample one is very ample by the graph
and Segre maps.

Compute the two mixed intersection numbers by intersecting with hyperplanes
for each of the $r$ factors, requiring finite transverse intersection.
General hyperplanes have this property. At each smooth point of a
successive section, vanishing with zero derivative imposes one more
condition than the dimension of that section, so the incidence of failures
does not dominate the hyperplane space. The cardinality and transversality
are finite polynomial tests.

Embeddings can be given with equations for the closed image and inverse
maps. Thus any complex certificate with fixed finite presentation yields one
over the algebraic closure of the generic field by elimination, and its
finitely many coefficients lie in a finite extension. Equivalently, impose
all these tests and then specialize a finitely generated coefficient
algebra at a geometric closed point of its spectrum.

\emph{Step 5.} We spread the tests over the base and conclude. All tests
just described persist after shrinking the base. Indeed, the locus where
the equations, charts, smooth projective birational maps, nonzero section,
or finite transverse intersections pass is constructible by the same tests
and contains the generic point. For a finite extension one may use a
primitive element, clear denominators and invert the discriminant, and
project the valid locus to the base.

For \eqref{conc:eq-A4} it suffices to find the data over the geometric
fibres. Enumerate the sizes and degrees of all presentations in the test, and
eliminate their unknown coefficients existentially over each geometric
fibre, accepting a format when its projected constructible set contains a
dense open. For the low test over $K(T)$, instead enumerate actual rational
functions with coefficients in $K$ and require validity on a dense open, so
that the section \eqref{conc:eq-A7} below is constructed over the base
field $K$.

In checking presentations of smooth sources one can require explicit local
defining equations with full conormal rank on a cover, and check equality
of their reduced zero sets with the given variety. The local equations are
then reduced by the Jacobian criterion.

Hence a successful test gives the asserted alternative on an open,
including the bound $a_+\le c$ from the specialized nonzero section. Pass to
the smaller-dimensional complement for all discarded restrictions. The
procedure terminates since the branching is finite and dimensions decrease.
\end{proof}

\subsection{Incidence exclusion on a low stratum}\label{conc:lowstratum}

On a low piece, the nonzero twisted pluricanonical section and
Theorem~\ref{conc:EV} together bound $\log P$ whenever $m$ points of height at most $P$ reduce
transversely into a residue hyperplane modulo a prime ideal of norm between
$P^\lambda$ and $P^\mu$. We fix the data for this bound.

Fix a rational low piece of Lemma~\ref{conc:A4}, of base dimension $v$, and
write $A_0$ for the Pl\"ucker hyperplane class. Let $c<\lambda<\mu$ and
$0<\eta<\lambda-c$ be rationals, and take an integer $m\ge2$ with
\begin{equation}\label{conc:eq-A5}
\xi=m(\lambda-c-\eta)-\lambda-(v+1+\eta)C_1-(s+1+\eta)\mu>0.
\end{equation}

Given a real number $P$, a parameter $t$, points
$x_1,\ldots,x_m\in\Omega_t(K)$ and a hyperplane $\Lambda$, we say that a
prime ideal $\mathfrak{p}$ of $\mathcal{O}_K$ with $q=N\mathfrak{p}$ is an
\emph{incidence prime ideal} for $(t,\mathbf{x},\Lambda)$ at height $P$ if
the following hold: $P^\lambda<q\le P^\mu$; the points $x_i$ and the
parameter $t$ reduce modulo $\mathfrak{p}$ into the designated chart
$J\ne0$; and $\Lambda$ satisfies \eqref{conc:eq-A2} and reduces modulo
$\mathfrak{p}$ to a hyperplane containing each reduction of $x_i$ but not
its tangent space.

\begin{lemma}\label{conc:A5}
After computable further shrinking of the piece, one
obtains a polynomial $\Upsilon(t,\mathbf{x},\Lambda)$ as in
Lemma~\ref{conc:A3}, nonzero on every fibre product there, a finite list of
bad prime ideals, and a computable constant $C_3\ge0$, with the following
property. Let $P$ be real, and suppose that \eqref{conc:eq-A3} holds, that
$x_i\in\Omega_t(K)$ have $H(x_i)\le P$ for $1\le i\le m$, and that
$\Upsilon(t,\mathbf{x},\Lambda)\ne0$. If there is an incidence prime ideal for
$(t,\mathbf{x},\Lambda)$ at height $P$ outside this list, then
\begin{equation}\label{conc:eq-A6}
\xi\log P\le C_3+(v+1+\eta)C_2+(s+1+\eta)K_e.
\end{equation}
\end{lemma}

Here the integer $e$ in \eqref{conc:eq-A2} and in $K_e$ is chosen after
$\Upsilon$ has been obtained, so as to bound its degrees indicated in
Lemma~\ref{conc:A3}.

\begin{proof}
\emph{Step 1.} We construct a twisted pluricanonical section on the fibre
power. Resolve the closure of the generic $m$-fold fibre power in
$T\times(\mathbb{P}^s)^m$, preserving the smooth open $\Omega^{[m]}$ over
the smooth base, to obtain $f:R_m\to T$, with point hyperplanes $H_i$. It
is geometrically integral by geometric integrality of the base and of the
generic fibre.

We claim that there is a nonzero section of
\begin{equation}\label{conc:eq-A7}
\ell\left(K_{R_m}+c\sum_{i=1}^m H_i+(v+1)f^*A_0\right).
\end{equation}
On the generic fibre, take the exterior product of the low section on the
product of generic resolutions. It transfers to the smooth generic fibre of
$R_m$ by birational invariance of twisted pluricanonical sections: resolve
the graph, use the Jacobian determinant to pull back, and extend downstairs
across codimension two on a smooth variety, as in
\cite[Lemma~2.1(ii)]{barreto-price-2026} with empty boundaries. The base
canonical factor is a one-dimensional vector space there.

Over $\mathbb{C}$ take a general divisor $D'$ of $\ell c\sum H_i$, a
basepoint-free system, and set $\Delta=D'/\ell$. The pair is log canonical,
since a general member is smooth by characteristic-zero Bertini, with
coefficient at most $1$.

We apply \cite[Variant~1.6]{popa-schnell-2014}: for a
normal projective source with a log canonical pair and a projective target
of dimension $v$, with $B\sim_{\mathbb{R}}\ell(K_{R_m}+\Delta+f^*H)$, $H$
ample, and $L'$ ample and globally generated, the sheaf
$f_*B\otimes(L')^j$ is globally generated for
$j\ge\ell(v+1-\sup\{s':H-s'L'\text{ ample}\})$.

Here $H=L'=A_0$ and $B=\ell(K_{R_m}+c\sum H_i+f^*A_0)$, and $j=\ell v$
works; for a point base use the generic section directly. The sheaf is
generically nonzero by the preceding argument, which proves
\eqref{conc:eq-A7} by the projection formula and field descent. The section
is found by enumerating the finite presentations of Lemma~\ref{conc:A4}.

\emph{Step 2.} We blow up the incidence centre and define $\Upsilon$. On
$R_m\times\check{\mathbb{P}}^s$ use the open over $\Omega^{[m]}$ where the
hyperplane contains none of the embedded affine tangent spaces.
Simultaneous incidence there is a smooth centre of codimension $m$, since
the $m$ equations have independent differentials on the respective fibre
factors. Blow up its closure and resolve, preserving the smooth blow-up on
this open, to obtain $W$. Denote the dual hyperplane by $H_*$ and suppress
pullbacks.

The Jacobian determinant of the birational map to the smooth product
vanishes to order $m-1$ on the exceptional divisor over the open: in smooth
centre coordinates the substitution $z_i=z_1 w_i$ for $2\le i\le m$
contributes $z_1^{m-1}$. Thus the section \eqref{conc:eq-A7} times the
$\ell$-th power of the Jacobian gives a nonzero section $\sigma$ of
\begin{equation}\label{conc:eq-A8}
\ell\left(K_W+c\sum_{i=1}^m H_i+(v+1)A_0+(s+1)H_*\right),
\end{equation}
vanishing there to order at least $\ell(m-1)$. The coefficient $s+1$ uses
$K_{\mathbb{P}^s}=-(s+1)H_*$.

The sum $L=\sum H_i+A_0+H_*$ is globally generated and big, because the map
into the product is birational onto its image and the Segre hyperplane is
ample there. Apply Theorem~\ref{conc:EV} on the smooth projective geometrically
integral variety $W$, with $h_L$ equal to the sum of the block heights and
$K_W=M-N'$ presented by generating systems of two bundles, via a common
high twist. Remove the incidence centre, the image of the Vojta cut, and
the image of the zeros of $\sigma$ on the open of isomorphism. These are
proper closed subsets there, because $W$ is proper and birational over
$R_m\times\check{\mathbb{P}}^s$.

In affine coordinates, take a principal open inside the remaining nonempty
open, using a dual chart and homogenizing its polynomial in the dual
coordinates while multiplying by the chart coordinate. This gives $\Upsilon$,
and shrinking by elimination makes it nonvanishing somewhere in each fibre;
nonzero on a fibre product means not identically zero there. The chosen
lift will have $\Upsilon\ne0$ in characteristic zero. The principal open ensures a
unique lift $w\in W(K)$ outside all exclusions.

\emph{Step 3.} We bound the local ratios of $\sigma$. Present
\eqref{conc:eq-A8} as $U-V$, using all products of generators for the
positive terms including $\ell M$, and $V=\ell N'$ with its product
generators. The associated height is exactly the indicated linear
combination. On each standard affine chart of a fixed projective embedding
of $W$, write each $\sigma v_j$ as $\sum_i f_{ji}u_i$ for the two generating
systems $v_j,u_i$. This is possible by surjectivity on sections of a
generated line bundle on an affine scheme, or by patching the expressions
on principal opens with a partition $1=\sum a_i g_i^N$ for a principal
cover $D(g_i)$. The $f_{ji}$ are polynomials in chart coordinates modulo
the ideal.

At each place choose the chart with maximal coordinate. Then the local
ratio $\|\sigma v\|/\|u\|$ is bounded by a computable $C_w'\ge1$: take the
maximum over charts of the largest coefficient modulus at finite places and
the maximum row sum of absolute coefficient values at embeddings (squaring
the full sum at complex places), enlarged to $1$. Only finitely many of the
$C_w'$ exceed $1$.

\emph{Step 4.} At a good incidence prime ideal the ratio improves to
$q^{-\ell(m-1)}$. For the finite exclusions, spread the finite affine
covers, bundle trivializations, identities, generating systems and
morphisms by clearing denominators. Over the transverse open, the pullback
of the ideal generated by the $m$ incidence equations is principal locally
on the blow-up. On its $j$-th chart its generator is the $j$-th equation,
and $\sigma$ in a trivialization is that generator to the power $\ell(m-1)$
times a regular function. Include these identities and chart covers,
restricted to the inverse image of the transverse open, in the spreading.

All covers and identities on affine charts can be checked by clearing
localizers and ideal membership, including unit-ideal identities for
covers. Hence they hold outside a computable finite list of prime ideals,
and we include the denominators in the height bounds as well.

The reduction
of $w$ in its projective closure maps to the required reductions by the
extended morphisms, by uniqueness of projective reduction. The
transversality and chart tests are open polynomial conditions there, so
the reduction lies on a designated blow-up chart. The generator reduces to
zero by incidence, and in integral local frames the maxima of both
generating systems are units by generation. This proves the improvement.

\emph{Step 5.} We conclude. By the product formula for the nonzero section
value, summing the negative log ratios gives $h_U-h_V$. Dividing by $\ell$
and using Theorem~\ref{conc:EV} yields
\[
(m-1)\log q\le(c+\eta)\sum_{i=1}^m h(x_i)+(v+1+\eta)h(t)+(s+1+\eta)h(\Lambda)+C_3,
\qquad C_3=C_V+\ell^{-1}\sum_w\log C_w',
\]
where $w$ in the sum indexes the places of $K$. Substituting
\eqref{conc:eq-A2}, \eqref{conc:eq-A3}, $h(x_i)\le\log P$, and
$P^\lambda<q\le P^\mu$ gives \eqref{conc:eq-A6}.
\end{proof}

\subsection{Proof of Theorem~\ref{conc:A6} and Corollary~\ref{conc:A7}}\label{conc:proofA6}

The proof of Theorem~\ref{conc:A6} first builds finitely many pieces and
constants, independently of $P$ and of $V$. It then descends from a
component of $V$ through hypersurface sections until the points span an
evaluation space. On a high piece this gives \eqref{conc:eq-A9}, and on a
low piece Lemmas~\ref{conc:A2}, \ref{conc:A3} and~\ref{conc:A5} give a
contradiction.

\begin{proof}[Proof of Theorem~\ref{conc:A6}]
\emph{Step 1.} We construct the pieces. Set $\delta=\rho/8$,
$c=u+\delta$, $\lambda=u+3\delta$, $\mu=u+4\delta$, and $\eta=\delta$. At
each degree bound $D_i$ below use Lemma~\ref{conc:A4} in its rational
version. Apply Lemma~\ref{conc:A5} on the low pieces, using
\eqref{conc:eq-A3} with $D_i$ and the least $m\ge2$ satisfying
\eqref{conc:eq-A5}, and redo the procedure on the smaller-dimensional
complements left by the extra restrictions. Thus there are finitely many
pieces, independent of $A$. On each low piece compute
$e\ge1$ bounding the degrees in Lemma~\ref{conc:A3} for its $\Upsilon$, and
compute the constants of Lemma~\ref{conc:A2}.

\emph{Step 2.} We set up the remaining inputs of Lemma~\ref{conc:A2}. Clear
the fixed denominators of the affine models, and include all excluded prime
ideals of Lemma~\ref{conc:A5} in a finite list $\mathcal{B}$. On each
$\Omega_t$ require integrality of the affine coordinates of $t,x$ and that
$J(t,x)$ be a unit, and at listed prime ideals declare all points bad. The
Jacobian chart construction of Lemma~\ref{conc:A4}, with its generator
identities and invertible minor, spreads after excluding finitely many
denominators, so that reductions have the designated tangent spaces.

For curves, if the fibre chart equations in $x$ have individual degrees at
most $d_i'$, use $J_{\rm count}=\prod_i\max(1,d_i')$ for the $J$ of
Lemma~\ref{conc:A2}. Indeed, components meeting the chart are curves by the
smooth chart equations, with sum of degrees at most this product by
successive intersections. On each geometric affine curve a nonconstant
coordinate separates its rational reductions into at most $q$ slices, each
of cardinality at most the degree.

Write $a_t,a_x$ for the degrees of $J$ in the two blocks, and $M_J$ for the
log coefficient bound obtained by summing over places the log of the
maximum of $1$ and the coefficient sup norm (the sum of moduli at infinity,
with the usual local exponent). For each point, the sum of $\log
N\mathfrak{p}$ over the excluded prime ideals is at most
\[
\sum_{\mathfrak{p}\in\mathcal{B}}\log N\mathfrak{p}
+(1+a_t)(C_1\log P+C_2)+(1+a_x)\log P+M_J.
\]
Indeed, for each block the denominator contributions are at most its
height, and the numerator prime ideals of the nonzero value of
$J$ contribute at most its height by the product formula.

Take $B$ equal to the
coefficient of $\log P$ plus the constant term divided by $\log 2$. Require
also $P^\lambda>\max_{\mathfrak{p}\in\mathcal{B}}N\mathfrak{p}$ (an empty
maximum being $1$), so that every prime ideal in range is unlisted.

\emph{Step 3.} We fix the degree bounds and the constant $C$. Start with
$D_0=D$ and $\alpha_0=1/D$. For $i=0,\ldots,s-1$, let $F_i$ be an integer
at least $D_i$, at least $1+\deg_x J$ for every piece (the extra degree
includes the chart hyperplane), and at least $\max(n,e)$ for each low
piece. Put $\tau_i=\min(1/4,\min_{\rm low}\theta/2)$, omitting empty
minima, and set
\[
D_{i+1}=D_i F_i,\qquad \alpha_{i+1}=\alpha_i\tau_i/D_{i+1}.
\]
These are finite computations, independent of $P$ and of $V$. Choose $C$ at least $2$, at
least all $D_i$ and at least all $2/\alpha_i$, and large enough that the
following tests hold for all $P\ge C$:
\begin{enumerate}
\item[(1)] $\alpha_s P^\rho>1$;
\item[(2)] on each low piece, the hypotheses of Lemma~\ref{conc:A1} and the
unlisted-prime condition hold, \eqref{conc:eq-A1} holds with $D=D_i$ and
with the lower bound $\alpha_i P^{u+\rho}/2$ substituted for $N$, and
\eqref{conc:eq-A6} is strictly violated.
\end{enumerate}
Each test reduces to a constant lower bound for $\log P$, or for $P$ to a
fixed positive power, since $u+\rho-\mu=\rho/2>0$ and $\xi>0$. All
comparisons are between rationals, using strict rational overestimates
where necessary.

\emph{Step 4.} We descend through hypersurface sections. Choose a geometric
component $Y$ of $V$ supporting at least $\alpha_0|A|$ points. At stage $i$
we have an integral geometric $Y$ with $\deg Y\le D_i$ supporting
$N_i\ge\alpha_i|A|$ points; by test~(1), $Y$ is not a point. If some
geometric hypersurface of degree at most $F_i$ not containing $Y$ cuts more
than $\tau_i N_i$ of these points, pass to a geometric component of the
intersection supporting at least $\alpha_{i+1}|A|$ points, using the degree
bound. This strictly decreases the dimension, so there are at most $s$ such
steps, and the last of them cannot give dimension zero.

\emph{Step 5.} We conclude. If no drop is possible, the points span the
degree-$D_i$ space of $Y$, so \eqref{conc:eq-A3} gives the rational
parameter and its height bound. Apply the piece for that parameter. The
complement of its smooth chart lies in a proper hypersurface of degree at
most $F_i$, obtained by homogenizing $J$ and multiplying by the chart
coordinate. Hence at least $N_i/2$ points remain.

A high piece gives \eqref{conc:eq-A9}. On a low piece the remaining $N$
points satisfy the occupancy hypothesis of Lemma~\ref{conc:A2}, since
$\tau_i N_i\le\theta N$. Lemmas~\ref{conc:A2} and~\ref{conc:A3} then give
precisely the transverse tuple and the lift avoiding $\Upsilon=0$ required in
Lemma~\ref{conc:A5}, which contradicts test~(2).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{conc:A7}]
Apply Theorem~\ref{conc:A6} with $\rho=\gamma/2$ and $u$ ranging over a
rational mesh of width $\gamma/2$ from $0$ to $s+1$, including the
endpoint, and take the largest resulting constant. Every
positive-dimensional integral $Y\subset\mathbb{P}^s$ satisfies
$a_+(Y)\le\dim Y+1\le s+1$ by \cite[Lemma~2.2]{barreto-price-2026}. Thus
the endpoint case rules out
$\log|A|/\log P\ge s+1+\gamma/2$. Take the first mesh point at or above
$\log|A|/\log P-\gamma$; it satisfies the size premise, and the strict
threshold follows.
\end{proof}

To produce the certified brackets of width at most $\gamma/5$ at a given
degree cap, apply the geometric test of Lemma~\ref{conc:A4} at that degree
cap for consecutive endpoints of a rational subdivision of $[0,s+1]$ of
mesh at most $\gamma/10$, and intersect the finitely many stratifications.
Use the greatest certified lower endpoint (including $0$) and the least
certified upper endpoint (including $s+1$). If the former is a mesh point,
the test starting at the next mesh point must be low unless it is already
at the last interval. This proves the asserted width. For $u>s+1$,
Theorem~\ref{conc:A6} is vacuous after applying its endpoint case.
\subsection{Explicit constants at a single degree cap}\label{conc:single}
We now construct an admissible constant $C$ in Theorem~\ref{conc:A6} a
second time, so that it can be bounded explicitly. Every arithmetic call is
made at one fixed degree cap, and the degree of a returned cut is never
used as the cap of another call. All point sets below are finite sets of
distinct $K$-points of height $H\le P$. We treat separately the
\emph{one-hit conclusion}, that some high $Y$ contains one of the points
(Lemma~\ref{conc:B2}), and the \emph{fixed-fraction conclusion}, that it
contains a fixed fraction of them (Theorem~\ref{conc:B4}), since their
constants differ.

Fix integers $s,D\ge1$ and rationals $0\le u\le s+1$, $0<\rho\le1$. Write
$R_z=\binom{s+z}{s}$ and $U=U_K$ from Lemma~\ref{conc:A1}. Set
\begin{equation}\label{conc:eq-B1}
\kappa=\frac{\rho}{8s^2},\qquad
t=\left\lceil 2\bigl(s(9+s)/\kappa\bigr)^s\right\rceil,\qquad
h_*=\lceil 8t/\kappa\rceil.
\end{equation}
The geometric and incidence calls below all use the cap $t$.

The first ingredient is a degree descent that works with the points
directly and needs no model of a subvariety of large degree. Its proof
combines a chart with a determinant drop at a prime ideal. For an integer
$L\ge1$ put
\[
B_*(L)=1+s\left(2R_L L+L+\frac{2d\log(R_L!)+d\log(LR_L)}{\log 2}\right).
\]

\begin{lemma}\label{conc:B1}
Let $Y\subset\mathbb{P}^s_{\overline{K}}$ be integral of dimension $r\ge1$
and degree $\le L$, supporting $N>0$ of our points. If no proper
hypersurface cut on $Y$ of degree at most $(s+2)L$ contains more than $N/4$
of these points, then $Y$ descends to $K$ and at least $3N/4$ of the points
are smooth. If moreover $\deg Y>t$ and
\begin{equation}\label{conc:eq-B2}
\log P>\max\bigl\{\log 2,\ 4U/\kappa,\ \kappa^{-1}\log(8B_*(L)/\kappa),\ d\log R_{2t}\bigr\},
\end{equation}
then some proper hypersurface cut of degree at most $2t$ contains at least
$N/(4P^{2s\kappa})$ points. In the first assertion one may replace $N/4$
throughout the hypothesis and bad-point bound by $N/2$.
\end{lemma}

\begin{proof}
\emph{Step 1: descent and smoothness.} The points span the degree-$L$
evaluation space, since otherwise a hypersurface contains them all. Thus
the parameter and $Y$ descend to $K$ by Lemma~\ref{conc:A4} (degree-$L$
forms cut out $Y$ set-theoretically). Choose a standard chart meeting $Y$
and affine coordinates $z_1,\ldots,z_r$ among the coordinates forming a
transcendence basis. For each remaining coordinate $y_j$ take the
irreducible relation $f_j(z,y_j)$ of its projection.

The image closure is an integral hypersurface, and $\deg f_j\le L$. Indeed,
its homogeneous coordinate ring injects degree by degree into that of $Y$,
so comparison of the leading coefficients of the Hilbert polynomials in the
same dimension gives the bound. Its equation is over $K$ since the image
is, and it can be normalized to have one coefficient equal to $1$.

In its exact total degree the affine relation space is one-dimensional.
The same is true on the points in the chart, because a spurious relation
after homogenization would capture at least half of all points. (In the
half version, if exactly half lie in the chart, multiply by the chart
coordinate to include the others, of degree at most $L+1$.) Thus maximal
minors on independent evaluation rows give the bound
\[
h(f_j)\le R_L L\log P+d\log(R_L!).
\]
Indeed, the row heights are at most $L\log P$, and only archimedean
determinants incur factorials.

The product of the derivatives $\partial_{y_j} f_j$ is generically nonzero
by separability. Its homogenization times the chart coordinate has degree
$\le 1+sL$. Off this hypersurface the independent equations have rank
$s-r$, so the points are smooth on $Y$. This proves the first assertion,
also when the product is empty.

\emph{Step 2: a good prime ideal and residue class.} For the second
assertion we use the resulting subset of at least $3N/4$ points. At a good
prime ideal we require integrality of affine coordinates and normalized
coefficients, and that all these derivatives are units at the point. Per
point the bad log norm sum is at most $B_*(L)\log P$. Indeed, denominators
contribute at most $\log P+\sum_j h(f_j)$, and prime-ideal divisors of each
nonzero derivative value contribute at most $h(f_j)+L\log P+d\log(LR_L)$ by
evaluation and the product formula.

In the range $P^\kappa<q=N\mathfrak{p}\le P^{2\kappa}$ the total weight
$\sum_{\mathfrak{p}}(\log q)/q$ is at least $\kappa\log P/2$ by
Lemma~\ref{conc:A1} and \eqref{conc:eq-B2}. Each point loses at most
$P^{-\kappa}B_*(L)\log P$ of weight, less than a quarter of the total.
Averaging gives a prime ideal with at least $N/4$ good points, and then an
affine residue class with at least $N/(4P^{2s\kappa})$ good points.

\emph{Step 3: many independent monomials.} We show that many monomials of
degree at most $2t$ are independent on $Y$. In the geometric homogeneous
coordinate domain $A$ of $Y$ take $r+1$ linear forms with no common
projective zero on $Y$, by successive general hyperplane sections. Over the
subalgebra $S$ they generate, $A$ is finite: the quotient by these forms
has zero graded parts in high degrees by the homogeneous Nullstellensatz,
and induction on degrees gives finite generation. Hence $S$ is polynomial
by dimension.

The rank of $A$ over $S$ is $\deg Y$. Indeed, a homogeneous fraction-field
basis chosen from generators gives a graded free submodule of that rank,
with torsion quotient annihilated by a nonzero homogeneous polynomial. The
quotient has Hilbert function $O(n^{r-1})$ by comparison with finitely many
shifts of the corresponding polynomial hypersurface, and comparison of
leading coefficients proves the rank formula.

Over $\operatorname{Frac}S$ the span of monomials in all coordinates of
degrees $\le j$ increases strictly in dimension until it fills this rank,
since equality at any step makes the span stable under all coordinates.
Since $\deg Y>t$, choose $t+1$ independent such monomials of degrees
$\le t$, and multiply each by all monomials in the linear forms of degree
complementary to $2t$. This yields at least $M$ independent degree-$2t$
forms, where
\[
M=(t+1)\binom{t+r}{r}.
\]
Consequently one can select $M$ independent
ordinary monomials of affine degree $\le 2t$ on $Y$. With
$J_*=\binom{h_*+r-1}{r}$ we have $M\ge 2J_*$, by
$J_*\le((9+s)t/\kappa)^r$, $\binom{t+r}{r}\ge(t/r)^r$, and
\eqref{conc:eq-B1}.

\emph{Step 4: the determinant drop.} At the selected prime ideal take any
point of the class as centre. Modulo $\mathfrak{p}^{h_*}$ the monomial
columns on the class are linear combinations, over the local integers, of
the $J_*$ evaluation columns of monomials of degree $<h_*$ in the $r$
differences of the $z$'s. Indeed, solve each equation for the difference of
$y_j$ formally at the centre: in each positive degree its new homogeneous
part is determined by division by the unit derivative, starting at constant
difference zero. Truncation at degree $h_*-1$ gives the actual difference
modulo $\mathfrak{p}^{h_*}$, since subtracting the two polynomial values
factors out the difference with unit cofactor.

Thus any $M$-row determinant has valuation at least $h_*(M-J_*)$ by
multilinearity, since terms with more than $J_*$ columns from the span
vanish. If such a determinant were nonzero, we would obtain the chain of
inequalities
\[
4tM\log P\le h_*(M-J_*)\log q\le 2tM\log P+d\log(M!)<4tM\log P
\]
by the product formula, integrality at this prime ideal, $M\le R_{2t}$, and
\eqref{conc:eq-B2}. The rank is therefore $<M$, also if the class has fewer
than $M$ points. Independence of the $M$ monomials on $Y$ gives the claimed
proper cut.
\end{proof}

Next we fix a single finite list of pieces and the constants entering the
lower bound $Z$ for $\log P$ below, all obtained by closed arithmetic
operations. Apply the rational-parameter construction of
Lemmas~\ref{conc:A4}--\ref{conc:A5} \emph{only at cap $t$}, including all
refinements on lower-dimensional parameter supports; the resulting pieces,
with their certificates, form the \emph{list}. Use
\[
\delta=\frac{\rho}{16},\quad c=u+\delta,\quad \eta=\delta,\quad
\lambda=u+3\delta,\quad \mu=u+4\delta,\quad C_1=tR_t,\quad C_2=d\log(R_t!).
\]
\needspace{4\baselineskip}
On a low piece of base dimension $v$ take
\[
W_0=\lambda+(v+1+\eta)C_1+(s+1+\eta)\mu,\qquad
m=\max\bigl(2,\,1+\lceil W_0/\delta\rceil\bigr),\qquad
\xi=m\delta-W_0\ge\delta.
\]
Since $v\le R_t^2$ on the Grassmann charts, $m$ is polynomially bounded in
$1/\rho$ for fixed $s$.

We retain the spreading of Lemma~\ref{conc:A5} and the section certificates
on the full designated opens, including inverse identities over the opens
and their full preimages. The lifted hyperplane is a $K$-point, so the
single local contribution is in relative units.

For each final low piece we use the following outputs, all as in
Lemma~\ref{conc:A5} and Theorem~\ref{conc:A6}. The integer $e\ge1$ bounds
the degree per point block and the individual hyperplane coefficient of the
polynomial $\Upsilon$ of Lemma~\ref{conc:A5}, taken after removal of the
cut, which is nonzero on every retained fibre product. The number $B\ge1$ bounds the per-point bad log norm sum
divided by $\log P$, for $P\ge2$ under the parameter height bound. Next,
$q_0\ge1$ is the maximum listed bad norm, or $1$. Finally, $J_c\ge1$ bounds
the number of good reductions divided by $q$ in dimension one (take $J_c=1$
otherwise).

With these outputs and $K_e$ as in \eqref{conc:eq-A2} put
\[
S=C_3+(v+1+\eta)C_2+(s+1+\eta)K_e,
\]
where $C_3$ includes the bound $C_V$ for the right-hand side in Theorem~\ref{conc:EV} and all section and
model height errors. Let $h_0=R_e$, $n$ and $\theta$ be the sampling
constants defined before Lemma~\ref{conc:A2} for these $e$ and $\delta$, and
write $L_0'=64h_0^2$ and $b'=\binom{n+2}{2}$ for its constants $L_0$
and $b$.

Over \emph{all} pieces let $F$ be the maximum of $2t$, of $1+\deg_x J$ for
the nonvanishing smooth-chart conditions, and of all low $n,e$. Let
$\tau=\min(1/4,\min_{\rm low}\theta/2)$. Empty maxima or minima of piece
contributions are omitted. These quantities are independent of any actual
$V$ and of $P$.

We now define the lower bound for $\log P$ in the one-hit conclusion. Let
$D'\ge1$ be an integer and $0<\beta\le1$ rational. Define for $0\le i<s$
\[
L_0=\max(D',F),\quad \alpha_0=\frac{\beta}{D'},\qquad
L_{i+1}=(s+2)L_i^2,\quad \alpha_{i+1}=\frac{\alpha_i\tau}{L_{i+1}},\quad a=\alpha_s.
\]
Let $Z(D',\beta)$ be the maximum of the right-hand side of
\eqref{conc:eq-B2} with $L=L_s$, of $2\rho^{-1}\log(2/a)$, and, over all
low pieces, of
\begin{equation}\label{conc:eq-B3}
\max\left\{\begin{gathered}
\frac{4U}{\delta},\ \frac{\log\max(2b',8h_0,8B/\delta,q_0)}{\lambda},\quad
d\log 2,\ \frac{2d\log(b'!)}{b'n},\\
\frac{\log(4b'/a)}{u+\rho/2},\quad
\frac{4}{\rho}\log\left(\frac{4\max(L_0',J_c t e)}{a}\right),\ \frac{S}{\xi}
\end{gathered}\right\}.
\end{equation}

\begin{lemma}\label{conc:B2}
Let $D'\ge1$ be an integer and
$0<\beta\le1$ rational. Let $V\subset\mathbb{P}^s$ be a reduced geometric
subvariety of degree at most $D'$, and let
$A'\subset V\cap\mathbb{P}^s(K)$ be a height-bounded set with
$|A'|\ge\beta P^{u+\rho}$. If $\log P>Z(D',\beta)$, then there is a
geometrically integral $K$-subvariety $Y\subset V$ of degree $\le t$ from a
high piece, with a point of $A'$ in its designated smooth chart and
$a_+(Y)>u$.
\end{lemma}

\begin{proof}
\emph{Step 1: descent to degree at most $t$.} Start on one geometric
component with at least $\alpha_0 P^{u+\rho}$ points. After $i$ drops we
maintain degree $\le L_i$ and at least $\alpha_i P^{u+\rho-2s\kappa i}$
points. This is at least $a P^{u+3\rho/4}>1$, which excludes dimension
zero. If a proper cut of degree $\le (s+2)L_i$ contains more than $\tau$
times the current number, pass to a component by B\'ezout. If no such cut
exists and the degree exceeds $t$, apply Lemma~\ref{conc:B1}. Since
$2t\le L_i$ and $\tau\le 1/4$, this gives exactly the same update, allowing
the loss $P^{2s\kappa}$. Every drop decreases dimension, so the total loss
is at most $P^{\rho/4}$.

\emph{Step 2: the parameter and the chart.} Otherwise the degree is $\le
t$, the degree-$t$ span is full, and Lemma~\ref{conc:A4} gives a rational
parameter of height $\le C_1\log P+C_2$. The chosen chart loses at most a
$\tau$ fraction, since its complement lies in a proper cut of degree
$\le F$. If the piece is high, the proof is complete.

\emph{Step 3: a low piece is impossible.} On a low piece the remaining
$N\ge a P^{u+\rho/2}/2$ points satisfy the degree-$\max(n,e)$ occupancy
bound $\theta N$, since $\tau\le\theta/2$. The first four terms of
\eqref{conc:eq-B3} give the prime-mass, exclusion, and size conditions of
Lemmas~\ref{conc:A1}--\ref{conc:A2}. The next two give $N\ge 2b'$,
$N\ge 2L_0' P^\mu$, and $N>2J_c t e P^\mu$, since $u+\rho/2-\mu=\rho/4$.

Hence Lemmas~\ref{conc:A2}--\ref{conc:A3} give a tuple in the chart and a
lifted residue hyperplane of height $\le\log q+K_e$ avoiding $\Upsilon=0$.
Lemma~\ref{conc:A5} now gives $\xi\log P\le S$, contradicting
\eqref{conc:eq-B3}.
\end{proof}

For Fano counting we use only the bound $Z(D,1)$. The factor
$P^{-\rho/4}$ lost in the descent of Lemma~\ref{conc:B2} is not a constant
fraction, so for the fixed-fraction conclusion we use an independent
geometric operation, which we now set up. Work over
$\overline{K}$. Split the high bases of the list into finitely many
irreducible locally closed pieces, open in their closures in affine
Grassmann charts, of constant fibre dimension $r\ge1$. Use the geometric
high certificates from Lemma~\ref{conc:A4}, valid at all geometric
parameters on each piece, including geometric generic points of subpieces
(the tests are algebraic and persist by elimination).

Write $p=R_t^2$, padding chart matrix coordinates with zeros if necessary,
and let $G\ge1$ be $1$ plus the sum of the degrees of these affine base
closures. It suffices to compute an upper bound for $G$ by the equations
and B\'ezout, and restricting to an open in a fixed chart adds no degree.
Only the fixed-fraction rate below uses a bound on $G$. The geometric
operation is the following sweep of the high fibres.

\begin{lemma}\label{conc:B3}
Let $Z\subset\mathbb{P}^s_{\overline{K}}$ be geometrically integral of
degree $\le B_1$ and positive dimension. If $a_+(Z)\le u$, then the union
of \emph{whole fibres} from the high list contained in $Z$ is contained
in a proper closed subset of $Z$ of degree at most
\begin{equation}\label{conc:eq-B4}
H(B_1)=G\left((s+1)(B_1+t+2)^{p+s}\right)^{p+1}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: degree conventions.} We first record three degree estimates.
For a closed affine set of degree $g$ in $n$ variables, imposing
arbitrarily many equations of degrees $\le b$ ($b\ge1$) leaves total degree
$\le g b^n$. Indeed, on each component not yet contained choose one
equation not vanishing identically and descend on its intersections by
hypersurface B\'ezout. The sum of child degrees is at most $b$ times the
parent degree, and the depth is at most $n$.

Second, for a linear morphism $\varphi:\mathbb{A}^n\to\mathbb{A}^{n'}$ and a
closed $V\subset\mathbb{A}^n$ we have
$\deg\overline{\varphi(V)}\le\deg V$ \cite[\S1.2.1]{krick-pardo-sombra-2001},
with the degree of a closed set taken as the sum of the degrees of its
components; in particular this holds for the closure of a coordinate
projection, also componentwise.

Third, affine closure followed by projective closure preserves degree, and
taking a cylinder by affine space preserves degree (adjoin polynomial
variables to the homogeneous ring).

\emph{Step 2: the incidence family.} Start with one high piece open in an
integral affine support $T$, keeping only points in the specified open
throughout the descent. The glued projective incidence family inside
$T\times\mathbb{P}^s$ is projective over $T$, and its fibres over the
specified open of $T$ are projective integral varieties of dimension $r$.
In each standard affine point chart $T\times\mathbb{A}^s$ this incidence is
cut out by equations of degree at most $t+1$, expressing membership of the
degree-$t$ Veronese vector in the row space of a matrix with identity pivot
block. Impose also membership of the point in $Z$ by degree-$B_1$ equations
as in Lemma~\ref{conc:A4}. Put $M_0=(s+1)(B_1+t+2)^{p+s}$.

\emph{Step 3: the generic fibre is not contained in $Z$.} In this case its
intersection with $Z$ has dimension $<r$. Choose $r$ constant hyperplanes
missing that generic intersection in common. Such choices exist over
$\overline{K}$, because the avoidance condition is a nonempty open over the
function field and constant tuples are Zariski dense over this field by
polynomial interpolation. Every contained projective fibre meets these
hyperplanes in common.

In the $s+1$ affine point charts impose these linear equations as well,
and project to $T$. The union of the closures is proper (there is no
generic intersection), of degree $\le M_0\deg T$ by Step~1. Pass to its
components meeting the open. The parameter dimension strictly decreases.

\emph{Step 4: the generic fibre is contained in $Z$.} Take the closure of
that fibre in $T\times\mathbb{P}^s$. It lies in $T\times Z$ and over every
point of the open contains the whole designated projective fibre. Indeed,
the specialization is contained in that integral fibre by the incidence
equations, and it has dimension at least $r$. Otherwise $r$ hyperplanes
could miss the specialization, and by projectivity of the glued incidence
family in $T\times\mathbb{P}^s$ over $T$ this avoidance would persist near
it, which is impossible on the generic fibre.

The closure is an irreducible component of the incidence over $T$, since
the generic fibre is integral. Its image closure in the point space
therefore has degree $\le M_0\deg T$ by the chart estimates. We claim that
this image is proper in $Z$.

\emph{Step 5: proof of the claim.} We allow $Z$ to be singular. Let
$F_0=\overline{K}(T)$ and $n_Z=\dim Z$, and suppose that the incidence
dominates $Z$. Resolve the generic fibre and its rational map to a
resolution $\widetilde{Z}$, to obtain a smooth projective $R/F_0$ with a
map $g:R\to\widetilde{Z}$ over $\overline{K}$ (equivalently, use the map to
its base change). This uses the characteristic-zero resolution input of
Lemma~\ref{conc:A4} applied to a projective graph.

Over $\overline{K}$ the map $g$ has differential of rank $n_Z$ at the
generic point, by the function-field injection and separability. On
relative tangent vectors it has rank $r$, because the generic image in $Z$
meets the isomorphism locus and the fibre embeds there on an open.
Moreover, there is a regular nonzero map
\[
g^*K_{\widetilde{Z}}\longrightarrow K_{R/F_0}\otimes_{F_0}
\bigwedge^{n_Z-r}\Omega_{F_0/\overline{K}}.
\]
Indeed, pull back absolute top forms and take the quotient by terms with
more than $n_Z-r$ base factors from $\Omega_{F_0/\overline{K}}$.

The exact sequence of differentials with base subspace
$\Omega_{F_0/\overline{K}}\otimes\mathcal{O}_R$ is locally split by
smoothness (in \'etale coordinates the remaining basis is the relative
coordinate differentials). The two ranks give nonvanishing. Apply an
$F_0$-linear functional preserving a nonzero map. The hyperplane bundles
agree under pullback.

Choose a rational $c'$ strictly between $u$ and the geometric generic high
threshold. Since $a_+(Z)\le u$, some integral multiple of
$K_{\widetilde{Z}}+c'H_Z$ has a nonzero section, by the section criterion
used in Lemma~\ref{conc:A4}. Pullback and the corresponding tensor power of
the map give a nonzero section on $R$ (by dominance), contradicting the
high certificate. This proves the claim.

\emph{Step 6: conclusion.} There are at most $p$ parameter drops before a
terminal projection, and at each operation the sum of degrees multiplies by
at most $M_0$. The union of finitely many proper closed subsets of the
integral variety $Z$ is proper. Summing gives \eqref{conc:eq-B4}.
\end{proof}

Lemmas~\ref{conc:B1}--\ref{conc:B3} give an explicit admissible constant
for the fixed-fraction conclusion of Theorem~\ref{conc:A6}. Define
\[
B_0=D,\quad \beta_0=\frac{1}{D},\qquad
B_{i+1}=B_i\max\bigl((s+2)B_i,H(B_i)\bigr),\quad
\beta_{i+1}=\frac{\beta_i}{2B_{i+1}}\quad (0\le i<s).
\]

\begin{theorem}\label{conc:B4}
An admissible constant $C$ in
Theorem~\ref{conc:A6} is any integer satisfying
\begin{equation}\label{conc:eq-B5}
\log C>\max\bigl\{Z(B_s,\beta_s/2),\,\log B_s,\,\log(2/\beta_s),\,\rho^{-1}\log(2/\beta_s)\bigr\}.
\end{equation}
For each lower bound for $\log C$ here and below one may take a rational
upper approximation within $1$, then exponentiate and take an integer
strictly above it within $2$ of the exponential (approximate the
exponential by a rational interval of width $<1/2$ and take the floor of
the upper endpoint plus $1$). For a nonnegative lower bound this adds at
most $3$ to $\log C$.
\end{theorem}

\begin{proof}
For $P\ge C$, take $A\subset V(K)$ with $\deg V\le D$ and
$|A|\ge P^{u+\rho}$. Start on a geometric component containing at least
$\beta_0|A|$ points. At step $i$ an integral $Z$ of degree $\le B_i$
contains at least $\beta_i|A|>1$ points. If a proper hypersurface cut of
degree at most $B_{i+1}/B_i$ contains more than half of these, pass to a
component by B\'ezout. The dimension drops, and dimension zero is
impossible, so the no-drop case occurs at some $i<s$. Then
Lemma~\ref{conc:B1} (first assertion, half version) gives descent to $K$
and at least $\beta_i|A|/2$ smooth points.

Suppose that $a_+(Z)\le u$. Then the subset of Lemma~\ref{conc:B3} lies in
a hypersurface of degree $\le H(B_i)$ not containing $Z$: separate a point
outside the subset by multiplying separating forms for its components as in
Lemma~\ref{conc:A4}, using the empty cut if necessary. At least
$\beta_s|A|/2$ points remain outside it. Apply Lemma~\ref{conc:B2} to these
points on $Z$ with $D'=B_s$ and $\beta=\beta_s/2$. The high fibre it
produces is contained in $Z$ and meets these points, contradicting
Lemma~\ref{conc:B3}. Hence $a_+(Z)>u$, and $Z$ itself has degree $\le C$
and at least $|A|/C$ smooth points.
\end{proof}

We now bound the constant $C$ in terms of the arithmetic outputs of the
list. From the single list of the one-hit construction we
define the number
\[
W=\max\Bigl\{2,\ \max_{\rm all}\log(2+\deg_x J),\
\max_{\rm low}\bigl\{S,\log(2+e),\log(2+B),\log(2+q_0),\log(2+J_c)\bigr\}\Bigr\}.
\]
For the fixed-fraction variant only, replace $W$ by $\max(W,\log(2+G))$.
For Fano varieties the pairs needed are $u=1/M+\rho$ and
$\rho=2^{-j-1}/M$ for $j\ge1$, and $W$ is taken without the $G$ term. For
general fixed-fraction concentration one uses the enlarged $W$ and the
desired range of pairs. The quantities entering $W$ are
heights, spreads, and equations for models on a prescribed Grassmann
family, with $t$ given by \eqref{conc:eq-B1} and $m$ by the one-hit
construction. They include the strata left over after every shrinking, and
the degree of the polynomial $\Upsilon$ on the base after removing the
cut, the section zeros, and the chart failures. The next theorem bounds
the constant $C$ by a polynomial in $\rho^{-1}$ and $W$.

\begin{theorem}\label{conc:B5}
For the one-hit conclusion at $(D,1)$, or the fixed-fraction conclusion
with the enlarged $W$, the integer $C$ obtained by the rounding of
Theorem~\ref{conc:B4} satisfies
\begin{equation}\label{conc:eq-B6}
\log C\le p_{K,s,D}(\rho^{-1},W)
\end{equation}
for an explicitly constructible polynomial $p_{K,s,D}$ with nonnegative
coefficients.
\end{theorem}

\begin{proof}
\emph{Step 1: the rules generating $p_{K,s,D}$.} We give arithmetic rules
that generate $p_{K,s,D}$ with no implicit constants. Use $x=\rho^{-1}$ and
$w=W$. Bound $t$ by $1+2(8s^3(9+s)x)^s$, and $p$ of \eqref{conc:eq-B4} by
$(s+t)^{2s}$ with this upper value of $t$. In the following rules $[z]$
denotes a polynomial majorant for $\log z$ when $z\ge1$. Use
\[
[z_1 z_2]=[z_1]+[z_2],\quad [z_1+z_2]=1+[z_1]+[z_2],\quad
[\max(z_1,z_2)]=[z_1]+[z_2],
\]
$[z^b]=b[z]$ for a nonnegative polynomial upper bound $b$ on the exponent,
and $[R_z]=s[s+z]$. For known polynomial quantities one may use the
polynomial itself for its log bound.

Use $w$ for all listed log inputs, including $[1+\deg_x J]$ and, when
needed, $[G]$. For the sampling constants use the formulas in the one-hit
construction with $n\le 1+8192 x L_0'$ and $b'\le (n+2)^2$. For $[F]$ and
$[\tau^{-1}]$ take the sum of the bounds over the \emph{kinds} of terms in
the defining maximum and minimum, using
$\tau^{-1}\le\max(4,32\max(b',h_0)^2)$ with the worst sampling constants.

\emph{Step 2: applying the rules.} Apply these log rules in
\eqref{conc:eq-B4}--\eqref{conc:eq-B5} to obtain $[B_i]$ and, if needed,
$[\beta_i^{-1}]$. Then apply them in Lemma~\ref{conc:B2} with the chosen
$D',\beta$, inverting fractions by the product formulas, for instance
\[
[a^{-1}]=[D']+[\beta^{-1}]+s[\tau^{-1}]+\sum_{i=1}^s[L_i],\qquad
[L_{i+1}]=[s+2]+2[L_i].
\]
For \eqref{conc:eq-B2} first majorize $B_*(L)$ by
$1+s(2R_L L+L+4d R_L^2+2d LR_L)$, using $\log(z!)\le z^2$ and
$1/\log 2<2$, and then take log bounds.

For \eqref{conc:eq-B3} use $2d\log(b'!)/(b'n)\le 2d[b']$, bound
$\lambda^{-1},\xi^{-1},\delta^{-1},(u+\rho/2)^{-1}$ by $16x$, $S$ by $w$,
and $\kappa^{-1}$ by $8s^2 x$. Replace the remaining logs by the stated
rules, the outside maxima of bounds by sums over the kinds of terms, and $U$ by any
computed integer upper bound, and add $3$ for rounding. These instructions
are finite polynomial operations, since the two dimension loops each have
fixed length $s$. This proves \eqref{conc:eq-B6}. In particular, $\log e$
enters only polynomially.

\end{proof}

\subsection{Computing the strict higher-threshold locus}\label{conc:geometry}
In this subsection we compute the strict higher-threshold locus $V_>$ of a
smooth Fano variety by a terminating algorithm (Theorem~\ref{conc:G5}).
The algorithm bounds the degrees of high subvarieties whose union is dense
in every high subvariety (Lemma~\ref{conc:G3}). Throughout the
subsection $H$ denotes a divisor, and $d$, in the degree recursion,
denotes a geometric dimension.

We work over $\mathbb{C}$ for the degree argument. In the algorithm $K$ is
a presented number field, $X/K$ is a smooth geometrically integral
projective Fano variety of dimension $n>0$, and $L=-K_X$, with embedding
hyperplane $H=ML$ for a positive integer $M$. On an integral
positive-dimensional $Y\subset X$ we compute thresholds on a smooth
projective resolution $R$ with the indicated pullbacks. Explicitly, with
$L_R$ the pulled-back polarization, put
\[
a(Y,L)=\inf\{z\in\mathbb{R}:K_R+zL_R\text{ is pseudoeffective}\}.
\]

The union defining the exceptional locus runs over positive-dimensional
integral subvarieties over $\overline{K}$. Write $b=1/M$. We call $Y$
\emph{high} if $K_R+bH_R$ is not pseudoeffective, equivalently
$a(Y,L)>1$. The pullback $H_R$ is big and nef, and the pseudoeffective cone
is closed, so this is a strict test. The projective threshold
above is $a_+(Y)=\max(0,a(Y,L)/M)$.

The key quantitative input is the finite-cover discrepancy inequality of
\cite[(4.9), Lemmas~2.6 and~9.1]{bie-du-yu-2026}. We use canonical
singularities to discard the positive part of a signed boundary on
\emph{every} resolution, and a given birational linear system to control
the projection. The method is a
variant of \cite[\S9]{bie-du-yu-2026} and of Birkar's covering-centre
argument \cite{birkar-2019,birkar-2021}.

The first step is an effective perturbation on a polarized centre. For a
signed pair $(F,\Lambda)$, $K_F+\Lambda$ is $\mathbb{Q}$-Cartier and
$A(w,F,\Lambda)$ denotes the log discrepancy at a normalized divisorial
valuation $w$. The pair is sub-$\eta$-lc if all these numbers are at least
$\eta$; the coefficients of $\Lambda$ may be negative. For $j\ge1$ put
\[
p_j=2^j-1,\qquad b_j=j2^{j-1}-1,\qquad A_1=1,\qquad
A_j=2+6^{p_{j-1}}A_{j-1}\quad(j\ge2).
\]
For $1\le j<d$ and integer $V\ge1$ set
\begin{equation}\label{conc:eq-G1}
C(d,j,V)=A_j\bigl(V^2+(d+1)V\bigr)^{b_j}(2V)^{p_j}V.
\end{equation}
The following lemma says that a signed finite-cover discrepancy bound
survives a sufficiently small effective perturbation.

\begin{lemma}\label{conc:G1}
Let $F$ be a normal projective $j$-fold. Let $P$ be ample
$\mathbb{Q}$-Cartier with $P^j\le V$, admitting a birational linear system
in the following precise sense: on a smooth birational model $p:W\to F$
there is a free integral Cartier system giving a birational map to its
image, with class $A$ and $p^*P\sim_{\mathbb{Q}} A+R$, $R\ge0$. Suppose
$(F,\Lambda)$ is sub-$1$-lc with $\Lambda$ rational and
$-(K_F+\Lambda)\equiv uP$, $0<u\le d+1$. If $D\ge0$ is $\mathbb{Q}$-Cartier
and $D\equiv tP$ with $0\le t\le 1/(2C(d,j,V))$, then the pair
$(F,\Lambda+D)$ is sub-$1/2$-lc.
\end{lemma}

\begin{proof}
\emph{Step 1: the projection.} We may pass to higher resolutions. Write
$\tau:W\to T$ for the map to the normalization of the image and
$\pi:T\to\mathbb{P}^j$ for a general finite linear projection. Then
$A=\tau^*A_T$, $A_T=\pi^*\mathcal{O}(1)$, and
\[
1\le N=\deg\pi=A^j\le A^{j-1}p^*P\le P^j\le V.
\]
Indeed, replace $A$ by $p^*P$ one factor at a time; the difference
intersects nef factors nonnegatively. The normalization is finite, and the
projection is finite by choosing a centre disjoint from the image (the
hyperplane bundle there is ample).

\emph{Step 2: the ramification divisor.} Let $R_\pi$ be the
codimension-one ramification divisor. We show that it satisfies
\begin{equation}\label{conc:eq-G2}
A_T^{j-1}R_\pi\le N^2.
\end{equation}
A general section by $j-1$ hyperplanes of the original image pulls back to
a smooth integral curve $C_T$ on $T$ by Bertini, avoiding the
codimension-two singular locus; for $j=1$ use $T$ itself. It maps
birationally to a curve of degree $N$, since the general section meets the
isomorphism open.

The genus of $C_T$ is at most $(N-1)(N-2)/2$. To see this, project the
curve birationally to a plane and use the plane arithmetic genus, with
genus zero for a line. For the projection, a general codimension-three
centre misses the curve and meets only finitely many secants parametrized
by distinct pairs: meeting a fixed line has codimension two on the
Grassmannian, and pairs have dimension two. One may work in the linear span
if the curve is already planar or linear. Now adjunction on the smooth
locus and $K_T=\pi^*K_{\mathbb{P}^j}+R_\pi$ give
$A_T^{j-1}R_\pi=2g(C_T)-2+2N\le N^2-N$, which proves \eqref{conc:eq-G2}.

\emph{Step 3: a crepant boundary on $T$.} Take $G\ge0$ general in the
rational class $-(K_F+\Lambda)$, dividing a member of a sufficiently
divisible very ample multiple by its multiplicity factor, chosen $\ge2$.
This is possible by ampleness. On a log resolution
$K_W+\Lambda_W=p^*(K_F+\Lambda)$, and \emph{all} coefficients of
$\Lambda_W$ are nonpositive by sub-$1$-lc. The general $p^*G$ is transverse
to the resolution boundary, with coefficients $\le1/2$ and no exceptional
components.

Thus $(F,\Lambda+G)$ is sub-$1/2$-lc, by the log smooth test: blowing up a
smooth codimension-$c$ centre contained in $s\le c$ crossing components
gives log discrepancy at least $c-s/2$ (equivalently, use the reduced snc
pair and the smooth ambient discrepancy $\ge1$ and average). Put
$\Gamma=\tau_*(\Lambda_W+p^*G)$. Since a multiple of
$K_W+\Lambda_W+p^*G$ is principal, pushing its rational function to $T$ and
pulling back gives precisely that multiple. Hence $(T,\Gamma)$ is crepant
to $(F,\Lambda+G)$ and sub-$1/2$-lc. With consistent canonical divisors,
\[
h=\max\bigl\{1,\,A_T^{j-1}(K_T+\Gamma-\pi^*K_{\mathbb{P}^j})^+\bigr\}
\le N^2+A^{j-1}p^*G\le V^2+(d+1)V,
\]
since $\Gamma^+\le\tau_*p^*G$.

\emph{Step 4: the pushed-forward perturbation.} Write $g=\pi\tau$ and
$U=g_*p^*D$. This effective rational divisor has degree
$A^{j-1}p^*D\le tV$, and $p^*D\le g^*U$. Indeed, after $\tau_*$ the last
inequality follows from the ramification and residue degrees of the finite
map, because each coefficient of $\tau_*p^*D$ contributes at least itself
after push-pull. Moreover $p^*D-g^*U$ is $\tau$-nef since $D$ is nef. Apply
negativity of contraction \cite[Lemma~3.6.2(2)]{bchm-2010}, with zero
downstairs, nef term $p^*D-g^*U$, and effective nonexceptional part of its
negative.

\emph{Step 5: comparison of discrepancies.} For a divisorial valuation $w$
over $T$, write $w|_{\mathbb{C}(\mathbb{P}^j)}=e\zeta$ with $\zeta$
normalized divisorial (a finite extension, \cite[\S2]{bie-du-yu-2026}). By
\cite[Lemma~9.1]{bie-du-yu-2026} applied to the normal finite degree-$N$
cover with signed sub-$\eta$-lc pair for $\eta=1/2$,
\[
eA(\zeta,\mathbb{P}^j,0)\le A_j h^{b_j}(N/\eta)^{p_j}A(w,T,\Gamma).
\]
By \cite[Lemma~2.6]{bie-du-yu-2026}, $\zeta(U)$ is bounded by $\deg U$
times the smooth discrepancy $A(\zeta,\mathbb{P}^j,0)$. Combining the two
bounds, we obtain
\[
w(D)\le e\zeta(U)\le t C(d,j,V)A(w,F,\Lambda+G)
\le \tfrac{1}{2}A(w,F,\Lambda).
\]
Subtracting proves the lemma.
\end{proof}

Next we bound the degree in the rank-one branch, where the minimal model
programme below ends on a variety of Picard number one. The bound rests on
an adjunction step from \cite{birkar-2019} on a general covering centre,
which we isolate in Lemma~\ref{conc:G2-adj}, together with the effect of a
final small ample perturbation.

The setting of Lemma~\ref{conc:G2-adj} is as follows. Let $Z$ be a
projective $\mathbb{Q}$-factorial canonical $d$-fold ($d\ge2$) over
$\mathbb{C}$, let $P$ be an ample integral Weil divisor on $Z$, and suppose
$-K_Z\equiv uP$ with $u>0$. Let $0\le\Delta_0\sim_{\mathbb{Q}} t_0 P$ be an
effective $\mathbb{Q}$-divisor on $Z$ with $0<t_0<u$. Fix a rational number
$\epsilon>0$ with $t:=t_0+\epsilon<u$, and let
$A_\epsilon\sim_{\mathbb{Q}}\epsilon P$ be a sufficiently general effective
$\mathbb{Q}$-divisor obtained by scaling a general member of a sufficiently
divisible very ample multiple of $P$. Put
$\Delta_{\rm tot}:=\Delta_0+A_\epsilon$. Finally, let $G\subset Z$ be a
positive-dimensional subvariety, let $\nu:F\to G$ be its normalization,
and set $P_F:=\nu^*(P|_G)$.

\begin{lemma}\label{conc:G2-adj}
In this setting, suppose that:
\begin{enumerate}
\item[(i)] $G$ is a non-klt centre of $(Z,\Delta_0)$ that is a general
member of a covering family of $Z$;
\item[(ii)] $(Z,\Delta_0)$ is lc at the generic point of $G$, with a unique
non-klt place whose centre on $Z$ is $G$;
\item[(iii)] $\operatorname{Nklt}(Z,\Delta_0)$ contains a point outside $G$
\textup{(}in particular, there is a non-klt place of $(Z,\Delta_0)$ whose
centre is not contained in $G$\textup{)}.
\end{enumerate}
Then there are on $F$ a $\mathbb{Q}$-divisor $\Lambda$, effective
$\mathbb{R}$-divisors $\Theta,P'\ge0$, and an effective $\mathbb{Q}$-Cartier
$\mathbb{Q}$-divisor $D\ge0$ such that:
\begin{enumerate}
\item[(1)] $K_F+\Lambda=\nu^*(K_Z|_G)$, $(F,\Lambda)$ is sub-$1$-lc, and
$\Lambda\le\Theta$;
\item[(2)] $K_F+\Theta+P'\sim_{\mathbb{R}}\nu^*((K_Z+\Delta_{\rm tot})|_G)$
and $(F,\Theta+P')$ is \emph{not} $1/2$-lc;
\item[(3)] $D\sim_{\mathbb{Q}} tP_F$ and $(F,\Lambda+D)$ is \emph{not}
sub-$1/2$-lc.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof applies the results \cite[Construction~3.9, Theorem~3.10, and
Lemmas~3.12 and~3.14(2)]{birkar-2019} in turn.

\emph{Step 1: adjunction before the final ample perturbation.}
Because $Z$ is projective, $\mathbb{Q}$-factorial, and canonical, the
unperturbed pair $(Z,0)$ is klt and $1$-lc. Take original boundary $0$
and perturbation $\Delta_0$.

Hypotheses~(i) and~(ii) say precisely that $G$
is a general member of a covering family of $Z$ and that $(Z,\Delta_0)$ is
lc at the generic point of $G$ with a unique non-klt place over $G$.
Applying \cite[Construction~3.9 and Theorem~3.10]{birkar-2019} to
$(Z,\Delta_0)$ at $G$ yields a decomposition, with $\Theta\ge0$ and
$P'_0$ pseudo-effective,
\[
K_F+\Theta+P'_0\sim_{\mathbb{R}}\nu^*\bigl((K_Z+\Delta_0)|_G\bigr).
\]

By \cite[Lemma~3.12]{birkar-2019}, we compare with the crepant pullback of
$K_Z$ to a smooth generically finite covering family, subtract the
canonical divisor of that family, restrict to a general fibre, and push
forward to $F$. This yields a divisor $\Lambda$ on $F$ satisfying
$K_F+\Lambda=\nu^*(K_Z|_G)$ and $\Lambda\le\Theta$. Since $(Z,0)$ is
$1$-lc, $(F,\Lambda)$ is sub-$1$-lc. Furthermore, $\Lambda$ is a
$\mathbb{Q}$-divisor because $K_Z$ is $\mathbb{Q}$-Cartier and pushforward
from a smooth covering fibre preserves rational coefficients.

\emph{Step 2: adding the small ample perturbation $A_\epsilon$.}
Following \cite[Proposition~5.1, Step~4]{birkar-2019}, choose a
sufficiently divisible integer $m\ge1$ such that $|mP|$ is very ample, and
let $A_\epsilon=(\epsilon/m)H_m$ for a general member $H_m\in|mP|$. We
choose $H_m$ to avoid the generic point of $G$ and all finitely many
non-klt and exceptional centres arising in the log resolution and relative
MMP of \cite[Construction~3.9]{birkar-2019} for $(Z,\Delta_0)$, and to
meet the strata of that log resolution transversely.

For sufficiently small $\epsilon/m$ (increasing $m$ if needed while keeping
$\epsilon$ fixed), the strict transform of $A_\epsilon$ coincides with its
pullback on the log resolution of Construction~3.9. So adding $A_\epsilon$
preserves the unique non-klt place over $G$, the relative MMP over $Z$, and
the auxiliary divisor $\Sigma_Y$ that defines $\Theta$. Consequently
$\Theta$ is unchanged, while $P'_0$ is replaced by
\[
P'_1:=P'_0+\nu^*(A_\epsilon|_G).
\]
Since $P'_0$ is pseudo-effective and $\nu^*(A_\epsilon|_G)\sim_{\mathbb{Q}}\epsilon P_F$
is ample, $P'_1$ is \emph{big}.

\emph{Step 3: persistence of an intersecting non-klt centre and failure of
$1/2$-lc.} Since $t=t_0+\epsilon<u$, the divisor
$-(K_Z+\Delta_{\rm tot})\equiv(u-t)P$ is ample. By the connectedness lemma
\cite[Lemma~2.14]{birkar-2019} (ordinary pair over a point), the non-klt
locus $\operatorname{Nklt}(Z,\Delta_{\rm tot})$ is connected. Because
$A_\epsilon\ge0$ avoids the generic point of $G$, we have
$\operatorname{Nklt}(Z,\Delta_0)\subseteq\operatorname{Nklt}(Z,\Delta_{\rm tot})$,
and $G$ remains a non-klt centre of $(Z,\Delta_{\rm tot})$ with a unique
non-klt place at its generic point. By hypothesis~(iii) there is a point of
$\operatorname{Nklt}(Z,\Delta_{\rm tot})$ outside $G$.

Write $\operatorname{Nklt}(Z,\Delta_{\rm tot})$ as the finite union of the
images on $Z$ of the divisors of log discrepancy $\le0$ on a log
resolution. Connectedness then gives a non-klt centre of
$(Z,\Delta_{\rm tot})$ distinct from $G$ that intersects $G$. With
$\Theta$ unchanged, $P'_1$ big, and an intersecting distinct non-klt centre
present, \cite[Lemma~3.14(2)]{birkar-2019} applies to
$(Z,\Delta_{\rm tot})$ at $G$. It gives an effective representative
$P'\ge0$ in the $\mathbb{R}$-linear equivalence class of $P'_1$ such that
$(F,\Theta+P')$ is \emph{not} $1/2$-lc. This establishes~(1) and~(2).

\emph{Step 4: rational approximation of the effective perturbation.}
Put $D_{\mathbb{R}}:=\Theta+P'-\Lambda$. Since $\Lambda\le\Theta$ and
$P'\ge0$, we have $D_{\mathbb{R}}\ge0$, and
\[
D_{\mathbb{R}}=(K_F+\Theta+P')-(K_F+\Lambda)
\sim_{\mathbb{R}}\nu^*(\Delta_{\rm tot}|_G)\sim_{\mathbb{R}} tP_F.
\]
Moreover $(F,\Lambda+D_{\mathbb{R}})=(F,\Theta+P')$ fails to be $1/2$-lc,
so there is a divisorial valuation $w$ over $F$ with
$A(w,F,\Lambda+D_{\mathbb{R}})<1/2$.

Fix the finite support of $D_{\mathbb{R}}$ and finitely many rational
functions $f_i$ in an expression
$D_{\mathbb{R}}=tP_F+\sum_i r_i\operatorname{div}(f_i)$
($r_i\in\mathbb{R}$). Requiring the resulting divisor to have nonnegative
coefficients supported on the same components defines a rational
polyhedron in the coefficients $(r_i)$. It contains the given real tuple
in the relative interior of a face, on which rational points are dense.
Since $t\in\mathbb{Q}$, $P_F$ is $\mathbb{Q}$-Cartier, and
$A(w,F,\Lambda+D)<1/2$ is an open condition in the coefficients, a
sufficiently close rational tuple yields an effective $\mathbb{Q}$-Cartier
$\mathbb{Q}$-divisor $D\sim_{\mathbb{Q}} tP_F$ such that $(F,\Lambda+D)$ is
not sub-$1/2$-lc. This proves~(3).
\end{proof}

For each $d\ge2$ and $M\ge1$ define integers
\begin{equation}\label{conc:eq-G3}
\begin{gathered}
q_0=10M,\qquad V_j=d^d q_{j-1}^{\,j},\qquad B_d=(2d q_{d-1})^d,\\
q_j=\max\bigl\{2q_{j-1},\,20C(d,j,V_j)\bigr\}\quad(1\le j<d).
\end{gathered}
\end{equation}
The degree bound in the rank-one branch is the following.

\begin{lemma}\label{conc:G2}
Let $Z$ be a projective $\mathbb{Q}$-factorial canonical $d$-fold, $d\ge2$,
with an ample integral Weil divisor $P$ whose linear system is birational.
Suppose $-K_Z\equiv uP$ with $1/M<u\le d+1$. Then $P^d\le B_d$.
\end{lemma}

\begin{proof}
Suppose to the contrary that $P^d>B_d$.

\emph{Step 1: the cutting tool.} We use
\cite[\S2.15(2) and Lemma~2.18]{birkar-2021}. Let $D_0$ be a big nef
rational divisor of volume $>(2d)^d$ on a normal projective $d$-fold. For
general points $x,y\in Z$ one obtains $0\le\Delta\sim_{\mathbb{Q}} D_0$, lc
near $x$ with a unique non-klt place whose centre contains $x$, say $G$,
and not klt at $y$. If $j=\dim G>0$ and $A_0$ is big nef rational with
$\operatorname{vol}(A_0|_G)>d^d$, one can replace $D_0$ by $D_0+2A_0$,
preserving those properties with a strictly smaller centre (possibly
switching $x,y$).

\emph{Step 2: a divisor that is not lc.} First fix a divisor $B\ge0$ in the
class $P/q_{d-1}$ that is not lc somewhere on $Z$, chosen before the
general points $x,y$. Indeed, at a smooth point a section of $mP/q_{d-1}$
for large divisible $m$ can vanish to order $>md$. The number of conditions
is asymptotic to $d^d m^d/d!$, which is less than the leading term from the
volume $(P/q_{d-1})^d>(2d)^d$. Divide by $m$ and blow up the point.

\emph{Step 3: cutting down the centre.} Now apply
\cite[\S2.15(2) and Lemma~2.18]{birkar-2021} starting with
$D_0=P/q_{d-1}$, which has volume $>(2d)^d$. Whenever the current centre
$G$ has dimension $j>0$ and $P^j\cdot G>V_j$, use $A_0=P/q_{j-1}$, which is
ample with restricted volume $(P^j\cdot G)/q_{j-1}^j>d^d$. Each new divisor
$D_0+2A_0$ is again ample of volume $>(2d)^d$. Stop on a point or on a centre
$G$ of dimension $j>0$ with $P^j\cdot G\le V_j$. There are at most $d-1$
cuts.

The generality convention is the following. Choose $(x,y)$ jointly generic
over a countable algebraically closed field of definition of $Z$, $P$, the
birational linear system, and $B$. The centres obtained are general members
of covering families. Indeed, take the locus over this field of their
Hilbert points; the universal incidence dominates $Z$ since it contains one
of the generic points, and the chosen parameter is generic on that locus.

Equivalently, spread the finitely many data, including the two points, the
divisors, and a log resolution, over their field of definition. Shrinking
preserves the support, crossing, and discrepancy conditions, and the pair
of points dominates $Z\times Z$. This provides a bounded family for each
successive application of \cite[Lemma~2.18]{birkar-2021} and establishes
hypothesis~(i) of Lemma~\ref{conc:G2-adj}.

In using genericity over this field, any nonempty open condition furnished
over $\mathbb{C}$ for data defined over the field holds for some generic
point. It therefore holds for a prescribed generic point, by conjugating
the witnesses by an automorphism of $\mathbb{C}$ over the field.

\emph{Step 4: the total coefficient and $\dim G\ge1$.} Let $\Delta_0$ be
the sum of the resulting cutting divisor and $B$. Reserve an additional
$\epsilon\in(0,1/q_{d-1}]$ in units of $P$ for a final general ample
divisor $A_\epsilon\sim_{\mathbb{Q}}\epsilon P$ as in
Lemma~\ref{conc:G2-adj}. Since $x,y$ are generic over the field of
definition of $B$, both points avoid $B$. So $(Z,\Delta_0)$ remains lc near
the generic point of $G$ with a unique non-klt place over $G$, while
$(Z,\Delta_0)$ fails to be lc at the non-lc point of $B$, which lies
outside $G$ since $G\not\subset\operatorname{Supp}(B)$.

At stopping dimension $j\ge0$, the total coefficient $t=t_0+\epsilon$ of
$P$ in $\Delta_{\rm tot}=\Delta_0+A_\epsilon$ satisfies
\begin{equation}\label{conc:eq-G4}
t\le 2\sum_{i=j}^{d-1}q_i^{-1}+2q_{d-1}^{-1}\le \frac{6}{q_j},
\end{equation}
because the cuts so far add $2/q_i$ only for indices $i\ge j$, besides the
initial $1/q_{d-1}$ and the two reserved terms $1/q_{d-1}$ from $B$ and
$\epsilon$.

Even at $j=0$, \eqref{conc:eq-G3} and \eqref{conc:eq-G4} give
$t\le 6/q_0=6/(10M)<1/M<u$, so $-(K_Z+\Delta_0)$ is ample. By
\cite[Lemma~2.14]{birkar-2019}, $\operatorname{Nklt}(Z,\Delta_0)$ is
connected, and it strictly contains $G$ since the non-lc point of $B$
avoids $G$. If $G$ were a point ($j=0$), connectedness of the finite union
of non-klt centres would force another non-klt centre to pass through $G$.
This contradicts that $(Z,\Delta_0)$ is lc at $G$ with a unique non-klt
place there. Hence $j=\dim G\ge1$.

\emph{Step 5: adjunction to $G$.} Now all hypotheses~(i)--(iii) of
Lemma~\ref{conc:G2-adj} hold for $(Z,\Delta_0)$ and $G$. Let $\nu:F\to G$
be the normalization and $P_F=\nu^*(P|_G)$. Lemma~\ref{conc:G2-adj}
produces a $\mathbb{Q}$-divisor $\Lambda$ on $F$ with $(F,\Lambda)$
sub-$1$-lc and $-(K_F+\Lambda)\equiv uP_F$, together with an effective
$\mathbb{Q}$-Cartier $\mathbb{Q}$-divisor $D\sim_{\mathbb{Q}} tP_F$ such
that $(F,\Lambda+D)$ is \emph{not} sub-$1/2$-lc.

\emph{Step 6: the birational linear system on $F$ and the contradiction.}
The birational linear-system hypothesis of Lemma~\ref{conc:G1} holds on
$F$. Indeed, choose a member $P_0\sim P$ not containing $G$. The rational
functions expressing the system relative to $P_0$ restrict at the generic
point of $G$, using the smooth isomorphism open of the birational system,
which $G$ meets by genericity. The resulting nonzero sections have
effective rational divisors $P_0|_F+\operatorname{div}(f|_F)$, as one sees
by restricting a Cartier multiple of $P_0$.

On resolving the rational map, their moving system is free, integral, and
birational. Its difference from $p^*(P_0|_F)$ up to linear equivalence is
effective, since the minimum of the orders of these rational divisors at
every prime is nonnegative. The moving system is birational because the
ambient map is an isomorphism onto its image on a dense open met by $G$.

Moreover $P_F$ is ample of volume $P_F^j=P^j\cdot G\le V_j$, and
$0<u\le d+1$. By \eqref{conc:eq-G3} and \eqref{conc:eq-G4},
\[
t\le\frac{6}{q_j}\le\frac{6}{20C(d,j,V_j)}<\frac{1}{2C(d,j,V_j)}.
\]
Lemma~\ref{conc:G1} then implies that $(F,\Lambda+D)$ is sub-$1/2$-lc, a
contradiction.
\end{proof}

The degree bound now passes to coverage: every high subvariety is swept
densely by high subvarieties of bounded degree.

\begin{lemma}\label{conc:G3}
In the stated embedding $H=M(-K_X)$, every high integral geometric
subvariety $Y\subset X_{\mathbb{C}}$ is swept densely by high integral
subvarieties of degree at most
\begin{equation}\label{conc:eq-G5}
D_*=\max\bigl(\{1,M\}\cup\{B_d:2\le d<n\}\bigr).
\end{equation}
Only the union is required to be dense, and a member may be $Y$ itself.
\end{lemma}

\begin{proof}
\emph{Step 1: curves.} $X$ is not high, since $K_X+bH=0$. We induct on
$d=\dim Y$. On a curve the test is $2g-2+\deg_H Y/M<0$, so $g=0$ and
$\deg_H Y<2M$. Since $\deg_H Y$ is a positive multiple of $M$, we get
$\deg_H Y=M$.

\emph{Step 2: a minimal model programme.} For $d\ge2$ take a smooth
projective resolution $R$ of $Y$ and choose a smooth irreducible general
$D_R$ in the pulled-back system of quadrics, of class $2H_R$. This is
Bertini for a basepoint-free system with image dimension $d\ge2$. The pair
$(R,D_R/(2M))$ is klt, and its adjoint divisor, of class $K_R+bH_R$, is not
pseudoeffective. By \cite[Corollary~1.3.2]{bchm-2010} for a projective
$\mathbb{Q}$-factorial klt pair over a point, there is a
$(K_R+D_R/(2M))$-MMP ending in a Mori fibre space $g:Z\to S$.

In particular $Z$ is $\mathbb{Q}$-factorial, the map $R\dashrightarrow Z$
contracts but does not extract divisors, and $-(K_Z+bP)$ is relatively
ample, where $P$ is the pushforward of a general hyperplane pullback.
Principal divisors push to principal divisors, so $P$ has a birational
system giving the original rational map to $Y$. The divisor $D_R$ is not
contracted, since its pushforward is linearly equivalent to $2P$ and the
latter moves nontrivially.

\emph{Step 3: $Z$ is canonical.} Log discrepancies for the pair do not
decrease under the programme. Indeed, on a common resolution the old
adjoint pullback minus the new one is effective by negativity: for a flip
it is exceptional and anti-nef over the new model, and for a divisorial
contraction the difference is exceptional and anti-nef over the target
\cite[Lemma~3.6.2]{bchm-2010}.

Every divisorial valuation other than $D_R$ has original log discrepancy
$\ge1$. Off the support of $D_R$ use smoothness. For an exceptional
valuation use that its smooth log discrepancy is at least $2$ and the pair
with coefficient $1$ is lc, interpolating with coefficient
$1/(2M)\le1/2$. Since $D_R$ is not exceptional over $Z$, exceptional
valuations over $Z$ have pair log discrepancy $\ge1$, which can only
increase on removing the effective boundary.

\emph{Step 4: comparison of polarizations.} Write $p:W\to R$, $q:W\to Z$
for a smooth common resolution. For a general hyperplane member,
\begin{equation}\label{conc:eq-G6}
q^*P=p^*H_R+E,\qquad E\ge0\text{ is }q\text{-exceptional}.
\end{equation}
Indeed, $p^*H_R$ has no $q$-exceptional component by freeness and general
choice, and its pushforward is the chosen member. The nonexceptional
components therefore agree, and the remaining coefficients of the pullback
of the effective $\mathbb{Q}$-Cartier member are nonnegative.

\emph{Step 5: the case $\dim S>0$.} Take a general fibre $W_s$ of $gq$. It
is smooth and integral of dimension $f=d-\dim S>0$, by generic smoothness
and connectedness of the fibres of the composite of contractions. It meets
the common isomorphism open and maps birationally to its image $Y_s$ in
$Y$. The $q$-exceptional divisors on $W$ restrict to divisors mapping to
codimension at least two on the general fibre of $Z$, or restrict to zero,
by the dimension formula.

By adjunction $K_{W_s}=K_W|_{W_s}$ up to linear equivalence. Since
$K_W-q^*K_Z$ is exceptional, \eqref{conc:eq-G6} gives, with $J$ any very
ample class on $Z$,
\[
(K_{W_s}+b\,p^*H_R|_{W_s})(q^*J|_{W_s})^{f-1}
=(K_Z+bP)J^{f-1}\cdot [Z_s]<0.
\]
The right-hand side is negative by relative anti-ampleness, and a
pseudoeffective divisor cannot have negative intersection against these
nef factors. Thus $Y_s$ is high and of smaller dimension, and these images
sweep $Y$ densely. Induction finishes this case.

\emph{Step 6: the case where $S$ is a point.} Then $\rho(Z)=1$, $P$ is
ample since it is effective, nonzero, and $\mathbb{Q}$-Cartier, and
$-K_Z\equiv uP$ with $u>b$. Also $K_R+(d+1)H_R$ is linearly equivalent to
an effective divisor, by the Jacobian of a generically finite general
linear projection to $\mathbb{P}^d$ in characteristic zero. Pushing forward
gives $u\le d+1$. Lemma~\ref{conc:G2} applies, and \eqref{conc:eq-G6} with
both classes nef implies $\deg_H Y=H_R^d\le P^d\le B_d$ by successive
replacement of factors. This proves the bound \eqref{conc:eq-G5}.
\end{proof}

It remains to decide the endpoint test and to output equations. The
classification at the endpoint is the following.

\begin{lemma}\label{conc:G4}
Let $X_0\subset\mathbb{P}^s_K$ be a presented projective variety (for
instance the smooth Fano $X$ in its embedding $H=ML$). Given a positive
degree bound $D$ and rational $b>0$, there is a terminating constructible
classification of the geometric positive-dimensional integral subvarieties
$Y\subset(X_0)_{\overline{K}}$ of degree $\le D$ according as $K_R+bH_R$ is
or is not pseudoeffective; it may also classify further integral members of
larger degree. On each high piece the algorithm also produces a rational
$\delta>0$ with $a_+(Y)>b+\delta$ throughout.
\end{lemma}

\begin{proof}
\emph{Step 1: the two searches.} We use the geometric parameter,
resolution, certificate, and spreading algorithms of Lemma~\ref{conc:A4},
with one change to the search, and with containment in $X_0$ added to the
elimination tests on the degree-$D$ parameter space. On each integral
stratum at its generic point take a smooth projective resolution $R$ and
search simultaneously for:
\begin{enumerate}
\item[(1)] a nonzero section of a positive integral multiple (clearing
denominators) of $K_R+bH_R$;
\item[(2)] a smooth projective birational modification $\mu:R'\to R$ and
very ample divisors $A_1,\ldots,A_{r-1}$ ($r=\dim R$) with
$d_0=\mu^*(K_R+bH_R)\cdot A_1\cdots A_{r-1}<0$ (ordinary degree for
curves).
\end{enumerate}

\emph{Step 2: termination at the endpoint.} These searches are at
\emph{the same} endpoint $b$. The negative search~(2) terminates on the
non-pseudoeffective side by the smooth projective movable-cone duality used
in Lemma~\ref{conc:A4} (\cite[Theorem~2.2]{bdpp-2013}). On the other side
take an integer $m>b$ and a general smooth reduced member
$D_m\in|mH_R|$. This system is basepoint-free and big, with the curve case
allowing several distinct points. The boundary $(b/m)D_m$ is big and klt.

By \cite[Theorem~D]{bchm-2010} for a projective klt pair with big boundary
over a point, its pseudoeffective adjoint is $\mathbb{R}$-linearly
effective. As in Lemma~\ref{conc:G2-adj}, fixing the finite support and
principal functions gives a nonempty rational linear system of equalities
and weak inequalities, hence $\mathbb{Q}$-linear effectivity since the
original class is rational. Clearing denominators gives certificate~(1),
\emph{including at equality}.

\emph{Step 3: effectivity over the generic field.} The finitely generated
generic field embeds in $\mathbb{C}$. Nonzero sections over $\mathbb{C}$
give nonzero dimension already over the field, by flat base change for the
kernel of the gluing maps. Negative certificates over $\mathbb{C}$ can be
searched over finite extensions. Indeed, the finite equations of a smooth
modification, inverse dense opens, very ample embeddings, and intersection
computation spread over a finitely generated algebra, and the successful
nonempty open has an algebraic closed point over the generic field.

These are exactly the two certificate types checked and spread in
Lemma~\ref{conc:A4}. One checks smooth integral fibres, birational inverse
identities on dense opens,
nonvanishing of the section on each fibre, or constancy of the
intersection numbers on a nonempty open via the corresponding Hilbert
polynomials. The negative tests can descend as constructible images from a
finite cover, requiring only one witness on a geometric fibre. On the
complement repeat in strictly smaller base dimension. Thus the searches and
the finite stratification terminate, including over arbitrary geometric
parameters.

\emph{Step 4: the gap $\delta$.} On a negative piece,
$h_0=\mu^*H_R\cdot A_1\cdots A_{r-1}>0$, because a general hyperplane pulls
back to a nonzero effective divisor and the other classes are very ample.
Set $\delta=-d_0/(2h_0)$; the same intersection remains $d_0/2<0$ at
$b+\delta$. Refine the piece for constancy of both numbers.
\end{proof}

Running Lemma~\ref{conc:G4} once at the degree cap $D_*$ of
Lemma~\ref{conc:G3} gives a certified computation of the strict
higher-threshold locus.

\begin{theorem}\label{conc:G5}
By terminating algorithms, the presentation of the smooth Fano
variety $X/K$ determines a reduced homogeneous ideal over $K$ defining
the strict higher-threshold locus
\[
V_>=\bigcup_{a(Y,L)>1}Y,
\]
the degrees of all its geometric irreducible components $V_i$, and a
rational $\delta_H>0$ with $a_+(V_i)>1/M+\delta_H$ on every such component.
Thus $M\delta_H$ is a strict lower gap in anticanonical units.
\end{theorem}

\begin{proof}
\emph{Step 1: the locus.} We use the geometric closedness and component
theorem \cite[Definition~3.1 and Theorem~3.3]{lehmann-tanimoto-2017}: on a
smooth uniruled projective variety with big nef rational polarization, the
higher-threshold union is proper and closed, and each irreducible component
has higher threshold. Here $L$ is ample, $a(X,L)=1$, and $K_X=-L$ is not
pseudoeffective, so $X$ is uniruled by \cite[Corollary~0.3]{bdpp-2013}.

Run Lemma~\ref{conc:G4} \emph{once} with degree cap $D_*$ from
\eqref{conc:eq-G5} and $b=1/M$. Project the incidence of the high pieces to
$X$ and take the reduced closure. It lies in $V_>$ by closedness.
Conversely, by Lemma~\ref{conc:G3} a dense subset of every high $Y$ lies
in this image. Hence the closure equals $V_>$.

\emph{Step 2: equations over $K$.} Projection, closure, radical, and
saturation are effective by the elimination procedures of
Lemma~\ref{conc:A4}. Include all conjugates if computations are made over
finite extensions; each conjugate still consists, before closure, of
certified high members. A Galois-invariant homogeneous ideal over a finite
normal extension descends to $K$, for instance by taking reduced row
echelon bases of its graded pieces through the maximum generator degree,
which are invariant by uniqueness.

\emph{Step 3: components and the gap.} Geometric decomposition and Hilbert
polynomials give the component degrees. Alternatively, use successive
geometric reducibility witnesses via the component-degree bound of
Lemma~\ref{conc:A4} together with the coordinate-projection degree bound of
Lemma~\ref{conc:B3}, followed by removing redundant components. Each
component is high, so run the negative search of Lemma~\ref{conc:G4} on
each individually and take the minimum of its positive $\delta$'s. For the
empty locus use $\delta_H=1$ and maximum degree $0$.

The same equations describe the geometric union over $\overline{K}$. The
computed components are defined over finite extensions and carry the
negative certificates, and every high $\overline{K}$-subvariety remains
high over $\mathbb{C}$ by the same dichotomy.
\end{proof}

\subsection{Two recursive counting consequences and strictly smaller-\texorpdfstring{$a$}{a} covers}\label{conc:stages}
We now return to the smooth Fano variety $X/K$ of
Subsection~\ref{conc:geometry} and count its rational points off $V_>$.
Here $H$ is again the relative multiplicative projective height, the
embedding divisor is $H_{\rm div}=ML$ with $L=-K_X$, and we write
$D=\deg X$ and $b=1/M$. For $U\subset X(K)$ put
\[
N_U(P)=\#\{x\in X(K)\setminus U:H(x)\le P\}.
\]
Counts can equally be read as bounds on every finite subset. The main
result of this subsection is the following concentration form of the
Fano count.

\begin{theorem}\label{conc:fano-conc}
For every integer $j\ge1$ one can
compute an integer $C_j\ge2$ such that $N_{V_>(K)}(P)<P^{b+b2^{-j}}$ for
every real $P\ge C_j$. In particular, if $H_X$ is a relative anticanonical
height with $H\le e^{\Delta}H_X^M$ on $X(K)$ for an effective
$\Delta\ge0$, then for every $j\ge1$ and every real $T\ge C_j^{1/M}$ we
have
\[
\#\{x\in X(K)\setminus V_>(K):H_X(x)\le T\}
\le e^{\Delta(1+2^{-j})/M}\,T^{1+2^{-j}}.
\]
\end{theorem}

Theorem~\ref{conc:fano-conc} is Theorem~\ref{intro:thmE} of the
introduction. It shows that the count off $V_>(K)$ is $T^{1+o(1)}$ with a
computable modulus.
The proof uses dyadic stages built on Lemma~\ref{conc:B2}. Harmonic stages
built on Corollary~\ref{conc:A7} give the same conclusion in the following
form.

\begin{proposition}\label{conc:harmonic}
For every integer $j\ge1$ one can
compute $T_j\ge2$ such that at most $T^{1+1/j}$ points
$x\in X(K)\setminus V_>(K)$ satisfy $H(x)^{1/M}\le T$, for every
$T\ge T_j$.
\end{proposition}

Both sequences of stages consist of closed cuts that lie in $V_>$ and equal
it from a computable stage on. We treat them in turn.

The harmonic stages are constructed as follows. For $j\ge1$, apply
Corollary~\ref{conc:A7} with $\gamma=1/(4Mj)$ to obtain its computed
constant $C$, and rerun the geometric bracket construction following
Corollary~\ref{conc:A7} at the enlarged degree cap $\max(j,C)$. Form a
closed cut by projecting the geometric incidences inside $X$ of degrees at
most $\max(j,C)$ whose lower bracket is strictly above $b$, taking reduced
closure, and taking cumulative unions.

The requirement of containment in $X$ is tested by elimination. A degree
test on an integral $r$-fold can use the number of distinct points cut out
by $r$ general hyperplanes: the parameter condition for a given number is
constructible, and the generic number is the degree by transversality.
Equivalently we can allow the extra members of the parameter space in
Lemma~\ref{conc:A4} with the same bracket test. We use the entire
geometric list, including the parameters that are not rational over~$K$.

\begin{proof}[Proof of Proposition~\ref{conc:harmonic}]
The construction descends to $K$ as in Theorem~\ref{conc:G5}, and each
cut is contained in $V_>$ by closedness. Let $P\ge C$. If a set avoiding
the cut had size at least $P^{b+1/(Mj)}$, the subvariety that
Corollary~\ref{conc:A7} produces for it would have lower bracket greater
than $b$, since the bracket loses at most $\gamma/5$. This is impossible.

Thus for the root height $H^{1/M}$
the count off this cut, and hence off $V_>(K)$, is at most $T^{1+1/j}$ for
$T\ge T_j$, for example with $T_j=\max(2,C)$. One may take running maxima
of the $T_j$.
\end{proof}

The dyadic stages use the parameters
\[
\epsilon_j=b2^{-j},\qquad \rho_j=\frac{\epsilon_j}{2},\qquad u_j=b+\rho_j,
\qquad t_j=\left\lceil 2\bigl(8s^3(9+s)/\rho_j\bigr)^s\right\rceil.
\]
Use the geometric construction of Lemma~\ref{conc:A4} at endpoints $b,u_j$
and cap $\max(j,t_j)$. Take the reduced closure of the projection to $X$ of
the high incidences contained in $X$, and take cumulative unions, writing
$E'_j$ for these closed cuts and $F_j=E'_j(K)$. Again these lie in $V_>$.

Every member of degree at most the cap with $a_+>u_j$ is included in
$E'_j$, since a low certificate would imply $a_+\le u_j$. The arithmetic
construction below uses a different list, with rational parameters,
endpoints $u_j,u_j+\rho_j/16$ and cap $t_j$.

Both sequences of cuts stabilize at a certified stage. Let $D_{\max}$ be
the largest computed geometric component degree of $V_>$. If $V_>$ is
empty, use $j_0=1$. Otherwise take an index $j_0\ge\max(1,D_{\max})$ with
\[
\frac{1}{20Mj_0}<\delta_H,\qquad \frac{2^{-j_0-1}}{M}<\delta_H.
\]
Continue at equality. For the dyadic stages alone omit the first test.
For $j\ge j_0$ every component has degree at most the cap and passes
the test by Theorem~\ref{conc:G5}, so both cuts equal $V_>$.

The index $j_0$ is certified by Theorem~\ref{conc:G5}. The cuts consist
of subvarieties of threshold strictly above $b$, so subvarieties of
threshold exactly $b$ with many rational points lie outside them. For
instance the cubic Veronese plane has degree $9$ and $a_+=1=b$ when $M=1$,
and its rational points are dense by the affine chart.

The arithmetic thresholds come from Lemma~\ref{conc:B2}. For each $j$
construct its entire list using Theorem~\ref{conc:EV} with $u=u_j$ and
$\rho=\rho_j$; in particular $\delta=\eta=\rho/16$, $\lambda-c-\eta=\delta$,
and $m\delta-W_0\ge\delta$ even at an integral quotient. For this list use
$Z=Z(D,1)$ and compute an integer $C_j\ge2$ with $Z<\log C_j<Z+3$ by the
rounding in Theorem~\ref{conc:B4}.

\begin{proof}[Proof of Theorem~\ref{conc:fano-conc}]
We claim that for all real $P\ge C_j$,
\begin{equation}\label{conc:eq-S1}
N_{F_j}(P)<P^{b+\epsilon_j}.
\end{equation}
Indeed, otherwise Lemma~\ref{conc:B2} gives a smooth hit on a
positive-dimensional geometrically integral $K$-variety inside $X$ of
degree $\le t_j$ and $a_+>u_j$, which is included in $E'_j$. The strict
rounding permits $P=C_j$. Since $F_j\subset V_>(K)$, we have
$N_{V_>(K)}(P)\le N_{F_j}(P)$, and the first assertion follows.

For the final assertion let $T\ge C_j^{1/M}$ and $P=e^\Delta T^M$, so that
$P\ge C_j$. Every $x$ with $H_X(x)\le T$ has $H(x)\le P$, and
$P^{b+\epsilon_j}=e^{\Delta(1+2^{-j})/M}T^{1+2^{-j}}$.
\end{proof}

The cuts also give a decidable set of points to delete, chosen pointwise
according to height. Use the exact thresholds
\begin{equation}\label{conc:eq-Q}
Q_1=\max(C_1,2^M,2),\qquad
Q_j=\max(C_j,Q_{j-1}^2,2^{jM})\quad(j\ge2),
\end{equation}
and define
\[
i(x)=\max\bigl(\{1\}\cup\{j:Q_j\le H(x)\}\bigr),\qquad
\mathcal{E}=\{x\in X(K):x\in F_{i(x)}\}.
\]

\begin{proposition}\label{conc:select}
The set $\mathcal{E}$ is decidable and
contained in $V_>(K)$, and it contains every point of $V_>(K)$ of height
at least $Q_{j_0}$. For $j\ge2$ and $Q_j\le P<Q_{j+1}$,
\[
N_{\mathcal{E}}(P)\le jP^{b+\epsilon_{j-1}}.
\]
In particular $N_{\mathcal{E}}(P)\le P^{b+o(1)}$ with a computable
modulus.
\end{proposition}

\begin{proof}
\emph{Step 1: decidability.} The threshold and membership constructions
above are each single terminating algorithms in the variable index. To
compare $H(x)$ with an integer exactly, clear coordinates to algebraic
integers, and divide the product of real maxima and squared complex maxima
(one per conjugate pair) by the norm of the ideal generated by these
coordinates. The result is a positive real algebraic number, invariant
by the product formula, so equality with an integer is decidable.

To find $i(x)$, compare $H(x)$ with $Q_1,Q_2,\ldots$ in turn and stop at
the first failed comparison, taking level one if the first comparison
fails. This terminates because $Q_j\ge Q_{j-1}^2$ tends to infinity, and a
tie at $Q_j$ selects $j$. This makes $\mathcal{E}$
decidable. It is contained in $V_>(K)$ because every $F_j$ is, and it
equals $V_>(K)$ at heights at least $Q_{j_0}$ because there
$i(x)\ge j_0$ and $F_{i(x)}=V_>(K)$.

\emph{Step 2: the count.} Let $Q_j\le P<Q_{j+1}$ with $j\ge2$. Survivors
at levels at least $j-1$ jointly avoid $F_{j-1}$ by nesting. Those at a
level $1\le i\le j-2$ have height below $Q_{i+1}\ge C_i$, including the
default case. By \eqref{conc:eq-S1} each such level contains at most
\[
Q_{i+1}^{b+\epsilon_i}\le Q_{j-1}^{2b}\le Q_j^b\le P^b.
\]
points. Thus $N_{\mathcal{E}}(P)\le jP^{b+\epsilon_{j-1}}$.

\emph{Step 3: the modulus.} Since $Q_j\ge 2^{2^{j-1}}$, the extra exponent
$\log j/\log P$ is at most $2j/2^{j-1}$, decreasing for $j\ge2$. Given any
rational tolerance, choose a level where this majorant plus
$\epsilon_{j-1}$ is smaller, and compute its $Q_j$. This gives the bound
$P^{b+o(1)}$ with a computable modulus.
\end{proof}

When the polarization threshold is strictly below $1$, a single application
of Theorem~\ref{conc:A6} at a fixed gap gives an effective power saving off a
computable proper closed subset. Let $X/K$ be a presented smooth projective
geometrically integral Fano variety of positive dimension, with $L=-K_X$
and relative anticanonical height $H_X$ effectively comparable to a fixed
projective embedding. Let $g:Y\to X$ be a dominant generically finite
morphism over $K$ from a presented smooth projective geometrically
integral variety $Y/K$, and set $L_Y=g^*L$.

Let $Y\to Y'\xrightarrow{\pi}X$ be the Stein factorization of $g$, with
$Y'$ the normalization of $X$ in $K(Y)$. Since $\pi$ is finite and $L$ is
ample, $\pi^*L$ is ample on $Y'$, so we may choose an integer $r\ge1$
such that $H'=r\pi^*L$ is very ample on $Y'$.

\begin{proposition}\label{conc:small-a}
Suppose that $a(Y,L_Y)<1$, and fix a
rational $\tau\in(\max(0,a(Y,L_Y)),1)$. Then one can compute a proper
closed subset $E_{Y'}\subsetneq Y'$ over $K$ and a constant
$C_{Y'}>0$ such that
\[
\#\bigl\{y'\in Y'(K)\setminus E_{Y'}(K):H_X(\pi(y'))\le T\bigr\}
\le C_{Y'}\,T^{(1+\tau)/2}\qquad(T\ge1).
\]
Setting $E_X:=\pi(E_{Y'})\subsetneq X$, the same effective power saving
$T^{1-\delta}$ with $\delta=(1-\tau)/2>0$ holds for
$g(Y(K))\cap(X(K)\setminus E_X(K))$.
\end{proposition}

\begin{proof}
Fix a projective embedding of $Y'$ by $H'$. By standard projective height
comparison for $\pi^*L$ against the given embedding of $X$, the relative
projective sup height $H_{H'}$ on $Y'$ satisfies
$H_{H'}(y')\le C_0 H_X(\pi(y'))^r$ for a computable constant $C_0\ge1$. On
the smooth resolution $Y\to Y'$, the projective threshold is
$a_+(Y',H')=\max(0,a(Y,L_Y))/r<\tau/r$. Apply Theorem~\ref{conc:A6} to $Y'$
at the fixed gap $u=\tau/r$ and $\rho=(1-\tau)/(2r)>0$, obtaining a
computable constant $C\ge2$.

Next apply the endpoint classification of Lemma~\ref{conc:G4} on $Y'$ at
degree cap $C$ and threshold $u$, and let $E_{Y'}\subset Y'$ be the reduced
closure of the union of the certified high members (descending to $K$ by
Galois invariance as in Theorem~\ref{conc:G5}). Then $E_{Y'}$ is a proper
closed subset of $Y'$: by the covering argument of Lemma~\ref{conc:B3}, no
family of whole high subvarieties with $a_+>u$ can dominate $Y'$, because
$a_+(Y',H')<u$.

For any real $P\ge C$, suppose that the set
$A=\{y'\in Y'(K)\setminus E_{Y'}(K):H_{H'}(y')\le P\}$ satisfied
$|A|\ge P^{u+\rho}$. Then Theorem~\ref{conc:A6} would produce a
positive-dimensional geometrically integral $K$-subvariety $W\subset Y'$
with $\deg W\le C$, $a_+(W)>u$, and $A\cap W_{\rm sm}(K)\ne\emptyset$,
contradicting $W\subset E_{Y'}$. Hence $|A|<P^{u+\rho}$ for all $P\ge C$.
Bounding the range $1\le P<C$ by $P=C$ gives $|A|\le C^{u+\rho}P^{u+\rho}$
for all $P\ge1$.

Substituting $P=C_0 T^r$ yields the asserted count with exponent
$r(u+\rho)=(1+\tau)/2$. Finally, since $\pi$ is finite,
$E_X=\pi(E_{Y'})$ is proper closed in $X$, and every
$x\in g(Y(K))\setminus E_X(K)$ lifts via $Y\to Y'$ to a point of
$Y'(K)\setminus E_{Y'}(K)$ of the same $H_X$-height. The same proof
applies to any fixed positive-dimensional integral subvariety $Z\subset X$
with $a(Z,L)<1$.
\end{proof}

\subsection{Resolutions that force projected equations of large degree}\label{conc:limits}
The four examples in this subsection and the next show the limits of the
concentration method. The data produced along the way in the proof of
Theorem~\ref{conc:A6}, namely the resolutions, the cuts, their projected
equations and the tests for $p$-adic contact, admit no size bounds that are
uniform in the choices made there. In this subsection we construct resolutions for which every projected equation of
a cut has large degree, first by one fixed rule at growing arity
(Theorem~\ref{conc:R}) and then at fixed arity
(Proposition~\ref{conc:fixed-arity}). The next subsection gives two local
examples.

Heights in these examples are rational logarithmic sup heights. A
projected equation is required to be nonzero on the indicated product.

The first example uses the arities $m(v)$ below and a reference cubic
Veronese plane. A single rule for the resolution, fixed before the
generating lists, the cut and the constant $V$ of Theorem~\ref{conc:R} are
chosen, forces every projected equation for the inequality of
Theorem~\ref{conc:R} to have a degree $\ell$ such that, for each fixed
$A$, the bound $\log(2+\ell)\le E_2(Ax)$ fails for all large $x$. Use $n\ge2$,
$D=10n$, $s=D-1$, $x=2^{j+1}$, $j\ge1$, $\eta=1/(16x)$,
$\lambda=1+19\eta$, $\mu=1+20\eta$, and
\[
\begin{gathered}
t=2\bigl(8s^3(9+s)x\bigr)^s,\qquad \kappa=t\binom{s+t}{s},\\
m=m(v)=\max\left(2,\,1+\left\lceil\frac{\lambda+(v+1+\eta)\kappa+(D+\eta)\mu}{\eta}\right\rceil\right),\qquad 1\le v<n.
\end{gathered}
\]

Here $t\ge s$, and $\kappa\le 2^s t^{s+1}$ by bounding each factor in the
numerator of the binomial by $2t$. Since $\lambda,\mu<2$ and
$v+1+\eta<n+1$,
\[
m(v)\le 2+16x\bigl[2+(n+1)\kappa+2(D+1)\bigr].
\]
Also $m>16xD$ and $m>16xt>x^2$.

Over $\mathbb{Q}$ put $X=(\mathbb{P}^2)^m\times\check{\mathbb{P}}^{D-1}$,
with the embedded marks $[\nu_3(U_i):0]$ of the reference plane $b^0$, and
write $F_i=\Lambda(\nu_3(U_i),0)$. Write $T\to X$ for the blow-up of the
reduced closure of transverse simultaneous incidence. For a resolution
$W\to T$, let $\pi:W\to X$ be the composite and
$E=\operatorname{div}(\det d\pi)$. Use the inverse open $O$ where all
$U_{i0},\Lambda_0,F_i$ are nonzero, with $\Lambda_0$ the coefficient of
$U_0^3$.

Write $P=3\sum_i h(U_i)$, $H=h(\Lambda)$, $L=P+H$, and
$h_K^*=h_E^*-P-DH$, where $h_E^*$ is the difference of log sup heights of
any two fixed generating lists presenting $E$. The parameter is a point of
height zero: the degree-$t$ nonzero columns are single monomials covering
all degree-$3t$ monomials by grouping triples, so maximal minors are
$0,\pm1$ with a unit pivot.

\begin{theorem}\label{conc:R}
For each integer $B\ge1$ one can construct a smooth projective resolution
$W=W(m,D,B)$ unchanged over $T_{\rm sm}$ with the following property. For
every such presentation of $h_E^*$ and \emph{any} finite real $V$, if a
closed cut gives
\[
h_K^*\le (\eta/2)L+V
\]
on its rational complement and a Segre equation covers its image on $O$,
then either the equation vanishes identically on the embedded plane product
with full dual or its degree is $>B$.
\end{theorem}

The proof has three steps. Lemma~\ref{conc:R1} finds a singular point of
the blow-up $T$, Lemma~\ref{conc:R2} constructs a resolution whose
Jacobian has high order along many curves through that point, and
Lemma~\ref{conc:R3} shows that these curves are forced into every cut.

\begin{lemma}\label{conc:R1}
Take the plane chart $(1:z_i:w_i)$ and normalize the coefficient of
$U_1^3$ to $1$. Let $p\in X$ have all marks $(1:0:0)$ and active cubic
\[
f^0(z,w)=z^3+zw+w^3
\]
with inactive coefficients zero. Then there is a singular point $y\in T$
above $p$ with all blow-up ratios $F_i/F_1=1$ for $i>1$.
\end{lemma}

\begin{proof}
On this affine chart write $f(z,w)$ for the variable cubic, monic in $z$,
and $F_i=f(z_i,w_i)$. The quotient by all $F_i$ is finite free over the
polynomial ring in the free dual coefficients and all $w_i$, with basis the
monomials $\prod z_i^{a_i}$, $0\le a_i<3$, by successive monic division.
Each polynomial in $z_i$ is separable over the fraction field: its
discriminant is a nonzero polynomial, as one sees by specializing to
the cubic $z^3-z$.

Over an algebraic closure of that field the quotient is therefore a product
of fields and every $f_z(z_i,w_i)$ is a unit. The original quotient embeds
into this generic algebra by freeness, so it is reduced and the product of
these derivatives is a nonzerodivisor. In particular the simultaneous
transverse open is dense. Hence this ideal is exactly the reduced
transverse-closure ideal.

The $F_1$-chart has presentation
\[
F_i-r_i F_1=0\qquad(2\le i\le m).
\]
Indeed, this quotient is free by monic division in $z_2,\ldots,z_m$ over
the polynomial ring in the remaining coordinates including the $r_i$. Thus
it has no $F_1$-torsion and agrees with the chart ring obtained by
adjoining the ratios inside the localization. At $(p,r_i=1)$ every equation
has zero differential: $F_1=0$ and all $dF_i$ equal the differential of the
constant coefficient. The tangent dimension is the ambient dimension,
greater by $m-1$ than the dimension of the chart (also given by freeness).
This proves singularity.
\end{proof}

The curves in Lemma~\ref{conc:R2} are as follows. Put $R=3B+2$. Consider
ordered configurations $a=(a_1,\ldots,a_m)$ of vectors in
$\{1,\ldots,R\}^2$ with $a_1,a_2,a_3$ affinely independent, and dual
vectors $\Lambda^*$ in the monic chart with every free coordinate in
$\{1,\ldots,R\}$. For each such pair, with $\Lambda^0$ the dual vector of
$p$, consider the curve given in affine parameter $u$ by
\begin{equation}\label{conc:eq-R1}
(z_i,w_i)=ua_i,\qquad \Lambda=\Lambda^0+u(\Lambda^*-\Lambda^0).
\end{equation}

\begin{lemma}\label{conc:R2}
One can construct a resolution $W\to T$ unchanged over $T_{\rm sm}$ such
that for every $a$ and $\Lambda^*$ as above the curve \eqref{conc:eq-R1}
lifts to a morphism $g:\mathbb{P}^1\to W$ with
\begin{equation}\label{conc:eq-R2}
\operatorname{ord}_{u=0}g^*(\det d\pi)\ge 4(m-3).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the ideals.} Let $I$ be the small diagonal ideal of
$M=(\mathbb{P}^2)^m$. For every such $a$ write
\[
a_i-a_1=\alpha_i(a_2-a_1)+\beta_i(a_3-a_1),\qquad i\ge4.
\]
Define an ideal $J_a$ on $M$ containing $I^2$ by adjoining, in a common
plane affine chart near the diagonal, the two entries for each $i\ge4$ of
\begin{equation}\label{conc:eq-R3}
l_i=q_i-q_1-\alpha_i(q_2-q_1)-\beta_i(q_3-q_1),\qquad q_i=(z_i,w_i).
\end{equation}
Off the diagonal take the unit ideal.

This glues: modulo $I^2$ a change of plane coordinates acts on each
difference by its same invertible differential at $q_1$, by the first-order
expansion of the chart transition. In particular these ideals are
invariant under simultaneous plane projectivities. Include also all
choices of an ordered independent triple in place of $(1,2,3)$, using the
same prescription with the indices relabeled. The resulting list is
permutation invariant.

\emph{Step 2: the resolution.} On $T$ let $S$ be the ideal of the reduced
singular locus, and for each entry form
\[
\mathcal{J}_a=J_a\mathcal{O}_T+S^2.
\]
Here the pullback is along $T\to X\to M$. These nonzero ideals are unit
ideals on $T_{\rm sm}$. Take the reduced closure of the common graph over
$T_{\rm sm}$ in the fibre product over $T$ of their blow-ups, and denote it
by $T'$.

This integral projective modification is unchanged over $T_{\rm sm}$, and
all the indicated ideals become invertible: each projection to a blow-up
gives local generators with the other generators regular multiples, and the
chosen generator is nonzero in the function field. Resolve $T'$
isomorphically over its smooth locus. Then $W\to T$ is projective
birational, smooth at the source and unchanged over $T_{\rm sm}$, and these
ideals are still invertible on $W$.

The resolution of $T'$ exists by
\cite[Theorem~6.1 and Remark~4.7(1)]{bmt-2011}: in characteristic zero the
functorial desingularization of varieties by smooth-centre blow-ups
preserves the smooth locus and is compatible with smooth morphisms.

Here $T'$ is an integral variety of finite type over $\mathbb{Q}$, projective
since blow-ups, the fibre product over $T$, and the closed graph are
projective over the projective $T$. The resolution is projective by the
sequence of blow-ups.

The constructions before desingularization also respect frame changes
$\left(\begin{smallmatrix}cI_{10}&0\\ C&F\end{smallmatrix}\right)$ with
$c\det F\ne0$: they scale the active cubic, preserving transversality and
its reduced closure, and fix the marks. The singular ideal is preserved by
isomorphisms; its formation commutes with smooth products here since the
smooth locus pulls back and products with smooth varieties over
$\mathbb{Q}$ preserve reducedness. The graph construction respects these
products by flat base change of blow-ups and density of the graph open.

Thus the frame action lifts algebraically by smooth functoriality applied
to action and projection on the smooth group product (the two maps differ
by an isomorphism of the product). The same argument applies to the mark
symmetries, with the contragredient cubic action on the active dual for
plane projectivities.

\emph{Step 3: the size of the data.} All the input lists are finite, of
explicit size. There are at most $m^3 R^{2m}$ ideals; by Cramer's rule the
numerators and common nonzero denominator for each pair
$(\alpha_i,\beta_i)$ have absolute value at most $2(R-1)^2$, so the
cleared linear coefficients in \eqref{conc:eq-R3} have absolute value at
most $6(R-1)^2$. The entire grid of endpoints has at most $R^{2m+D-1}$
records with primitive coordinate norms at most $R$ in the planes and
the dual, and at most $R^3$ in the embedded marks.

The graph can use one blow-up per ideal, so the presentation depends on
$R$. The log counts are at most $3\log m+2m\log R$ and
$(2m+D-1)\log R$, respectively. The endpoint grid alone is covered by an
equation of Segre degree at most $R$, namely the product of the $R$
factors $U_{10}^2(U_{11}-kU_{10})$ in the first mark, padded in the other
marks and the dual. Below we show that every projected equation for the
cut has degree strictly greater than $(R-2)/3$, for every finite $V$.

\emph{Step 4: the lifted curves.} To verify \eqref{conc:eq-R2}, note that
all blocks of \eqref{conc:eq-R1} extend by linear homogenization without
base points: every $a_i$ is nonzero, the constant coefficient of
$\Lambda^*$ is nonzero whereas that of $\Lambda^0$ is zero, and the monic
coordinate stays $1$. At $u=1$ all incidence values are positive, so the
generic point lies in $O$. The unique generic lift extends to
$\mathbb{P}^1$ by projectivity: locally at any missing point scale
projective coordinates by a uniformizer power to give minimum order zero,
after which the closed equations still hold.

Since
\[
F_i(u)=u\Lambda_0^*+O(u^2),
\]
the image in $T$ at zero is exactly $y$ of Lemma~\ref{conc:R1}. In
particular all local elements of $S$ there pull back to functions vanishing
at zero.

\emph{Step 5: the order of the Jacobian.} Use the ideal for this $a$ and
the triple $(1,2,3)$. Choose $\tau$ to be a coordinate of $q_2-q_1$ whose
value on \eqref{conc:eq-R1} is a nonzero constant times $u$. Each entry of
\eqref{conc:eq-R3} vanishes identically on \eqref{conc:eq-R1}, while $I^2$
and $S^2$ pull back to order at least $2$. Since $\tau^2\in I^2$, the order
of the pulled-back ideal is exactly $2$.

Near $g(0)$ on $W$ this invertible ideal is generated by $\tau^2$:
dividing it by a local generator gives a regular function whose restriction
to the curve has order zero, hence a unit at that point. Consequently on
$W$ each of the $2(m-3)$ scalar entries of \eqref{conc:eq-R3} equals
$\tau^2\phi$ for some regular local function $\phi$.

In the downstairs volume form use the first three mark pairs, all entries
of \eqref{conc:eq-R3}, and the free dual coordinates. The change is
triangular with unit determinant. In the pullback wedge the term
$2\tau\phi\,d\tau$ from each $d(\tau^2\phi)$ drops out because $d\tau$
lies in the span of the first three mark pairs' differentials. Thus the top
differential is divisible by $\tau^{4(m-3)}$ in the locally free top
differential sheaf on $W$. Restricting its coefficient in a local volume
frame to \eqref{conc:eq-R1} proves \eqref{conc:eq-R2}.
\end{proof}

\begin{lemma}\label{conc:R3}
With $W$ from Lemma~\ref{conc:R2}, for every fixed pair of generating lists
with bundle difference $E$, a cut as in Theorem~\ref{conc:R} contains every
lifted curve \eqref{conc:eq-R1}.
\end{lemma}

\begin{proof}
For a generating list restricted to $\mathbb{P}^1$ of degree $d$, its
height at integers $u\to+\infty$ is $d\log u+O(1)$. Indeed, the list
becomes homogeneous forms of degree $d$ with no common geometric zero after
a choice of frame of $\mathcal{O}(d)$ and clearing fixed denominators. At
least one has nonzero leading coefficient on dehomogenizing, and the gcd of
their integer values divides a fixed nonzero integer by the univariate
B\'ezout identity for the dehomogenizations. This proves the formula
for each list.

Subtract the two formulas. The nonzero Jacobian section on the generic
lift has effective zero divisor of degree $\deg g^*E\ge 4(m-3)$ by
\eqref{conc:eq-R2}. Each plane and the dual have degree $1$ on the
curve \eqref{conc:eq-R1}. Hence
\[
h_K^*-(\eta/2)L\ge\bigl[4(m-3)-3m-D-(\eta/2)(3m+1)\bigr]\log u-O(1).
\]
The worst-case lower slope is $(125m-1537)/128-D$. The coefficient is
positive: it is at least $(125/128)m-D-12-1/128$ by $x\ge4$, and $m>64D$,
$D\ge20$.

All positive integer parameters lie in $O$, since the interpolated
coefficients for $u\ge1$ are nonnegative with positive constant
coefficient. For each finite $V$ a tail of these integers must therefore
lie in the cut. Its inverse image is closed in $\mathbb{P}^1$, hence the
whole curve.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{conc:R}]
Dehomogenize the restriction of a purported equation of degree $\ell\le B$
in the charts used above, obtaining $Q$. Each plane variable has degree at
most $3\ell$ and each free dual variable degree at most $\ell$. By
Lemma~\ref{conc:R3}, $Q$ vanishes at the endpoints $u=1$ on the grid
whenever the first three marks are affinely independent. Multiplying by
$\det(q_2-q_1,q_3-q_1)$, a nonzero polynomial of degree at most $1$ in each
scalar variable, gives vanishing on the full grid.

The separate degrees are at most $3B+1<R$. Repeated univariate
interpolation forces the product, hence $Q$, to be zero. The chart is
dense, so the equation vanishes identically on the embedded plane product
with full dual. The same conclusion holds if the complement of $O$ is
added to the cut, or if the equation is multiplied by a factor in the dual
coordinates.
\end{proof}

The models in Theorem~\ref{conc:R} are computable. For example,
the closure and graph steps are given by ideal elimination on affine charts
(adjoin generator ratios and saturate by the pivot); the singular locus is
obtained by the Jacobian criterion and reduction. Instead of specifying the
desingularization algorithm, one can enumerate projective graph equations
for a smooth integral source over $T'$ isomorphic over $T'_{\rm sm}$,
checking the dense-open inverse maps, smoothness, and that the graph is the
closure of that open by polynomial ideal tests.

This enumeration terminates by the existence result above. For
equivariance one may also enumerate the group action maps and test the
required identities.

The required fixed lists are constructed before any cut or constant $V$
is chosen. Start with a projective embedding of $W$ and twist $E$ by a
sufficiently positive power of its hyperplane bundle to generate,
subtracting that power. Explicitly $E=K_W-\pi^*K_X$. For $f=\dim W$ the
forms $\sum_{i=0}^f(-1)^i Z_{j_i}\,dZ_{j_0}\wedge\cdots\widehat{dZ_{j_i}}\cdots\wedge dZ_{j_f}$
generate $K_W(f+1)$, since on a unit chart they include all top wedges of
affine coordinate differentials, and the alternating sum cancels the
derivatives of common rescalings.

Multiply by full monomials for $-K_X$ of plane degrees $3$ and dual degree
$D$, and use degree $f+1$ monomials as the negative list. Adjoin to the
positive list the products of the Jacobian section with the negative list.

Finally fix the single rule $B=2^{2^{2^m}}$ on input arity $m$, using the
models above for all prescribed positive indices. Thus
$R=3\cdot 2^{2^{2^m}}+2$, and by Theorem~\ref{conc:R} the degree $\ell$ of
every valid projected equation satisfies $\ell>B$. But
\[
\log\log\log B=\log\bigl(2^m\log 2+\log\log 2\bigr)\ge (m-1)\log 2-1
\]
for $m\ge2$, whereas $\log(2+\ell)\le E_2(Ax)=\exp(\exp(Ax))$ would imply
$\log\log\log B<Ax$. Since $m>x^2$, no fixed $A$ gives such a bound, even
for one positive index along the stages, and this holds for every finite
real $V$.

The second example has a fixed arity $m>64$, and its resolution depends
on the degree bound $B$. Take
$Y=(\mathbb{P}^2)^m\times(\mathbb{P}^{10})^\vee$, point blocks
$[\nu_3(U_i):0]$, and full dual $\Lambda$ (one inactive coefficient). Write
$D\to Y$ for the blow-up of the reduced closure of transverse simultaneous
incidence. For a resolution $W\to D$ write $E$ for the Jacobian divisor of
$W\to Y$. On the inverse open where all first point and dual coordinates
and incidences are nonzero, put $P=3\sum_i h(U_i)$ and $h_*=h(\Lambda)$.

\begin{proposition}\label{conc:fixed-arity}
For every integer $B\ge1$ there exists a smooth projective resolution
$W\to D$, unchanged over $D_{\rm sm}$, with the following property. For
every fixed generated-difference presentation of $h_E$, every
$0\le\sigma\le1/64$, and every finite $V$, no nonidentity projected Segre
equation of degree at most $B$ covers the rational violations of
\[
h_E-P-11h_*-\sigma(P+h_*)\le V.
\]
\end{proposition}

\begin{proof}
\emph{Step 1: a singular point.} Work in affine plane charts
$U_i=[1:z_i:w_i]$ and normalize the coefficient of the cubic monomial
$U_1^3$ to $1$ in the dual chart (here $U_1$ as a monomial variable denotes
the second coordinate of an individual plane).

The proof of
Lemma~\ref{conc:R1} uses only that the cubic is monic in $z$, and that the
cubic at the chosen point vanishes together with its first derivatives at
the common mark $(0,0)$. It therefore applies verbatim with one inactive
coefficient, and with the cubic $z^3$ in place of $f^0$. Thus the
evaluated incidences $F_i$ generate the transverse-closure ideal, the
$F_1$ blow-up chart has equations $F_i-b_iF_1=0$ for $i>1$ in ratio
coordinates $b_i$, and the point with all marks $(z_i,w_i)=(0,0)$, cubic
$U_1^3$, inactive coefficient zero, and $b_i=1$ is a singular point $q$
of $D$.

\emph{Step 2: the resolution.} Fix any integer $B\ge1$. Start with any
smooth projective resolution $W'$ of $D$ that is an isomorphism
over its smooth locus. Take finitely many parameter curves on $Y$ of the
form $U_i(v)=[1:v z_i:v w_i]$, $\Lambda(v)=\Lambda^0+vG$, with $\Lambda^0$
the unit vector for $U_1^3$. All $z_i,w_i$ and the ten free entries of $G$
vary over $\{1,\ldots,3B+1\}$, with the entry of $G$ for $U_1^3$ equal to
zero.

These curves have degree $1$ in every block. At all positive integers
every incidence and first coordinate is nonzero. Writing
$F_i(v)=vG_0+O(v^2)$, where $G_0>0$ is the constant cubic coefficient,
shows that all curves tend to $q$ on $D$ at $v=0$. Their generic lifts
extend to morphisms from $\mathbb{P}^1$ by projectivity, as in Step~4 of
the proof of Lemma~\ref{conc:R2}.

Blow up the reduced union of their values at zero on $W'$ and then blow up
the reduced union of the new values at zero. The resulting smooth
projective resolution is unchanged away from $q$ over $D$. In dimension
$f=2m+10$, a point blow-up in local parameters has charts $y_i=y_j u_i$ for
$i\ne j$ and Jacobian factor $y_j^{f-1}$. Each of the two blow-ups adds at
least $f-1$ to the order of the total Jacobian coefficient along each
lifted curve at zero. The original Jacobian was regular, so $E$ has degree
at least $2(f-1)$ on the lifted parameter line.

\emph{Step 3: the heights along the curves.} By the first paragraph of
the proof of Lemma~\ref{conc:R3}, a fixed generating list of degree $e$
on $\mathbb{P}^1$ has height $e\log v+O(1)$ at positive integers $v$.
Taking differences gives the corresponding formula for $h_E$ for every
fixed presentation.

\emph{Step 4: interpolation.} Hence the excess
$h_E-P-11h_*-\sigma(P+h_*)$ on each curve is at least
$[m+7-\sigma(3m+1)]\log v-O(1)$, tending to infinity; at the largest
tolerance $\sigma=1/64$ the slope is $(61m+447)/64$. For every finite
$V$, any projected equation for the cut vanishes along the entire
projected curve, since it vanishes at all sufficiently large positive
integers. Evaluating at $v=1$ gives vanishing on the full grid.

A Segre form of degree $\ell\le B$ restricts there to a polynomial of
individual degrees at most $3\ell$ in each plane variable and $\ell$ in
each free dual variable. The grid has $3B+1$ values per coordinate, so
successive univariate interpolation forces the polynomial to be
identically zero. The chart is dense, contradicting intrinsic nonidentity.
Since $B$ is arbitrary there is no bound of this type
uniform in the resolution.
\end{proof}

\subsection{Two local examples}\label{conc:local}
The two remaining examples are local. The first is a fixed finite
projection of the plane for which the excess of the branch equation at
suitable rational points exceeds $3h(Q)+H/4+C$ for every constant $C$
(Proposition~\ref{conc:fixed-proj}). The second shows that a small finite
family of polynomials, fixed in advance, cannot detect high $p$-adic
contact at every tuple of lifts of points on a generic residue cubic
(Proposition~\ref{conc:small-menus}).

For a reduced branch equation $P$ over $\mathbb{Q}$, write
$E(P;Q)=\sum_p (v_p(P(Q))-1)_+\log p$ on primitive integral coordinates,
with separate primitive blocks on a product. Below, $H$ denotes the
logarithmic embedded source height after the coordinate change described
in the proof.

\begin{proposition}\label{conc:fixed-proj}
There is a fixed finite projection
$\mathbb{P}^2_{\mathbb{Q}}\to\mathbb{P}^2_{\mathbb{Q}}$ with the following
property. For every degree cap $L\ge1$, all sufficiently small positive
$\tau$ depending on $L$, every finite $C$, and every height cutoff, there
exist points above the cutoff, separated in the two target ratios $(x,z)$
from all nonzero rational-coefficient relations of degree at most $L$ whose
primitive integral representatives have coefficient height at most
$\tau H$, such that
\[
E(P;Q)>3h(Q)+H/4+C.
\]
The analogous excess for the closure of the affine critical-value locus in
$\mathbb{P}^1\times\mathbb{P}^1$ also exceeds $2(h(x)+h(z))+H/4+C$.
\end{proposition}

\begin{proof}
\emph{Step 1: the projection.} Embed $\mathbb{P}^2_{\mathbb{Q}}$ by all
degree-six monomials in $[s:t:u]$. Take $\psi=[X:Z:U]=[s^6-6st^5:t^6:u^6]$,
and let $H$ be the logarithmic rational projective sup height of the
Veronese tuple with $s^6$ replaced by $X$ (an invertible coordinate
change). These three forms have no common projective zero. The map is
finite since $t,u,s$ successively satisfy monic equations over the ring
generated by $X,Z,U$, all homogeneous, so the degree-zero localizations on
the three target charts are finite modules.

Its homogeneous derivative determinant is $216 t^5 u^5(s^5-t^5)$; by
Euler's identity this detects projective differential rank. The divisors
$t=0$ and $u=0$ map onto the coordinate lines $Z=0$ and $U=0$, and the
lines $s=\zeta t$ ($\zeta^5=1$) map onto $X=-5\zeta Z$. Thus the reduced
branch equation is $P=UZ(X^5+3125Z^5)$.

The ratios $x=X/U$ and $z=Z/U$ have independent differentials off that
determinant on $U\ne0$. For the closure of the affine critical-value locus
in $\mathbb{P}^1\times\mathbb{P}^1$, the defining equation is
$z_0(x_0^5 z_1^5+3125 z_0^5 x_1^5)$ in the two coordinate pairs
$[x_0:x_1],[z_0:z_1]$.

\emph{Step 2: the points and their excess.} Fix an arbitrary integer
$L\ge1$, choose integers $N>6L$ and $q\ge1$, and put $M=qN$ with
$5/M+1/(6q)<1/2$. For any fixed prime $p>5$ take $T=p^a$ as $a\to\infty$
and set $s=2T^M+T^{M-1}$, $t=T^M$, $u=(T^N+1)^q$, with image point $Q=\psi([s:t:u])$. The source and target
tuples are primitive because $\gcd(t,u)=1$, and the coordinate change is
integral unimodular. The determinant is nonzero. One has
$H=6M\log T+O(1)$ and $h(Q),h(x),h(z)\le H$.

At $p$, the orders of $X,Z,U$ are $6(M-1)a$, $6Ma$, $0$, giving
$\operatorname{ord}_p P=(36M-30)a$. Away from $p$ the $U$ factor alone
contributes at least $(6q-1)\log(T^N+1)$ to the excess (for each order
$k\ge1$ of $T^N+1$, use $6qk-1\ge(6q-1)k$). Thus the projective excess
divided by $H$ has limit inferior at least $7-5/M-1/(6q)$.

In $\mathbb{P}^1\times\mathbb{P}^1$ both denominators are $p$-units, so
the same order $(36M-30)a$ alone yields limit inferior at least $6-5/M$
for its excess divided by $H$. These both exceed the corresponding
proposed slopes $3+1/4$ and $4+1/4$.

\emph{Step 3: separation.} Write $f(T)=(2+T^{-1})^6-6(2+T^{-1})$ and
$g(W)=(W/(W+1))^{6q}$; the pair is $(f(T)g(T^N),g(T^N))$. For any nonzero
rational-coefficient relation of degree at most $L$ with primitive integral
representative $B(x,z)$, the polynomial
$T^{6L}(W+1)^{6qL}B(f(T)g(W),g(W))$ is nonzero: group by total degree of
$B$ to obtain powers of the nonconstant $g$ with coefficients polynomials
in the nonconstant $f$, in independent variables. Its $T$-degree is at most
$6L$, so substituting $W=T^N$ preserves nonvanishing by disjoint exponent
intervals.

If $B_*$ is the maximum absolute coefficient of $B$, the substituted
polynomial's coefficient sum is at most
$B_*\binom{L+2}{2}747^L 2^{6qL}$: the cleared numerator of $f$ has norm at
most $3^6+18$ and the other factors are binomial powers. A positive integer
root $T$ divides the lowest nonzero coefficient after removing the leading
power of the variable at zero; hence $T$ is at most that bound.

For every $0<\tau\le 1/(24M)$ and $\log B_*\le\tau H$, this is impossible
for large $T$, uniformly in $B$. Primitive clearing identifies $\log B_*$
with the projective coefficient height of the relation. This gives
arbitrarily large heights for every such $\tau$ and any height cutoff and
finite $C$, with $p$ also chosen outside any prescribed finite set.
\end{proof}

The last example concerns residue hyperplanes. Fix $0<\varepsilon<1/10$
and a prime $p$. We view hyperplanes in the ambient space of the cubic
Veronese plane as projective residue cubics $f$, and write $f$ also for the
affine cubic. Put
\[
S_f=\{(z,y)\in\mathbb{F}_p^2:f(z,y)=0,\ f_z(z,y)\ne0\}.
\]
For $m\ge1$, a \emph{random contact tuple} has as residues $m$
independent uniform points of $S_f$, and all its higher $p$-adic digits
are independent and uniform. Thus contact is imposed only modulo~$p$.

A \emph{test polynomial}, after specialization, is a nonzero integer
polynomial $G(z_1,y_1,\ldots,z_m,y_m)$ of total degree at most $3a_i$ in
the pair $(z_i,y_i)$ for each $i$, where the $a_i\ge0$ are integers with
$A=\sum_i a_i>0$. We say that $G$ \emph{detects} a tuple if
\[
v_p(G)-\log_p\|G\|_1\ge(9/10+\varepsilon)A.
\]
Here the valuation is at the tuple, $v_p(0)=+\infty$, $\|G\|_1$ is the sum
of absolute coefficients, and $\log_p$ denotes logarithm to base $p$.

A \emph{test family} is a finite set of test polynomials. It may depend
on the prime and on the hyperplane data, including the lift, but not on
the marks, and it detects a tuple if one of its members does. Put
\[
c_p=\frac{2}{\varepsilon}\left(\frac{18}{p}+\frac{3}{p-1}\right).
\]

\begin{proposition}\label{conc:small-menus}
For every sufficiently large prime $p$ there is a set
$\mathcal{F}_{p,\varepsilon}$ of residue cubics with
\[
\frac{|\mathcal{F}_{p,\varepsilon}|}{|\mathbb{P}^9(\mathbb{F}_p)|}
\ge 1-O_\varepsilon(p^{-5\varepsilon/36}+p^{-1})
\]
such that for every $f\in\mathcal{F}_{p,\varepsilon}$, every choice of
lift of that hyperplane, and every $m\ge1$ the following hold. Each test
polynomial detects a random contact tuple with probability at most $c_p$.
A test family of size $N_0$ with $N_0 c_p<1$ fails to detect some tuple of
integral lifts of residues in $S_f$. In particular test families of size
$o(p)$ do not detect all such tuples on $\mathcal{F}_{p,\varepsilon}$,
uniformly in the arity and the degrees.
\end{proposition}

\begin{proof}
\emph{Step 1: the good set.} The set $\mathcal{F}_{p,\varepsilon}$
depends only on $p$ and $\varepsilon$. Fix $\tau=\varepsilon/4$ and put
$R=p^{9/10-\tau/18}$, $T=\lfloor p^{9/10+\tau}\rfloor$. The $z^3$
coefficient is nonzero except with probability $O(1/p)$. The fraction of
reducible projective cubics is $O(1/p)$ by counting line times quadric
(number of factors bounded by $(1+p+p^2)(1+\cdots+p^5)$).

For a uniform coefficient vector, the affine zero count has mean $p$ and
variance at most $p$, because vanishing at two distinct points imposes
independent conditions; the mean count of zeros with $f_z=0$ is $1$ from
the constant and $z$ columns. Chebyshev and Markov give $|S_f|\ge p/2$ off
a further $O(1/p)$ fraction, since conditioning on a nonzero coefficient
vector changes probabilities by a bounded factor.

The lattice of integral coefficients reducing into the line of $f$ has
index $p^9$; the chance of a nonzero vector through sup radius $R$ in it
is at most $(2R+1)^{10}/p^9$, since such vectors are nonzero modulo $p$.
Take $\mathcal{F}_{p,\varepsilon}$ to consist of the cubics passing all
four tests: nonzero $z^3$ coefficient, irreducibility over $\mathbb{F}_p$,
$|S_f|\ge p/2$, and no such short nonzero vector. The last exceptional
fraction is $O(p^{-10\tau/18})=O(p^{-5\varepsilon/36})$.

Fix any member. In one coset, the integer cube $[0,T]^{10}$ has at least
$(T+1)^{10}/p^9$ points. Subtract a fixed one and note that the
differences are pairwise at Euclidean distance $>R$. If they span at most
nine dimensions, packing radius-$R/2$ balls there bounds their number by
$(1+2\sqrt{10}T/R)^9$, which is impossible for large $p$ since
$10\tau>9(\tau+\tau/18)$.

This gives ten independent integral cubics $B_j$ of norm in each
coefficient at most $T$, each reducing to a nonzero multiple of $f$
because $T<p$. Normalize $f$ to be monic in $z$. Its dehomogenization is
irreducible, because the homogeneous form is irreducible and the
dehomogenization still has degree~$3$.

\emph{Step 2: the monic expansion.} Take an auxiliary integral monic lift
$F$ of $f$ (chosen independently of the lift of the hyperplane) of total
degree $3$, and set $F_i=F(z_i,y_i)$. Monic division gives a unique
expansion $G=\sum_\alpha R_\alpha\prod_i F_i^{\alpha_i}$ with
$\deg_{z_i}R_\alpha<3$ and pair degrees $\le 3a_i-3\alpha_i$ (assign weight
$3$ to $F_i$ when replacing a $z_i^3$). Put
$w=\min_\alpha(v_p(R_\alpha)+|\alpha|)$, where coefficient valuation is
the minimum and zeros are omitted.

\emph{Step 3: an upper bound for $w$ by resultants.} Let
$C_i=\sum_j U_{ij}B_j(z_i,y_i)$ with independent indeterminates $U_{ij}$
and leading coefficient $l_i$ in $z_i$. Take successive resultants in
$z_i$ of $C_i$ and the current polynomial, padding the latter to degree
$D_i=3^i a_i$. The final integral polynomial $N$ is nonzero: the cubic
coefficients of each new $C_i$ are independent over the fraction field of
the other variables and can be specialized to $(z_i-c)^3$ avoiding the
roots of the current nonzero polynomial.

The padded Sylvester determinant is $l_i^{D_i}$ times the determinant of
multiplication by the current polynomial in the monic rank-three algebra,
up to sign, by reducing its last three rows modulo $C_i/l_i$. Its
coefficient norm is bounded by the product of the coefficient row norms
(expand the determinant and bound by allowing repeated column choices).
Each term has degree $3$ in the current polynomial's coefficients, so each
untouched pair degree at most triples. With $H_0=100 p^{9/10+\tau}$ this
gives $\|N\|_1\le(\|G\|_1 H_0^A)^{3^m}$.

Over the localization of $\mathbb{Z}[U_{ij},y_i]$ at $(p)$, the $l_i$ are
units, and in the free joint algebra of the monic $C_i/l_i$ every $F_i$ is
divisible by $p$. Thus multiplication by $G$ has determinant divisible by
$p^{3^m w}$. The successive determinants give this same joint determinant
up to unit factors, as seen after splitting the generic cubics and taking
the product over all root tuples. Hence $v_p(N)\ge 3^m w$ on its
coefficients. The two bounds give
\[
w-\log_p\|G\|_1\le (9/10+\tau+\log_p 100)A.
\]

\emph{Step 4: the mean local order.} We next bound the mean excess over
$w$. For a nonzero residue polynomial $R$ of $z_i$-degrees below $3$ and
pair degrees at most $d_i$, its local power-series restriction on the
product of $f(z_i,y_i)=0$ at uniform points of $S_f^m$ has expected
vanishing order at most $3\sum_i d_i/|S_f|$.

For one pair, multiplication by $R$ modulo monic irreducible $f$ has
nonzero determinant over $\mathbb{F}_p(y)$, of $y$-degree at most $3d_i$:
in the remainder of $z^j R$, the $z^l$ coefficient has degree at most
$d_i+j-l$, and the indices cancel in the determinant.

At each selected
simple root the formal solution for $z$ in the local parameter
$y-\bar{y}$ is found coefficient by coefficient using the unit derivative.
The corresponding linear factors split off as pairwise comaximal factors
over the power series ring, so the sum of their series orders is at most
the order of that determinant at $\bar{y}$.

For several pairs, expand in the last pair's monomials, select a nonzero
coefficient in the earlier pairs and a lowest-order term of that
coefficient after their local substitution. The same term of the total
expansion has a nonzero coefficient polynomial in the last pair, to which
the one-pair estimate applies. This gives the sum bound by induction,
since total order is at most the chosen order plus its last-pair order.

\emph{Step 5: comparison on residue balls.} Choose $\alpha$ attaining $w$
and use this bound for $R=R_\alpha/p^{v_p(R_\alpha)}\bmod p$ with
$d_i\le 3a_i$. At a residue tuple of local order $h$, the minimum
coefficient valuation of $G(\hat{z}_i+pZ_i,\hat{y}_i+pY_i)$ is at most
$w+h$. In fact, solve $F_i=pW_i$ over $\mathbb{Z}_p[[T_i,W_i]]$ with
$y_i=\hat{y}_i+T_i$ and $z_i$ based at the Hensel lift of the simple root
for $W_i=T_i=0$ (lift the constant digit by digit and the other
coefficients by the unit derivative).

Modulo $p$ the series is independent of $W_i$. In the substituted $G/p^w$
the coefficient series of $W^\alpha$ modulo $p$ is exactly the local series
for $R$, and some term of $T$-degree $h$ is a unit there. Substituting
$T_i=pY_i$ gives a coefficient of order $w+h$ before dividing by $p^w$,
and the $z_i$ substitutions now are $\hat{z}_i+p$ times integral
perturbations in the sense $z_i=\hat{z}_i+pZ_i'$. Such a substitution
cannot lower the minimum coefficient valuation, and the bound follows.

\emph{Step 6: mean valuation at random digits.} For any nonzero $p$-adic
integral polynomial of degree $D$ and coefficient valuation $g$, the mean
valuation at independent uniform digits is at most $g+D/(p-1)$. For a
primitive polynomial, the mean order of its reduction at uniform residue
tuples is at most $D/p$: the univariate multiplicity bound extends by
induction by taking a lowest-order term of the leading coefficient in the
last variable in the earlier variables and then using the univariate bound
on that term's polynomial in the last variable.

On each residue ball translate and substitute $p$ times every variable.
The new coefficient valuation increment is at most that local order by its
unit coefficient in the original translation, and the degree of the new
primitive reduction is at most the increment because the degree-$j$
monomials gained $p^j$. Iteration gives expected increments at most
$D/p,D/p^2,\ldots$. Their increasing sum tends to the value valuation,
since on a ball modulo $p^n$ all nonconstant terms are divisible by $p^n$
and the constant agrees with the value modulo $p^n$. This proves the
bound, with probability zero for zeros.

\emph{Step 7: conclusion.} Apply this bound after the residue-ball
coefficient estimate of Step~5 with $D\le 3A$. Averaging $h$ gives
\[
\mathbb{E}[v_p(G)-w]\le 9A/|S_f|+3A/(p-1).
\]
For sufficiently large $p$, $\log_p 100\le\varepsilon/4$, so detection
requires excess at least $\varepsilon A/2$. Every contact tuple has
$v_p(G)\ge w$ by the monic expansion, so Markov's inequality gives
probability at most~$c_p$.

By the union bound, the family detects a random contact tuple with
probability at most $N_0 c_p<1$. The set of tuples that no member of the
finite family detects is open in the balls, since each condition is a
strict inequality, and the integral grid is dense there by truncating
digits. Hence some tuple of integral lifts is not detected.
\end{proof}

The restriction to the good set in Proposition~\ref{conc:small-menus}
cannot be dropped. For $p>3$ the projective Fermat cubic with affine
equation $f=z^3+y^3-1$ is smooth (its partial derivatives have no common
projective zero), and $(1,0)\in S_f$. Its own integer lift has coefficient
sup norm $1$, so the short-vector test discards it.

For this lift the single test polynomial $G=\prod_{i=1}^m f(z_i,y_i)$,
with $a_i=1$, detects every integral contact tuple as soon as
$p>3^{1/(1/10-\varepsilon)}$, because its coefficient norm is $3^m$ and
$v_p(G)-\log_p\|G\|_1$ is at least $m(1-\log_p 3)$.
\section{Limits of the auxiliary construction}\label{lim:section}

This section bounds from below the parameters of the counting argument of
Sections~\ref{gp:section}--\ref{ec:section}.  Three counts occur: the
short integral velocities at one point, the possible output indices of a
polynomial substitution, and the distinct integral points.  We bound each
from below, the third in the last subsection.  Here $\log^{\circ j}$ is the
$j$-fold iterated logarithm of \eqref{ec:Phi}.

The main conclusion is that the harmonic auxiliary construction with zero
base cost, subject to the height tests, requires $k=O(\log\log\log T)$, and that
explicit parameters attain this order.  The reason is that a strict saving
in the comparison of degrees forces the harmonic number
$\sum_{i\le m}1/i$ to exceed a constant times $k$, while the height tests
bound the harmonic number by $1+\log\log(C\log T)$ for a constant $C\ge1$.

\subsection{Resolution of a linear measurement}

Let $\Lambda\subseteq\mathbb Z^n$ be a subgroup of rank $d$, where $n\ge1$.
For radii $B_i\ge1$ put
\[
\|u\|=\max_i |u_i|/B_i,\qquad B_*=\max_i B_i,
\qquad N(t)=\#\{u\in\Lambda:\|u\|\le t\}.
\]
Fix positive integers $m_i$ with $B_*/2\le m_i B_i\le 2B_*$, and fix
$U\ge2$.  We consider rows $a$ with entries $a_i=m_i v_i$, where the
$v_i$ are integers with $1\le v_i\le A$, and ask that the row separate
the short velocities:
\begin{equation}\label{lim:resolution}
|a\cdot u|>B_*U\qquad (u\in\Lambda,\ 0<\|u\|\le U).
\end{equation}
Here $A$ bounds the multipliers $v_i$.  Its least admissible value is
comparable to the number of lattice points in the enlarged box.

\begin{proposition}\label{lim:aperture}
The least positive integer $A$ admitting a row satisfying
\eqref{lim:resolution} lies between $N(U)/(9^d(2n+1))$ and $10N(U)$.
For a nonempty finite indexed family of such lattices, with common radii
and $m_i$, ranks at most $d$ and $N(1)\le B_0$, one row with
$A=\lceil10(1+4U)^dB_0\rceil$ satisfies \eqref{lim:resolution} for at
least half of the indices.
\end{proposition}

\begin{proof}
We first prove a packing bound.  In the real span of $\Lambda$, a maximal
$t/2$-separated subset of the ball of radius $s$ has at most
$(1+4s/t)^d$ elements, since the open balls of radius $t/4$ about its
points are disjoint.  The balls of radius $t/2$ about these points cover
the ball of radius $s$, and each contains at most $N(t)$ lattice points by
subtraction.  Thus
\[
N(s)\le(1+4s/t)^dN(t)\qquad(s\ge t>0).
\]

For the lower bound, the $N(U/2)$ values $a\cdot u$ with $\|u\|\le U/2$
must be separated by more than $B_*U$, and they lie in an interval of
length at most $2nAB_*U$.  Thus $N(U/2)\le 2nA+1\le(2n+1)A$, also for
signed $v_i$ with $|v_i|\le A$ and $A\ge1$.  The packing bound with
$s=U$, $t=U/2$ gives $N(U)\le9^dN(U/2)$, which proves the lower bound.
Since $A\ge1$, this includes the case $N(U)=1$.
With several rows the analogous packing bounds the \emph{product} of the
numbers of cells of their respective resolutions, since two points in one
product cell would have an unseparated difference.

For the upper bound choose the $v_i$ uniformly and independently.  For a
fixed nonzero $z$ of norm at most $U$, conditioning off a maximizing
coordinate bounds the probability of failure by
$(1+4U/\|z\|)/A\le5U/(A\|z\|)$.  It suffices to test primitive vectors in
$\Lambda$ itself, one sign per line.  Their signed nonzero multiples are
disjoint, so $\sum_z U/\|z\|\le\sum_z 2\lfloor U/\|z\|\rfloor=N(U)-1$.
The union bound gives the first assertion.  For the family, the packing
bound gives $N(U)\le(1+4U)^dB_0$ at each index, and taking the expectation
over the family gives the second assertion.
\end{proof}

The lower bound is stated in terms of $N(U)$ itself, also when the box is
a cube.  For instance, in
$\mathbb Z^{16}$ take the saturated graph lattice with basis
$e_i+\rho e_{10+i}$ for $1\le i\le6$ and $e_i$ for $7\le i\le10$, where
$\rho$ is a positive integer.  In the cube of radius $\rho$ it has
$N(t)=(2\lfloor t\rfloor+1)^6(2\lfloor \rho t\rfloor+1)^4$, by the ten free
coordinates.

We next verify this order for the kernel of an actual matching system, the
septic matching velocities.  Let $t,c\in\mathbb Z$ with
$\Delta=t^2-4c\ne0$, let $\mathcal O=\mathbb Z[Z]/(Z^2-tZ+c)$ be the
associated quadratic order, and let $z$ denote the class of $Z$ in
$\mathcal O$.  Thus $\mathcal O=\mathbb Z\oplus\mathbb Zz$ and
$z^2=tz-c$, also when $\Delta$ is a square.  Write $[a+bz]=b$ and
$\bar z=t-z$.

In the real quadratic algebra $\mathcal O\otimes_{\mathbb Z}\mathbb R$,
let oriented rank-two lattices $L_i$, indexed modulo seven, satisfy
$L_0=\mathcal O$, $L_iL_j=L_{i+j}$ (span of products) and
$L_{-i}=\bar L_i$, with $[\bar x_i y_i]=1$ in the chosen bases.  Form three
integral tensors with labels $(1,1,2),(1,2,3),(1,3,3)$, respectively, by
$[ab\bar c']$, $[ab\bar c']$, $[abc']$.  We use actual multilinear
entries, identifying repeated symmetric entries, so that the combined
vector $x$ has $6+8+6=20$ coordinates.

In each slot take the quadratic form obtained by inserting its argument
and taking the determinant in the other slots.  Use signs $(+,+,-)$,
$(+,+,-)$, $(-,-,-)$ on the three respective lists.  Let $J_x$ be the
Jacobian of equality of these signed forms for each common label.  Let
$W_x$ be the matrix of the ten columns given by $x$ and by the
infinitesimal input actions of $E_{12},E_{21},\operatorname{diag}(1,-1)$
on each label, summed over its occurrences.

\begin{proposition}\label{lim:septic}
In this setting
\[
\operatorname{rank}J_x=\operatorname{rank}W_x=10,\qquad
[\ker_{\mathbb Z}J_x:W_x\mathbb Z^{10}]=14|\Delta|.
\]
For $R\ge1$ let $x/R$ lie in a fixed compact set on which the absolute
form discriminant and the ten-column volume at $x/R$ are bounded below by
positive constants.  For $\Lambda=\ker_{\mathbb Z}J_x$ and $B_i=R$ one has
$N(t')\asymp R^4(t')^{10}$ for $t'\ge1$.  In particular the least
admissible value of $A$ at resolution $RU$ is $\asymp R^4U^{10}$.
\end{proposition}

\begin{proof}
\emph{Step 1: the forms.}  The alternating form $[a\bar b]$ is unimodular
in each basis, and the oriented areas of the bases agree.  Multiplication
by $a$ has determinant $a\bar a$, and conjugation reverses orientation.
Expressing the remaining pairing as this alternating form after
multiplication, with one conjugation for a fixed barred slot or an
all-unbarred tensor, gives precisely the stated signs and the norm forms.
Their discriminant is $\Delta$ since the basis determinants in $1,z$ are
one.

\emph{Step 2: the action lattice.}  Consider the integral rank-ten lattice
of triples of endomorphisms $A_i$ with common trace $s$, acting by summing
over inputs and subtracting $s$ times the tensor.  Its image is tangent:
trace-zero actions preserve matching infinitesimally by determinant
covariance, dilation preserves it by homogeneity, and these span the
action over $\mathbb Q$.  Even trace gives exactly the generators of
$W_x$, since the identity triple acts by dilation.  The sublattice of
even-trace triples has index two in the domain.

\emph{Step 3: a local basis.}  At a prime $\ell$ choose $v\in L_1$ whose
norm is an $\ell$-unit.  Indeed $\mathcal O/\ell$ has at most two residue
fields, and in each the pairing $(a,b)\mapsto a\bar b$ from $L_1/\ell L_1$
is nonzero by the product hypothesis.  Choose $a$ outside the union of the
left radicals and then $b$ outside the two kernels.  Two proper subspaces
cannot cover, even in characteristic two: for incomparable subspaces add
elements exclusive to each.  Thus $a\bar b$ is a unit modulo $\ell$, so
both integral norms are units there.  Lift $a$ to $v$.

Locally $L_i=v^i\mathcal O$ for $i=1,2,3$, by multiplying back by
$\bar v^i/N(v)^i$, and $w=v^7$ is a unit of the local order.  In these
bases the first two pairings acquire unit factors $N(v)^2,N(v)^3$, and the
third becomes $[wabc']$.

\emph{Step 4: the zero-action equations.}  Over $B=\mathcal
O/\ell^l\mathcal O$ the first two zero-action equations are, by perfection
of the alternating pairing and the trace identity in dimension two,
\[
A_2(ab)=A_1(a)b+aA_1(b),\qquad A_3(ab)=A_1(a)b+aA_2(b).
\]
Setting arguments equal to one and substituting back gives exactly
$A_i=iM_u+D$, where $M_u$ is multiplication by $u=A_1(1)$ and $D$ is a
derivation.  The common trace condition says $\operatorname{Tr}u=0$ and
$s=\operatorname{tr}D$.  For $D(z)=a+bz$ the defining relation gives
$2a+tb=ta+2cb=0$.  Hence $D$ commutes with conjugation and
$[D(y)]=b[y]=s[y]$.  The third equation is $[(7uw-Dw)y]=0$ for all $y$,
that is $7u=Dw/w$, by perfection of $[xy]$.  The right side has trace zero,
as one sees by differentiating $w\bar w$.

\emph{Step 5: the local index.}  The two-by-two system for $(a,b)$ has
determinant $-\Delta$.  For $l>v_\ell(\Delta)+1$ it has
$\ell^{v_\ell(\Delta)}$ solutions, all divisible by
$\ell^{l-v_\ell(\Delta)}$, by pivoting over $\mathbb Z_\ell$ on an entry
of least valuation and clearing its row and column.  Away from seven each
solution gives one $u$.  At seven the trace-zero line has basis $z-t/2$
and the right side is divisible by seven in that line, giving seven
choices.  Thus the kernel size modulo $\ell^l$ stabilizes at
$\ell^{v_\ell(7|\Delta|)}$.

The same pivot procedure for the action matrix shows full column rank,
since a zero column after reduction to diagonal form would give unbounded
kernel size.  It also identifies this eventual size with the local index
in the saturation, each pivot contributing its valuation.  Multiplying
over primes and using the even-trace step of Step~2 gives $14|\Delta|$.

\emph{Step 6: the rank.}  The equations defining $J_x$ are the matching
equations $F=0$ of Section~\ref{glob:geometry}, possibly with redundant
linear combinations added, so $\operatorname{rank}J_x=\operatorname{rank}dF_x$.
By Step~1, $x$ satisfies $F(x)=0$ and has form discriminant $\Delta\ne0$.
Over $\mathbb C$ it therefore lies in the open orbit of
Lemma~\ref{glob:orbit}, whose tangent space $\ker dF_x$ has dimension ten.
Hence $\operatorname{rank}J_x=20-10=10$, which identifies the saturation.

\emph{Step 7: the count.}  The form discriminant has degree four in $x$
and the column volume has degree ten, so the covolume in the span is
$\asymp R^6$.  The least singular value of $W_x$ is $\gg R$ by compactness
and the volume bound.  Each of the $O(R^4)$ cosets of the column lattice
therefore contributes $O((t')^{10})$ points, by Euclidean packing in the
span.  Conversely, some translate of the half-sized box section in the span
contains at least its volume divided by the covolume many lattice points:
integrate over a fundamental domain and tile.  Its volume is
$\gg(Rt')^{10}$ by the inscribed ball.  Subtract one point and apply
Proposition~\ref{lim:aperture} with $m_i=1$.
\end{proof}

\subsection{Slicing by one measurement}

We now count the slices into which one measurement divides a set of
tuples.   Take a nonempty finite set of
distinct integral tuples solving a common polynomial system at fixed shares
in a common box $|x_i-c_i|\le B_i$, and apply
Proposition~\ref{lim:aperture} to their integral Jacobian kernels with the
shares fixed.  On the successful half, $a\cdot x$ ranges over an
interval of length at most $4nAB_*$.  Binning integers in blocks of
$\lfloor B_*\rfloor$ consecutive values gives at most $8nA+2$ cells.

Append the coordinate $z=a\cdot x-c_0$, where $c_0$ is the integer left
endpoint of the cell, and freeze $a$ and $c_0$.  Then
$0\le z<\lfloor B_*\rfloor$, and $|\dot z|\le B_*U$ forces $\dot x=0$ for
$\|\dot x\|\le U$, and then $\dot z=0$.  Suppose therefore that a
\emph{separate} rigid bound $T^{C'/k}$ holds for each such cell at
$U=T^{K_0/k}$, applied to the augmented data.  Then there are at most
$2\mu(8nA+2)T^{C'/k}$ records, where $\mu$ is the reconstruction
multiplicity.

In \eqref{ec:slices} the scale is the padded integer $T'$, so that
$U=(T')^{K_0/k}$, where $R$ and $K_0=128R^2$ are the constants of
Definition~\ref{ec:constants}.  The counter uses $m_i=\lceil B_*/B_i\rceil$
and the value of $A$ given by Lemma~\ref{gp:measurement}.  Lemma~\ref{gp:links} retains $x_i$ at
absolute radius $(T')^R$ and adds $x_i-b_i$ at radius $2B_i$ for a fixed
member $b$ of the slice.  With the links imposed, aperture $U/2$ in these
new radii suffices, since $|\dot x_i|\le 2B_i(U/2)$ at fixed shares.

The gap coordinates are handled by appended pairs.  For a selected tuple
of $k$ records from one slice, with scalar gap coordinates $x_j$ and shared
anchor $x_*$, append $(A_j,B_j)=(x_j-x_*,1)$.  Give $B_j$ radius one and
$A_j$ any radius covering the gap.  The pair satisfies the single
equation $A_j-B_j(x_j-x_*)=0$.  Scaling both entries and the associated residual
by one independent unit per pair preserves this graph when the other
equations avoid the pairs.

Consider integral velocities at the same selected tuple satisfying both
the differentiated record equations (including the measurement and any
links) and the differentiated pair equations.  Suppose that all other
appended velocities are determined by these coordinates, and that pairwise
differences in each record lie in its rigid box.  Then projection to the
shared and denominator velocities is injective on this collection.

Indeed,
subtract two velocities with equal projections.  Rigidity kills each record
difference, and then
\[
\dot A_j=(x_j-x_*)\dot B_j+\dot x_j-\dot x_*
\]
kills the remaining gap differences.  For differences in the small norm
range of Lemma~\ref{gp:first}, integrality first forces the residual
component $v=0$.  Then $\|Jw\|_\infty<(T')^{C_0}$ upgrades
$v-Jw\equiv0\pmod{(T')^{C_0}}$ to $Jw=0$.

\subsection{Harmonic concentration}

The full degree comparison rests on the concentration of a weighted sum of
exponential variables about the harmonic number.  For independent
mean-one exponential variables $E_j$ and $m\ge1$ put
\[
S_m=\sum_{j=1}^m E_j/j,\qquad h=H_m=\sum_{j=1}^m1/j,
\]
and let $\gamma=\lim_m(H_m-\log m)$ be Euler's constant.  For $0<\xi<1$
and $\delta>0$ let $m_\xi(\delta)$ be the least depth $m$ for which
$\Pr(|S_m/h-1|\le\delta)\ge\xi$.

\begin{lemma}\label{lim:law}
For $x\ge0$ one has $\Pr(S_m\le x)=(1-e^{-x})^m$.  Let $0<\xi<1$.  If
$\Pr(|S_m/h-1|\le\delta)\ge\xi$, then $\delta h\ge\xi/2$, and this
probability is at least $\xi$ whenever $\delta h\ge\pi/\sqrt{6(1-\xi)}$.
Moreover
\[
\delta\log m_\xi(\delta)\longrightarrow c_\xi,\qquad
e^{-e^{-\gamma-c_\xi}}-e^{-e^{-\gamma+c_\xi}}=\xi
\quad(\delta\downarrow0).
\]
\end{lemma}

\begin{proof}
The increasingly ordered sample of $m$ exponentials has density
$m!\exp(-\sum x_i)$ on $0<x_1<\cdots<x_m$.  Its successive differences,
starting from zero, have unit Jacobian and independent rates
$m,m-1,\ldots,1$.  Thus $S_m$ has the law of the maximum, which is the
first assertion.

The density of $S_m$ is bounded by one, by maximizing $my(1-y)^{m-1}$.
The mean is $h$ and the variance is $\sum_{j\le m} j^{-2}\le\pi^2/6$, by
Euler's evaluation $\sum_{j\ge1}j^{-2}=\pi^2/6$.  The
interval length and Chebyshev's inequality give the two bounds for
$\delta h$, respectively.

By integral comparison, $h-\log m$ decreases to a finite limit and
$\log(m+1)\le h\le1+\log m$.  At $h+x$ the distribution function tends to
$e^{-e^{-\gamma-x}}$.  The limiting symmetric band mass increases strictly
from zero to one.  For any $0<\epsilon<c_\xi$, comparison with the fixed
half-widths $c_\xi\pm\epsilon$ excludes all sufficiently large $m$ with
$\delta h\le c_\xi-\epsilon$ and admits all sufficiently large $m$ with
$\delta h\ge c_\xi+\epsilon$.  Bounded $m$ fail eventually.  For the upper
bound take $m=\lceil e^{(c_\xi+\epsilon)/\delta}\rceil$.
\end{proof}

We now set up the capped rows.  Let $p$ be prime, $P=p^m$ and $W=MP$
with $M$ a positive integer.  Digit $j$, for $0\le j\le m$, has weight
$p^j$ and energy $jp^j$.  A monomial of energy $E$ receives mass
$e^{-hE/W}$.  In an unrestricted row of positive digits (indices $j>0$)
the mass sum is
\[
\mathcal Z=\prod_{j=1}^m(1-e^{-hjp^j/W})^{-1}.
\]
By geometric summation, its normalized law has independent exponents
$a_j=\lfloor WE_j/(hjp^j)\rfloor$.  Write $Z=\sum_{j>0}p^ja_j/W$; then
$0\le S_m/h-Z\le2/M$.

The row mass $D_r$, the mass of a whole row capped at weight $W$,
satisfies the exact identity
\[
D_r/\mathcal Z=\mathbb E\big[\mathbf1_{Z\le1}\{W(1-Z)+1\}\big].
\]
Capping each row separately makes the rows independent.

Let $\Pr_{\rm cap}$ denote the normalized mass on a capped row and
$\operatorname{wt}$ its weight.  For $M\ge\max(2,m)^{100}$ put
$c=\min(e^{-2\sqrt e},(1-e^{-1/2})^3)$ and $q=c/12$.  Then
\begin{align}
c/(4h)&\le D_r/(W\mathcal Z)\le\min(3/h,e^{-1}+2/M+1/W),\label{lim:row}\\
\Pr_{\rm cap}(1-\operatorname{wt}/W\ge1/(4h))&\ge q,\qquad
\Pr(Z\le2)\ge1-e^{-2},\qquad \mathbb E e^{h|Z-1|/4}\le5.\nonumber
\end{align}

For the upper bounds, $\mathbb E(1-S_m/h)_+$ is bounded by the standard
deviation divided by $h$, and also by $\mathbb E(1-E_1)_+=e^{-1}$, by
convexity with weights $1/(jh)$.  For the lower bounds, the event
$S_m\le h-1/2$ has probability at least $c$: for $m\le3$ take every
$E_j\le1/2$, and otherwise use $(1-\sqrt e/m)^m\ge e^{-2\sqrt e}$.  On this
event each integer $0\le a_0\le W/(4h)$ leaves deficit at least $1/(4h)$,
which gives both lower bounds.

For the last two bounds, $me^{-2h}\le e^{-2}$ since
$2/j\ge\log(j/(j-1))$ for $j\ge2$.  Finally, for $u=\pm1/4$ the log moment
of $u(S_m-h)$ is
\[
\sum_j\big(-u/j-\log(1-u/j)\big)\le\sum_j u^2/j^2\le1/8
\]
by the power series.  Sum the two signs and use the rounding error.

\subsection{The charged indices and the full degree comparison}\label{lim:transfer-sub}

We now determine exactly which output indices the substitution charges.
Take $d\ge2$ independent capped rows, including $1\le b\le d$ residual
rows.  The finite chart substitutes $U^{C_0}Y+_W F$ in the residual rows
and leaves the others unchanged.  Here $U$ is the scale row, $F$ has
degree at most $d_F$ in the other rows, and $C_0\ge8$ and $d_F\ge1$ are
integers.  After the substitution, set one ordinary output residual $Y_o$
equal to the Witt unit, as in Section~\ref{aux:section}.

The \emph{admissible output set} consists of all nonnegative exponent arrays on the
$d-1$ ordinary rows and the scale satisfying
\begin{align*}
&\text{retained residual weights}\le W\text{ individually, with sum }r,\\
&\operatorname{wt}_U=C_0(r+t),\quad t\in\{0,\dots,W\},\quad
D_*=b-(r+t)/W,\\
&\text{nonresidual total weight}\le(d-b)W+d_FD_*W.
\end{align*}
These bounds follow by splitting the weight of each addition digit between
the scaled residual and $F$: at most $D_*W$ is assigned to $F$, and $t$ is
the weight assigned to the omitted scaled row.  Digit homogeneity is as in
Section~\ref{aux:section}.

With $D_+=\sum_{i\ {\rm ordinary}}(1-Z_i)_+$ one has $D_*\le1+D_+$.
Subtracting positive weights bounds the total ordinary base weight by
$W[D_++d_F(1+D_+)]$.  We charge all indices with $D_*>D$ or $Z_U>2$.  For
$D=2$ these are contained in the \emph{larger mask}, defined by $D_+>1$ or
$Z_U>2$, on the admissible output set.

For $b=b_F$ the unshifted scale base exponent is
$\beta=C_0(b-D_*)W-WZ_U$.  Thus the exact finite negative-base test after
the shift in \eqref{aux:charts} is
\[
\beta<C_0(b-D_f)W
\quad\Longleftrightarrow\quad D_*+Z_U/C_0>D_f,
\qquad D_f=2+2/C_0.
\]
In particular $D_*>D_f$ suffices, and the exact test implies $D_*>2$ or
$Z_U>2$.  The actual map of Lemma~\ref{aux:support} uses the larger mask
on the union of basis supports, stacking both chart projections on the
same input space.

At infinity we use the unsheared chart.  There the ordinary weights are
at most $W$ separately, the signed total scale weight is $\sum e_i t_i$
with $t_i$ the ordinary weights including an omitted weight in $[0,W]$
and $|e_i|\le C_1 k$, and only the scale base is allowed to be negative.
The following proposition compares the charged mass with the input mass
$D_r^d$ in both directions.

\begin{proposition}\label{lim:integrated}
Suppose $M\ge\max(2,m)^{100}$ or $m=M=1$, with the same numerical constant
$q$ in either case.  If $D\ge0$, $b-1\ge100/q^2$ and
$h\le qb/(32(D+1))$, then the charged finite mass alone exceeds $D_r^d$.
Conversely, for $M\ge\max(2,m)^{100}$, $D=2$, $d\asymp b\asymp k$ and fixed
$d_F,C_0,C_1$, the larger mask on the admissible output sets of both charts together has mass less
than $D_r^d$ once $h/d$ is large enough.
\end{proposition}

\begin{proof}
\emph{Step 1: the lower bound for large $M$.}  Take the product capped law
in the $d-1$ ordinary rows.  Except on a set of probability at most
$4/(q^2(b-1))$, the retained residual deficit sum is at least
$q(b-1)/(8h)>D$: count the rows of deficit at least $1/(4h)$ and use
independence and Chebyshev's inequality.  For every such choice and any
scale positive tuple of weight $w_+\le2W$, take every integer $t$ between
$W/4$ and $3W/4$ and fill the scale base with $C_0(r+t)-w_+\ge0$.  This
gives at least $W/2-1$ distinct choices and retains the scale congruence.
Dividing by the input mass gives the lower bound
\[
\left(1-\frac4{q^2(b-1)}\right)
\frac{(1/2-1/W)(1-e^{-2})}{e^{-1}+2/M+1/W}>1
\]
by $M\ge2^{100}$.

\emph{Step 2: the case $m=M=1$.}  For the convention $M=m^{100}$ this is
the only missing case.  Then $W=p$ and $D_r=W+1+e^{-1}$.  A capped row has
probability at least $1/4$ of deficit at least $1/2$, by taking no
positive digit and base at most $W/2$, so the same good-event estimate
works.  Use scale first exponents $0,1,2$ and all $0\le t\le W$ when
$r\ge W/4$.  This last condition fails with probability at most
$(3/4)^{b-1}$, since a residual base in $[W/2,W]$ with no positive digit
has probability at least $1/4$.  Thus uniformly the ratio is at least
\[
0.95(W+1)(1+e^{-1}+e^{-2})/(W+1+e^{-1})>1.
\]

\emph{Step 3: the converse.}  Put $n=d-1$ and $B=e(d_F+2)$.  At given
positive digits the number of ordinary bases is at most
$(BW(1+D_+)/n)^n$, by counting weak compositions with slack and using
$n!\ge(n/e)^n$ and $W\ge n$.  The two intervals of scale weights give at
most $Jd^2W$ base options altogether, with $J=C_0+2C_1k/d+2$.  Under the
unrestricted positive laws, when $h\ge8n$,
\[
\mathbb E[(1+D_+)^n\mathbf1_{\{D_+>1\}\cup\{Z_U>2\}}]
\le 5^n e^{-h/8}+5^{n+1}e^{-h/4}.
\]
Indeed $(1+D_+)^n\le e^{hD_+/8}$.  On the first event insert
$e^{h(D_+-1)/8}$, and for the second use independence.  The ratio is
therefore at most
\[
6Jd^2(4h/c)\left(20Bh/(cn)\right)^n e^{-h/8}.
\]
For large $h/d$, the term $-h/8$ in the logarithm of this ratio
outweighs the remaining terms $n\log(h/n)+O(n+\log(dh))$.
\end{proof}

The mass comparison is the integrated form of a count comparison.  For a
filtered matrix whose terms never increase energy, injectivity would imply
that the input count at each cutoff $a$ is at most the stacked output
count there.  Integration against $(h/W)e^{-ha/W}\,da$ gives the mass
comparison.  Thus a strict saving gives a common kernel for both charts.

For the charts of Section~\ref{aux:section}, the digit calculation there
proves this filtration property, and the restoration argument there uses
$p\nmid C_0k$ and a residual of infinite exponent $k$.  That argument
imposes unit symmetry in the unnormalized regularity space.  For $M=m^{100}$,
$d\asymp b\asymp k$ and fixed chart constants, the least depth giving a
strict saving for the integrated admissible output sets with the larger mask at
deficit $2$ therefore has $\log m\asymp k$, by
Proposition~\ref{lim:integrated}.

\subsection{An obstruction at every cutoff}

Proposition~\ref{lim:integrated} concerns the integrated comparison.  A
stronger conclusion holds at each individual cutoff when the admissible
output set admits the transfers of weight suggested by the product
$B_jx_j$.  In this subsection degrees are divided by $W$, so the mesh in digit $j$ is
$h_j=p^j/W$.  We allow a nonnegative cost $c_{ij}$ per unit of normalized
degree in slot $j>0$ of row $i$ and zero base cost, and we sum these costs
with multiplicities in degree units.  With $c_{ij}=j$ the total cost is the
energy divided by $W$.

\begin{definition}\label{lim:transfer}
The admissible output set and the costs \emph{admit transfers along $r_0$
triples} if the following two conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Outside the omitted residual row $o$ there are $r_0$ disjoint triples of
rows $(R,B,X)$, each consisting of one residual and two nonresidual rows,
for which the admissible output set of the finite chart allows the degrees
\begin{equation}\label{lim:triple}
0\le u\le1,\qquad 0\le v,w\le2-u,\qquad |v-w|\le1
\end{equation}
respectively.  The scale rule above is allowed for any omitted degree in
$[0,1]$ on the base mesh and any positive scale digits of degree at most
one with nonnegative resulting base, and the admissible set contains the
Cartesian product of the indicated choices over the $r_0$ disjoint
triples, with this common scale rule and with the remaining ordinary rows
capped individually at one.
\item The costs satisfy $c_{R,i+j}\ge c_{R,i}+c_{R,j}$ for $i,j\ge1$, $i+j\le m$, as well as
$c_{B,j},c_{X,j}\le c_{R,j}$ and $c_{U,j}\le c_{o,j}$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{lim:cutoff}
Suppose that $M\ge\max(2,m)^{100}$ and that the admissible output set and
the costs admit transfers along $r_0$ triples
(Definition~\ref{lim:transfer}).  If
\[
r_0\ge\lceil10000h\rceil,\qquad D<2^{-27}r_0/h,
\]
then at every cost cutoff $a\ge0$ the number of finite indices with
$D_*>D$ up to that cutoff is at least $e^{r_0/200}$ times the number of
capped inputs up to it.  The same holds with any common exponential tilt
of nonnegative rate, with or without the cutoff.
\end{theorem}

The triples \eqref{lim:triple} lie in the admissible output set defined above
for $d_F\ge2$.  Indeed $\tau=\max(0,v-1,w-1)\le\min(1-u,v,w)$, so
$(u+\tau,v-\tau,w-\tau)$ is capped.  The total nonresidual excess is at
most twice the residual deficit, and summing the deficits and transfers
over the $r_0$ disjoint triples verifies condition~(i) of Definition~\ref{lim:transfer}
for that set as well.  In the gap graph one can take at least
$k-1$ such triples, using the distinct record coordinates in the gaps.

\begin{proof}
\emph{Step 1: a continuous row.}  For a list $a_1,\ldots,a_J\ge0$ of
tilted costs put
\[
F(t)=\int_{x_i\ge0,\ \sum_{i=0}^J x_i\le t}
e^{-\sum_{j=1}^J a_j x_j}\,dx,\qquad g=(\log F)'.
\]
Integration in the base variable gives a positive-part factor, so $F$ is
convex and increasing.  It is log-concave on $t>0$.  Indeed, start with
$F=t$; appending a cost $b$ gives $G(t)=\int_0^t e^{-bu}F(t-u)\,du$.  Then
$G/F$ increases by log-concavity of $F$, and $G'/G=F/G-b$ decreases.

In particular, appending entries weakly increases $F(1+\delta)/F(1)$.  So
does decreasing a cost $b$ by $s\in[0,b]$.  To see this, put that entry
last and observe that the ratio of the new to the old integral is the
expectation of $e^{su}$ under the density proportional to $e^{-bu}F(t-u)$
on $[0,t]$.  As $t$ increases, the ratio of densities on the old interval
increases in $u$ by log-concavity, and the extra support is on the right.
The expectation increases by nonnegative covariance of increasing
functions (integrate the product of their differences at two independent
draws).  Also $g(1)\ge1$ by convexity and $F(0)=0$, and $0\le(1/g)'\le1$
by log-concavity and convexity.

\emph{Step 2: the tilt inequality.}  For a superadditive list of length
$J\le m$, we claim that some $2^{-26}/h\le\delta\le1/20$ gives
\begin{equation}\label{lim:tilt}
\log\frac{F(1-\delta)}{F(1)}+
2(1-\delta)\log\frac{F(1+\delta)}{F(1)}>0.03.
\end{equation}
Define $\alpha=\alpha(t)>0$ uniquely by
\[
t=2/\alpha+\sum_j(\alpha+a_j)^{-1},\qquad
V=2/\alpha^2+\sum_j(\alpha+a_j)^{-2},\qquad \alpha'=-1/V.
\]
If $l$ entries are at most $\alpha$, they form a prefix, and for $j>l$,
$a_j\ge\lfloor j/(l+1)\rfloor a_{l+1}\ge j\alpha/(2(l+1))$.  Thus
$t\le4(l+1)h/\alpha$ and $V\ge(l+1)/(4\alpha^2)\ge t/(16h\alpha)$.

Consider the sum of independent exponentials of rates
$\alpha,\alpha,\alpha+a_j$ (two copies of $\alpha$ and one rate per
entry).  It has mean $t$, variance $V$ and density proportional to
$e^{-\alpha y}F(y)$, by integrating out one summand.  For its centered
version $Z'$ the fourth moment is at most $9V^2$: the individual centered
fourth moments are nine times the squared variances by direct
integration, and the cross terms are six times products of variances.
H\"older's inequality gives
$V\le(\mathbb E|Z'|)^{2/3}(\mathbb E(Z')^4)^{1/3}$, so each of the two
one-sided first moments is at least $\sqrt V/6$.

If the log-density slope $s=g(t)-\alpha$ is positive, shifting points
below the mean to the left by $u$ reduces the density by a factor at most
$e^{-su}$, by concavity.  Integrating gives $\Pr(Z'\le-u)\le e^{-su}$, and
hence the negative-part mean is at most $1/s$.  For a negative slope use
the right tail.  Consequently
\[
|g(t)-\alpha(t)|\le6/\sqrt V\le34\sqrt{h\alpha(t)}\qquad(t\ge1/2).
\]

If $\alpha(1)\ge2^{20}h$, take $\delta=1/(1000h)$.  On this band
$|(\log\alpha)'|\le32h$, hence $\alpha(t)/\alpha(1)$ lies between
$e^{-0.032}$ and $e^{0.032}$, and $g(t)/\alpha(1)$ between $0.9$ and
$1.1$.  Integrating gives at least
$(2\cdot0.95\cdot0.9-1.1)\delta\alpha(1)>0.03$ in \eqref{lim:tilt}.
Otherwise $1\le g(1)<2^{21}h$.  Take $\delta=1/(20g(1))$; the bound on
$(1/g)'$ gives the lower estimate $(2\cdot0.95/1.05-1/0.95)/20>0.03$.  Both
choices lie in the claimed interval.

\emph{Step 3: continuous triples.}  Use $n$ triples of continuous rows,
each with a base variable.  The residual retains a prefix of its positive
slots, and the others retain at least that prefix, possibly with
additional slots.  Let $N$ be the total dimension, $I$ the product of the
unit row simplices and $\mathcal K$ the product of the regions
\[
\exists\delta\in[2^{-26}/h,1/20]:\quad
u\le1-\delta,\quad v,w\le1+\delta,\quad |v-w|\le1
\]
in nonnegative coordinates, where $u,v,w$ are the row sums.  Denote the
total linear cost by $Q_c$.

For each tilt $\lambda\ge0$, apply \eqref{lim:tilt} in each residual with
costs $\lambda c_{R,j}$.  If $R_*=F(1+\delta)/F(1)$ there, each other row
has ratio at least $R_*$, by the monotonicities of Step~1.  In units of
its mass up to one, its interval $[\delta,1]$ has mass at least
$1-\delta$, by convexity.  Admit three cases: both sums at most one; one
sum in $(1,1+\delta]$ with the other in $[\delta,1]$; or both sums in
$(1,1+\delta]$.  These satisfy the difference constraint and give combined
ratio at least $[1+(1-\delta)(R_*-1)]^2\ge R_*^{2(1-\delta)}$, by the
weighted arithmetic-geometric mean inequality.  Therefore
\[
\int_{\mathcal K} e^{-\lambda Q_c}\ge e^{0.03n}\int_I e^{-\lambda Q_c}.
\]
For $0<\epsilon<1/10$ the same comparison on
$\mathcal K'=(1-4\epsilon)\mathcal K$ and $I'=(1+\epsilon)I$ loses at most
a factor $e^{9\epsilon N}$, by scaling and nonnegativity of the cost.

\emph{Step 4: hard cutoffs.}  The volume of a compact convex set cut by a
linear inequality is log-concave in the cutoff where it is positive.
Indeed, for nonempty compact convex sets $P_0,P_1\subset\mathbb R^N$ and
$0<\theta<1$ the Brunn--Minkowski
inequality~\cite[Theorem~4.1, inequality~(10)]{gardner-2002} and the
arithmetic-geometric mean inequality give
\[
|(1-\theta)P_0+\theta P_1|\ge|P_0|^{1-\theta}|P_1|^\theta.
\]
Interpolated sublevel sets are contained in the sublevel set of the
interpolated cutoff, which gives the log-concavity.

In particular $V(t)=|\mathcal K'\cap\{Q_c\le t\}|$ is log-concave, since
$\mathcal K$ is a projection of a polytope defined by linear inequalities.
It contains the origin, so $V(bt)\le b^N V(t)$ for $b\ge1$.

At $a>0$
choose a supporting slope $\lambda$ of $\log V$; monotonicity and dilation
give $0\le\lambda\le N/a$.  For $\lambda>0$,
\[
\int_{\mathcal K'}e^{-\lambda Q_c}=\int_0^\infty\lambda e^{-\lambda t}V(t)\,dt
\le(2N+2)e^{-\lambda a}V(a).
\]
Indeed, up to $t_0=2N/\lambda$ use $V(t)\le V(a)e^{\lambda(t-a)}$, and
beyond it $V(t)\le V(t_0)(t/t_0)^N\le V(t_0)e^{\lambda(t-t_0)/2}$.  For
$\lambda=0$ one has $V(a)=|\mathcal K'|$.  Bounding the integral on $I'$
from below on the enlarged sublevel set now gives
\begin{equation}\label{lim:volume}
\frac{V(a)}{|I'\cap\{Q_c\le(1+m\epsilon)a\}|}
\ge \frac{\exp(0.03n-(9+m)\epsilon N)}{2N+2}.
\end{equation}

\emph{Step 5: rounding with arbitrarily large costs.}  Partition the
triples into blocks of sizes $s$ between $\lceil10000h\rceil$ and twice
that number, merging a short final block.  In one block put
$A=\max(2,m)^{18}$ and $\epsilon=1/A$.  Let $a$ denote the remaining
cutoff, initially the given one.  While a free mesh step costs $c_{ij}h_j>a/(3sA)$,
choose the largest such cost, breaking ties in favor of residuals and
then by a fixed order of the slots.

Branch on its integer exponent, keeping only
branches realized by capped inputs, and subtract its cost from $a$.  If any
row in that triple now has fixed degree exceeding $\epsilon$, fix all
remaining entries of the triple by branching too, subtract their costs,
and retire that triple.  Copy all fixed entries unchanged on output.
Different leaves remain disjoint by their first different fixed entry.

Each step selected by the cost rule has exponent at most $3sA$ (zero if
$a=0$).  Their combined degree, excluding completions, is at most
$9s^2mA/M$, since each mesh is at most $1/M$.  Fewer than $s/2$ triples
retire, since $9smA^2/M\le9\cdot20002 m^2/\max(2,m)^{64}<1/2$.  In the
$n\ge s/2$ continuing triples the free residual slots form a prefix, by
superadditivity and increasing meshes.  Each other row retains at least
this prefix, by domination and the tie rule, and the bases of all these rows are free.

At a leaf attach to each free input point its right half-open mesh box in
degree coordinates.  Its volume is the product $\Delta_0$ of the free
meshes.  Each row increases by at most $2/M\le\epsilon$, and the cost by at
most $3sm\cdot a/(3sA)=m\epsilon a$.  Thus the input count times
$\Delta_0$ is at most the denominator volume in \eqref{lim:volume}.

Round the numerator region down and restore the fixed entries.  The cost
stays at most the original cutoff.  The shrinkage
$1-4\epsilon$ absorbs the fixed degree, at most $\epsilon$, in each
continuing row, so $u\le1-\delta$ and $v,w\le1+\delta$, and the difference
is at most $1-4\epsilon+2\epsilon\le1$.  Each output has preimage volume at
most $\Delta_0$.  For $a=0$ the free costs are zero, so apply the volume
calculation at cutoff one.  Since $N\le3n(m+1)$,
\[
(9+m)\epsilon N/n\le3(m+1)(m+9)/\max(2,m)^{18}<0.001,
\qquad \log(2N+2)/n<0.003,
\]
using $2N+2\le8n(m+1)$ and $n\ge5000h\ge5000\log(m+1)$.  This gives ratio
at least $e^{0.02n}\ge e^{s/200}$ and residual deficit at least
$n2^{-26}/h\ge2^{-27}s/h$ in the block.  Sum over the leaves.

\emph{Step 6: assembling the blocks.}  The cutoff comparisons multiply:
hold the other blocks fixed and replace one block at a time at the
remaining cutoff, taking counts at negative cutoffs to be zero.  Fix the
unused rows also, including $o$.  Use the weight of $o$ as $t$ in the
scale rule, copy its positive digits into the scale, and fill the scale
base with $C_0(r+t)$ minus their weight.  This is nonnegative, costs no
more, and is injective given the ordinary outputs, since the scale total
recovers $t$ and then the omitted base.  The total deficit exceeds $D$.
This proves the count comparison.  For a positive tilt rate, integrate it
against $\lambda e^{-\lambda a}\,da$, adding the terminal count times
$e^{-\lambda a_*}$ if stopping at $a_*$.  Zero tilt is immediate.
\end{proof}

\subsection{Actual coefficient maps}

We now give contrasting results for actual projections.  In this
subsection we work over $\overline{\mathbb F}_p$ and use Witt arithmetic
in row expressions.  The order of a polynomial in a set of rows is the
minimum total weight there on its support, and its degree is the maximum.
Recall that addition at slot $j$ is ordinary addition there plus
lower-slot terms, and that multiplication by a fixed unit is triangular,
with diagonal its base to the power $p^j$.  We use the digit
homogeneities of Section~\ref{aux:section}.

The first result concerns a variable anchor.  On the full space of
polynomials capped at $W$ in each row, suppose that the finite shear has
$k$ gap translations $A_i-B_i(x_i-T_*)$, with a common independent anchor
row $T_*$ and independent denominator rows $B_i$.  Here $A_i,B_i,x_i$ are
nonresidual rows distinct from the anchor, and all translations use only
nonresiduals.  For $D_f\ge0$ with integral shift, project
\[
U_0^{-C_0(b-D_f)W} Q(U^{C_0}Y+_W F,Z)
\]
onto negative base powers of $U_0$, without any output caps.  For nonzero
$Q$ in the kernel of this projection, let $a_{ij}$ be the greatest
exponent tuple in the gap residuals, ordered lexicographically by
descending slot and then by row.

\begin{proposition}\label{lim:anchor}
For nonzero $Q$ in the kernel,
\[
c_j=p^j\sum_i a_{ij}/W\le1+D_f,\qquad \sum_{j=0}^m c_j\ge k-D_f.
\]
Thus the projection is injective if $k>D_f+(m+1)(1+D_f)$, and in any case
on input energy cutoffs strictly below
$W\sum_{l=1}^m(k-D_f-l(1+D_f))_+$.
\end{proposition}

\begin{proof}
\emph{Step 1: the sum bound.}  Set $U=[u]=(u,0,\ldots,0)$ for an
indeterminate $u$.  Each translated monomial acquires $u$ to the power
$C_0$ times its residual weight before the shift.  Thus the translated
polynomial has residual order at least $(b-D_f)W$.  Each nongap residual
still has degree at most $W$, so the gap order is at least $(k-D_f)W$.
Undo the nongap translations, which introduce no gap variables.

Over the
fraction field in all rows other than the gaps and the anchor put
\[
\widetilde Q(H,T_*)=Q\big((A_i-B_ix_i+B_iH_i)_{i\le k},T_*,\ldots\big).
\]
The $B_i$ are units there.  Triangularity preserves the greatest tuple.
The polynomial $\widetilde Q$ retains each cap in $H,T_*$, and $\widetilde Q((H_i+T_*)_i,T_*)$
has the same leading tuple and gap order at least $(k-D_f)W$.  This gives
the sum bound.

\emph{Step 2: one slot.}  Fix $j$ and write $[z]_j$ for the single-slot
row.  With an independent generic row $S$ form
$\widetilde Q_j(H,z)=\widetilde Q((H_i+S)_i,S+[z]_j)$.  It has degree at most
$\lfloor W/p^j\rfloor$ in $z$ by addition homogeneity, and its greatest
gap tuple is still $a$ (already at $z=0$).  By associativity
$\widetilde Q_j((H_i+[z]_j)_i,z)$ has gap order at least $(k-D_f)W$.

Extract the coefficient with all slots other than $j$ fixed at their
exponents in $a$, leaving $G(y,z)$ with $y_i=H_{i,j}$.  This coefficient
is nonzero.  The translated coefficient is exactly $G((y_i+z)_i,z)$: the
upper tuple was maximal, so no nondiagonal term there contributes, the
lower slots do not change, and the $j$-th slot adds $z$ ordinarily.

\emph{Step 3: order against degree.}  Set $b_i'=\sum_{l\ne j}p^la_{il}$,
$n_i=\lfloor(W-b_i')/p^j\rfloor$ and $N=\sum_i n_i$.  The individual
degrees of $G$ in $y_i$ are at most $n_i$, and the translated $y$-order is
at least $N-D_fW/p^j$.  For each nonzero total homogeneous component of
degree $l$ the same order condition holds, since the substitution is
linear homogeneous.  At $z=1$ the component becomes a nonzero polynomial
$g(y)$ vanishing at $\mathbf1$ to that order, with all degrees in total at
least $l-\lfloor W/p^j\rfloor$.

The reciprocal $\prod_i y_i^{n_i}g((1/y_i)_i)$ has the same vanishing order,
by local invertibility, and degree at most $N-l+\lfloor W/p^j\rfloor$.
Order cannot exceed degree, which proves $l\le(1+D_f)W/p^j$.  This bounds
$c_j$.  Finally, the leading gap tuple alone has energy
$W\sum_{l=1}^m\sum_{j\ge l}c_j$.
\end{proof}

In contrast with the harmonic depth of the admissible output sets, a polynomial depth
suffices for affine translations.  Take $d\ge2$ independent rows, of which
$1\le b\le d$ are residual, with $m\ge128d^3$, $p>100dm+1$ and $P=p^m$.
Consider the monomial span with individual caps $P$, residual order at
least $(b-1)P$, and only digits $0,\ldots,m-1$.

\begin{proposition}\label{lim:affine}
On this span, an integral affine linear translation of residuals by
nonresiduals followed by extraction of residual weights below $(b-1)P$ has
rank less than half the dimension of this nonzero space.  The same holds
on a nonzero subspace if the translations are integral affine linear
combinations of $c$ integral multi-affine polynomials on disjoint
nonresidual blocks, each nonconstant modulo $p$, with $b+c\ge2$.
\end{proposition}

\begin{proof}
Put $h_j=p^j/P$ for $0\le j<m$ and $\epsilon=\sum h_j<1/(p-1)$.  The number
$A$ of capped one-row arrays is at least $V=(m!\prod h_j)^{-1}$, since the
right mesh boxes cover the unit simplex.  Before residual order is
restricted the dimension is $A^d$.  Affine substitution preserves the total
upper weight bound $dP$ and uses no higher digits.  Both the number of
dimensions removed and the output rank are at most the number $N_-$ of
exponent arrays of total normalized weight at most $d$ and residual weight
below $b-1$, without individual caps.

Their mesh boxes have coordinate sum $t\le d(1+\epsilon)$ and residual sum
$u\le b-1+b\epsilon$.  Bound the indicator of their union on the orthant
by $\exp(m[d(1+\epsilon)-t]+mx[b-1+b\epsilon-u])$, where $x=1/(2b)$.
Integrating each coordinate and dividing by the box volume and by $V^d$
gives
\[
\frac{N_-}{A^d}\le(m!e^m/m^m)^d
\exp\{m[(d+xb)\epsilon+b(x-\log(1+x))-x]\}.
\]
The logarithm of the ratio is at most $d(1+\log m)+1-m/(4d)<-\log4$.  For
this use integral comparison for $\log(m!)$, the bound
$x-\log(1+x)\le x^2/2$ and $m(d+xb)\epsilon<1$; the bound decreases from
$m=128d^3$, where $\log128<5$ and $\log d\le d$ suffice.  Thus more than
$3A^d/4$ dimensions remain and the rank is below $A^d/4$.

For blocks, apply the linear case to $b+c\le d$ formal rows.  Substituting
the block polynomials preserves every cap, by separate digit homogeneity,
multi-affinity and disjointness.  The substitution is injective: in each
block specialize all but one variable to Boolean constants making its
linear coefficient nonzero modulo $p$ (successive linear interpolation
detects a nonzero multi-affine coefficient).  The resulting affine Witt
maps have unit slopes.  Extraction of residual weights commutes with this pullback.
\end{proof}

The projection of Proposition~\ref{lim:affine} tests two orders on one
input.  Overlaps and shared degrees change the bound, as the following
example with one measured copy shows.  Take independent private rows
$v_1,v_2,v_z$, common rows $u_1,u_2,u_z,a_1,a_2,c_0,S_1$ and residuals
$Y_1,Y_2$.  Write $x_i=v_i+u_i$ and translate by $(C_1-S_1,C_2+c_0)$, where
$C_1=x_1^2-x_2$ and $C_2=v_z+u_z-a_1x_1-a_2x_2$.

For a nonzero polynomial $Q$ capped at $P$ separately in private and
residual rows, let $d_1$ and $d_2$ be $2P$ minus the residual order before
and after translation, respectively, and let $D_Q$ be the largest
individual common degree.  Then
\[
d_1+d_2+\deg_{\{S_1,c_0\}}Q\ge2P,\qquad
\max(d_1+d_2,D_Q)\ge2P/3.
\]
Indeed, over the fraction field in the other nonresiduals change
coordinates to $S_1=C_1-Y_1+V_1$ and $c_0=Y_2-V_2-C_2$.  This change is
invertible with $Y$ fixed.  The resulting polynomial has $Y$-order at least
$2P-d_1$ and, written instead as the translated polynomial at $V$, also
$V$-order at least $2P-d_2$.  Its joint degree is at most
$2P+\deg_{\{S_1,c_0\}}Q$, since Witt addition and subtraction are
homogeneous.

\subsection{The numerical height ceiling}

The height tests bound the harmonic number $h$, and with it the number $k$
of copies.  Let $L=\log T\ge e$, and suppose the height tests include
\begin{equation}\label{lim:height}
Y\ge256(m+1),\quad \nu\ge m+1,\qquad
Y^{2^{35}\nu}\le H_{\rm at}\le CLY^2
\end{equation}
with $C\ge1$ fixed.  When the scale is the padded integer $T'$, read $T'$
for $T$.

The test $H_{\rm at}\ge8Y^{2^{35}\nu}$, the range condition
\eqref{wt:range} with the factor $8$ of \cite[Theorem~3.5]{fang-tang-2026},
is stronger than
$H_{\rm at}\ge\max(Y^{2^{35}\nu},8Y^{2^{13}\nu})$.  The estimate
\eqref{lim:height} drops the front factor $8$, and the construction below
meets the stronger test.

The upper bound in \eqref{lim:height} follows
when $H_{\rm at}/Y^2\le\eta L/(8\kappa)$ is required in the second family,
where $0<\eta\le1$ and $\kappa\ge1$.  Directly,
\[
\log(CL)\ge(2^{35}\nu-2)\log Y\gg(m+1)\log(m+1),\qquad
h\le1+\log\log(CL).
\]

Thus, in the cap range of Proposition~\ref{lim:integrated}, an integrated
saving on the admissible output sets with $b\asymp k$ and bounded $D\ge0$ requires
$k=O(\log\log\log T)$.  Let $D\ge0$ and $r_0\ge k-1$, and retain the mesh,
transfer and cost assumptions of Theorem~\ref{lim:cutoff}.  Then a strict
saving on the admissible output set at a single nonnegative cutoff
requires
\[
h\ge\frac{k-1}{\max(10001,2^{27}D)},
\]
because at least one of the two numerical hypotheses of that theorem must
fail.  If the enlargement also requires $K_0\ge c'(1+D)$ with $c'>0$, then
uniformly in $D$ we obtain $K_0/k\ge c'/[1+2^{27}(1+\log\log(CL))]$.

Explicit parameters attain the order $k\asymp\log\log\log T$ under the numerical
tests.  Fix $R\ge10^6$, let $k\ge10R^6$ and $3k\le d\le Rk$, and use the
parameters of Section~\ref{ex:section},
\begin{align*}
m&=2^{R^4k},\quad n=m+1,\quad M=m^{100},\quad D_0=dM+1,\\
\kappa&=(knD_0+2)^{kn+2},\quad \eta=(20k\kappa)^{-10k},\quad
s=(d-2k)M+2,\\
a_{\rm at}&=m^{105},\quad \nu=(s+3)^2a_{\rm at}n,\qquad
Y=m^{1000}(20k\kappa)^{20k},\quad H_{\rm at}=m^{120}L.
\end{align*}

Here $h\ge R^4k\log2$.  For $d_F\le R$, $C_0=R^3$ and $C_1=2R$ the upper
ratio in Proposition~\ref{lim:integrated} is below one.  For example, put
$x=h/(d-1)\ge R^3/2$.  Then $20B/c\le10^5R$, $J\le2R^3$,
$\log(10^5Rx)\le x/32$ and $\log(6Jd^2(4h/c))\le h/32$, by $d\le h$,
$R\le h^{1/3}$ and $h\ge10^{18}$.  Also $D_0\le m^{101}$,
$s+3\le m^{102}$ and $\nu\le m^{320}$, while $kn+2\le m^2$ and
$knD_0+2\le m^{104}$ give $\log\kappa\le m^4$ and $\log Y\le m^7$.
Therefore, if $\log L\ge m^{1000}$,
\[
\log8+2^{35}\nu\log Y\le m^{330}<\log L,\qquad
H_{\rm at}/Y^2\le\eta L/(8\kappa)\le ML,
\]
the latter by $Y=m^{1000}\eta^{-2}$.

Both arithmetic surpluses thus suffice, given the record and frame
hypotheses of the two families.  Taking
$k=\lfloor\log\log\log T/(1000R^4\log2)\rfloor$ meets the numerical threshold
$\log L\ge m^{1000}$ as soon as this integer is at least $10R^6$.  The
schedule \eqref{gp:parameters} of the common-box counter takes the
denominator $C_{14}=1000R^4$, without the factor $\log2$, which leaves
room for the atlas width and the surplus margins of the counter.  The denominator
$1000R^4\log 2$ refers only to the numerical threshold above.

An independent constraint holds if one retains $s>(d-2k)M+1$,
$d-2k\ge k$, $Y\ge a_{\rm at}>s$ and $\nu=(s+3)^2a_{\rm at}(m+1)$.
Substitution in \eqref{lim:height} gives
\[
\log(CL)\ge(2^{35}(kM)^3(m+1)-2)\log(kM).
\]
For the exact variable-anchor test, $D_f=2+2/C_0\le4$.  A nonzero kernel
then requires $m\ge(k-9)/5\ge k/10$ for $k\ge18$, by
Proposition~\ref{lim:anchor}.  If also $M\ge m^{100}$, then
$\log(CL)\ge10^{-301}k^{304}\log k$.  Thus, while these tests are
retained, an improvement of the rank estimate alone does not allow
$k\asymp\log\log T$.

For fixed $K_0>0$ and $U=T^{K_0/k}$, the least admissible $A$ for one row
at the numerical optimum in Proposition~\ref{lim:septic}, apart from the
fourth power of the box radius, is $U^{10}=\exp(\Theta(L/\log\log\log T))$ up to
constant factors, and one row of this size serves for all $T$.

\subsection{A lower bound for records themselves}

The last count is that of records.  Let $J_0,B_0\ge0$, and take a finite
batch of integral solutions in one common box at fixed shares.  Suppose
that each tuple occurs with multiplicity at most $J_0$, and that at every
solution there are at most $B_0$ integral velocities at fixed shares in the
box of the same radii centered at zero.  Suppose further that $h_0$
designated coordinates divide fixed nonzero integers $N_i$ with
$|N_i|\le T^A$, where $A\ge1$, and that after these coordinates are fixed
the equations are affine linear in the other $d_0$ coordinates.

\begin{proposition}\label{lim:divisor}
In this setting, for $L=\log T\ge e^{16}$ the number of records is at most
\[
J_0\,2^{d_0+h_0}B_0
\exp\!\left((1+2A\log2)h_0\frac{L}{\log L}\right).
\]
For $xy=N$ with $1\le N\le T$ and multiplicity one, the limsup as
$T\to\infty$, over nonempty batches, boxes and such shares, of
$\log(\#\mathrm{records}/B_0)/(L/\log L)$ is $\log2$.
\end{proposition}

\begin{proof}
\emph{Step 1: reduction to divisors.}  For an empty batch the claimed upper
bound is nonnegative, so it holds.  Otherwise $J_0\ge1$, since some tuple
occurs, and $B_0\ge1$, since the zero velocity is always admissible.  In
particular the logarithm in the limsup is defined.

For each
specialization split every remaining interval at its midpoint, assigning a
tie to just one half.  In each nonempty product of halves subtract a fixed
solution.  The differences have coordinates bounded by the radii and lie
in the differential kernel at that solution, by affine linearity, with the
designated coordinates and shares fixed.  This gives $2^{d_0}B_0$ tuples
per specialization.  Each divisor coordinate has at most $2\tau(|N_i|)$
possibilities, where $\tau(n)$ is the number of positive divisors
of $n$.

\emph{Step 2: the divisor bound.}  For $n=\prod p^{e_p}\le e^{AL}$ and
$z>1$ put $\sigma=\log2/\log z$.  For $p>z$ one has
$e_p+1\le2^{e_p}\le p^{\sigma e_p}$, and for smaller primes summing the
geometric series gives $e_p+1\le p^{\sigma e_p}/(1-p^{-\sigma})$.  Hence
\[
\log\tau(n)\le\sigma AL+z\log(1/(1-2^{-\sigma})).
\]
For $z=\sqrt L$ the last logarithm is at most
$\log(\log L/(\log2)^2)\le\log L$, by $1-e^{-x}\ge x/2$ on $[0,1]$.  Since
$(\log L)^2\le\sqrt L$ on the stated range, this proves the explicit bound.
For $A=1$ and large $L$ use $z=L/(\log L)^3$ instead: the second term is
$O(L\log\log L/(\log L)^3)$ and the first is $(\log2+o(1))L/\log L$.
Apply this with $x$ designated to get the upper bound for the limsup.

\emph{Step 3: the example.}  Let $N=T$ be the product of the first $j$
primes.  Then $L\sim j\log j$, using $N\ge j!$ for the lower bound.  For
the upper bound, each prime up to $2l$ contributes at most $\log(2l)$ to
$\log\binom{2l}l$, since in the difference of factorial valuations each
power contributes at most one.  Summing the row bounds the central
coefficient below, so
\begin{equation}\label{lim:chebyshev}
\frac{4^l}{2l+1}\le\binom{2l}l\le(2l)^{\pi(2l)}\qquad(l\ge1).
\end{equation}
Taking $l=\lceil j(\log j)^2\rceil$ gives at least $j$ primes up to $2l$
for large $j$.

Among the $2^j$ divisors choose one dyadic interval $[R,2R)$ containing at
least $2^j/(1+\lfloor L/\log2\rfloor)$ of them.  The pairs $(x,N/x)$ from
it lie in one zero-centered box with radii $\min(2R,T)$ and $T/R$.
Squarefreeness gives $\gcd(x,y)=1$, so every integral velocity solving
$y\dot x+x\dot y=0$ is a multiple of $(x,-y)$.  The first radius allows at
most five such multiples, so $B_0=5$ suffices.  Taking logarithms after
dividing by five gives at least $j\log2-O(\log L)=(\log2+o(1))L/\log L$.
\end{proof}

Thus a universal bound $B_0\exp(o(L/\log L))$ fails already for a single
fixed bilinear equation, once its share is allowed to vary.

\begin{remark}\label{lim:shifted-barrier}
Theorem~\ref{lim:cutoff} assumes zero ordinary base cost.  The shifted
digit-cost construction of Section~\ref{aux:shifted}, with digit cost
$(a+j)p^j$, avoids this harmonic barrier on affine and disjoint-product
shears.  The polynomial-depth mechanism does not extend directly to general
double-logarithmic weak Malle bounds, because of the overlapping-product
shear in the general field system.  In the associativity equations
$\sum_h\mu_{ih}^l\mu_{jk}^h-\sum_h\mu_{ij}^h\mu_{hk}^l=0$ and the
inverse-trace equations $\sum_{j,u,v}\mu_{iu}^v\mu_{jv}^u Z_{jl}=q\delta_{il}$,
the same row variables recur across many overlapping monomial products.
Under the shifted ordinary digit cost $(a+j)p^j$, a product monomial
$X_0^{p^j}Y_j$ has cost $(2a+j)p^j$, whereas the residual digit $j$
gives only $(a+j)p^j$.  The deficit $ap^j$ is comparable to the shift
that drives the concentration gain.

Grouping $XY$ into a formal variable eliminates this loss for disjoint
products.  For the overlapping multiplication-table and inverse-trace
products, however, the formal pullbacks overlap and no longer preserve
individual row caps, and shrinking the formal caps by the maximum overlap
loses a positive fraction of the residual degree, which a
bounded deficit cannot absorb.

The remaining algebraic input for general
sub-triple-logarithmic weak Malle bounds is therefore a
nonzero common auxiliary polynomial $Q$ with $m\le Ck^c$,
$M\le C(km)^{c'}$, $\deg_i Q\le MP$, and height-independent deficit bounds
on both charts for the actual multiplication-table shear.
\end{remark}

\section{Global obstructions: from velocities to arithmetic counts}\label{glob:section}

This section separates three quantities attached to a point of a cone: the
number of short integral tangent vectors (velocities) at the point, the
number of other integral points of the cone close to it that arise from
ideal classes (the records of Section~\ref{glob:reconstruction}), and the
total number of such points, counted by covering the cone with small balls
and adding the number of points in each ball. The first quantity concerns a linear space, the tangent
space at the point. A bounded chord joining two regular records can leave
that space.

We prove this on the matched septic cone, for records with fundamental
discriminants and nontrivial classes, and we show that the resulting
failures of uniform packing are compatible with a small total count. We then
test the passage from pointwise bounds to sums on a second homogeneous cone,
on field discriminants, and on smooth Fano varieties. Unless specified
otherwise, coordinate norms and balls use the sup norm.

\subsection{The regular matched septic cone}\label{glob:geometry}

An \emph{arithmetic inversion orbit} is a datum $(d,\{C,C^{-1}\})$, where $d$
is a quadratic field discriminant and $C$ is an ideal class of exact order
seven. All tensor distances displayed as exact numbers use the entrywise sup
norm, before the coordinates are divided by the scale $R$.

Let $W_1,W_2,W_3$ be binary spaces with fixed frames. The ambient affine space
has dimension $6+8+6=20$. A point $X=(T,U,V_3)$ consists of trilinear forms
with respective slot labels $(1,1,2)$, $(1,2,3)$, $(1,3,3)$, symmetric in
equal labels. We use ordinary multilinear entries, with no factors of two,
ordered as follows:
\[
\begin{array}{c|l}
T&000,001,010,011,110,111\\
U&000,001,010,011,100,101,110,111\\
V_3&000,001,011,100,101,111.
\end{array}
\]

For a cube $D$ let $f_j(D)$ denote the determinant after inserting $(u,v)$ in
slot $j$, with signs in slot order $(+,+,-)$ on $T,U$ and $(-,-,-)$ on $V_3$.
The twelve quadratics $F$ are the coefficient lists, ordered by $u^2,uv,v^2$,
of
\[
f_1(T)-f_1(U),\quad f_1(T)-f_1(V_3),\quad
f_3(T)-f_2(U),\quad f_3(U)-f_2(V_3).
\]

On the locus $F=0$ write $q_1,q_2,q_3$ for the forms on the three labels.
They have a common discriminant $\Delta$. Indeed, for the lexicographic
entries $a,b,c,d,e,f,g,h$ of a full cube, the first discriminant is
\[
\begin{aligned}
&(ah+de-bg-cf)^2-4(ad-bc)(eh-fg)\\
&\qquad=\sum_i s_i^2-2\sum_{i<j}s_i s_j+4(adfg+bceh),
\qquad s=(ah,bg,cf,de).
\end{aligned}
\]
The right-hand side is invariant under slot permutations, and the overall
sign of a form does not affect its discriminant.

Let $X_0$ be the point with entries $-1$ at $001$ and $110$ in each of $T$
and $U$, entries $+1$ at $000$ and $111$ in $V_3$, and zeros elsewhere. The
cone $\mathcal C_7$ is the Zariski closure of the orbit of $X_0$ under common
nonzero dilation and the three special-linear frame changes; a frame change
acts by precomposition in every slot with the given label.

\begin{lemma}\label{glob:orbit}
Over an algebraically closed field of characteristic zero, the part of the
matching scheme $F=0$ where $\Delta\ne0$ is a single orbit of
$\mathbb G_m\times\mathrm{SL}_2^3$ through $X_0$. It is smooth of dimension
ten, with tangent space $\ker dF_X$ at each of its points $X$. The stabilizer
in $\mathrm{SL}_2^3$ has order seven.
\end{lemma}
\begin{proof}
\emph{Step 1.} We move every point with $\Delta\ne0$ to a point at which all
three signed forms equal $-uv$. A frame change transforms each signed form
by precomposition on its own label, since the determinants on the other two
labels are one. Dilation by $s$ scales the forms by $s^2$ and the
discriminant by $s^4$, so we may first make the discriminant one. On each
label, put the two null lines on the coordinate axes, using columns rescaled
to determinant one. The resulting form is $\pm uv$, and the determinant-one
substitution $(u,v)\mapsto(-v,u)$ reverses its sign. We normalize all three
forms to $-uv$.

\emph{Step 2.} We determine the points at which every slot form is a nonzero
multiple of $uv$. At such a point both first-slot slices have determinant
zero, and neither vanishes, since otherwise the pencil would have
identically zero determinant. Write them as $b_0c_0^t$ and $b_1c_1^t$. Each
pair of factors is independent, because the mixed determinant is nonzero.
The second-slot determinant is proportional to $(b_0^t z)(b_1^t z)$, and the
third similarly involves $c_0,c_1$. Hence both pairs are coordinate covectors
up to scalars and ordering, and only complementary bit strings occur.

If the first string is $0jk$ and the product of the two coefficients is $m$,
the three unsigned mixed determinants are
$m((-1)^{j+k},(-1)^k,(-1)^j)$. With all signed forms equal to $-uv$, this
forces the strings $001,110$ for $T$ and $U$ and $000,111$ for $V_3$, with
$m=1$ in every case.

\emph{Step 3.} We prove transitivity and compute the stabilizer. Diagonal
frame changes $\operatorname{diag}(z_i,z_i^{-1})$ multiply the first entries
of the three pairs by the monomials of the matrix
\[
M=\begin{pmatrix}2&-1&0\\1&1&-1\\1&0&2\end{pmatrix},\qquad \det M=7.
\]
This map is onto: take seventh roots componentwise and apply the monomials
of $\operatorname{adj} M$. Its kernel is given by $z_2=z_1^2$, $z_3=z_1^3$,
$z_1^7=1$. In $\mathrm{SL}_2$ only diagonal matrices preserve $-uv$, since
antidiagonal matrices of determinant one negate it. This proves transitivity
and shows that the stabilizer in $\mathrm{SL}_2^3$ has order seven.

\emph{Step 4.} We show that the orbit has dimension ten and that the matching
scheme is smooth along it. The orbit map has rank ten. Indeed, an
infinitesimal stabilizer has zero dilation component because it preserves
the discriminant, it then lies in the three diagonal Lie algebras because it
preserves the forms, and it then vanishes because $M$ is invertible. Thus ten
coordinate functions of the orbit map have independent differentials in
local group parameters, hence are algebraically independent (the invertible
linear term admits formal inversion degree by degree). The irreducible orbit
closure therefore has dimension ten: at least ten by these coordinates, and
at most ten by the ten group parameters.

A minor of $dF$ gives the reverse bound on the tangent dimension. Number rows
and columns starting at zero, in the orders fixed above. At $X_0$ select rows
$(0,1,2,3,4,5,6,8,9,11)$ and columns $(0,1,2,3,5,6,7,8,11,13)$. In terms of
the ten selected variation coordinates $b_1,\ldots,b_{10}$, the selected
output is
\[
(b_3-b_8,b_2-b_7,b_4-b_9,b_3,b_2,b_4,b_1,b_5,b_6,b_{10}).
\]
This follows by replacing each determinant $ad-bc$ by
$d\,\delta a+a\,\delta d-c\,\delta b-b\,\delta c$ on the two slices and on
their sum, and subtracting the two extreme coefficients to obtain the middle
one. Subtracting rows four through six from rows one through three gives a
signed permutation.

Thus the rank is at least ten, hence exactly ten by the orbit directions,
and equivariance transports the rank along the orbit. At every such closed
point the matching scheme has local dimension ten and tangent dimension ten,
so it is regular there, and smooth in characteristic zero by the Jacobian
criterion. In particular there is no additional scheme structure there, and
the tangent space is $\ker dF_X$.
\end{proof}

\subsection{Simultaneous arithmetic reconstruction}\label{glob:reconstruction}

We now show that the integral points of the open orbit with fundamental
discriminant come from arithmetic data attached to a quadratic field. Let $d$ be a fundamental quadratic field
discriminant, $K=\mathbb Q(\sqrt d)$, $E=K\otimes\mathbb R$, and
$\mathcal O=\mathbb Z[(d+\sqrt d)/2]$. Here a fundamental quadratic field
discriminant is either squarefree and $1\bmod 4$ (excluding $d=1$) or $4m$
with $m$ squarefree and $m\equiv2,3\bmod 4$.

The ring $\mathcal O$ is the maximal order of $K$. Indeed, writing
$K=\mathbb Q(\sqrt m)$ with $m$ squarefree, an integer of $K$ has the form
$(u+v\sqrt m)/2$ with $u,v\in\mathbb Z$: the trace gives $u$, and $mv^2$ is
integral by the norm, so $v$ is integral. The norm condition
$u^2\equiv mv^2\pmod4$ gives the displayed order in both cases, and
conversely gives integrality.

Take $E=\mathbb C$ for $d<0$ and $E=\mathbb R\times\mathbb R$ for $d>0$, with
conjugation the usual one or the interchange of components. Put
$N(z)=z\bar z$ and $[z]=(z-\bar z)/\sqrt d$, and orient bases by
$[\bar x y]=1$. Products of lattices mean the additive span of products.

A \emph{seventh-power record} is built from an invertible ideal $I$ and
$\theta\in E^\times$ with $I^7=\theta^7\mathcal O$ and $\theta^7\in K^\times$,
using oriented bases of $L_i=(\theta^{-1}I)^i$ with
$L_i\bar L_i=\mathcal O$. Its entries on the three labels are given by the brackets
\begin{equation}
T(a,b,c)=[ab\bar c],\qquad U(a,b,c)=[ab\bar c],\qquad V_3(a,b,c)=[abc]. \label{glob:model}
\end{equation}

\begin{lemma}\label{glob:real}
Let $X$ be a real matched tuple of discriminant $d$ as above, with all $q_i$
positive definite if $d<0$. Then there are oriented real bases of $E$ on the
three labels realizing both the norm forms $q_i$ and the given tensors by
\eqref{glob:model}.
\end{lemma}
\begin{proof}
Write $q_i=(A_i,B_i,C_i)$. We may arrange $A_i\ne0$ by integral
determinant-one frame changes: take columns $(1,j)^t,(0,1)^t$ with
$j\in\mathbb Z$ avoiding the at most two roots of $q_i(1,j)$, using the same
change in every slot of label $i$. Undoing these changes at the end
preserves integrality and the resulting lattices.

Choose $x_i$ of norm $A_i$, which is possible by positivity or because the
norm is split, and set $y_i=x_i(B_i+\sqrt d)/(2A_i)$. Then
$[\bar x_i y_i]=1$ and $N(ux_i+vy_i)=q_i(u,v)$. Use the two embedding
coordinates $(a_+,a_-)$ of an element $a$, complexifying the vector spaces in
the imaginary case. The matrix sending frame coordinates to these coordinates
has determinant $x_{i,+} y_{i,-}-y_{i,+}x_{i,-}=-\sqrt d$ in the first
embedding. Consequently the signed slot determinants of the given tuple,
expressed in embedding coordinates, are $a_+a_-/d$, because each of the two
other slots contributes the inverse determinant. This calculation also
applies when labels repeat.

By the complementary-support argument of Lemma~\ref{glob:orbit}, the supports
are the same as there, now with product $-1/d$ in each pair. In these
coordinates \eqref{glob:model} has coefficients $1/\sqrt d,-1/\sqrt d$ on the
corresponding strings; for instance the first expression is
$(a_+b_+c_--a_-b_-c_+)/\sqrt d$. Thus \eqref{glob:model} has precisely the
required signed forms in the original frames, and the ratios of the given to
the model coefficients are reciprocal within each pair. For $d<0$ they are
also conjugate, since both tensors are real, so the first ratios lie on the
unit circle. For $d>0$ they are nonzero reals.

Multiplying each basis by a norm-one element with coordinates
$(z_i,z_i^{-1})$ preserves its orientation and norm, and acts on the first
coefficients of \eqref{glob:model} by $M$. Seventh powers map onto both the
circle and $\mathbb R^\times$ (including signs), so the adjugate argument
gives the three desired ratios simultaneously. Finally undo the preliminary
frame changes.
\end{proof}

\begin{lemma}\label{glob:powers}
Suppose that $X$ is integral and satisfies the hypotheses of
Lemma~\ref{glob:real}. Then $X$ is a seventh-power record. Its first norm
class is killed by seven, and the second and third are its square and its
cube, both for ordinary classes and for the oriented classes defined in the
proof.
\end{lemma}
\begin{proof}
All three forms are primitive. An odd common prime divisor of the
coefficients of a form would have its square dividing $d$. A common factor
two would make $d/4$ a discriminant, which is impossible because
$d/4\equiv2,3\pmod4$ for even fundamental $d$.

In the bases from Lemma~\ref{glob:real} (with nonzero leading terms) put
\[
\beta_i=(B_i+\sqrt d)/2,\quad J_i=\mathbb Z A_i+\mathbb Z\beta_i,\quad
L_i=\mathbb Z x_i+\mathbb Z y_i=a_i J_i,\qquad a_i=x_i/A_i.
\]
Here $\mathcal O=\mathbb Z[\beta_i]$ by parity, and
$\beta_i^2=B_i\beta_i-A_i C_i$, so $J_i$ is an ideal of index $|A_i|$. The
product $J_i\bar J_i$ is $A_i$ times the span of
$A_i,\beta_i,\bar\beta_i,C_i$, namely $A_i\mathcal O$, by primitivity and
$\beta_i+\bar\beta_i=B_i$. This proves invertibility, and
$L_i\bar L_i=\mathcal O$ follows since $N(a_i)=1/A_i$. Here $a_i$ is only an
element of $E^\times$.

The pairing $(a,b)\mapsto[a\bar b]$ has matrix
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ on each such
basis, so its integral dual is the lattice itself; the same holds for the
conjugate lattice, with the opposite sign. Testing \eqref{glob:model} on
basis vectors yields
\[
L_1^2\subset L_2,\qquad L_1L_2\subset L_3,\qquad L_1L_3\subset\bar L_3.
\]

For any of these inclusions $D\subset B$, the product $Q=D\bar B$ lies in
$\mathcal O$, is an $\mathcal O$-module, and satisfies $Q\bar Q=\mathcal O$.
As $\bar Q\subset\mathcal O$, this implies $\mathcal O\subset Q$, giving
$Q=\mathcal O$ and $D=B$. Hence $L_2=L_1^2$, $L_3=L_1^3$ and
$L_1^7=\mathcal O$. Taking $I=J_1$ and $\theta=a_1^{-1}$ gives
$I^7=\theta^7\mathcal O$; in particular $\theta^7\in I^7\subset K$ is
nonzero. Conversely, for these lattices the products in \eqref{glob:model} lie in
$\mathcal O$, so the entries are integers.

We take the class of a normalized lattice $aJ$ to be the pair
$(J,\operatorname{sgn}N(a))$ modulo
$(J,\epsilon)\sim(kJ,\epsilon\operatorname{sgn}N(k))$ for $k\in K^\times$,
with componentwise multiplication. If $aJ=bJ'$, then $a/b\in K^\times$, as
one sees by applying it to a nonzero member of $J$; so the class is well
defined and multiplicative. For our forms it is $(J_i,\operatorname{sgn}A_i)$.

A change of oriented frame preserves the lattice, and by the formula for
$y_i/x_i$ the freedom in the choice of norm basis for a fixed form only
multiplies it by a norm-one element. Forgetting the sign gives the ordinary
class. The lattice equalities therefore give all asserted class relations.
For $d<0$ our convention uses $J=(A,(B+\sqrt d)/2)$; conjugating all ideals
inverts every class without changing any inversion orbit.
\end{proof}

\subsection{Two integral planes and a chord test}

We now exhibit two integral planes in $\mathcal C_7$ whose first classes are
related by squaring. In the coordinate order above, define linear maps
$P=(T,U,V_3)$ and $\widetilde P=(\widetilde T,\widetilde U,\widetilde V_3)$
of $(w,t)$ by
\[
\begin{aligned}
T&=(-t,-2t-2w,0,-t,t-2w,-w),\\
U&=(-2t,-t-2w,-t,-t-w,-t,-t,-2w,-t),\\
V_3&=(t+4w,t,0,2t,t,w),\\
\widetilde T&=(-3t-2w,t+w,2t+2w,-t,-t-4w,t),\\
\widetilde U&=(-t+w,2t+w,w,-t-w,t+2w,-3t-2w,-2w,t+2w),\\
\widetilde V_3&=(3w,-t-2w,2t+2w,-2w,t,-t).
\end{aligned}
\]

\begin{lemma}\label{glob:planes}
The linear planes $P$ and $\widetilde P$ lie in $\mathcal C_7$ and have
discriminant
\[
\mathcal D(w,t)=wG(w,t),\qquad G(w,t)=4t^3-15t^2w+8tw^2+16w^3.
\]
For integral arguments with negative fundamental discriminant and positive
forms on $P$, the first class of $\widetilde P$ is the square of the first
class of $P$.
\end{lemma}
\begin{proof}
For each plane the three ordered lists of signed forms on $T,U,V_3$ are
$(q_1,q_1,q_2)$, $(q_1,q_2,q_3)$, $(q_1,q_3,q_3)$, using that plane's forms.
In coefficient triples, for $P$ one obtains
\[
\begin{aligned}
q_1&=(t^2,2t^2-tw-4w^2,t(t-2w)),\\
q_2&=(t(t-2w),2t^2-3tw-4w^2,t^2-2tw-2w^2),\\
q_3&=(t(t-4w),-tw-4w^2,-tw),
\end{aligned}
\]
and for $\widetilde P$ the corresponding triples are
\[
\begin{aligned}
\tilde q_1&=(t^2-2tw-2w^2,-2t^2+3tw+4w^2,t(t-2w)),\\
\tilde q_2&=(t^2-6tw-4w^2,3tw+4w^2,-tw),\\
\tilde q_3&=(-tw+4w^2,-tw-4w^2,t^2).
\end{aligned}
\]

These triples come from the substitution rule: for a slot with zero and one
slices $(a,b;c,d)$ and $(e,f;g,h)$ in row order, the form is its sign times
$(ad-bc,ah+de-bg-cf,eh-fg)$. For example, the first $T$-slices are
$(-t,-2t-2w;0,-t)$ and $(0,-t;t-2w,-w)$. This verifies the matching and gives
$\Delta=(2t^2-tw-4w^2)^2-4t^3(t-2w)=wG$.

The tilde forms are $q_2(-v,u)$, $q_3(-u,-u+v)$ and $q_1(-u+v,u)$
respectively. These are unimodular substitutions, the first of
determinant $+1$. Hence positivity transfers, and Lemma~\ref{glob:powers}
gives the assertion on the first classes. At $(1,-1)$ both arrays coincide,
with discriminant $-11$, so $\Delta\ne0$ on a dense open subset of each
plane. Lemma~\ref{glob:orbit} and closure then place the entire planes in
$\mathcal C_7$, including the points of discriminant zero.
\end{proof}

\begin{lemma}\label{glob:chord}
Write $\widetilde P-P=(w+t)Z$ and $Y=4\partial_t\widetilde P-2\partial_t P$.
Then $\|Z\|_\infty=3$, $\|Y\|_\infty=10$, and $F(Z)$, $F(Y)$ are both
nonzero. A chord $v$ equal to $2Z$ or $Y$ between regular points of the cone
is not tangent at its starting point.
\end{lemma}
\begin{proof}
Subtracting gives
\[
\begin{aligned}
Z&=(-2,3,2,0,-2,1;1,3,1,0,2,-2,0,2;-1,-2,2,-2,0,-1),\\
Y/2&=(-5,4,4,-1,-3,2;0,5,1,-1,3,-5,0,3;-1,-3,4,-2,1,-2).
\end{aligned}
\]
By the slice rule, the pair $(f_1(T),f_1(U))$ is
\[
((-6,4,2),(-3,4,4))\ \text{on } Z,\qquad ((-11,2,5),(-5,2,9))\ \text{on } Y/2.
\]
For a chord from $X$ to $X+v$ with
both endpoints matched, quadratic expansion gives $dF_X(v)=-F(v)$, which
proves the assertion.
\end{proof}

\subsection{Many distinct classes on one compact patch}

Let
$\mathcal B=[1-10^{-3},1+10^{-3}]\times[-1-10^{-3},-1+10^{-3}]$. The next
estimates show that the two images of $\mathcal B$ form a fixed compact
subset of the regular definite locus. We enlarge this union slightly to a
compact neighborhood inside that locus.

\begin{lemma}\label{glob:mult}
Let $R\ge3$ and $(w,t)\in R\mathcal B\cap\mathbb Z^2$ with $\mathcal D$
fundamental. Both arrays give records of exact order seven. Each inversion
orbit occurs for at most $13^4$ parameter pairs on $P$ in $R\mathcal B$.
\end{lemma}
\begin{proof}
On $\mathcal B$ the sum of the absolute partial derivatives of $\mathcal D$
is bounded by $4(4+15+8+16)(1.001)^3<174$. Thus $-12<\mathcal D<-10$ there.
All three leading terms of the forms on $P$ are positive, and those on the
other plane are positive by the substitution. For the first form on $P$, on
$R\mathcal B$, the symmetric matrix (with off-diagonal entry $B_1/2$) has
trace $2t^2-2tw<10 R^2$ and determinant $-\mathcal D/4> 2.5 R^4$.
Consequently
\begin{equation}
\tfrac14 R^2(m^2+n^2)\le q_1(m,n)\le 10 R^2(m^2+n^2). \label{glob:norm}
\end{equation}

If the first class were principal, then $L_1=a\mathcal O$ with
$a\in\mathbb C^\times$ and $N(a)\mathcal O=\mathcal O$. A positive real unit
of $\mathcal O$ is one, as $\mathcal O\cap\mathbb R=\mathbb Z$, so $L_1$
would contain a norm-one vector, contrary to \eqref{glob:norm}.
Lemmas~\ref{glob:powers} and~\ref{glob:planes} now give exact order seven for
both classes.

For equal discriminants and equal or inverse classes, the two normalized
first lattices differ by a complex scalar, possibly after conjugation,
because $J\bar J=A\mathcal O$. The scalar has norm one by the same unit
argument. Their bases thus give $q'_1=q_1\circ g$ for some
$g\in\mathrm{GL}_2(\mathbb Z)$. Applying \eqref{glob:norm} to the columns of
$g$ gives squared length at most $40$ for each, hence at most $13^4$
matrices. The first and last coefficients $t^2$ and $t(t-2w)$ recover first
$t<0$ and then $w$. This proves the bound on the number of parameter
pairs.
\end{proof}

\begin{lemma}\label{glob:sieve}
For every sufficiently large $R$, at least $c_0R^2$ pairs of odd integers in
$R\mathcal B$ have squarefree $\mathcal D$, for an effective absolute
constant $c_0>0$.
\end{lemma}
\begin{proof}
\emph{Step 1.} We describe the local roots of $G$. Put
$g(s)=G(1,s)=4s^3-15s^2+8s+16$. Modulo three it is $s^3+2s+1$, which takes
only the value one, so $g$ is irreducible over $\mathbb Q$. Its discriminant
is $-26624=-2^{11}\cdot13$, by the formula
$b^2c^2-4ac^3-4b^3d-27a^2d^2+18abcd$ for coefficients $a,b,c,d$. Hence for
every odd prime $p\ne13$ it has at most three simple roots modulo $p$, each
with one lift modulo $p^2$, by the expansion
$g(a+pj)\equiv g(a)+pjg'(a)\pmod{p^2}$.

\emph{Step 2.} We bound the local densities. For such primes $p$, the
proportion of pairs modulo $p^2$ excluded by $p^2\mid wG$ is at most $5/p^2$.
Indeed, allow $p\mid w,t$. If $p\mid w$ but $p\nmid t$, then
$G\equiv4t^3\not\equiv0\pmod p$, so we need $p^2\mid w$. Otherwise
$t\equiv aw\pmod{p^2}$ for a lifted root $a$. The pair $(1,-1)$ gives $-11$,
so at $13$ a fraction at least $13^{-4}$ survives. Restricting to two odd
coordinates has density $1/4$ and gives $\mathcal D\equiv1\pmod4$ by the
formula for $\mathcal D$.

\emph{Step 3.} We count the pairs passing the sieve by small primes. Sieving
by the odd primes up to $M\ge13$ leaves, by the Chinese remainder theorem, a
fraction at least
\[
\delta=\frac{3^{-8}}{4\cdot13^4}
\]
of all pairs of classes modulo $Q=2\prod_{3\le p\le M}p^2$. For this use
$\log(1-x)\ge-3x$ for $0\le x\le5/9$, $\sum_{n\ge3}1/n^2\le1/2$, and $e<3$.
For $R\ge1000Q$ each allowed pair of classes occurs at least
$(10^{-3}R/Q)^2$ times in $R\mathcal B$, by taking floors of the interval
lengths divided by $Q$. This gives at least $10^{-6}\delta R^2$ pairs before
the tail.

\emph{Step 4.} We bound the tail, using $0<w\le2R$ and $0<-t\le2R$. A
surviving nonprimitive pair has a common prime $p>M$, since a common prime
gives a fourth-power divisor; these pairs number at most
$4R^2\sum_{p>M}p^{-2}$. Pairs with $p^2\mid w$ number at most the same. For
primitive pairs the remaining obstruction requires $p\nmid w$ and one of the
three root congruences. Since $0<|G(w,t)|\le344R^3$, only primes
$p\le19R^{3/2}$ occur.

For a given congruence, any two distinct primitive vectors in this quadrant
have different directions, and their determinant is a nonzero multiple of
$p^2$. Their lengths are at most $2\sqrt2 R$, so their angular separation is
at least $p^2/(8R^2)$ by $|\sin\alpha|\le |\alpha|$. Ordering the angles
around the full circle gives at most $1+16\pi R^2/p^2$ vectors per
congruence. Summing over the congruences and the primes, for integral $M$
the total tail is at most
\[
(8+48\pi)R^2/M+57 R^{3/2}.
\]

\emph{Step 5.} We fix the constants. Take $M=\lceil 10^9/\delta\rceil$ and
$R\ge\max(1000Q,(3\cdot10^8/\delta)^2)$. This leaves at least $c_0R^2$ pairs
with $c_0=10^{-6}\delta/2$. Negative squarefree integers congruent to one
modulo four are fundamental quadratic discriminants.
\end{proof}

The two lemmas give many records of distinct inversion orbits in one small
ball.

\begin{theorem}\label{glob:cluster}
For every sufficiently large $R$ and each $1\le r\le R$, there is a center,
possibly depending on $R$ and $r$, among the records in the scaled patch,
whose radius-$r$ ball contains $\gg r^2$ records in that patch of exact order
seven in pairwise distinct inversion orbits. The discriminant may vary within
the ball, and the values $|d|$ are comparable to $R^4$.
\end{theorem}
\begin{proof}
Select one representative for each inversion orbit furnished by
Lemmas~\ref{glob:mult} and~\ref{glob:sieve}, obtaining at least
$c_0R^2/13^4$ points. Partition the rectangle into at most
$(1+0.01R/r)^2\le4(R/r)^2$ squares or partial squares of side $r/5$. The row
sums of absolute coefficients of the linear map $P$ are at most five, so
every such cell has image of sup diameter at most $r$. Centering at a
selected point in the fullest cell proves the result.

The whole relative ball stays in the enlarged compact region after
normalization when $r\le cR$, for $c$ smaller than the margin of the
neighborhood. In particular, at radii $cR^{1/2}$ and $cR^{3/5}$ the
respective maxima are $\gg R$ and $\gg R^{6/5}$.
\end{proof}

\subsection{Infinite fixed-distance families}

Along one-parameter specializations, the two planes give infinitely many
pairs of records at a fixed bounded distance.

\begin{lemma}\label{glob:odd}
For a set of positive odd $w$ of positive relative natural density among the
odd integers $w>0$, both $d_h(w)=\mathcal D(w,h-w)$ for $h=2,4$ are negative
fundamental discriminants.
\end{lemma}
\begin{proof}
\emph{Step 1.} We recall the squarefree sieve that we use. Substituting gives
\[
d_h(w)=wG_h(w),\qquad G_h(w)=-11w^3+50hw^2-27h^2w+4h^3.
\]
We use Booker--Browning~\cite[\S~1, standing assumptions on p.~1, and
Theorem~1.2 on p.~4]{booker-browning-2016}. For a nonconstant squarefree
$H\in\mathbb Z[n]$ with no fixed prime divisor and every irreducible factor
of degree at most three, their count of $1\le n\le x$ with squarefree value
$H(n)$ is
\[
\begin{gathered}
x\prod_p(1-\rho_H(p^2)/p^2)+O_H(x/\log x),\\
\rho_H(q)=\#\{a\bmod q:H(a)\equiv0\pmod q\}.
\end{gathered}
\]

\emph{Step 2.} We verify the hypotheses for $H(n)=wG_2(w)G_4(w)$ with
$w=2n+1$. Each cubic $G_h$ has
constant term $4h^3\ne0$ and satisfies $G_h(w)=w^3g(h/w-1)$ for $w\ne0$. A
nonzero rational root would therefore give a rational root $h/w-1$ of $g$
from Lemma~\ref{glob:sieve}. Thus both cubics are irreducible and separable,
and they are distinct even up to proportionality by their leading and
constant coefficients. Neither contains the linear factor $w$, and these
properties persist under the invertible rational affine substitution.

At $w=1$ the two cubic values are $13,13$, and at $w=-1$ they are $251,899$,
both coprime to $13$. These are the integer inputs $n=0,-1$, so $H$ has no
fixed prime divisor, and in particular it is primitive. Thus all hypotheses
hold.

\emph{Step 3.} We conclude. Each Euler factor is positive, and outside the
primes dividing the nonzero leading coefficient or the discriminant,
$\rho_H(p^2)\le7$ by simple lifting. So the product is positive. The
polynomial $H$ is eventually positive, and squarefreeness of $H(n)$ implies
that of each $wG_h(w)$. Both discriminants are eventually negative, and they
are congruent to one modulo four because $w$ and $h-w$ are odd. This gives a
positive-density subset of the simultaneous set.

\emph{Step 4.} We show that the simultaneous set itself has a relative
natural density. Each $-wG_h(w)$, after the substitution $w=2n+1$, also
satisfies the hypotheses of the cited theorem, by the same witnesses and
factor checks. For each of these polynomials, the density of $n$ passing its
finite squarefree sieve through $p\le M$ but failing the full sieve equals
the finite Euler product minus the infinite one, by the Chinese remainder
theorem and the cited asymptotic. Both differences tend to zero, and their
sum bounds the upper density of $n$ passing the simultaneous finite sieve but
failing the simultaneous full sieve.

The simultaneous finite densities decrease to a limit, and the preceding
bound squeezes the upper and lower densities in $n$ to that same limit. This
limit is the relative density among odd $w>0$ under $w=2n+1$, or twice the
density of these odd parameters among all positive integers, and it is
positive by Step~3. The product-polynomial sieve gives only a lower bound for
it, because a prime may divide both cubics without its square dividing
either discriminant. Here the discriminants are odd and $1\bmod 4$, so for
large $w$ the simultaneous squarefree condition is exactly the desired
condition.
\end{proof}

\begin{theorem}\label{glob:pairs}
Infinitely many negative fundamental discriminants, tending to $-\infty$,
admit two records at sup distance six with non-tangent chord, whose first
classes are $C$ and $C^2$ and which lie in distinct inversion orbits.
Infinitely many pairs of different negative fundamental discriminants admit
records at sup distance ten with non-tangent chord and discriminant gap
$\asymp R^3$. All these records have exact order seven and belong, after
normalization, to one fixed compact definite patch of the cone.
\end{theorem}
\begin{proof}
Use the unbounded sequence from Lemma~\ref{glob:odd} and put $R=w$. The
records
\[
X=P(w,2-w),\qquad X'=\widetilde P(w,2-w),\qquad X''=\widetilde P(w,4-w)
\]
all tend after division by $w$ to $X_*=P(1,-1)=\widetilde P(1,-1)$, and
eventually lie after normalization in the patch of Lemma~\ref{glob:mult}.
That lemma proves the claims on the order.

The first two records have discriminant $d_2(w)\sim-11w^4$ and first classes
$C$ and $C^2$ by Lemma~\ref{glob:planes}. Since $2\not\equiv\pm1\pmod7$, they
lie in different inversion orbits. Their difference is $2Z$. For the first
and third records the discriminants differ by
\[
d_4(w)-d_2(w)=100w^3-324w^2+224w,
\]
so even the quadratic fields differ for large $w$, while
$d_4(w)\sim-11w^4$. Linearity and equality at $(1,-1)$ give $X''-X=Y$.
Lemma~\ref{glob:chord} now gives both exact distances and shows that
neither chord is tangent at its starting point.
\end{proof}

\begin{corollary}\label{glob:normal}
For each of the two chords $v$, the Euclidean distance to
$T_X\mathcal C_7$ is $\asymp R^{-1}$. The normalized pairs can be taken in one
local section of the $\mathrm{SL}_2(\mathbb Z)^3$ quotient.
\end{corollary}
\begin{proof}
On a compact regular patch, Lemma~\ref{glob:orbit} and continuity bound the
largest singular value of $dF$ above and the tenth singular value away from
zero. At $X$ these bounds scale by $R$. Applying both inequalities to the
orthogonal projection of $v$ onto $(\ker dF_X)^\perp$, and using the fixed
nonzero vector $dF_X(v)=-F(v)$, gives the comparison.

On any compact definite patch all three forms have eigenvalues in a fixed
positive interval. If a frame change maps a point of the patch into the same
patch, each integral matrix has bounded columns, by comparing the two forms
on coordinate vectors, so only finitely many changes occur. The stabilizer
at $X_*$ is trivial by Lemma~\ref{glob:orbit}. Indeed, an element of order
seven would have a nontrivial projection of order seven, which is impossible
for a rational two-by-two matrix since a primitive seventh root of unity has
degree six (Eisenstein at seven after translating $1+x+\cdots+x^6$ by one).
Shrinking a compact neighborhood to avoid its finitely many nonidentity
translates gives a neighborhood injecting into the quotient, and both
normalized pairs eventually lie there.
\end{proof}

The clusters of Theorem~\ref{glob:cluster} concern a maximum over
centers, and the discriminant varies within a cluster. The two records of
the first pair of Theorem~\ref{glob:pairs} give two inversion orbits in
one cyclic subgroup $\langle C\rangle=\langle C^2\rangle$ of order
seven of the class group, and hence the same unmarked septic field at
that discriminant. Identifying all
generators of a cyclic subgroup of order seven loses at most three inversion
orbits per subgroup in the cluster count of Theorem~\ref{glob:cluster}. The
second pair has different discriminants, and so different quadratic
fields.

These examples rule out, for these records, uniform bounded occupancy at the
stated growing radii and uniform separation $\gg R^\eta$ for any $\eta>0$.
Moreover, at regular points of $P$ its two independent integral parameter
derivatives are bounded tangent vectors. Taking both integer coefficients of
absolute value at most $\lfloor r/10\rfloor$ (including zero) yields
$\gg r^2$ integral tangent vectors of norm at most $r$ for $r\ge 1$. Thus
even $O(1+r^{10}/R^6)$ is not a uniform bound for these counts, for example
at $r=R^{1/2}$.

Yet the entire plane has only $O(R^2)$ integral points in a coordinate box of
radius $R$, since the $T$-entries include $-t$ and $-w$. The examples are
therefore compatible with a global bound $O(R^4)$. Lemma~\ref{glob:sieve} is
effective, whereas the infinitude of the pairs in Theorem~\ref{glob:pairs}
rests on the asymptotic of~\cite{booker-browning-2016} and comes with no
explicit starting threshold.

\subsection{The discriminant-zero boundary}

Off the open orbit the cone has many more integral points of bounded norm.

\begin{lemma}\label{glob:boundary}
The cone $\mathcal C_7$ contains $\gg R^5$ primitive integral tensors with
$\Delta=0$ and with all entries of absolute value at most $R$.
\end{lemma}
\begin{proof}
At $X_0$, with slot variables $x,y,z$ for the three labels, make a
second-label determinant-one change with first column $(a,b)^t$, $ab\ne0$.
Then substitute $(s^{-1}y_0,sy_1)$ in the new coordinates and multiply all
tensors by $s$. At $s=0$ the polynomial limit is $(x^t A x\,y_0,x^t Bz\,y_0,0)$
with
\[
A=\operatorname{diag}(-b,-a),\qquad B=\begin{pmatrix}0&-a\\-b&0\end{pmatrix}.
\]
Here $x^tAx$ denotes the bilinear tensor $x^tAx'$ on the two first-label
slots, with $x'$ an independent vector. This limit lies in the closure
$\mathcal C_7$.

Over $\mathbb C$ every nonsingular symmetric $A$ of prescribed determinant
$ab$ occurs: diagonalize by congruence and rescale, correcting a determinant
$-1$ change by a reflection preserving the starting form. The third label
then takes the transformed $B$ to any matrix of determinant $-ab$ by right
multiplication of determinant one. The first form vanishes since $V_3=0$, and
the matching equations hold on the closure.

Choose the two diagonal entries of $A$ in $[R/10,R/8]$ and the off-diagonal
entry in $[0,R/20]$, giving $\gg R^3$ choices with $0<\det A\le R^2/64$.
Choose a coprime first row $(u,v)$ of $B$ in $[R/4,R/2]^2$. There are
$\gg R^2$ choices: with interval length $L=R/4$, the noncoprime pairs number
at most
$\sum_{2\le j\le R/2}(L/j+1)^2\le (\sum_{j\ge2}j^{-2})L^2+O(R\log R)$, and
the coefficient is less than one by integral comparison.

Solve $uz-vy=-\det A$ by choosing $y$ in its residue class modulo $u$ with
$|y|\le u/2$. Then $|z|\le R/16+v/2<R$. The first row ensures primitivity,
and the choices are recovered from the tensor. Hence on the whole cone the
bound $O(R^{4+\epsilon})$ fails for every $\epsilon<1$.
Projectivizing these primitive points loses at most a sign for the naive
coordinate height.
\end{proof}

\subsection{Local estimates and covering counts}

We now compare pointwise estimates with the counts they give after covering.
For sufficiently large $R$ fix
$c_1>0$ and put $E(R)=\exp(c_1\log R/\log\log\log R)$. In the next lemma a fixed compact
piece of a smooth real ten-dimensional orbit is dilated by $R$, and the
covers are ordinary chart covers by balls of radius $1\le r\le cR$. For its
last item let $w_i\ge0$ be the weights and $m_i\ge0$ the integer occupancies
of a finite family of cells, with $\sum_i w_i\ll M$.

\begin{lemma}\label{glob:cells}
A cover of the dilated piece on scale $r$ needs $O((R/r)^{10})$ balls, and
this order is necessary to cover a full patch with relative interior.
Consequently:
\begin{enumerate}
\item A uniform constant occupancy would give $O(R^5)$ from the radius
$R^{1/2}$ cover and $O(R^4)$ from the radius $R^{3/5}$ cover.
\item The numerical local bound $O((1+r)^4E(R))$ at every record gives the
chart-cover estimate $O(R^{10}r^{-6}E(R))$. This local bound alone does not
imply $O(R^4(\log R)^A)$ for any fixed $A$.
\item One has $\sum_i w_i m_i\ll M$ if and only if
$\sum_i w_i(m_i-1)_+\ll M$.
\end{enumerate}
\end{lemma}

By Theorem~\ref{glob:cluster} the uniform occupancy of the first item fails.
In the second item, optimizing over $r$ does not remove the loss $E(R)$.
\begin{proof}
\emph{Step 1.} We prove the covering bounds. Use finitely many relatively
compact graph charts with bounded derivatives, and the coordinate projection
for the converse volume bound on a smaller patch. If needed, replace a cover
ball meeting the records by a ball of twice its radius centered at a record.
The assertions on exponents in the first two items follow by substitution.

\emph{Step 2.} We disprove the purely numerical implication of the second item. Take
$[1,\lfloor R\rfloor]^4\cap\mathbb Z^4$ in each of $\lfloor E(R)\rfloor$
distinct parallel layers in a ten-dimensional box, using successive integer
fifth coordinates and zero remaining coordinates. For large $R$,
$E(R)<R$ but $E(R)/(\log R)^A\to\infty$. Each ball meets at most $(1+2r)^4$
points per layer.

Even for lattices, the determinant and the top-scale count do not control
occupancy at the critical scale. With $R=s^5$ for integral $s$, the spacings
$(1,1,1,1,R,\ldots,R)$ and ten spacings $s^3$ both give determinant $R^6$ and
$\asymp R^4$ points in the centered radius-$R$ box, but $\asymp R^{12/5}$ and
$3^{10}$ points respectively at radius $R^{3/5}$.

\emph{Step 3.} We prove the third item. We have $m=\mathbf{1}_{m>0}+(m-1)_+$. A bound
for $\sum w_i\binom{m_i}2$ suffices by termwise domination, but it is not
necessary, as one cell of weight one and occupancy $\lfloor M\rfloor$ shows.
This applies in particular to weights $\prod_j B_j^{-2}$ \emph{if} the total
cell weight bound holds. Neither the plane, which contributes only $O(R^2)$
records in the box, nor the close pairs give a large total excess.
\end{proof}

The next lemma is the determinant step of orbit completion. Here
\emph{projected graph velocities} are the projections of integral tangent
vectors to a chosen graph model, subject to the prescribed coordinate bounds.

\begin{lemma}\label{glob:det}
At a fixed rational point of an $n$-dimensional orbit, with $R\ge1$, let $S$
be the set of bounded integral projected graph velocities, containing zero.
Suppose a maximal-volume independent list $v_1,\ldots,v_a$ from $S$ can be
completed by action directions $w$ to a tangent basis. Suppose some top form
is nonvanishing there, its evaluation on this basis has absolute value at
most $C R^b$, and its evaluations on every $a$-tuple from $S$ followed by the
same $w$ lie in $D^{-1}\mathbb Z$ for fixed $D\ge1$. Then
$|S|\ll_{n,C,D} R^b$ for $b\ge0$, and the same holds for velocities upstairs
if the lift multiplicities are bounded.
\end{lemma}
\begin{proof}
The independent list is taken of full rank in $\operatorname{span}_{\mathbb R} S$,
maximizing Euclidean volume among lists of that length. The rank-zero case is
immediate. Let $L=\mathbb Z S$ and $L_0=\sum\mathbb Z v_i$. The coordinates of
any member of $S$ in the basis $v_i$ are bounded by one, by maximality and
the replacement formula for determinants.

A basis of $L$ has nonzero mixed evaluation in $D^{-1}\mathbb Z$, by
multilinearity. Multiplication by $[L:L_0]$ gives the absolute evaluation on
the chosen list, up to sign, so $[L:L_0]\le DC R^b$. Each coset contributes
at most $3^a$ points by the coordinate bound.
\end{proof}

Lemma~\ref{glob:det} is a pointwise statement. A generically nonzero
differential can vanish at the point of evaluation, so the lemma requires
this check or a covering family with the required bounds. For instance, on
$\mathbb A^2$ with orbit $xy\ne0$, the form $(x-y)dx\wedge dy$ is homogeneous
and regular but vanishes at $(1,1)$.

Even with sharp velocity control, the inference of a log-free bound for
records fails on a regular orbit, as the next theorem shows. Fix integers
$d\ge2$ and $k\ge1$, and let $X=(\mathbb P^{d-1})^k$ in its Segre embedding
over $\mathbb Q$. We consider the affine cone of rank-one tensors in
$\mathbb Q^{d^k}$, and on it the open orbit of tensors having no zero
coordinate.

For a primitive integral tensor $z$ we write $H=\|z\|$. For an
integral $x=mz$ with $0<|m|H\le R$, a \emph{graph-lift velocity} is an
integral pair $(\dot x,\dot z)$ tangent to the conditions that $z$ lies on
the rank-one cone and $x\wedge z=0$, with coordinate radii $O(R)$ and
$O(H)$ respectively. Step~1
of the proof below shows that the open orbit has dimension $1+k(d-1)$, that
its acting split torus can be taken to have trivial stabilizer, and that it
has a top differential of dilation weight $d$ that extends to a resolution.

\begin{theorem}\label{glob:segre}
For every primitive integral tensor $z$ in the open orbit, the integral
tangent velocities satisfy
\[
\#\{v\in T_z\cap\mathbb Z^{d^k}:\|v\|\le r\}\ll_{d,k}(1+r)^d,\qquad 1\le r\le H.
\]
At such $x$ the graph-lift velocities number $O_{d,k}(R^d)$, where the
constant also depends on the radius multipliers. The primitive records up to
sign on the orbit number
\[
N_k(R)\sim \frac{c_d^k d^{k-1}}{(k-1)!}\,R^d(\log R)^{k-1},\qquad c_d=2^{d-1}/\zeta(d).
\]
\end{theorem}

In particular $d=4$ and $k=3$ give dimension ten, weight four, and a
necessary factor $(\log R)^2$ on this cone. For the standard product
anticanonical height this is the Manin order $B(\log B)^{k-1}$ with $B=R^d$,
as the end of the proof shows.

\begin{proof}
\emph{Step 1.} We establish the geometry. A nonzero decomposable tensor
determines its factor lines, which are recovered by slicing at a nonzero
entry. The affine cone is integral, as it is the closure of the image of the
tensor-product parametrization (on the nonzero coordinate charts the
rank-one flattening minors express each entry through ratios of one-slot
changes). The global scalar and the $k(d-1)$ independent diagonal ratios
relative to coordinate zero in each factor act simply transitively on the
indicated torus, with fixed integral diagonal infinitesimal generators.

The incidence variety of pairs $(x,[z])$ with $[z]\in X$ and $x$ in that line
is a resolution: it is closed in the product with the projective variety $X$,
smooth as the tautological line bundle, and isomorphic to the cone away from
the vertex.

In a chart with each factor normalized to a chosen coordinate
one, let $\lambda$ be the tensor entry at those coordinates and $u$ the
remaining ratios. The differential
\[
\lambda^{d-1}d\lambda\wedge\bigwedge du
\]
extends over $\lambda=0$. Indeed, change the chosen coordinate in one factor
to the one with ratio $t$. Then
$\lambda'=t\lambda$, and the ratio transformation has Jacobian $\pm t^{-d}$,
from one reciprocal and $d-2$ divisions by $t$. The extra $dt$ term
wedges to zero, so the initial rational form is regular in each chart up to
the sign of the chart ordering. It is nonvanishing away from the vertex and
has dilation weight $d$.

\emph{Step 2.} We bound the velocities at the top scale. Write
$z=\bigotimes_i u_i$ with primitive integer vectors $u_i$, absorbing a sign.
The product is primitive, since modulo any prime each factor is nonzero, and
the rational lines determine the vectors up to sign. Put $h_i=\|u_i\|$, so
that $H=\prod h_i$. Extend each primitive vector to a unimodular basis by the
Euclidean algorithm. In the tensor basis, by differentiation and dimension,
the tangent space is spanned by the original product and the tensors with
just one basis vector changed. Thus every integral tangent vector is an
integer radial multiple of $z$ plus single replacements by integral vectors
$p_i$, each determined modulo $\mathbb Z u_i$.

For $\|v\|\le C H$, freeze all slots other than $i$ at coordinates of maximum
size of the corresponding $u_j$. Dividing that slice by the signed product of
those coordinates gives $p_i+\alpha_i u_i$ of norm $\le C h_i$ for some real
$\alpha_i$. Rounding $\alpha_i$ gives an integral representative of norm
$\le(C+1)h_i$, so there are $O(h_i^d)$ possibilities per quotient. Once these
are fixed, the remaining radial integer has $O_C(1)$ choices, by taking
differences. This proves the bound $O_C(H^d)$ at radius $CH$.

\emph{Step 3.} We pass to smaller radii and to graph lifts. For smaller $r$,
let $a$ be the rank spanned by the integral tangent vectors in the radius-$r$
box. If $a\le d$, projection to $a$ suitably chosen coordinates is injective
there, which gives the claim. Otherwise take a maximal-volume list of $a$
vectors as in Lemma~\ref{glob:det}. Translate the entire radius-$r$ set by
all combinations of these vectors with coefficients $3j_i$,
$0\le j_i\le\lfloor H/r\rfloor$. The translates are disjoint by the
coordinate bound one, and lie in the radius-$(1+3a)H$ box. Hence the small
count is $O(H^d(r/H)^a)=O(r^d)$.

For a graph lift $(x,z)$, the differentiated proportionality is
$\dot x=m\dot z+\alpha z$, with $\alpha\in\mathbb Z$ by primitivity and
$\|\dot z\|\ll H$. For each of the $O(H^d)$ choices of $\dot z$ there are
$O(R/H)$ choices of $\alpha$. This gives $O(RH^{d-1})\le O(R^d)$.

\emph{Step 4.} We count the records. The number $A(T)$ of primitive factor
vectors up to sign with nonzero coordinates and norm $\le T$ is
\[
2^{d-1}\sum_{j\le T}\mu(j)\lfloor T/j\rfloor^d=c_d T^d+O_d(T^{d-1}\log(2T)).
\]
Indeed $\sum_{j\mid n}\mu(j)=\mathbf{1}_{n=1}$ by inclusion-exclusion, the
absolutely convergent series $\sum\mu(j)/j^d=1/\zeta(d)$ follows by
multiplication, and the floor error and the tail are bounded absolutely. Put
$a_h=A(h)-A(h-1)$. Partial summation gives
$\sum_{h\le T}a_h h^{-d}=dc_d\log T+O(1)$, since
$\int_1^\infty t^{-2}\log(2t)\,dt<\infty$. Hence for fixed $j\ge0$,
\[
\sum_{h\le R} a_h h^{-d}(\log(R/h))^j
=\frac{dc_d}{j+1}(\log R)^{j+1}+O_j((1+\log R)^j),
\]
by integrating against this partial sum (for $j=0$ use it directly).

The product decomposition is unique modulo factor signs, so
\[
N_1=A,\qquad N_k(R)=\sum_{h\le R}a_h N_{k-1}(R/h)\quad(k\ge2).
\]
For $k=2$ the propagated error is
\[
O\Bigl(R^{d-1}\sum_{h\le R}\log(2R/h)\Bigr)=O(R^d),
\]
since $a_h\ll h^{d-1}$ by shell counting and the sum is $O(R)$ by integral
comparison.

For $k\ge3$ the formula for powers of logarithms inductively
sends the previous error $O(T^d(1+\log T)^{k-3})$ to
$O(R^d(1+\log R)^{k-2})$, and multiplies the previous leading coefficient by
$dc_d/(k-1)$. This proves the asymptotic. All nonzero integral multiples
together still have this order, since $\sum_{m\ge1} m^{-d}<\infty$.

\emph{Step 5.} We identify the Manin order. By the same Jacobian
transformation $-K_X=\mathcal O(d,\ldots,d)$, so the product height is
$H^d$. The Picard rank is $k$. Removing one hyperplane from each factor gives
an affine space, which is factorial, so the boundary divisors generate
(restrict any divisor, subtract a principal divisor and take the closure);
lines in the factors show independence. Thus the exponent $k-1$ equals
$\rho-1$ for the Picard rank $\rho=k$, and it comes from summing over
relative factor sizes.
\end{proof}

\subsection{Field counts: multiplicity and the logarithm}

For a number field $K$ and $n\ge2$, count degree-$n$ extensions $L/K$ up to
$K$-isomorphism with fixed transitive permutation group $G\le S_n$ on the
embeddings and $D=\mathrm N_{K/\mathbb Q}\mathfrak d_{L/K}\le X$. The usual
counting conventions differ by fixed factors, as follows. Put
$C=C_{S_n}(G)$ and $N=N_{S_n}(G)$.

The embeddings of one field form a transitive Galois set, and after labeling
its equivariant permutations are exactly $C$. They come from field
automorphisms by precomposition. Indeed, the image of one chosen embedding
under such a permutation is fixed by its stabilizer, so it lands in the same
embedded field by the Galois correspondence, and it determines the
permutation. Thus there are $n/|C|$ embedded subfields per isomorphism class.

Starting with one labeling with image $G$, the other labelings with
precisely this image are obtained by $N$, and two give the same homomorphism
exactly when they differ by a centralizing permutation. Conversely, a
continuous surjection to this permutation group recovers the field up to
isomorphism by taking a point stabilizer. Consequently there are $|N|/|C|$
such surjections per class. These conversions preserve upper bounds, and
they preserve positive asymptotics after the constant is adjusted.

Write $a=a(G)=\min_{1\ne g\in G}(n-\#\text{cycles}(g))$, counting fixed points
as cycles; thus $a$ is the minimum index. Malle's
original scale is $X^{1/a}(\log X)^{b_M-1}$, where $b_M$ is the number of
orbits of minimal-index conjugacy classes under cyclotomic powering over $K$:
for $e$ the exponent of $G$, a Galois element taking $\zeta_e$ to
$\zeta_e^u$ acts by $[g]\mapsto[g^u]$.

\begin{theorem}\label{glob:klein}
For the regular Klein four group over $\mathbb Q$, $a=2$ and $b_M=3$. Let
$M(D)$ count the fields of discriminant $D$, and let
$S(X)=\#\{D\le X:M(D)>0\}$. Then
\[
S(X)\asymp \sqrt X,\qquad \sum_{D\le X}M(D)\asymp\sqrt X(\log X)^2,
\]
but $S(X)\max_{D\le X}M(D)$ exceeds $\sqrt X(\log X)^A$ by an unbounded
factor for every fixed $A$.
\end{theorem}

\begin{proof}
\emph{Step 1.} We describe the fields. Every nonidentity element is a double
transposition, fixed by odd powering. The three quadratic subfields have
distinct signed squarefree radicands $a_1,a_2,a_3$ with square product: the
three subgroups of index two give the subfields, and the product of any two
defining square roots produces the third squareclass. Conversely, any two
distinct nontrivial squareclasses generate such a field, and the unordered
triple determines it. In particular each prime dividing the product divides
exactly two radicands. Let $m$ be the product of its odd primes.

\emph{Step 2.} We determine the support. The basis
$1,\sqrt{a_1},\sqrt{a_2},\sqrt{a_3}$ spans a full integral lattice with
diagonal trace matrix $4\operatorname{diag}(1,a_1,a_2,a_3)$, by the sign
changes. Its index in the integers is a power of two, because signed sums of
the four conjugates of an integer isolate four times each basis component as
an algebraic integer. For a rational $q$, integrality of $4q\sqrt{a_i}$ gives
$(4q)^2a_i\in\mathbb Z$, hence $4q\in\mathbb Z$ by squarefreeness.

The basis discriminant is $4^4 a_1a_2a_3$, and passage to the full lattice
divides it by the square of the index. Hence $D=2^e m^2$ with $0\le e\le10$,
which gives the upper bound for the support. Conversely, for every odd
squarefree $1<m\le \sqrt X/32$ the radicands $-1,m,-m$ work, and different
$m$ give different odd parts. There are $\gg Y$ odd squarefree integers up to
$Y$: among the odd ones the number removed is at most
$Y\sum_{j\ge3}j^{-2}<Y/2$, with a fixed margin by strict integral comparison.

\emph{Step 3.} We bound the sum of multiplicities. Labeling the three
radicands gives three choices of omitted radicand for each odd prime, and
boundedly many choices at $2$ and at infinity. For squarefree $m$, the
number $3^{\omega(m)}$ counts the ordered factorizations into three positive
integers. Thus
\[
\sum_{D\le X}M(D)\ll\sum_{uvw\le\sqrt X}1\le\sqrt X(1+\log\sqrt X)^2,
\]
by summing over $w$ first.

For a matching lower bound take $u,v,w$ odd, squarefree, pairwise coprime and
$>1$, with $uvw\le Y=\sqrt X/32$, and radicands $uv,uw,vw$. At most six
triples yield the same field, since pairwise gcds recover the factors.
Consider dyadic intervals $[2^i,2^{i+1})$, $[2^j,2^{j+1})$, $[2^l,2^{l+1})$
with $i+j+l=\lfloor\log Y/\log 2\rfloor-3=:N$ and all three indices at least
$N/5$. A fixed positive proportion of the triples in such a box satisfy the
conditions, for large $N$.

Indeed, at odd primes $p$ the bad proportion is $\le6/p^2$, by the three
square events and the three shared-prime events, and the residue $(1,1,1)$
always works. A fixed cutoff and the Chinese remainder theorem give a uniform
positive limiting lower proportion, with oddness imposed. Above the cutoff
$M$ the proportion removed is $O(\sum_{j>M}j^{-2})$, since in $[L,2L)$ at
most $2L/q$ integers are divisible by $q$. This proves the assertion
uniformly as the minimum side grows. There are $\gg N^2$ such boxes (take
$i,j$ between $N/4$ and $N/3$), each of volume $2^N\asymp Y$.

\emph{Step 4.} We produce a large fiber. Let $m$ be the product of all odd
primes up to $z$, and put $k=\omega(m)$. The nontrivial complementary
factorizations $m=uv$ give $2^{k-1}-1$ distinct fields with triple $u,v,m$,
all at one of at most eleven discriminants up to $X=1024m^2$. Here
$k\gg z/\log z$, by \eqref{lim:chebyshev} with $l=\lfloor z/2\rfloor$. As $\log X\ll z\log z$, the
largest multiplicity among these discriminants exceeds every fixed power of
$\log X$ for large $z$.
\end{proof}

\begin{proposition}\label{glob:logs}
There are permutation groups over $\mathbb Q$ for which the logarithm
in Malle's original scale is too small even for an upper bound, and others for which a
proposed corrected logarithm is too large for an asymptotic.
\end{proposition}
\begin{proof}
\emph{Step 1.} We treat the first assertion. Kl\"uners~\cite[\S~2]{kluners-2005}
gives $\gg\sqrt X\log X$ for $C_3\wr C_2$ on two blocks of size three over
$\mathbb Q$, by towers over $\mathbb Q(\zeta_3)$ that exclude smaller groups.
Here a single block rotation has index two, two nontrivial rotations have
index four, and a block interchange has no fixed point, hence index at least
three. The two inverse single-rotation classes are interchanged by rational
cyclotomic powering. Thus $a=2$ and $b_M=1$.

For this group (6T5), Alberts, Lemke Oliver, Wang and
Wood~\cite[Corollary~1.4(d) with $n_1=3$, $n_2=2$, and the explicit 6T5
application of Theorem~1.11]{aloww-2025} give the positive asymptotic
$c\sqrt X\log X$. The block kernel $C_3^2$ is abelian and normal and contains
every minimal-index element, and the block quotient is $C_2$; this is their
explicit degree-six case. In the maximum in their computation one can use the
surjection for $\mathbb Q(\zeta_3)/\mathbb Q$, giving $b=2$.
They count embedded fields, and here $|C|=3$: commuting with the individual
rotations preserves each block and forces a rotation there, and commuting
with the interchange forces the rotations to agree. Thus even an
$O(\sqrt X)$ bound is false.

\emph{Step 2.} We treat the second assertion.
Wang~\cite[Example~1.1 and Lemmas~3.1 and~3.7]{wang-2025} treats
$G=C_3\wr C_4$ on four blocks of size three over $\mathbb Q$. Here $\ell=3$
is an odd prime and $d=4\ne2$ is the cyclic block order. For the auxiliary
finite field in the comparison take $q=5^{2j+1}$ arbitrarily large, coprime
to $|G|=324$ and acting by inversion on $\mu_3$. Lemma~3.1 gives
$b_T=\gcd(d,\ell-1)=2$ and $b_M=1$. In Lemma~3.7 the sole prime dividing this
gcd is $2$, with $v_2(d)=2>v_2(\ell-1)=1$. Thus the equal-exponent product is
empty, the extra exponent is $s=v_2(\ell-1)-1=0$, which gives Wang's exponent $b=1$.

Again only single-block rotations achieve index two. The quadratic
cyclotomic subfield cannot occur in a cyclic quartic field over $\mathbb Q$:
complex conjugation acts with order at most two, hence belongs to the unique
subgroup of order two and fixes its quadratic subfield, whereas
$\mathbb Q(\zeta_3)$ is imaginary. For the existence of the positive
asymptotic use also Alberts, Lemke Oliver, Wang and
Wood~\cite[Corollary~1.4(a)]{aloww-2025}, since $n_1=3$ and $n_2=4>2$.

With $a=2$ and Wang's $b=1$, this gives $\sim c\sqrt X$ for some $c>0$, also
for isomorphism classes: the embedded-field count and Wang's surjection count
differ from our count by the respective fixed factors $12/|C|$ and
$|N|/|C|$. The proposed extra logarithm would give an incorrect positive
asymptotic but a valid, weaker upper bound.
\end{proof}

Even with a correct candidate exponent, a numerical support bound
$O(X^{1/a})$ and individual bounds $M(D)\le E(D)$ alone force no fixed power
of the logarithm. For abstract nonnegative multiplicities on $D=j^a$, take
$\lfloor E(D)\rfloor$ for large $D$. Already the range $X/2<D\le X$ gives
$\gg X^{1/a}\exp((c_1/2)\log X/\log\log\log X)$, by counting $j$.
Theorem~\ref{glob:klein} gives an arithmetic example of the same
phenomenon.

\subsection{Rational points: closed and thin deletions}

We use relative multiplicative heights $H_K=H_{\rm abs}^{[K:\mathbb Q]}$. In
projective coordinates this is $\prod_v\max_i |x_i|_v$, with local absolute
values given by the Haar scaling factors (in particular the squared modulus at
a complex place). Write $N(U,B)$ for the number of $K$-points of $U$ with the
specified height at most $B$. For a smooth projective Fano variety of
positive dimension and Picard rank $\rho$ over $K$, the ordinary
anticanonical candidate scale is $B(\log B)^{\rho-1}$.

More generally, let $L$ be a big nef polarization in the ground-field
numerical divisor space $N^1(X)_K$, following
Lehmann--Tanimoto~\cite{lehmann-tanimoto-2017}. The Fujita invariant $a=a(X,L)$ is
the infimum of real $t$ for which $K_X+tL$ lies in the ground-field
pseudoeffective cone $\overline{\mathrm{Eff}}^1(X)_K\subset N^1(X)_K$. The
invariant $b=b(K,X,L)$ is the codimension in $N^1(X)_K$ of the minimal
supported face of $\overline{\mathrm{Eff}}^1(X)_K$ containing the class
$K_X+aL$.

For $L=-K_X$ the Fujita invariant is one, as one sees by intersecting with powers of
the ample class. The class $K_X+aL$ is then the origin, its minimal supported
face in $\overline{\mathrm{Eff}}^1(X)_K$ is $\{0\}$, and
$b=\dim N^1(X)_K=\rho$. Indeed, negative multiples of an ample class pair
negatively with its $(\dim X-1)$-st power, whereas effective divisors, and
hence their limits, pair nonnegatively.

A thin set here means a subset of a finite union of proper closed loci and of
images of rational points under dominant generically finite covers of degree
$>1$ from integral varieties, in characteristic zero. Such a set can be
dense: the squares in $\mathbb P^1(\mathbb Q)$ form an infinite thin set.

\begin{proposition}\label{glob:fano}
A closed subset of a smooth Fano variety can violate even the predicted
power. There is also a smooth Fano variety on which no nonempty Zariski open
subset has an upper bound of the predicted logarithmic order.
\end{proposition}
\begin{proof}
\emph{Step 1.} We treat the first assertion. On the smooth Fermat cubic
surface $\sum_{i=0}^3 X_i^3=0$ over $\mathbb Q$ (the partial derivatives have
no common projective zero), $X_0=-X_1$, $X_2=-X_3$ defines a line. The
conormal sequence of the hypersurface gives $K_X=\mathcal O_X(-4+3)$ by
determinants, so on the line the standard anticanonical height is
$\max(|u|,|v|)$ for a primitive pair. The calculation of $A(T)$ in the proof
of Theorem~\ref{glob:segre} with $d=2$ gives $\asymp B^2$ points, even after
removing finitely many points from the line.

\emph{Step 2.} We treat the second assertion, using
Batyrev--Tschinkel~\cite[Propositions~1.1--1.3 and
Theorem~3.1]{batyrev-tschinkel-1996}. Their specialization to
\[
X:\quad\sum_{i=0}^3 x_i y_i^3=0\quad\subset\mathbb P^3\times\mathbb P^3,
\qquad K\supset\mathbb Q(\sqrt{-3}),
\]
over a number field $K$, with the relative product-basis anticanonical height
$H_K(x)^3H_K(y)$, gives $N(U,B)\gg_{U,K} B(\log B)^3$ on \emph{every}
nonempty Zariski open $U$. For this height take all degree-three monomials in
$x$ times the individual $y_i$, so that the local maximum factors at every
place. Here the four coefficient linear forms are independent, the base has
dimension three, and the field contains the cube roots of unity.

The variety $X$ is a smooth Fano variety. The
$x$-partials $y_i^3$ cannot vanish simultaneously, projection to $y$
exhibits a projective plane bundle (the kernel of the surjection
$\mathcal O^4\to\mathcal O(3)$), and adjunction gives
$-K_X=\mathcal O(3,1)$, which is ample.

The rank is two. Over $y_0\ne0$ the bundle
trivializes by solving for $x_0$, and removing also $x_1=0$ leaves an affine
space. The two boundary divisors are irreducible: the first is a bundle over
a hyperplane, and the second is, over $y_0\ne0$, a hyperplane bundle whose
closure gives the other component. So the rank is at most two by the divisor
argument in the proof of Theorem~\ref{glob:segre}. Lines varying $x$ over a
fixed $y$, and lines varying $y$ with $x=(1,0,0,0)$ and $y_0=0$, prove
independence. The lower bound contradicts $O(B\log B)$.

\emph{Step 3.} We locate the thin set responsible for this lower bound.
Specialize to coefficients $[x_i]=[s_i^3]$ with all $s_i\ne0$ in $K$. This
set lies in the image of a degree-$27$ cover, obtained by base change under
coordinate cubing on the coefficient torus. After $y'_i=s_i y_i$ the source
there is a product with the smooth geometrically integral Fermat cubic
surface; smoothness excludes a factorization, since components of a
projective hypersurface would intersect. The source is integral, and the
base cubing is finite \'etale of degree $27$ there, a property preserved by
base change. By dominance and the density of rational torus points, these
coefficients are Zariski dense in the coefficient torus.

In the argument of~\cite{batyrev-tschinkel-1996} one can choose such a fiber
meeting $U$. Indeed, pull $U$ back to the product over the cubing torus; the
inverse image is a nonempty open subset there, by dominance. Its projection
contains a nonempty open subset of the parameter torus: over an algebraic
closure, fix the surface coordinate of any one point of that inverse image
and vary the parameter. Rational torus points over $K$ are dense, even
geometrically, by successive interpolation in one variable.

Batyrev--Tschinkel~\cite[Corollary~2.4]{batyrev-tschinkel-1996}, for a
smooth diagonal cubic surface whose four coefficients are nonzero cubes over
a number field containing $\mathbb Q(\sqrt{-3})$, gives the lower bound
$\gg B(\log B)^3$ on the nonempty open subset of the fiber, with
anticanonical height. On the fixed fiber $\mathcal O(3,1)$ restricts to
$\mathcal O(1)$, and the height changes by bounded factors. Thus the points
in this one thin image already give the lower bound on every nonempty open
subset, so the image on rational points is Zariski dense.
\end{proof}

The lower bound of Batyrev--Tschinkel~\cite{batyrev-tschinkel-1996},
$N(U,B)\gg_{U,K} B(\log B)^3$ on every nonempty Zariski open $U$, is
consistent with Theorem~\ref{fan:main}. That theorem proves the
upper bound $T\exp(C\Phi(T))$ with only $V_>(K)$ removed.
Numerically, for every fixed $A\ge0$ and $C>0$,
\[
(\log B)^A=\exp(A\log\log B)\ll\exp\!\left(C\frac{\log B}{\log\log\log B}\right),
\]
since $(\log\log B)(\log\log\log B)/\log B\to0$.

Geometrically, resolve a compactification of the degree-$27$
coordinate-cubing cover $g\colon Y\to X$ visible on the coefficient torus.
Its general fiber over the cubing parameters is the Fermat cubic surface, and
$L_Y=g^*(-K_X)$ restricts to the anticanonical class of that fiber. For
$t<1$ the restriction of $K_Y+tL_Y$ to a general fiber is a negative multiple
of its anticanonical class, so $a(Y,L_Y)\ge1$, while the Jacobian inequality
gives $a(Y,L_Y)\le1$. Thus $a(Y,L_Y)=1$, in the sense
of~\cite{lehmann-tanimoto-2017}. This cover with equal $a$-invariant
obstructs the sharp logarithmic exponent $B(\log B)^{\rho-1}$, but not the
triple-logarithmic weak Manin bound off $V_>(K)$; the upper bound for the
rational image of $Y$ off $V_>(K)$ follows directly from
Theorem~\ref{fan:main}.

\subsection{Pointwise estimates and global counts}

The examples of this section show what is needed to pass from pointwise
estimates to global counts. For a height inequality cutting out exceptional points, the needed statement
is quantitative. If the retained points number $O(M)$, then by nonnegativity
the full count is $O(M)$ \emph{if and only if} the discarded contribution is
$O(M)$. When one counts only a specified complement, every further discarded
part of that complement must still be bounded. Even a proper closed deletion
cannot always realize the desired target, by Proposition~\ref{glob:fano}. For
a retained asymptotic with a specified constant to persist unchanged, the
added contribution must be $o(M)$.

Counts also depend on the parametrization. On
$\mathbb P^1\times\mathbb P^1$, for instance, the distinction between affine
and projective lifts already matters, since scalar multiples are not extra
projective points. More generally, a $\mathbb Z$-box is not by itself a
bounded-height parametrization over $K$. Primitive integral coordinates
require that the fractional ideal generated by the coordinates be principal
(rescaling changes it only by a principal ideal), and units preserve
primitivity without changing the projective point. A single rational group
orbit can also miss part of the rational locus of a geometric orbit, as the
action $t\cdot x=t^2x$ on $\mathbb G_m$ over $\mathbb Q$ shows.

For an upper bound, the weighted excess criterion of Lemma~\ref{glob:cells},
or a suitable majorant summed over fibers as in Theorem~\ref{glob:klein},
suffices in its stated counting model. No limiting distribution enters that
criterion. A scalar asymptotic requires the correct mass and constant, not
merely the correct order of magnitude. It does not determine the
distribution in extra classes: assigning all objects the mark zero, or
alternating marks in order of height, leaves every scalar count unchanged.

In contrast, suppose one asserts asymptotics on every continuity set of a
prescribed limiting probability measure, with constants equal to the total
constant times the measures of the sets. Division by the total asymptotic
then gives equidistribution on those sets, so this formulation is strictly
stronger. Theorems~\ref{glob:segre} and~\ref{glob:klein} obtain sharp orders
by positive summation, without cancellation or distribution estimates.

\end{document}